\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Ordinary and uniform Turán densities of single hypergraphs},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\EE}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lo}{\mathsf{Lower}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\one}{\mathbf 1}
\newcommand{\fin}{\mathsf{FIN}}
\newcommand{\ord}{\mathrm{o}}
\newcommand{\unif}{\mathrm{u}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\cA}{\mathcal A}
\newcommand{\LL}{\mathsf{Pal}}

\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
Ordinary and uniform Turán densities\\
of single hypergraphs\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 29 December 2026
\end{center}

\noindent\textbf{Abstract.}
We characterize the ordinary Turán densities of single
forbidden hypergraphs over all uniformities as the reals in
\([0,1)\) admitting nondeterministic lower approximation
in exponential time. The same characterization holds for
\((k-2)\)-uniform density. Each value occurs in both spectra
for every sufficiently large \(k\). For fixed time exponent
\(c>0\) and fixed \(\xi>0\), the ordinary realization is
uniform on \([(1+\xi)p_k,1)\), where \(p_k=k!/k^k\),
and the uniform realization on \([\exp(-\tau_c k),1)\)
for some \(\tau_c>0\). On the ordinary interval the
values admitting a finite optimum are exactly the real
algebraic numbers. If a repeated color is required on
the optimal support, the least value is \(2p_k\) and
every algebraic number in \([(2+\xi)p_k,1)\) occurs.
For triples we answer a question of Conlon and Schülke
by realizing \(1/2\) as the ordinary density of a single
3-graph. We also realize \(1/2-1/(2n^2)\) for every
positive integer \(n\). The closure contains a right
neighborhood of \(4/9\), answering two questions of
Chen and Liu, and a left neighborhood of \(1/2\).

\section{The spectra of single forbidden hypergraphs}

A limit of densities of single forbidden graphs need not itself
be the density of any one graph. Chen and Liu~\cite[Theorem~1.1
and Corollary~1.2]{CL2} proved that for all sufficiently
large \(k\) the ordinary single-graph spectrum has closure
\(\{0\}\cup[k!/k^k,1]\). The spectrum itself is countable.
We determine its exact union over \(k\) and prove that each
member occurs for all sufficiently large \(k\). The criterion
is a time bound for computing lower approximations. It gives
the same set of numbers for the uniform problem.

For triples the distinction is visible at two classical
values. We construct one finite 3-graph of ordinary density
\(1/2\). We also find a right neighborhood of \(4/9\) and
a left neighborhood of \(1/2\) in the closure. The value \(4/9\) also has a structural meaning. It is
the smallest ordinary triple density with an optimal finite
pattern using a repeated color. An exact transformation
below \(1/2\) relates the two neighborhoods.

At the March 2011 AIM workshop Jacob Fox asked for a
transcendental Turán density, both for a single forbidden
hypergraph and for a family~\cite[Section~3, Question~2,
p.~9]{AIM}. Examples are now known in both settings.

To prescribe the value in advance we must select one finite
graph that works at every precision. In our construction
this graph enforces a test on every finite prefix of a
single infinite sequence.

\subsection{Exact realization over all uniformities}

For a finite \(k\)-uniform hypergraph \(H\) with an edge, let
\(\pi(H)\) be the limit of the largest edge density of an
\(H\)-free \(k\)-graph as its order tends to infinity.
We forbid copies as subgraphs. Write \(\pi_{k-2}(H)\) for
the supremum of the \(d\) such that, for every \(\eps>0\),
there are arbitrarily large \(H\)-free \(k\)-graphs \(G\) on
\(n\) vertices satisfying
\[
 |E(G)\cap K_k(J)|\ \ge\ d|K_k(J)|-\eps n^k
\]
for every \((k-2)\)-graph \(J\) on the same vertices.
Here \(K_k(J)\) consists of the \(k\)-sets all of whose
\((k-2)\)-subsets belong to \(J\). Denote the two sets of
values, for one forbidden \(H\) at a time, by
\(\Pi_k^\ord\) and \(\Pi_k^\unif\).

A real \(b\in[0,1]\) belongs to \(\lo(c)\) if a nondeterministic
Turing machine on input \(1^m\) halts on every branch in time
\(O(2^{cm})\), outputs a dyadic rational in \([0,1]\) on
each branch and satisfies
\begin{equation}\label{eq:lower}
             b-2^{-m}\le\max_{\rm branches}\ \text{output}\le b .
\end{equation}
Here \(c>0\), \(m\) is a positive integer, and the implicit
constant is allowed to depend on the machine. We use a fixed
finite number of tapes per machine and explicit binary fractions.
There is no requirement that the best branches for different
precisions be compatible. In particular a two-sided approximation in
polynomial time suffices. Compute two more places, subtract the
error bound, round down and clip at zero.

Write
\[
             \mathcal L=\bigcup_{c\ge1}\lo(c),
             \qquad p_k=\frac{k!}{k^k}.
\]
A positive ordinary density is at least \(p_k\). Indeed a
\(k\)-partite forbidden graph has density zero by
Erdős's complete partite theorem~\cite[Theorem~1]{Erdos}.
Otherwise a balanced complete \(k\)-partite graph avoids it.

\begin{theorem}\label{var:main}
For each \(c>0\) there are \(C_c>0\) and \(k_c\) such that
\[
           [C_c p_k,1)\cap\lo(c)\subseteq\Pi_k^\ord
                      \qquad(k\ge k_c).
\]
Consequently
\[
 \bigcup_{k\ge3}\Pi_k^\ord
 =\bigcup_{k_0\ge3}\bigcap_{k\ge k_0}\Pi_k^\ord
 =\mathcal L\cap[0,1).
\]
\end{theorem}

\begin{theorem}\label{var:sharp}
For every \(c>0\) and \(\xi>0\), there is a \(k_0(c,\xi)\)
such that
\[
            [(1+\xi)p_k,1)\cap\lo(c)\subseteq\Pi_k^\ord
                         \qquad(k\ge k_0(c,\xi)).
\]
\end{theorem}

Theorem~\ref{var:main} has a direct proof. To obtain
Theorem~\ref{var:sharp} we change just the part of the
construction that produces the smallest densities.
The threshold on \(k\) may grow as \(\xi\) decreases.
The endpoint \(p_k\) itself is attained by an expansion of
a clique, as recalled in Section~\ref{sec:tools}.
Li and Liu~\cite[Theorems~1.1(i) and~1.2(i)]{Spectrum}
proved that for \(k\ge4\) the ordinary jumps form
\([0,p_k)\), using the spectrum of arbitrary forbidden families.

For \(0<x<1\) put \(k_*(x)=\min\{k\ge3:p_k\le x\}\).
If \(x\) belongs to \(\mathcal L\), write \(m(x)\) for the
least \(k\ge3\) with \(x\in\Pi_k^\ord\).
For fixed \(c\) and all sufficiently small positive
\(x\in\lo(c)\),
\[
       k_*(x)\le m(x)\le k_*(x)+1.
\]
Indeed \(p_k/p_{k+1}=(1+1/k)^k\to e\), so we can apply
Theorem~\ref{var:sharp} with \(\xi=1/2\) at \(k=k_*(x)+1\).
Stirling's formula gives
\[
       m(x)=\log(1/x)+\tfrac12\log\log(1/x)+O(1).
\]
Here and below unmarked logarithms are natural.

\begin{theorem}\label{uni:main}
For every \(c>0\) there is a \(\tau_c>0\) such that
\[
 [\exp(-\tau_c k),1)\cap\lo(c)\subseteq \Pi_k^\unif
                   \quad\text{for all sufficiently large }k.
\]
Consequently
\[
 \bigcup_{k\ge3}\Pi_k^\unif
 =\bigcup_{k_0\ge3}\bigcap_{k\ge k_0}\Pi_k^\unif
 =\mathcal L\cap[0,1).
\]
\end{theorem}

In these three theorems the threshold on \(k\) is independent
of the target value and its machine. The two forbidden graphs
may differ. The uniform range stays above \(4k^{-k}\) for
all sufficiently large \(k\). Below this latter threshold
Li and Liu~\cite[Theorem~1.4(i)]{Spectrum} proved finite
attainment for uniform density. Their algebraicity
conclusion includes the endpoint \(4k^{-k}\).

\begin{corollary}\label{var:families}
Every ordinary or \((s-2)\)-uniform density of a nonempty
finite family of \(s\)-graphs with an edge in each member,
\(s\ge3\), occurs in both single-graph spectra for every
sufficiently large \(k\).
\end{corollary}

\begin{proof}
The sampling argument of Proposition~\ref{prop:approx}
applies to the whole finite family. In the ordinary formula
take the homomorphic images of all its members. In the
uniform formula the palette theorem applies to families
as stated in~\cite[Theorem~1.4]{LSWZ}. Check the finitely
many prohibitions simultaneously in the sampling algorithm.
This keeps the branch time polynomial in the size of the
sample. Each value is less than one by considering any
one forbidden member, so Theorems~\ref{var:main}
and~\ref{uni:main} apply.
\end{proof}

\subsection{Exact values and limits for triples}\label{sec:tripleintro}

The preceding thresholds depend on the time bound. They
give no test for whether the ordinary spectrum at \(k=3\)
contains the rational number \(1/2\). The distinction
between prescribed values and limits already matters here.

Conlon and Schülke~\cite[Theorems 1.1 and 1.2, p.~2]{CS} found
a sequence of single densities tending to \(1/2\) from below
and, for each \(\varepsilon>0\), one in
\([1/2,1/2+\varepsilon]\). In the paragraph after Theorem 1.2
they singled out the question whether \(1/2\) itself belongs
to \(\Pi_3^\ord\). Their subsequent work~\cite[Theorems 1.2 and 1.3]{CS2}
gave infinitely many accumulation points. We prove exact
attainment at \(1/2\).

\begin{theorem}\label{low:thm:half}
The single-graph spectrum \(\Pi_3^\ord\) contains
\(1/2,\ 4/7,\ 5/8\) and \(2/3\).
\end{theorem}

For five parts, the natural construction iterates the
complete five-partite 3-graph inside each part. With balanced
parts its density after \(h\) levels tends to \((1-25^{-h})/2\)
as the order grows. The main step is to find one finite
obstruction valid at every depth. Theorem~\ref{low:thm:qsub}
does this for substitutions with five to eight parts.

For \(x<1/2\) write \(u(x)=(1-2x)^{-1/2}\) and put
\[
 T(x)=\frac12-\frac1{2(u(x)+2)^2}.
\]

\begin{theorem}\label{low:thm:linktransfer}
For \(x\in\Pi_3^\ord\cap[3/8,1/2)\), we have \(T(x)\in\Pi_3^\ord\).
\end{theorem}

For comparison, Ai, Ding, Liu and Yang~\cite[Theorem 1.1]{ADLY}
give the ordinary triple transfers
\(x\mapsto 1-(1+(1-x)^{-1/2})^{-2}\) and
\(x\mapsto 4/(3-x)^2\). Both send \(4/9\) above \(1/2\).
The new operation stays below \(1/2\). Since \(u(3/8)=2\),
\(u(4/9)=3\) and \(u(T(x))=u(x)+2\), we obtain
\begin{corollary}\label{low:cor:integer}
For every positive integer \(n\),
\(\tfrac12-\tfrac1{2n^2}\in\Pi_3^\ord\).
\end{corollary}

The starting values are \(0\) for a single edge, \(3/8\) for
the 3-uniform expansion of the graph \(K_5\), and \(4/9\) for
\(\{123,124,125,345\}\) by Füredi, Pikhurko and
Simonovits~\cite{FPS}. We verify the expansion formula in
Section~\ref{sec:tools}. The translation also acts on
limits, which gives a second use for it.

\begin{theorem}\label{low:thm:main}
There are \(\varepsilon,\eta>0\) such that
\[
 [4/9,4/9+\varepsilon]\ \cup\ [1/2-\eta,1/2]\subseteq\overline{\Pi_3^\ord}.
\]
In particular \(\overline{\Pi_3^\ord}\cap(4/9,4/9+\delta)\) has Hausdorff dimension
one and positive Lebesgue measure for every \(\delta>0\).
\end{theorem}

This answers both questions of Chen and Liu on the local
size of the closure at \(4/9\)~\cite[Section~8, p.~22]{CL1}.
They asked for positive Hausdorff dimension and, more
strongly, for a right interval starting there. Their Theorem 1.4 gives a sequence of
single densities \(4/9+1/(9n)+O(n^{-3})\). Their construction of
an interval uses a five-part operation that moves the values away
from \(4/9\). For arbitrary forbidden families, Li and
Liu~\cite[Theorem 1.2(ii)]{Spectrum} obtain the entire interval
\([5/16,1]\). Here each approximant uses one finite forbidden
3-graph. The countability of \(\Pi_3^\ord\) makes passage to the
closure essential here.

The right interval at \(4/9\) comes from varying the
internal graphs in a collection of disjoint blocks in a
cone. The translation \(u\mapsto u+2\), together with
\(u\mapsto5u\) from the five-part construction, carries
this interval to a full left neighborhood of \(1/2\) in
the closure.

\subsection{A terminal interval at each fixed uniformity}

At a given \(k\), a slower growth rate for the computation
already permits exact realization on an interval below one.

\begin{theorem}\label{thm:main}
For each \(k\ge3\) there is a \(b_k<1\) such that, for every
positive rational \(c<1/32\),
\[
       (b_k,1)\cap\lo(c)\ \subseteq\
                          \Pi_k^\ord\cap\Pi_k^\unif .
\]
The forbidden graphs may differ. For fixed \(k,c\), given a
machine with a specified time bound and the promise that its
value lies in this interval, both graphs can be constructed
effectively.
\end{theorem}

In particular this includes \(\lo(1/128)\), all polynomial-time
computable reals in the interval, and hence all its real
algebraic numbers. For a fixed algebraic number one can bisect
a rational isolating interval for a square-free polynomial,
using exact arithmetic with linearly many bits per evaluation.
Other examples are \(1-1/(j\pi)\) and \(1-\exp(-\sqrt2)/j\)
for sufficiently large integers \(j\), by the arctangent series
in Machin's formula and the exponential series. Conversely each
single-graph density in either problem belongs to some
\(\lo(C)\), with \(C\) depending on the graph
(Proposition~\ref{prop:approx}).

\subsection{Finite palettes}

For triples, the role of finite optimal constructions can
be seen in the two numbers
\[
                         1-\frac{2\pm\sqrt2}{n}.
\]
For every sufficiently large integer \(n\), both occur as
ordinary and uniform densities of single triple systems.
The larger has a finite optimal palette in each problem.
For the smaller, every realization requires arbitrarily
many colors to approach the optimum. We will also give two
graphs with the same rational density, one admitting a finite
optimum and the other approaching that value at a prescribed
rate.

A palette \(P\) on a finite nonempty set \(I\) is a set of
allowed ordered \(k\)-tuples of colors in \(I\). Entries may
repeat. A \emph{pattern} will mean a symmetric palette, closed
under every permutation of the positions. Write \(\Delta_I\)
for the probability simplex on \(I\). Put
\[
 \Lambda_P(z)=\sum_{(i_1,\ldots,i_k)\in P}
                         z_{i_1}\cdots z_{i_k},\qquad
 \lambda(P)=\max_{z\in\Delta_I}\Lambda_P(z).
\]
Thus \(\lambda(P)\) is the largest acceptance probability of
\(k\) independent draws with a common law. A map between
palettes preserves tuples. We write \(Q\to P\) for the existence
of such a map. A palette is rainbow if every allowed tuple has
distinct entries. We identify a \(k\)-graph with its symmetric
rainbow palette.

For ordinary density a palette admissible for \(H\) is a
pattern \(P\) with \(H\not\to P\). For uniform density it is
any palette \(P\) for which \(H\) has no face coloring. Such
a coloring orders the vertices and assigns a color to every
\((k-1)\)-set. On each edge the faces, obtained by deleting
one vertex at a time in increasing order, must give a tuple
of \(P\). In either problem let \(s_N(H)\) denote the largest
\(\lambda(P)\) among admissible palettes on at most \(N\)
colors. The supremum over \(N\) is the density, as recalled
in Section~\ref{sec:tools}. We say there is \emph{finite
attainment} if equality holds for some \(N\).

Write \(\LL_k\) for the set of Lagrangians of finite patterns,
\(\LL_k^{\rm all}\) for those of all finite palettes, and
\(\Pi_{k,\rm att}^\sigma\) for the single-graph values having
at least one realization with finite attainment, where
\(\sigma=\ord,\unif\). Let \(\cA\) be the real algebraic numbers
and set
\[
 \cA_3=\{b\in\cA:b\text{ is its largest real conjugate}\},
 \qquad \cA_k=\cA\quad(k\ge4).
\]

\begin{theorem}\label{thm:finite}
For each \(k\ge3\), on \(I_k=(b_k,1)\) after increasing
\(b_k\) if necessary,
\[
 \LL_k\cap I_k=\LL_k^{\rm all}\cap I_k
 =\Pi_{k,\rm att}^{\ord}\cap I_k
 =\Pi_{k,\rm att}^{\unif}\cap I_k
 =\cA_k\cap I_k .
\]
For each such \(b\) a single pattern \(P\) of value \(b\)
is admissible for both realizations. Its maximizing vector
is unique, has full support and has all coordinates in
\(\Q(b)\). In particular the weights are rational for rational
\(b\). Moreover one can take \(P\) to be a simple
\(k\)-graph, with the same assertions on the weights.
\end{theorem}

The field assertion is sharp since the value is a polynomial
over \(\Q\) in the weights. In particular every number field
\(K\subset\R\) occurs as the field of both the value and the
optimal weights. In the chosen embedding take a generator in
\(I_k\) with all its other real conjugates smaller, by weak
approximation and avoidance of the finitely many proper
intermediate fields. The restriction in degree three
comes from a statement independent of hypergraphs. The maxima
of rational cubics on rational simplices are precisely
\(\cA_3\). Allowing a specified class in a blowup to be
partitioned again changes this comparison.

\begin{theorem}\label{thm:recursive}
For every \(b\in\cA\cap I_3\), after a possible further
restriction of \(I_3\), a single forbidden triple system has
ordinary density \(b\) witnessed by a finite rule with
recursion. More precisely, one outer partition and repeated
use of one fixed finite pattern in marked parts give
admissible finite patterns with values tending to \(b\).
\end{theorem}

\subsection{Finite ordinary optima at small densities}

There is a second threshold in the ordinary problem if we
require a finite optimal pattern to use a repeated color.
Let \(\Pi_{k,\rm rep}^{\ord}\) consist of the values for
which some single forbidden graph has an admissible finite
optimal pattern with a tuple repeating a color in the
positive support. All entries of this tuple must have
positive weight. We allow other optimizers.

\begin{theorem}\label{var:algebraic}
For every \(k\ge3\),
\[
 \min\Pi_{k,\rm rep}^{\ord}=2p_k .
\]
Fix \(\xi>0\) and let \(J_{j,k}=[(j+\xi)p_k,1)\)
for \(j=1,2\). For all sufficiently large \(k\),
\[
 \begin{aligned}
 \Pi_{k,\rm att}^{\ord}\cap J_{1,k}
     &=\cA\cap J_{1,k},\\
 \Pi_{k,\rm rep}^{\ord}\cap J_{2,k}
     &=\cA\cap J_{2,k}.
 \end{aligned}
\]
For some \(\eta=\eta(\xi)>0\), each algebraic value
in the smaller interval
\[
           [(1+\xi)p_k,\exp(-(1-\eta)k)]
\]
admits a simple optimizing graph.

\end{theorem}

To see the lower bound, let the distinct colors of one
tuple have multiplicities \(m_i\). Give them masses
\(m_i/k\). The permutations of this tuple alone give
\[
                p_k\prod_i\frac{m_i^{m_i}}{m_i!}.
\]
Each factor with \(m_i\ge2\) is at least two. Thus below
\(2p_k\) any finite optimal pattern restricts on its
positive support to a simple graph. The remaining
inclusion in \(\cA\) follows by real quantifier elimination.
The converse requires two different inputs. Near \(p_k\)
we start with a simple optimal graph. Near \(2p_k\)
we preserve a repeated pair. In either case the number
of colors of the input can be arbitrarily large, even
after the final uniformity has been fixed.

For triples \(2p_3=4/9\). The two intervals of
Theorem~\ref{low:thm:main} admit a more precise description
in terms of their optimizing graphs. Let \(\mathcal S_3\)
consist of the ordinary densities \(\pi(F)\) for which
there is a finite simple 3-graph \(G\) with
\(F\not\to G\) and \(\lambda(G)=\pi(F)\).

\begin{corollary}\label{low:attained}
For some \(\varepsilon,\eta>0\),
\[
 [4/9,4/9+\varepsilon]\subseteq\overline{\mathcal S_3},
 \qquad
 [1/2-\eta,1/2]\subseteq
                    \overline{\Pi_{3,\rm rep}^{\ord}} .
\]
Moreover \(\tfrac12-\tfrac1{2n^2}\in\Pi_{3,\rm rep}^{\ord}\)
for every integer \(n\ge3\).
\end{corollary}

These assertions concern the approximants. The exact
realization of \(1/2\) uses recursion of unbounded depth.

\subsection{Decision problems and rates of approximation}

We use \(\Sigma^0_2\) for predicates of the form
\(\exists i\,\forall j\,R(x,i,j)\) with \(R\) decidable,
and \(\Pi^0_1\) for a single universal quantifier. The inputs
below are individual finite \(k\)-graphs with an edge.
Completeness is with respect to computable many-one reductions.

\begin{theorem}\label{thm:complexity}
For each fixed \(k\ge3\) and either density, rationality and
algebraicity are each \(\Sigma^0_2\)-complete, even with the
output values in any prescribed nonempty open subinterval
of \(I_k\). For each rational \(p\in I_k\), equality to \(p\)
is \(\Pi^0_1\)-complete, with hardness even under the promise
that the density is at least \(p\).
\end{theorem}

We also allow countably many colors with a probability vector
and the same rule of independent draws. Finite palettes are
included. A countable optimum is an admissible countable
palette with a vector attaining the density.

\begin{theorem}\label{thm:attain}
For each fixed \(k\ge3\) and either density, deciding whether
there is a finite optimal admissible palette is
\(\Sigma^0_2\)-complete. Hardness holds in every prescribed nonempty open
subinterval of \(I_k\), even for graphs with a countable
optimum.
\end{theorem}

The last theorem concerns the given graph. Theorem~\ref{thm:finite}
instead asks for the existence of some graph at a given value.
In the next theorem the same graph is used at every \(N\).
The exponent may be chosen independently of the prescribed value.

\begin{theorem}\label{thm:gap}
Fix \(k\ge3\), integers \(D>b\ge2\) and
\(\nu=2\log_bD-1\). Put \(r=\max(6,\lceil\nu+2\rceil)\).
There is a \(b_{k,\nu}<1\) such that for every positive
rational \(c\) with \(4(r+2)c<1\), each
\(\beta\in(b_{k,\nu},1)\cap\lo(c)\) has both realizations
of Theorem~\ref{thm:main} satisfying
\begin{equation}\label{eq:sharp}
             \beta-s_N(H)=\Theta_H(N^{-\nu})
                      \qquad(N\ge1).
\end{equation}
Each admits a countable optimal palette. In decreasing order
of the weights, every countable optimum has tail mass
\(\sum_{i>n}p_i=\Omega_H(n^{-(\nu-1)/2})\), and one has
the matching upper bound.
\end{theorem}

For \(\nu=1+u/v\) with positive integers \(u,v\), take
\(b=2^{2v}\) and \(D=2^{2v+u}\). Thus every rational power
greater than one occurs, including at polynomial-time
computable densities. Taking \(D=b+1\) and \(b\) large
recovers, throughout the original class \(\lo(1/128)\),
a deficit at least \(c_H N^{-1-\eta}\) for any given
\(\eta>0\), on a terminal interval depending on \(k,\eta\).
Corollary~\ref{cor:summable} gives the exact summability
threshold for the weights of countable optima.

\subsection{Prior results and proof strategy}

Li, Liu and Liu~\cite[Theorem 1.2]{LLL} obtained transcendental
ordinary densities for finite families in sufficiently large
uniformities. Liu's formalization~\cite{Green} gives a single
triple system with transcendental ordinary density, using the
Green function of a quadrant. Li and Liu~\cite[Theorem 1.1]{LU}
gave a finite family with transcendental uniform density for
\(k=14\,484\,112\). Their polynomial transformation
\cite[Theorem 1.1]{LL} preserves transcendence on passing to
a single forbidden graph.

Liu and Pikhurko~\cite[Theorem 1.2]{LPdeg} proved unbounded
algebraic degree for ordinary densities of finite families.
Xiao and Yang~\cite[Theorem 1.1]{XY} realized generators of
every real number field as ordinary single-graph densities
arbitrarily close to one. Teschke~\cite[Theorem A]{Tes} obtained
sequences of single triple systems with uniform density of
any fixed degree at least two approaching \(1/2\). For
certain stars he also identified a maximizing weight ratio
generating the same field as the value~\cite{Stars}.
Light~\cite[Theorem~1]{Light} constructed a strictly
decreasing infinite sequence in \(\Pi_3^\unif\).
Liu and Pikhurko~\cite{LP} proved a terminal interval theorem
for arbitrary forbidden families. Li, Liu and Pikhurko~\cite{LLP}
treated uniform intervals. Chen and Liu~\cite{CL1,CL2}
obtained an interval in the closure of the ordinary single-graph
spectrum and determined the closure for large uniformities.

Li and Liu established undecidability of comparison for
uniform density at high uniformity~\cite{Und}. Their Turing
universality theorem~\cite[Theorem 1.1]{TU} encodes halting
in the optimality of a specified ordinary blowup for each
\(k\ge3\), and rules out every finite simple blowup in the
halting case. Our finite palettes allow repeated colors in
a tuple, including in the ordinary problem. Theorem~\ref{thm:attain}
quantifies over their sizes and weights. Its hard instances
can all be chosen to admit a countable optimum. For uniform triples,
King, Piga, Sales and Schülke~\cite[Section 8, p.~36]{KPSS}
report an announcement by Lamaison and Wu of an example
without a finite maximizing palette. Ai et al.~\cite{Ai}
give sharp finite-color bounds for specified forbidden
palettes. In~\eqref{eq:sharp} the number of colors varies
for a fixed forbidden graph, with unrestricted weights.

There are two relevant precedents for replacing a family by
a single graph. Li and Liu~\cite[Theorem 1.1]{LLtwo} construct
one connected graph for all nondegenerate position systems at
once. At a system of parameters \(t,p\) the value \(a\) is
sent to \(1-(q_t+(1-a)^{-1/p})^{-p}\), where the choices of
\(q_t\) can depend on an order bound for the forbidden graphs.
Their Lemmas 2.1 and 2.2 pass through minimum completion
probabilities in a relation with separate domains for the
different face sizes. For ordinary density,
Li and Liu~\cite[Theorem 7.2]{TU} allow a join parameter depending
only on \(k,h\) for families admitting strong \(h\)-colorings,
even with certain regular deletions among the outer edges.
Here strong means that all colors on each edge are distinct.
Li and Liu~\cite[Theorem~1.2]{Structures} also obtained
the exact ordinary values \(1-M^{1-k}\) for each \(k\ge3\)
and all sufficiently large integers \(M\). In their
construction one may first prescribe the stability number,
a positive integer or infinity, and then take \(M\)
sufficiently large.

We seek the exact value specified in advance. In the computational
construction we choose a join parameter \(q\), invert its map
\(\Phi_{q,k}\) on the target and only then construct the inner
problem. Increasing \(q\) afterwards to fit a large witness would
change the answer. Section~\ref{sec:tools} uses a product in
which the threshold for \(q\) depends on a bound for inner cliques
and the number of positions that we need to read in one factor.
We also control finite palettes when passing back from the
product. The two graphs we construct may differ. The requirement
of a common graph for all systems with fixed transformations in
\cite[Question 7.4]{LLtwo} and the hierarchy by family size at fixed uniformity
asked about by Baber and Talbot~\cite[Question~26]{Pik}
have different quantifiers from Corollary~\ref{var:families}.

For the computational construction we use the root codes and
matching penalties of Li and Liu~\cite{TU}. A weighted path
records a sequence of digits. Eliminating its vertices from
the far end gives nested intervals. The digits affect the
value at exponentially decreasing scales, so an accepting
computation for each prefix can select a prescribed real
without computing a particular digit expansion.

An error far out in a computation could still change an early
digit. With a penalty \((u-v)^2\) per step, a descent from
weight \(x\) to zero in \(j\) equal increments costs only
\(x^2/j\). We require each outward step in the computation
to double the weight up to a controlled error. Looking back
from a failure, the errors now enter with geometrically
decreasing coefficients. Sections~\ref{sec:verify}--\ref{sec:machine}
implement this construction. We then change the path so that
stopping it is free, and use this change to characterize
finite attainment. A separate branching construction controls
the number of colors.

For the finite patterns, the obstruction already appears in
one-variable calculus along a line through two critical
points. We prescribe the values and gradients at all embeddings
of \(\Q(b)\) and then implement the polynomials by zero-one
rules. The key uniform bound is on the number of exceptions
when one label varies with the other positions fixed.
Appendices~\ref{sec:critical}--\ref{sec:single} treat the finite
case. Appendices~\ref{sec:recursive} and~\ref{sec:all} show
how a marked recursive class changes the comparison between
critical values.

The proofs over all uniformities occupy
Sections~\ref{var:outer}--\ref{uni:final}. There are two
different costs to control. At the sparse end, even changing
the number of outer labels by one can move the density past
the target. Section~\ref{var:outer} first reaches a long interval
at an intermediate uniformity. A common bound for the
number of colors of the intermediate graphs permits a
second step. Moving one outer label to the inner graph
then suffices to make successive images overlap. Classes
with prescribed edge counts take us the rest of the way
to a constant multiple of \(p_k\).
Section~\ref{var:near-edge} brings the constant arbitrarily
close to one by splitting the edges of any simple graph
into groups after adding auxiliary vertices. In each
group the edges with large extension weights at one level
form a partite graph.

The other cost is that of a missing test. A computation of
length exponential in a prefix of \(i\) digits may use a table
on \(2^i\) positions in each of many coordinates. Erasing
the initial entry could make a false computation pass at
negligible cost. In Sections~\ref{var:inner}--\ref{var:long}
we encode the initial conditions and the transitions together.
Rejection then forces enough erasures to pay for discarding
the entire unverified tail. For the uniform problem an
additional difficulty is that the color on a face can vary
with the other vertices of its edge. Sections~\ref{uni:sparse}
and~\ref{uni:model} enforce consistent readings by finite
arrays of edges. Theorem~\ref{uni:power} transfers the resulting
interval to larger uniformities while preserving the
optimization at each color bound.

Sections~\ref{low:sec:triple}--\ref{low:sec:filling} return
to the ordinary spectrum for triples. They can be read
directly after Section~\ref{sec:tools}. Here it is
essential to control the structure of colorings of a product,
even when the density being prescribed is too small to
allow many auxiliary labels.

Our earlier work on algebraic densities~\cite{Alg} supplied
finite patterns and a marked recursive construction.
For the realization near one,
Theorem~\ref{thm:finite} now gives simple graphs as
optimizers. The reduction requires a spare label of
weight zero. Lemma~\ref{lem:rigid-support} gives a
bounded obstruction with this label still present,
by distinguishing colors using links on the positive
support. Interpolating the combined objective at
a rational choice of the total group mass also gives the
field of the optimal weights. The right interval at \(4/9\)
was proved in~\cite{Low}, with the connectivity and
bounded-witness arguments corrected in its version 1.1.
Here the five-part substitution and the transformation
below \(1/2\) extend that interval result to the other
endpoint. The proof of Theorem~\ref{thm:main} extends the
fixed-uniformity exponent \(1/128\) of~\cite{Comp} to each
positive rational \(c<1/32\). For unbounded uniformity
the local tests must accommodate every fixed exponent.

One detail in the computation is essential even for a
fixed exponent. The input must be read on the square of
the correct computation. Section~\ref{sec:verify} uses
the correction in version 1.1 of~\cite{Comp}, identifying
the bottom input arrow with a child and forcing the remaining
arrows up the stem. Appendix~\ref{app:old} gives a
counterexample to Lemmas 2.1(i) and 4.1(ii) of version 1.0.

\section{Palette bounds and products}\label{sec:tools}

\subsection{Density formulas and optimal supports}

For a single \(k\)-graph \(H\) we have
\begin{align}
 \pi(H)&=\sup\{\lambda(G):G\text{ a finite }k\text{-graph},
                                           \ H\not\to G\},
                  \label{eq:hom}\\
 \pi_{k-2}(H)&=\sup\{\lambda(Q):Q\text{ a finite palette},
                 \ H\text{ has no face coloring by }Q\}.
                  \label{eq:face}
\end{align}
For \eqref{eq:hom}, blowups give the lower bound. For the
reverse direction forbid all simple homomorphic images of
\(H\), a finite list. Above the density of the list by a
fixed amount, sampling a fixed number of vertices and
counting embeddings gives \(\Omega(n^{v(J)})\) labeled copies
of some image \(J\). The partite hypergraph of these embeddings
contains every fixed complete partite grid by the theorem of
Erdős~\cite[Theorem 1]{Erdos}, giving a blowup of \(J\) containing \(H\).
Thus the list has the same density as \(H\), and uniform
weights give the upper bound. Formula~\eqref{eq:face} is the
palette theorem of Lin, Sun, Wang and Zhou~\cite[Theorem
1.4]{LSWZ}. Rational approximation and replacing colors by
clones give the displayed weighted version.

Indeed, pull back all tuples along the projection onto the
original colors, with multiplicities proportional to rational
weights. Projection preserves face colorings. In the ordinary
formula we may also use every admissible symmetric palette
with repetitions. Replace each color by \(l\) equal clones,
discard tuples repeating a clone and project to the original
palette. This loses at most \(\binom k2/l\) by a union bound.
The same approximation works without symmetry.

A fact used for both formulas is that an optimum of minimum
support covers every pair of distinct colors on its support.
If two such colors never occur together in a supported tuple,
varying their masses \(t,s-t\) at fixed sum gives a polynomial
\[
   C+\sum_{d=1}^k \big(a_d t^d+b_d(s-t)^d\big),
               \qquad a_d,b_d\ge0 .
\]
It is convex on \([0,s]\), so an endpoint is also optimal,
contrary to minimality. This argument allows repeated
entries and applies again after deletion.

For example, expand the graph \(K_{s+1}\), \(s\ge k\),
by adding \(k-2\) new vertices to each pair, disjoint
for different pairs. The resulting \(k\)-graph maps
to \(G\) exactly when \(G\) has \(s+1\) vertices
whose pairs are all covered by edges of \(G\).
A minimum optimal support of order at most \(s\) gives
value at most \((s)_k/s^k\) by the elementary symmetric
means, where \((s)_k=s(s-1)\cdots(s-k+1)\). A larger
one receives the expansion. Since the complete \(k\)-graph
on \(s\) vertices avoids it, \eqref{eq:hom} gives density
\((s)_k/s^k\) with a simple optimizer. Taking \(s=k\)
gives \(p_k\), and taking \((k,s)=(3,4)\) gives \(3/8\).

\subsection{The outer transformation}

Consider inner palettes whose Lagrangians have supremum
\(\alpha<1\).

Add \(q\) distinct outer labels. Allow every tuple meeting
these labels that does not repeat any outer label, without
any restriction on its other entries. Keep the original
rule on inner tuples. Call the resulting palettes targets.
Equalizing the \(q\) weights maximizes their elementary
symmetric polynomials at a fixed total. Thus the supremum
of the target Lagrangians is
\begin{equation}\label{eq:join}
 \beta=\Phi_{q,k}(\alpha)=\max_{0\le t\le1}
      \left(\alpha t^k+\sum_{j=1}^k\binom kj
       \frac{(q)_j}{q^j}(1-t)^j t^{k-j}\right),
\end{equation}
where \(t\) is the inner mass and
\((q)_j=q(q-1)\cdots(q-j+1)\), with \((q)_0=1\).
For \(q\ge k\) we have \(1-\binom k2/q<\beta<1\). The
first bound follows from the union bound at \(t=0\) and
the strictly positive derivative there. For the other bound,
if \(t<1\) a repeated outer label has positive probability,
and if \(t=1\) the inner value is strictly below one.

For any fixed rational \(c_\sigma>0\) set
\(T_q(u)=\Phi_{q,k}(c_\sigma u)\) on \(0\le c_\sigma u\le1\).
The objective has derivative
\(k((q)_{k-1}/q^{k-1}-(q)_k/q^k)>0\) at \(t=0\).
For fixed \(q\) compactness bounds all optimizing \(t\)'s
away from zero. Evaluating at optimizers for the two inputs
gives a \(c_q>0\) with
\begin{equation}\label{eq:lowerslope}
 c_q(v-u)\le T_q(v)-T_q(u)\le c_\sigma(v-u)\qquad(v\ge u).
\end{equation}
The map is semialgebraic over \(\Q\).

As \(q\) runs through all sufficiently large integers, the
images under \(\Phi_{q,k}\) of any nondegenerate open interval
with closure in \((0,1)\) cover a terminal interval. Indeed
for \(\alpha\) in this compact closure put \(c=\binom k2\).

Expanding the falling factorials gives, uniformly in \(t\),
\[
           1-\frac cq(1-t)^2-(1-\alpha)t^k+O_k(q^{-2})
\]
for the objective. The maximum of
\(2ct/q-(1-\alpha)t^k\) is attained for large \(q\) at
\(t=(2c/(k(1-\alpha)q))^{1/(k-1)}\).
Dropping \(-ct^2/q\) gives an upper bound and evaluating
at this \(t\) gives a matching lower bound to first order
in the gain. Hence
\begin{align}
 \Phi_{q,k}(\alpha)
  &=1-c/q+D_k(\alpha)q^{-1-1/(k-1)}
                         +o(q^{-1-1/(k-1)}),\notag\\
 D_k(\alpha)&=2c(1-1/k)
                   \left(\frac{2c}{k(1-\alpha)}\right)^{1/(k-1)} .
 \label{eq:near}
\end{align}
The difference of the coefficients at the endpoints is
positive. This term dominates the \(O(q^{-2})\) change of
the main term between consecutive \(q\)'s, since \(k\ge3\).

\subsection{Products of finite witnesses}\label{sec:profiles}

Put \(c=\binom k2\) and \(\gamma=1-c/q\).
A palette covers a pair if some tuple contains both colors.
A clique of order \(t\) consists of \(t\) colors supporting
all ordered \(k\)-tuples of distinct members. Products of
palettes use the relations coordinatewise.

Here is the finite selection argument used throughout. Let
\(\beta>\gamma\). Suppose every rainbow palette of value
above \(\beta\) covering all pairs contains a bounded induced
subpalette with some property \(\mathcal P\), preserved under
enlargement inside that palette. Choose \(n_0\ge k\) with
\[
                     (n_0)_k\beta/n_0^k>\gamma .
\]
Add the colors of a sample of size \(n_0\) to the bounded
witness. Some such sample gives value above \(\gamma\), since
the expected score of its empirical weights is at least
\((n_0)_k/n_0^k\) times the original optimum, by keeping just
the distinct sample positions.

List the rainbow palettes \(A_i\) within the enlarged bound
with property \(\mathcal P\) and \(\lambda(A_i)>\gamma\).
Extend each to \(E_i\) by covering every uncovered pair with
a tuple using \(k-2\) fresh colors, private to that pair.
List every ordered choice of the two positions for each
pair, repeating \(A_i\) as needed. Put
\begin{equation}\label{eq:W}
                         W=\prod_i E_i .
\end{equation}
Then \(W\to Q\) for every finite \(Q\) with
\(\lambda(Q)>\beta\). First pass to a rainbow palette above
\(\beta\) mapping to \(Q\) by cloning. Restrict it to the
support of a minimum-support optimum, which covers pairs.
Find \(A_i\) in it as above. Its pair witnesses allow one
extension \(E_i\) to map to the palette, and projection onto
that factor proves the assertion. The list is nonempty
since the one-color full palette has value one. We can
duplicate one factor to have at least two. This argument
also works throughout in the symmetric rainbow category,
with unordered edges as extensions and a large complete
graph for nonemptiness.

We shall sometimes require a witness to survive arbitrary
deletion of at most \(q\) colors. If after each such deletion
a certificate using at most \(T\) colors exists, take one
certificate, branch over deleting any one of its colors
and repeat through depth \(q\). Include all auxiliary colors
of each certificate. Their union has order at most
\(T\sum_{j=0}^q T^j\). A deletion meeting every certificate
would supply a new deleted color at each level along a branch.
Thus one certificate survives intact. The same proof works
for several simultaneous requirements by using the union
of their certificates at each node.

\subsection{Separation of outer labels}\label{sec:separation}

We need a bound independent of the number and orders of
the factors. We give the argument from the product method
of Li and Liu~\cite[Lemmas 3.2--3.5 and Proposition 3.8]{LL}
in the form used in~\cite{Alg}. Let \(W\) be a product
as in \eqref{eq:W}, with at least two factors. Suppose
\(\phi\) assigns each color of \(W\) one of \(q\) outer
labels or the designation inner. No tuple repeats an outer
label, and at most \(b\) members of any clique are inner.
The same conclusions will apply if each inner assignment
also carries more information.

Choose optimal probability vectors \(\mu_i\) on \(A_i\), with
supports \(X_i\), and put \(\mu=\bigotimes_i\mu_i\). On \(X_i\)
join two labels if they can be completed in \(E_i\) in
\emph{every} ordered pair of distinct positions. Call this
symmetric relation \(G_i\). For a fixed label in the support,
the sum over positions of its conditional acceptance probabilities
in \(A_i\) is \(k\lambda(A_i)\), by stationarity on the support.
For a prescribed position of this label and another position,
the mass of impossible partners is bounded by one minus the
corresponding conditional probability. Summing over the ordered
position pairs gives missing mass at most \(k(k-1)c/q\) in
each row of \(G_i\).

We use three estimates. In the second, \(\alpha\) denotes
the measure of a set for that estimate only.
\begin{enumerate}
\item There are symmetric Markov kernels on \(G_i\), stationary
for \(\mu_i\), with norm at most \(\rho=C_1/q\) on mean-zero
functions. In any nonempty product of them, sets of measures
\(a,b\) with no transition between them satisfy \(ab\le\rho^2\).
\item An independent set of measure \(\alpha\ge24\rho^2\)
in such a product has a coordinate section of conditional
measure at least \((\alpha/\rho)^{3/2}/4\).
\item For \(t=\lfloor q^{1/(k+2)}\rfloor\), each \(A_i\)
has a probability distribution on ordered \(t\)-cliques with
every position of law \(\mu_i\).
\end{enumerate}
Here and below independence of a set means absence of a
transition between any two of its points.
For the first assertion, if \(\epsilon\) bounds the missing
row masses, start with the kernel
\((1-\epsilon)\one_{G_i}\) relative to \(\mu_i\).
The deficits lie between \(\epsilon\) and \(2\epsilon\).
They admit a transport supported on \(G_i\) by weighted Hall.
A nonempty set of measure at most \(\epsilon\) has demand
at most \(2\epsilon^2\) and neighbors of total deficit at
least \(\epsilon(1-\epsilon)\). A larger set reaches every
column. Symmetrize the transport. The missing kernel and
the correction have norms at most \(\epsilon\) and
\(2\epsilon\) by their line sums. On mean-zero functions the
constant kernel vanishes, giving the claim with
\(C_1=3k(k-1)c\). The mean-zero bound persists in products by
orthogonal decomposition according to the nonconstant
coordinates. Subtracting the means in the two indicators
gives \(ab\le\rho\sqrt{ab}\).

For the second assertion, write \(f\) for the indicator,
\(g_i=\EE[f\mid x_i]-\alpha\), \(g=\sum_i g_i\), and
\(V=\EE g^2\). Terms with at least two nonconstant coordinates
have norm at most \(\rho^2\) under the product operator. The
zero transition integral of \(f\) against itself gives
\[
           0\ge\alpha^2-\rho V-\rho^2\alpha,\qquad
                       V\ge\alpha^2/(2\rho).
\]
If \(M\) is the largest section measure, \(|g_i|\le M\).
Independence of the centered \(g_i\), followed by Hölder's
inequality applied to \(\EE[fg]=V\), gives
\[
     \EE g^4\le M^2 V+3V^2,\qquad
     V^4\le\alpha^3(M^2V+3V^2).
\]
Since \(V^2/\alpha^3\ge6\), we obtain
\(M^2\ge V^3/(2\alpha^3)\ge\alpha^3/(16\rho^3)\).

For the third assertion, prescribe one positive-weight label
and sample the remaining \(t-1\) positions independently.
On any \(k\) positions the sum of the failure probabilities over
all orders is \(k!(1-\lambda(A_i))\). If the prescribed label
is involved, this follows by summing its \(k\) conditional
probabilities with multiplicity \((k-1)!\). Thus failure has
probability at most \(k!\binom tk c/q<1/t\), counting repeated
entries as failures since \(t\ge k\). To see why one can impose the marginals exactly,
apply fractional matching duality to the \(t\)-cliques
contained in \(X_i=\supp\mu_i\), with capacities \(\mu_i\)
on \(X_i\). If no matching saturates them, there
is a nonnegative fractional cover of cost less than \(1/t\).
Subtract its minimum \(b\) from all weights and divide by
\(1-tb\). This keeps the cost below \(1/t\) and makes some
label have weight zero. This label belongs to \(X_i\), so we can prescribe it
in the experiment.
The expected cover sum is below \((t-1)/t\), although with
probability greater than \((t-1)/t\) it is at least one.
This contradiction gives the matching. Weight each clique
by \(t\) times its matching weight and order it uniformly.

\begin{lemma}\label{lem:profiles}
Given \(b\) and any fixed \(l\ge k\), once \(q\) is sufficiently large,
there is a coordinate \(j\) for which one can choose \(l\) points \(w_1,\ldots,w_l\) in the product
of the other supports forming a clique in every coordinate,
such that for distinct labels \(x,x'\) of \(A_j\) the two lists
\[
           (\phi(x,w_a))_{a=1}^l,\qquad
           (\phi(x',w_a))_{a=1}^l
\]
have no individual outer label in common.
\end{lemma}

\begin{proof}
Sample the cliques just constructed independently in the
factors and align their positions. At most \(b\) aligned positions can have the inner
designation by hypothesis.
Each aligned position
has law \(\mu\). Thus the mass marked inner is \(o(1)\).

The fiber in the product of supports of each individual outer label
is independent. Indeed, simultaneous completion of any
transition would repeat an outer label. Call an outer label heavy if its mass
is at least \(q^{-5/4}\). The other outer labels together carry
at most \(q^{-1/4}\). Each heavy outer label has some section of
measure \(\Omega(q^{-3/8})\) by the second assertion. Assign
it to the resulting coordinate and slice. Any other section
on that coordinate is cross-independent from the chosen
one, by pair coverage and completion in the other factors.
Its measure is \(O(q^{-13/8})\). Thus the assigned slices
cover mass \(1-o(1)\).

Write \(n_i\) for the number of heavy outer labels assigned to
coordinate \(i\), and \(s_i\) for the mass of the union of
their slices in \(X_i\). We have
\[
      \sum_i n_i\le q,\qquad \prod_i(1-s_i)=o(1),\qquad
      s_i\le C_2 n_i/q,\qquad
      s_i^2\le(1+O(1/q))n_i/q .
\]
To verify the last two estimates, the mean conditional
degree of a label of weight \(p\) is at most
\((1-p)^{k-1}\) by the rainbow condition. Thus the largest
weight is \(O(1/q)\). For two independent samples the
collision probability is \(S_2=\sum_x\mu_i(x)^2\). The sum
of intersections of pairs of the \(\binom k2\) collision
events is \(O(S_2/q)\), since both \(\sum_x\mu_i(x)^3\)
and \(S_2^2\) have this bound. Consequently
\(cS_2-O(S_2/q)\le1-\lambda(A_i)<c/q\).
Now use Cauchy--Schwarz.

Since \(\sum_i s_i\le C_2\) and the product tends to zero,
some \(s_j=1-o(1)\). Otherwise \(-\log(1-s_i)\) would be
bounded by a fixed multiple of \(s_i\) along a subsequence.
Hence \(n_j=(1-o(1))q\).

In the product of the other factors call a point bad for an outer label \(r\) if on
the line through it at least two distinct labels of \(A_j\)
map to \(r\). This definition includes zero-weight labels.
The bad set is independent, by using different occurrences
on two lines and covering their pair in \(E_j\). For a heavy
outer label assigned to \(j\), it is also cross-independent from
its chosen section, since one of the occurrences differs
from the chosen label. Thus the union of all bad sets has
measure at most
\[
                    q\,O(q^{-13/8})+o(q)\,O(1/q)=o(1).
\]
A sample of aligned cliques in the other factors therefore
has at least \(l\) good positions for some outcome.
Two distinct labels cannot share an outer label at any one good
position. If they share it at two different positions, cover
the pair in \(E_j\) and complete the corresponding positions
in the other cliques. This would also repeat an outer label.
\end{proof}

\section{Local verification with increasing weights}
\label{sec:verify}

\subsection{Relations and their costs}

A datum is a vertex with one of finitely many types and a
nonnegative weight \(x_v\). A relation used below has a set
\(V\) of target types and disjoint sets \(U_1,\ldots,U_\ell\)
of source types, called slots, all disjoint from \(V\).
We use the same notation for the corresponding vertex sets and
put \(U=\bigcup_j U_j\). The relation is a partial function
\(f:U\to V\) which is injective on each slot. Its cost is
\begin{equation}\label{eq:relation}
 D_f=\sum_{v\in V}\left(x_v-\sum_{u:f(u)=v}x_u\right)^2
              +\sum_{u\in U\setminus\operatorname{dom} f}x_u^2 .
\end{equation}
A single slot gives a partial matching. No slots give
\(\sum_{v\in V}x_v^2\). We allow many relations on the same
vertices.

We test implications that use only specified types and the
presence of finitely many arrows. For example, if two specified
walks from a common vertex both exist, their endpoints must
agree. A violation is witnessed by the two walks and distinct
endpoints. We also use the reverse requirement of distinctness.
When we describe a test on a diagram, it is applied whenever
all its displayed arrows are present. An arrow that is missing
will be charged by \eqref{eq:relation}. Only a finite list of
finite diagrams will be used for each input. Deleting arrows
or vertices preserves validity. In particular we do not require
a positive-weight vertex to have an outgoing arrow as a
condition for validity.

We will often send \(u\) to \(v\) with the intended inequality
\(x_v\ge x_u\). Use one slot for \(u\) and one extra slot
of a fresh type. A vertex of this last type, used nowhere else,
can supply the difference at \(v\), or all of \(x_v\) when
there is no ordinary incoming arrow. We call it a slack
vertex. Omission of the arrow out of \(u\) costs \(x_u^2\)
regardless of the slack. Each such instruction uses a separate
relation. We allow a union of types at either end when their
roles agree. Splitting into finitely many cases below always
uses the type of the source to select the required relation.

For a step from \(u\) to a child \(v\) requiring
\(x_v\ge2x_u\), send \(u\) to two intermediate vertices \(u_1,u_2\)
by two such instructions, with separate new target types.
Use these two types as two slots in a third relation to the
child type, with a third, slack slot. If both routes from \(u\)
to a child exist, require that they end at the same vertex.
Take the same child along both routes in a realization. All
tests involving this step can be written with its two routes.
For each of the four possible children use separate relations.

Let \(E\) be the sum of costs of the verification relations,
including their intermediate steps and slack slots, and put
\(\delta=\sqrt E\). A required single arrow out of a vertex
of weight greater than \(\delta\) exists and reaches weight
at least \(x_u-\delta\). From weight greater than
\(2\delta\), both routes to each required child exist and
\begin{equation}\label{eq:doubling}
                 x_v\ge2x_u-3\delta .
\end{equation}
Indeed each intermediate weight is at least \(x_u-\delta\)
and the error in the last sum is at most \(\delta\).

\subsection{A test for all initial segments}

Fix an integer \(r\ge6\), put \(R=2^r,\ a=64R^2\),
and use the digit alphabet \(\{0,\ldots,a\}\).
A path starts at a vertex of type \(X_*\) and continues with
vertices of alternating odd and positive even types, carrying
digits \(d_1,d_2,\ldots\). The sets of types in these two
classes are denoted by \(X_1,X_2\). A finite flag will also
be part of their types. The successive arrows are two partial
matchings
\begin{equation}\label{eq:spine}
                 X_*\cup X_2\longrightarrow X_1,\qquad
                        X_1\longrightarrow X_2.
\end{equation}
A path from \(X_*\) cannot repeat a vertex, by injectivity
and the absence of an arrow into \(X_*\). We charge these
two relations separately from \(E\). The notation \(p_i\)
refers to path vertices beginning with \(p_0\), of weights
\(x_i\).

Fix a universal nondeterministic one-tape machine on a tape
with a left endpoint. The input comprises a program on one
track and a word in reverse order on another. The program
may include fixed parameters. It is convenient to have an
accepting state in which the head has returned to the left
endpoint and stays there. We say a word of length \(i\) passes
if some computation accepts in at most \(2^i-1\) steps using
the first \(2^i\) cells. For \(1\le i<i_0\) replace this test
by an arbitrary specified finite table. Choose \(i_0\ge2\)
large enough to fit the program, its delimiter and the input
delimiter for every \(i\ge i_0\).

\begin{lemma}\label{lem:verification}
There are finite types and verification relations, independent
of the program, the table and \(i_0\), with the following
properties. The finite tests on these relations may depend on
all three inputs.
\begin{enumerate}
\item If \(x_j>10\sqrt E\) for \(0\le j\le n\), every nonempty
initial segment of \(d_1\cdots d_n\) passes.
\item If all these segments pass and
\(0\le x_{j+1}\le x_j/40\), we can choose the prescribed path flags
and extend the path by verification vertices with \(E=0\). The total weight, including
the path, is at most \(1000x_0\).
\end{enumerate}
In the second assertion we may add isolated vertices of any
type. A set of such vertices with squared weights summing to
\(\eta\) adds at most \(O(\eta)\) to the total cost.
\end{lemma}

\begin{proof}
We give the construction in detail because the size of the
computation being verified is unbounded. The flag on \(p_i\)
is off for \(i<i_0\) and on from \(i_0\) onwards. Give
\(p_0\) the off flag. On paths starting at \(X_*\), check the
first \(i_0\) steps by the finitely many path tests of lengths
up to \(i_0\), including the table where applicable. Forbid a
change from on to off. These are tests of existing steps only.

\smallskip
\noindent\textit{Squares of addresses.}
Send \(p_i\) by a single instruction to the root of a tree.
Nodes have the parity of \(i\), the path flag, an indication
of whether they are the root, and a leaf or internal status.
Only the root belonging to \(p_0\) starts as a leaf. Require
these conventions at path attachments and transmit the parity
and flag unchanged to children. An internal node has the
four steps described in \eqref{eq:doubling}, indexed by
\(\epsilon=(\epsilon_1,\epsilon_2)\in\{0,1\}^2\). Its children
are nonroots and record their last bits. At depth \(j\) the
two strings of bits give a row and column in
\(\{0,\ldots,2^j-1\}\), most significant bit first. Two
flags per coordinate record whether all bits so far are zero
or all are one. They start true and are updated by conjunction
with the corresponding bit test.

At every nonroot impose single instructions \(N_1,N_2\)
for cyclic increase of the row and column, respectively.
Separate each by the last bit in that coordinate, with the
opposite bit at the target. Think of \(N_d\) on a root
as the identity, requiring no arrow. Require leaf status
to agree across each horizontal or vertical arrow. For a child
step \(C_\epsilon\) check
\begin{equation}\label{eq:grid}
 N_d C_\epsilon(v)=
 \begin{cases}
 C_{\epsilon\oplus e_d}(v),&\epsilon_d=0,\\
 C_{\epsilon\oplus e_d}(N_dv),&\epsilon_d=1 .
 \end{cases}
\end{equation}
Here \(e_d\) changes bit \(d\) and \(\oplus\) denotes addition
modulo two. These equations are tests on bounded diagrams.
Whenever the steps are present they prove by induction that
the \(N_d\)'s act on the addresses as addition with carry.
The two cyclic shifts connect the entire square. Thus all
addresses of a given depth have the same leaf status. We can
pull labels back to the square of addresses, whether or not
all addresses have different images.

\smallskip
\noindent\textit{Height and input.}
Call the nodes at address \((0,0)\) the stem, as recognized
by the zero flags. On each internal stem node require a
single instruction \(P\) to a stem node of opposite path
parity. Split this instruction according to parity.
At consecutive path attachments require \(P\) to send the
new root to the preceding root. Write \(C=C_{(0,0)}\).
Require \(Cv\) to have the leaf status of \(Pv\), and,
if the two are internal, check
\[
                         P(Cv)=C(Pv).
\]
Consequently the stem on the \(i\)-th tree has length \(i\)
in steps. In fact, if the preceding stem has length \(i-1\),
the new stem is internal up to depth \(i-1\), and its child
there is a leaf. Together with \eqref{eq:grid} this proves the
height of the full tree. The base tree consists of its root.

The input must be read on the very square reached from the
path vertex. A first-row flag and a first-column flag identify
the origin within a square, but many squares can have such an
origin. We therefore start at the end of the stem, where one
child step reaches the actual origin. The two digit labels
below let us read the word in reverse order from there.

On every internal stem node \(v\), even with the flag off, put
digits \(b(v)\) and \(\sigma(v)\). At the root attached to
\(p_i\), \(i\ge1\), set \(b=d_i\). Require \(b(Cv)=b(v)\)
when \(Cv\) is internal, and impose
\[
 \sigma(v)=
 \begin{cases}
   \sigma(Pv),& Pv\text{ is internal},\\
   b(v),& Pv\text{ is a leaf}.
 \end{cases}
\]
Write \(v_0,\ldots,v_i\) for the stem of tree \(i\), starting
at its root. The height comparison identifies \(Pv_j\) with
the node at depth \(j\) on the preceding stem for \(0\le j<i\).
Only the last of these images is a leaf. Thus the first
\(i-1\) internal nodes copy their \(\sigma\) digits from the
preceding tree and the last receives \(d_i\). Induction from
\(i=1\) gives \(\sigma(v_j)=d_{j+1}\) for \(0\le j<i\).

With the flag on, use a single instruction \(I\) from internal
stem nodes to leaves in row zero. Test equality of endpoints
in the diagrams
\[
 Iv=
 \begin{cases}
  Cv,& Cv\text{ is a leaf},\\
  N_2(I(Cv)),& Cv\text{ is internal}.
 \end{cases}
\]
The first test fixes \(Iv_{i-1}=v_i\). Inducting upwards and
using~\eqref{eq:grid} gives
\(Iv_j=N_2^{\,i-1-j}v_i\), the leaf at column \(i-1-j\)
of row zero in this tree. Only the displayed local equalities
are tested. The long walk is their consequence. At \(Iv\)
require the input digit \(\sigma(v)\), and when \(v\) is
the root require the delimiter at \(N_2(Iv)\). Thus columns
\(0,\ldots,i-1\) read \(d_i,\ldots,d_1\), and column \(i\)
holds the delimiter, since \(i<2^i\).

On row zero require the delimiter and every subsequent blank
to be followed by a blank, except at the last column. Use
the same rule on the program track. From each leaf with
both zero flags on an enabled square, check the program
and its delimiter along a forward \(N_2\) walk, including
at least one step even for an empty program. This test can
depend on the program. The two digit labels enlarge the
fixed type list but require no additional relation.

\smallskip
\noindent\textit{Acceptance.}
On the leaves of an enabled tree give each address a tape symbol,
with a possible head state and, at a head, the chosen legal
transition. In row zero put the initial head at column zero,
no other heads, and blank work tracks. Between each two
successive rows, excluding the wrap from the last, check
the new symbol and head at a column using the old cell and
its two neighbors. Indeed the old head, if at the cell,
writes the indicated symbol. The new head and state come
from exactly the old head staying there or moving into it,
with the prescribed convention at zero. Reject moves beyond
the right wall and conflicting arrivals. The boundary flags
remove the nonexistent neighbors. This finite rule can be
tested by forward \(N_2\) arrows on windows of at most
three cells and \(N_1\) on the central cell. Induction gives
one head on every row. Require the accepting head at column
zero in the last row. Conditions on one type alone can be
incorporated by omitting disallowed types from the finite
alphabet. All remaining restrictions involve arrows. Isolated
vertices therefore create no violations.

\smallskip
\noindent\textit{Cost of an incomplete certificate.}
Suppose \(x_j>10\delta\) up to \(n\). The corresponding tree
roots have weights greater than \(9\delta\). At every internal
node reached, both routes to each child must exist. By
\eqref{eq:doubling} all reached nodes have weights greater
than \(9\delta\), so all their prescribed ordinary outgoing
arrows also exist. The grid and stem inductions are now
valid. More explicitly, construct each full level whose
predecessor is internal. Equation~\eqref{eq:grid} gives the
shifts on the new level, which determine the common status
there from the stem. The preceding tree supplies the stem
comparison until the desired height is reached. For the input
induction, the base \(v_i\) is a reached leaf. Once \(I(Cv)\)
is a reached leaf, its weight exceeds \(9\delta\), so its
\(N_2\) arrow exists and stays on the reached level by
\eqref{eq:grid}. Thus the next equality for \(Iv\) is tested.
This argument uses no lower bound on the weight of an
unidentified image. The program walk, delimiter check and
transition windows likewise use only reached leaves.
This proves the first assertion.

Conversely take disjoint address trees and use the indicated
maps on the addresses, including \(P\) to the preceding tree
at equal depth along the stem. On an enabled tree the
\(I\)-images occupy distinct columns \(0,\ldots,i-1\).
All maps are injective on their respective source slots. Put weight \(2^j x_i\) at
every depth \(j\) of tree \(i\). Give each intermediate vertex
its parent's weight. The shifts preserve weights. The backward
comparison from depth \(j\) reaches weight
\(2^j x_{i-1}\), and the input arrow reaches weight \(2^i x_i\).
Both are at least \(2^j x_i\). Give each target the slack needed to make its
residual zero. Put accepting histories on the enabled squares.
The mass in the trees is bounded by
\[
         \sum_{i=0}^n x_i\sum_{j=0}^i8^j
             \le \frac87 x_0\sum_{i\ge0}(8/40)^i .
\]
There are eight intermediate vertices per internal node,
and at each tree vertex at most ten incoming relations that
could require slack. Indeed there are the attachment, at
most four child relations, the two shifts, the comparison
and the input relation. Each intermediate vertex needs at
most its own weight in slack. This proves the stated generous
bound, since even \(27(10/7)+40/39<40\) accounts for the
trees, intermediate vertices, slack and path together.
Finally \eqref{eq:relation} gives
the estimate for isolated vertices, since there are only
finitely many relations.
\end{proof}

\section{An optimization on triple systems}
\label{sec:links}

\subsection{Roots and declared types}

We realize all the costs of Section~\ref{sec:verify} by
ordinary edges. For a triple system with probability weights
use the score
\[
                       \sum_{e}\prod_{v\in e}x_v .
\]
It is one sixth of the normalized density of the corresponding
weighted blowup. The construction uses the disjoint matchings
in root pairs of Li and Liu~\cite[Section 3]{TU}. We need
several sources at the same target in \eqref{eq:relation}.
A missing pair between sources will supply the cross term.

Fix the types and relations in Lemma~\ref{lem:verification}.
Add a type \(N\) and enough unused types to give \(m\) types
in total. We take \(m\) a sufficiently large multiple of
\(24\), with
\[
                              h=m^2/24 .
\]
There are \(h\) root labels. A rooting assigns some of these
labels to distinct vertices and treats every remaining
vertex as data. Only one vertex may occupy each root label.
The following rules define validity. The underlying triple
systems admitting a valid rooting will be called models.

Allow all root triples and no triples of data. On the full
set of \(h\) labels take \(m\) edge-disjoint perfect matchings
\(M_c\), one per type. For example, use cyclic shifts between
equal halves. A datum has candidate type \(c\) if its link
on root pairs avoids \(M_c\). Require a nonempty candidate
set. A single candidate declares the type. Multiple candidates
make the datum ambiguous. At one root allow any pair involving
an ambiguous datum. The following one-root rules and all
relations use declared data only.

By default a root allows precisely the pairs of different
types. Reserve disjoint groups of roots for the following
exceptions. Group sizes are constants fixed independently
of \(m\).
\begin{enumerate}
\item Reserve one root \(*\) for the pair of types \(X_*,N\).
Of these cross pairs it permits a star, with at most one
center in \(X_*\). We call the center, when used, the marked
vertex.
\item Give each relation \(f\) a group of roots. Add all
within-type pairs for each type in \(U\cup V\). Replace the
cross pairs between \(U\) and \(V\) by the arrows of \(f\).
More precisely the union of the pairs between \(U,V\)
actually present at these roots must give a partial function
injective on each slot. At every root of the group forbid
a pair of sources with the same image. All other rules at
this group start from the ordinary different-type rule.
The relations so read must satisfy the finite tests above.
\item Each of the two path relations in \eqref{eq:spine}
has \(a\) roots. Each verification relation has \(10^6Ra\)
roots. In addition use a relation with no slots on
\(X=X_*\cup X_1\cup X_2\) with \(2Ra\) roots. For each
\(j=1,\ldots,a\) use a one-root relation with no slots on
the path types of digit at least \(j\), excluding \(X_*\).
\end{enumerate}
All statements of permission allow edges to be omitted.
An empty group of actual root vertices supplies no arrows.

Validity is inherited by taking subgraphs with the restricted
rooting. Indeed, candidate sets only grow upon deletion, so
a datum still declared keeps its type. Any forbidden occurrence
has a bounded witness. To witness a declaration we may keep
all present roots and the datum's incident root pairs.
All further failures involve finitely many specified arrows,
types, incidences or coincidences. Their verification uses
only the endpoints in the test and the roots. Thus a bound
\(w\) on the number of vertices of a witness is computable
from the tests. It may depend on the program, even though \(h\)
and the number of types do not.

\subsection{The score identity}

Write \(z_r\) for a root weight, set to zero for an absent
root, \(y_c\) for a type mass when all data are declared,
\(s=\sum z_r\) and \(t=1-s\). Use \(e_i\) for the elementary
symmetric polynomial of degree \(i\). Put
\[
 \ell_c(z)=e_2(z)-\sum_{ij\in M_c}z_i z_j,\quad
 Z_f=\sum_{r\ {\rm in\ the\ group\ of}\ f}z_r,\quad
 L=z_* y_N .
\]
For any set of types \(S\) use \(y(S)=\sum_{c\in S}y_c\).
Define
\begin{align}
 P_0(z,y)={}&e_3(z)+\sum_c y_c\ell_c(z)+s e_2(y)
                    -z_* y_{X_*}y_N \notag\\
 &+\sum_f Z_f\left(\frac12\sum_{c\in U_f\cup V_f}y_c^2
                                -y(U_f)y(V_f)\right).
 \label{eq:base}
\end{align}

\begin{lemma}\label{lem:score}
With all data declared, the score is at most
\begin{equation}\label{eq:score}
             P_0(z,y)+Lx_0-\frac12\sum_f Z_f D_f ,
\end{equation}
where \(x_0\) is the weight of the marked vertex, zero if
there is none. With all roots present, arbitrary data of
specified types and valid relations realize equality by
including their full root-pair codes, all allowed root triples,
all permitted pairs in the root links and the full specified
star, if any.
\end{lemma}

\begin{proof}
The full code for type \(c\) declares it uniquely because
the matchings are disjoint. At a root of the group of \(f\)
the within-type additions contribute
\[
          \frac12\sum_{c\in U_f\cup V_f}y_c^2
                  -\frac12\sum_{v\in U_f\cup V_f}x_v^2 .
\]
Subtract the original cross term \(y(U_f)y(V_f)\), add
\(\sum_{u\in\operatorname{dom} f}x_u x_{f(u)}\), and subtract
the sum of \(x_u x_{u'}\) over distinct unordered source pairs
with the same image. The terms in individual weights give
exactly \(-D_f/2\). Saturating all roots of the group with
these same arrows leaves their union unchanged. The star
has the displayed contribution. The two-root and three-root
terms are obtained by completing the prescribed links.
\end{proof}

\subsection{Localization}

All the numbers of types used by special rules and all
exceptional group sizes are fixed as \(m\) increases.
In particular constants in \(O(\cdot)\) below are independent
of the computation. We shall work throughout on the compact
polytope
\begin{equation}\label{eq:box}
 \mathcal B=\left\{(z,y):
 \sum_r z_r+\sum_c y_c=1,\quad
 \frac{.9}{h}\le z_r\le\frac{1.1}{h},\quad
 \frac1{8h}\le y_c\le\frac1{5h}\right\}.
\end{equation}

\begin{lemma}\label{lem:box}
For \(m\) sufficiently large the supremum of the scores of
models is unchanged by requiring all roots present, all data
declared and \((z,y)\in\mathcal B\).
\end{lemma}

\begin{proof}
We give the estimates for arbitrary finite models. With all
root weights \(z=s/h\), equal type masses \(t/m\) and the
ordinary different-type links, the baseline polynomial is
\[
 B(t)=\binom h3 z^3+\frac{h(h-2)}2 z^2t+
                        \frac{m-1}{2m}st^2.
\]
It satisfies
\[
  2 B'(t)=\frac{1-2/h}{h}s^2+
            2(2/h-1/m)st-(1-1/m)t^2 .
\]
Thus \(B''(t)\le-1/(2m)\) on \([0,1]\) for large \(m\),
and its maximum \(B^*\) occurs at
\(t_0=(4+o(1))/m\), by substituting \(t=c/m\) in the
derivative. In particular \(t_0/m=(1/6+o(1))/h\) and
\(B^*-B(0)=\Omega(m^{-3})\).
Take these equal weights and masses, with no arrows or mark
and with each type divided into many isolated data for
the relations. The correction to \(B^*\) in
\eqref{eq:base} is \(O(h^{-3})\) and the sum of squared
individual weights tends to zero. These are valid models
in the box. We may therefore restrict attention to scores
\(P\ge B^*-C h^{-3}>B(0)\) for a fixed sufficiently large \(C\).

Write \(U^2=\sum_r(z_r-s/h)^2\). In three independent draws,
a repeated root in the first two places and three data are
disjoint failures. Hence \(t^3+\sum z_r^2\le1-6P<3/h\).
In particular \(s=1-o(1)\) and \(\max z_r=o(1)\). With
\(\bar z\) the equal vector, expansion gives
\[
 e_3(\bar z)-e_3(z)=
 \sum_r (z_r-s/h)^2\,\frac{3s-4s/h-2z_r}{6}
                 \ \ge\ U^2/3.
\]
Also \(\ell_c(\bar z)-\ell_c(z)\) is half the sum over
\(ij\in M_c\) of \((z_i+z_j-2s/h)^2\), between zero and
\(U^2\). Use any candidate at an ambiguous datum. The
one-root score is at most \(st^2/2\). Thus
\[
  6P\le6B(t)+3st^2/m-2U^2,\qquad
        0<6(P-B(0))\le3t(1+t)/h-t^3-2U^2 .
\]
It follows that \(t\le( \sqrt3+o(1))/\sqrt h\) and
\(U^2=O(h^{-3/2})\).

An ambiguous datum misses two disjoint perfect matchings.
The weight of each matching differs from \(s^2/(2h)\)
by at most \(U^2/2\), by pairing deviations. Replace all
ambiguous mass \(b\) by new vertices split equally among the
\(m-O(1)\) unused types. These types are absent from all
special rules. We may use arbitrarily many new vertices of
each such type. Complete their codes and all permitted
links. The gain on root pairs is at least
\(b(s^2/(2h)-3U^2/2)\). With \(p=m-O(1)\) such types, the loss in one-root links is
at most \(s(b(t-b)+b^2/2)/p\le sbt/p\), by counting the
new equal-type collisions involving the replacement. Its coefficient is at most
\((1/\sqrt8+o(1))/h\), strictly less than the gain per unit
mass. We may add missing roots at zero weight before this
operation, giving the old data no new root-pair incidences.
No test on the original declared data has been changed.

Finally set \(V^2=\sum_c(y_c-t/m)^2\). The correction from
the exceptional root groups, including the star, is at most
\[
         O\big((1/h+U)(h^{-2}+V^2)\big),
\]
since they involve only a fixed number of types and
\(t/m=O(1/h)\). Dropping the nonpositive costs in
\eqref{eq:score} gives
\[
       P\le B(t)-U^2/3-sV^2/2+
                    O\big((1/h+U)(h^{-2}+V^2)\big).
\]
Absorb the \(V^2\) error using \(U=o(1)\), and the linear
term in \(U\) using \(O(U/h^2)\le U^2/6+O(h^{-4})\).
Consequently \(U^2+V^2+(t-t_0)^2/m=O(h^{-3})\).
Every root weight is \((1+o(1))/h\) and every type mass is
\((1/6+o(1))/h\). This gives \eqref{eq:box}.
\end{proof}

\section{Intervals from a weighted path}
\label{sec:interval}

All coefficients in this section retain their dependence on
\((z,y)\in\mathcal B\). Write \(A_i\) for the root mass of
the relation from \(p_i\) to \(p_{i+1}\), so \(A_i\) has
period two. Let \(G\) be the root mass of the relation on
all of \(X\) with no slots. Write \(D(d)\) for the sum of the
first \(d\) one-root masses in the digit relations. Thus
\(D(0)=0\), and
\begin{equation}\label{eq:scale}
 .9a\le h A_i\le1.1a,\quad
 .9(2Ra)\le hG\le1.1(2Ra),\quad
 .9\le h(D(d+1)-D(d))\le1.1.
\end{equation}
For a word \(w=d_1\cdots d_n\), put \(d_0=0\), \(x_{n+1}=0\)
and define
\begin{equation}\label{eq:path}
 Q_w(x)=\sum_{i=0}^n (G+D(d_i))x_i^2+
                     \sum_{i=0}^n A_i(x_i-x_{i+1})^2 .
\end{equation}
The final term \(A_n x_n^2\) is the actual cost of a missing
successor. Write
\begin{equation}\label{eq:M}
 M(w)=\max_{\mathcal B,\ x\ge0}
             \big(P_0+Lx_0-Q_w(x)/2\big).
\end{equation}
This expression ignores the tests. It is also defined for
the empty word, with a single path vertex.

\begin{lemma}\label{lem:path}
Take any fixed test as in Lemma~\ref{lem:verification} and
write \(P^*\) for the supremum of model scores.
\begin{enumerate}
\item If all nonempty prefixes of \(w\) pass, then
\(P^*\ge M(w)\).
\item Suppose a number \(B\) bounds \(M(wa)\) from above
for every \(w\) whose nonempty prefixes pass, including the
empty word. Then \(P^*\le B\). Here \(wa\) appends one copy
of the largest digit \(a\).
\end{enumerate}
\end{lemma}

\begin{proof}
Eliminating from the last coordinate gives, with \(A_{-1}=0\),
\begin{equation}\label{eq:rec}
 C_i=G+D(d_i)+A_{i-1}+A_i-\frac{A_i^2}{C_{i+1}}
                 \qquad(0\le i\le n),
\end{equation}
where the fraction at \(i=n\) is zero. The identity
\[
       Q_w(x)= C_0x_0^2+
             \sum_{i=1}^n C_i(x_i-A_{i-1}x_{i-1}/C_i)^2
\]
follows by expansion. Induction gives \(G+A_{i-1}\le C_i\)
and hence
\[
   1.8Ra/h\le C_i\le(2.2R+3.3)a/h<3Ra/h .
\]
In particular
\begin{equation}\label{eq:ratio}
  \frac1{4R}<\frac{A_{i-1}}{C_i}<\frac1R\quad (i\ge1),
   \qquad
 M(w)=\max_{\mathcal B}\big(P_0+L^2/(2C_0)\big).
\end{equation}
The maximizing path at given \((z,y)\) has
\(x_0=L/C_0\le .22/(1.8Rah)<1/(200ah)\) and the indicated
ratios, all below \(1/40\).
If the prefixes pass, apply the second part of
Lemma~\ref{lem:verification}. The entire active mass is
less than \(1/(8h)\), hence fits in every type budget.
Distribute each remaining mass equally on arbitrarily many
isolated vertices for the relations. Complete the actual
links by Lemma~\ref{lem:score}, with the star at \(p_0\).
The extra costs tend to zero. This proves the first assertion.

For the upper bound use Lemma~\ref{lem:box}. If the mark
is absent, \(P_0\) suffices as an upper bound and
\(P_0\le M(a)\). Otherwise follow the path from the mark
until it stops, say at \(p_n\). It stops because the model
is finite. Its contribution to the costs in
\eqref{eq:score} includes all of \(Q_w\), with no interference
from other paths by injectivity. In addition the verification
cost in the same sum is at least
\[
                         .9\cdot10^6 Ra E/h .
\]
If every \(x_i>10\sqrt E\), the input on each enabled
square is the reverse of the corresponding prefix by
Lemma~\ref{lem:verification}. Thus all nonempty prefixes
pass and the score is at most \(M(w)\le M(wa)\), by giving the added
vertex zero weight.

Otherwise take the first \(i\) with \(x_i\le10\sqrt E\).
The verification cost is at least \(9000Ra x_i^2/h\)
inside the sum in \eqref{eq:score}, before the factor \(1/2\).
For \(i\ge1\) keep the path through \(p_i\), discard all
later costs and all costs at \(i\) except the incoming link,
and pay from this verification cost the amount
\[
                   (G+D(a)+A_i)x_i^2 .
\]
The amount is at most \(3Ra x_i^2/h\) by \eqref{eq:scale}. The resulting upper
bound is \(M(d_1\cdots d_{i-1}a)\). All nonempty prefixes
ending before \(i\) pass. At \(i=0\) pay
\((G+A_0)x_0^2\) in the same way and bound by
\(M(\varnothing)\le M(a)\). This proves the second assertion.
The extra digit in it allows the interaction across the last
verified link even when \(x_i\) is very small.
\end{proof}

\begin{lemma}\label{lem:overlap}
The values \(M\) extend by limits along prefixes to infinite
words. They have the following properties.
\begin{enumerate}
\item The set of infinite values is a nondegenerate closed
interval \(\mathcal I\subset(0,1/6)\).
\item There are fixed \(c_0,C>0\) such that, whenever \(w\)
is a prefix of length \(n\) of an infinite word \(\omega\),
\[
       M(\omega)-M(wa)\ge c_0(4R)^{-2n},\qquad
       0\le M(\omega)-M(w)\le C R^{-2n} .
\]
\item Given a finite \(w\), comparison of \(M(w)\) with a
rational takes time polynomial in the length of \(w\) and
the bit size of the rational. The same holds after applying
any fixed increasing function with semialgebraic graph
over \(\Q\) on the relevant compact interval.
\end{enumerate}
\end{lemma}

\begin{proof}
In the range of \eqref{eq:rec} the dependence of one
coefficient on the next has derivative between \((4R)^{-2}\)
and \(R^{-2}\) by \eqref{eq:ratio}. All \(C_i\)'s stay in
a fixed compact positive interval. Their limits for a fixed
infinite word exist, uniformly in \((z,y)\) and in the word,
by the upper bound on the derivative. The same holds for
the optimized values. Increasing a digit increases the
corresponding \(C_i\) and thus decreases the value. Fixed
strict changes remain strict after optimization when the
pointwise difference has a positive uniform lower bound,
as it does here for a single change at a fixed index.

For consecutive digits \(d,d+1\) at position \(i\) following
a common prefix, compare the continuation \(d a a\cdots\)
with \((d+1)0 0\cdots\). The \(C_{i+1}\) of the first exceeds
that of the second by at least \(.9a/h\), by monotonicity of
the remaining tail. At \(C_i\) this gives a gain of at least
\(.9a/((4R)^2 h)=3.6/h\), greater than the opposite change
\(1.1/h\) in the digit term. Thus the worst value with \(d\)
is below the best with \(d+1\), pointwise and after taking
the maximum. For every prefix the closed intervals between
the two constant-tail values of its children therefore cover
its own interval. Their diameters tend uniformly to zero,
so successive choices realize every number between
\(M(aaa\cdots)\) and \(M(000\cdots)\). The latter is strictly
larger. These values are positive and less than \(1/6\).
Indeed, for each finite word choose \(i_0\) larger than
its length and let the table accept every short word.
The construction in Lemma~\ref{lem:path} approximates its
value by scores in the same box, where the probability of
a repeated root in the first two draws is bounded below. Positivity also follows from the baseline in
Lemma~\ref{lem:box}.

At position \(n+1\), the coefficient for \(wa\) exceeds that
for the infinite word by at least
\[
             A_{n+1}^2/C_{n+2}(\omega)\ge a/(4Rh).
\]
Propagate this through \(n+1\) earlier indices. At a maximizer
for \(wa\) the multiplier from changing \(C_0\) to the
infinite coefficient is at least
\((.9/(8h^2))^2/(2(3Ra/h)^2)\). This gives the first
inequality, absorbing one factor \((4R)^{-2}\) into \(c_0\).
Conversely the change at position \(n\) on extending \(w\)
is bounded by \(3Ra/h\). Propagating through \(n\) indices
and using the upper bound for \(L\) gives the second
inequality uniformly before maximization, hence after it.
Both constants can therefore be computed.

Finally write \(C_i=B_i/B_{i+1}\), where \(B_{n+1}=1\),
\(B_{n+2}=0\) and
\[
 B_i=(G+D(d_i)+A_{i-1}+A_i)B_{i+1}-A_i^2B_{i+2}.
\]
All \(B_i\) through \(B_{n+1}\) are positive by \eqref{eq:rec}.
This uses a fixed number of variables. After clearing fixed denominators the degrees
are \(O(n+1)\), coefficient bit sizes are polynomial and
the dense coefficient lists have polynomial length. These
lists can be computed by successive multiplications.
The coefficient \(\ell^1\) norms grow at most exponentially
since all multipliers have fixed norms. Comparison in \eqref{eq:ratio} is thus a first-order question
over the reals with a fixed number of variables. Renegar's
polynomial-time bound in fixed dimension~\cite[Theorem 1.1]{Ren} applies,
also after adjoining a fixed semialgebraic graph. One can
specify the optimized value by one point attaining it and
one universally quantified comparison point.
\end{proof}

\section{Two realizations of the same optimization}
\label{sec:realize}

\subsection{Suspensions and ordered faces}

Fix the tests of Section~\ref{sec:verify}. From each model
make an inner palette as follows. Add \(k-3\) distinct
vertices called apices, in a fixed order. In the ordinary
case take the suspension, adjoining all apices to each
model edge and allowing every order. For the uniform case
insist that positions \(4,\ldots,k\) are the apices in their
specified order. In the first three positions allow exactly
the following two orders per model edge.
\begin{enumerate}
\item On three roots the least root label comes first.
\item On two roots and one datum the datum comes first.
\item On one root and two data the root comes last.
\end{enumerate}
In particular whenever two data occur together they are in
positions one and two. We shall use this fact to recover
partial functions from face colorings. We also consider
the reversed uniform rule, obtained by reversing the entire
ordered tuple, including the apices.

For either choice \(\sigma=\ord,\unif\), let \(\alpha\)
be the supremum of the inner Lagrangians. If the apices
have weights \(u_1,\ldots,u_{k-3}\) and the remaining mass
is \(v\), the multiplier on the score with conditional
weights is \(k!\,v^3\prod u_j\) in the ordinary case and
\(2v^3\prod u_j\) in the uniform case. Maximizing gives
\begin{equation}\label{eq:scaleinner}
  \alpha=c_\sigma P^*,\qquad
           c_\ord=\frac{27 k!}{k^k},\qquad
           c_\unif=\frac{54}{k^k}.
\end{equation}
The formula includes \(k=3\). The reversed rule gives the
same number. In either case we write
\(T_q(u)=\Phi_{q,k}(c_\sigma u)\) as in \eqref{eq:lowerslope}.

From each such inner palette form the target by adding
\(q\) outer labels as in \eqref{eq:join}. Write
\(\beta=\Phi_{q,k}(\alpha)\).

\begin{proposition}\label{prop:transfer}
For fixed \(k\) and the fixed type and relation lists, for all sufficiently large \(q\),
\(\Phi_{q,k}(c_\sigma P^*)\) belongs to \(\Pi_k^\sigma\)
for both choices of \(\sigma\). The bound on \(q\) is
independent of the program, table and length cutoff in the tests. Once \(q\) is fixed, the forbidden
graph can be constructed from the tests and a rational lower
bound for \(\beta\) strictly above \(1-\binom k2/q\).
\end{proposition}

We prove the proposition in the remainder of this section and
Section~\ref{sec:contacts}. The profile argument comes from
Li and Liu~\cite[Section 3]{LL}. Using their transfer directly
with a bound depending on all the test sizes would make the
choice of the computation circular. Our profiles depend only on \(k\) and the root labels.
We recover the partial functions separately.

\subsection{Bounded witnesses in a palette}

Given a rainbow palette \(A\), call an assignment of the
\(h+k-3\) inner root and apex labels to distinct colors,
leaving the rest as data, valid if every allowed tuple
respects the required format and the resulting triples are
a valid rooted model. We may leave some labels unused.
The resulting triples are obtained by deleting the apices
and forgetting order. The format includes the order rules
in the uniform case. If a required apex is missing, no
tuple is possible. A valid palette has Lagrangian at most
\(\alpha\), by filling any missing apices with zero weight
and including all permitted orders of the resulting triples.

For a specified rooting, invalidity has a witness of bounded
size. A format violation needs just one tuple. For a violation
in the projection use the witness following the model
definition and restore one tuple per required triple,
including the apices. Validity passes to restrictions.
Consequently failure to admit \emph{any} valid assignment
also has a bounded witness. Start with no labels assigned.
Keep an invalidity witness and branch over assigning any
unused label to any unassigned color in that witness.
Repeat to depth at most \(h+k-3\), retaining all witnesses
and the assigned colors. Their union has bounded size.
A valid assignment on the union would follow a branch,
since at every witness it must use a new label on one of
its data colors. This is impossible at full depth. This is
the finite branching argument of~\cite[Lemma 2.4]{TU}.

For later use call a core an induced subpalette with no
valid assignment, accompanied by a tuple covering each
pair of its colors. These tuples may use auxiliary colors
outside the core. If a rainbow palette has Lagrangian
greater than \(\alpha\), pass to the support of an optimum
of minimum support size. Every pair there occurs in a tuple by Section~\ref{sec:tools}. The preceding
argument now gives a bounded core with its covering tuples.
In the uniform case do this for both orders, keeping the
union of the two certificates.

Take a pair-covered rainbow palette \(Q'\) of value
greater than \(\beta\). Deleting any at most \(q\) colors of \(Q'\) leaves value
above \(\alpha\). Otherwise use the deleted colors as outer
labels and bound the score at the original weights by
\eqref{eq:join}. An empty remainder has inner contribution
zero and leads to the same contradiction.

Consequently after each such deletion there are cores
with their covering tuples in the remainder for every required
order. Apply the selection argument of Section~\ref{sec:profiles}
with this survival property. A core on \(s\) colors together
with its covering tuples involves at most
\(s+(k-2)\binom s2\) colors. Thus the argument gives a
computable size bound, possibly depending on the tests.
Choose \(n_0\) there using the supplied lower bound for
\(\beta\). Every factor before pair completion satisfies
\begin{equation}\label{eq:core}
 \lambda(A_i)>1-\binom k2/q,\qquad
 \text{the certificates survive any \(q\) or fewer deletions.}
\end{equation}
Use all rainbow factors within the bound satisfying these
conditions. They are found by finite search and quantifier
elimination, including the ordered choices for completion.
The product \(W\) of \eqref{eq:W} maps to every palette
of value greater than \(\beta\).

\section{Recovery of the relations}
\label{sec:contacts}

\subsection{Information needed on a core}

The signature of an inner color records its exact root
or apex label, if any. For a datum record the full set
of root pairs in its link in the triple model. This uses
at most
\[
                         B_0=h+k+2^{\binom h2}
\]
signatures. It determines the candidate set. In particular,
it determines a declared type when there is one. This
number is independent of the program and of the number of
data vertices.

In a map to a target at most \(h+k\) members of a clique
are inner. If there are at least \(k\) inner members, no two
can share a root or apex label, and no three can be data,
by completing them to an inner tuple. Apply
Lemma~\ref{lem:profiles} with \(b=h+k\) and
\(l\ge (k+2)B_0\). Delete from \(A_j\) every color having
an outer label at some chosen position. This deletes at
most \(q\) colors. On each remaining color \(x\), given
inner signatures on the product, keep a set \(I_x\) of at
least \(k+2\) indices with one common signature. Write
\[
                         [x,i]=(x,w_i)\quad(i\in I_x)
\]
for the corresponding colors of \(W\), inserting \(x\)
at coordinate \(j\). A tuple of the remaining palette
lifts to \(W\) on any choice of pairwise distinct retained
indices. Moreover we can prescribe any two such distinct
indices in advance.

By \eqref{eq:core} take a core \(C\) of the required order
with its covering tuples in the remainder. Suppose that
every lifted tuple, including lifts of the covering tuples,
can be realized with these signatures in one target. For
now allow the actual data colors in that target to vary
from one occurrence to another. Root and apex labels on
\(C\) are necessarily distinct by pair coverage, and the
format holds. Read the root-pair codes and one-root links from the
projection of \(C\) alone. The covering tuples will be used
to separate colors. A datum in \(C\) has a root-pair link
contained in its recorded link, since the adjacent roots
are specified exactly. It has a nonempty candidate set,
and if it is declared then every occurrence of it in the
target is declared with the same type.

We describe the remaining condition on occurrences that
suffices for validity. A contact is an occurrence of two
declared data in a triple of the core with a root. In a
root group for \(f\), a contact across \(U_f,V_f\)
specifies an arrow. Either endpoint determines the other
given the slot, by the partial function and slot injectivity.
Call both endpoints of these arrows fixed. At a contact
of types \(X_*,N\) at the star root call the \(X_*\)
endpoint fixed. It is unique in the target whenever the
star is used.

\begin{lemma}\label{lem:contact}
Suppose all contacts can be realized with one consistent
actual color for each fixed datum, distinct for different
fixed data. Then the assignment on \(C\) is valid.
\end{lemma}

\begin{proof}
Every arrow read in the core is present between the
corresponding actual vertices. The uniqueness, injectivity
and all tests on arrows follow, since the map on participating
data is injective and preserves types and arrows. The
unique-center test follows in the same way. Every other
permission at a root depends only on types, except that two
sources of a common image may not be paired there. Any such
violation involves two fixed data and is excluded by their
actual contact. Ambiguous data have no one-root tests.
Root triples and the two-root permissions have already been
checked.
\end{proof}

This lemma contradicts the definition of the core. The
point is that consistency is needed only on the endpoints
of functional relations and on the star center.

\subsection{The ordinary realization}

Suppose \(W\) maps to an ordinary target. Use the outer
labels and inner signatures of the images. After the
selection above, each fixed datum has the same image at
all its retained indices. For an arrow incident with \(x\),
compare two indices of \(x\) by using one index of its
partner different from both. Complete both tuples on
distinct indices. The partner and the slot force the same
image of \(x\). For a star center use its uniqueness.
Covering tuples distinguish the images of any two fixed
data by choosing distinct indices. Lemma~\ref{lem:contact}
now excludes the map.

Take the underlying \(k\)-graph of \(W\), ignoring order.
It maps to every \(k\)-graph of Lagrangian greater than
\(\beta\) by construction, and to no ordinary target, even with
repetitions in mixed tuples. Equation~\eqref{eq:hom}
proves the ordinary case of Proposition~\ref{prop:transfer}.

\subsection{The uniform realization}

Here the number of actual data colors in the target is
unbounded. Ramsey theory applied to the signatures alone
would leave open whether the same source or target of an
arrow was used in two places. We give a construction to
ensure this consistency.

Work with finite ordered vertex sets partially coloring
their \((k-1)\)-sets by \(W\), and with embeddings preserving
colors and absence of a color. This is a Ramsey class by
the relational free amalgamation theorem
\cite[Theorem 1.2]{EHN}, since one can leave faces crossing
the two parts of an amalgam uncolored. We use the partial
coloring method of~\cite[Lemma 3.9]{LL}.

Take a finite ordered structure \(B\) containing disjoint
copies of all the blocks specified below, with faces
between blocks uncolored. Include a face for every color
and a \(k\)-vertex block in deletion order for every tuple
of \(W\). Include triangles with every possible assignment
of pair colors when \(k=3\), allowing the uncolored status.
For some larger finite ordered structure \(B'\) we have
the following property. If each colored face is marked by
one of the \(q\) outer labels or an inner signature, and a
second vertex order is given, some copy of \(B\) has marks
depending only on the original face color and has the two
orders agreeing or opposite. Indeed take successive Ramsey
extensions for a single face of each color and for each
two-vertex structure, marking a pair by its comparison in
the second order. For \(k>3\) there is just one pair type.
For \(k=3\) two types with different comparisons would
contradict transitivity on a triangle having the first type
on its two short pairs and the second on its long pair.
The extensions can be found by finite search.

Complete the partial coloring of \(B'\) arbitrarily by \(W\)
and make the \(k\)-sets with allowed tuples the edges of
\(H\). It has a face coloring by \(W\), hence by every
palette of Lagrangian above \(\beta\). Suppose \(H\)
has a face coloring by a uniform target in some order.
Mark the original faces by the resulting outer labels or
inner signatures and take the indicated \(B\). If necessary
reverse the target tuples so we work throughout in the
original order of \(B\). The tuple blocks realize each lift
individually in this target. In particular no tuple repeats
an outer label. In a clique with at least \(k\) inner colors,
any two of them, and any three of them, extend to an entirely
inner tuple. Hence no root or apex label repeats and at most
two of the colors are data. This verifies the hypotheses of
Lemma~\ref{lem:profiles} using just the signatures, before
we identify any data across occurrences. Choose the core
for this order. We now specify the additional blocks of \(B\)
that give the simultaneous realizations in
Lemma~\ref{lem:contact}.

\smallskip
\noindent\textit{One common set of vertices.}
We give the construction for the forward format. If the
chosen core uses the reversed format, temporarily reverse
each lifted tuple for the construction. Reversing the vertex
order of the entire block then reverses the deletion order
of its faces, restoring each original \(W\)-tuple. This
requires no reversal symmetry of \(W\). In the forward format
the two data occupy positions one and two. Fix an ordered
set \(T\) of \(k-2\) vertices. A new vertex \(s\) below all
of \(T\) represents a datum \(x\) at index \(i\) by coloring
\(\{s\}\cup T\) with \([x,i]\). For \(s<s'\) the first two
faces of \(\{s,s'\}\cup T\) are represented by \(s'\)
and \(s\), in that order. To impose a lifted pair contact
choose the order accordingly and color the remaining
faces as prescribed by that lift. Each of those faces
contains both \(s,s'\). Hence different unordered pairs of
new vertices have no conflicting prescriptions on these
remaining faces.

\smallskip
\noindent\textit{Identifying occurrences.}
For each contact in the core take a fresh pair of representing
vertices. Also take a fresh pair for a covering tuple for each
pair of fixed data. These tuples are in the remainder, so
they too have the two data in the designated positions.
For each fixed datum choose a separate reference vertex
with any retained index. For a datum fixed by a functional
arrow, use one incident arrow as its test. To tie an
occurrence to the reference vertex, choose a fresh vertex
representing the partner in that arrow, at an index different
from the indices of the occurrence and the reference.
Impose both copies of the test tuple with that same partner
vertex, completing their other indices separately. Put the
partner vertex before both or after both, as dictated by
the orientation of the test. All such choices are possible
at once. First order the disjoint occurrence pairs and
reference vertices, then insert each fresh partner at the
appropriate end below \(T\). Each prescribed pair is used
only once.

In the target the two new edges share the actual color of
the face at the partner vertex. They both use the required
root label. The occurrence and the reference have the same
declared type by the signature argument. The partner has
the prescribed type as well. Thus the slot is fixed and
functionality in the appropriate direction identifies the two actual colors under test.
For a datum fixed just by the star, use a star contact
in the same construction and the uniqueness of the center.
Each fresh partner is used only for this comparison. Its
single shared face supplies the same color on both edges.
The extra covering pairs separate all the reference colors,
because the inner palette is rainbow. Each contact is now
realized with the indicated fixed endpoints, exactly as
required by Lemma~\ref{lem:contact}.

There are only finitely many choices in this construction
before the target coloring is known. Include blocks for all
of them, in both orders, retaining only prescriptions by
allowed tuples of \(W\). Indeed the factors, profile choices,
signatures, cores, pairs, tests and index choices all range
over finite sets. The argument uses no bound on the actual
number of data in a target. We obtain a contradiction, so
\(H\) has no face coloring by any target. Their values tend
to \(\beta\). By \eqref{eq:face} this proves the uniform
case and finishes Proposition~\ref{prop:transfer}.

\subsection{The number of large weights}

Two further facts about this transfer are useful. In a
particular realization of the score, call a datum a filler
if it is introduced solely to use the remaining mass of
its type. These vertices carry no arrows and none is the
star center. Their actual root codes and links are filled
out according to Lemma~\ref{lem:score}.

\begin{lemma}\label{lem:compress}
Fix the active part of a model and complete its type masses
by \(s\) fillers of each type, sharing the remaining mass
equally. Suppose the completed scores tend to \(P\) as
\(s\to\infty\). For the graph from the transfer there is
an admissible palette of value at least \(T_q(P)\) with
just one color per filler type, in addition to the active
vertices, roots, apices and outer labels.
\end{lemma}

\begin{proof}
Identify the fillers of each type in the target, retaining
the images of all tuples, including repetitions. The quotient
is independent of \(s\) for \(s\ge k\). Indeed any permutation
of fillers within a type preserves the full links. In an inner
tuple all occurrences of a given filler color can be lifted
to any distinct representatives. In a mixed tuple the inner
entries are unrestricted.

A homomorphism from \(H\) in the ordinary case would lift by
taking distinct representatives for all vertices sent to a
given filler color. In the uniform case keep the order and
take distinct representatives for all \((k-1)\)-sets sent
to it. Make the choice once per face, so that it works in
every edge containing the face. For sufficiently large \(s\)
this gives a forbidden coloring by an original target, excluded
in Section~\ref{sec:contacts}. Pushing the weights of each
target forward to the quotient preserves at least its score.
Optimizing the outer and apex weights and passing to the limit
gives the assertion.
\end{proof}

\begin{lemma}\label{lem:descent}
There is a constant \(\delta>0\), independent of \(N\), with
the following property. For an admissible \(Q\) on at most
\(N\) colors with \(\lambda(Q)>\beta-\delta\), there is a
sequence of valid triple models of scores \(P_l\) such that
\[
  \beta-\lambda(Q)\ \ge\
                  c_q\big(P^*-\limsup_l P_l\big).
\]
With at most \(N\) exceptions in each model, the weights tend
uniformly to zero. We can require all roots present, all data
declared and the parameters in \(\mathcal B\).
\end{lemma}

\begin{proof}
In either problem \(W\not\to Q\). For ordinary density this
uses symmetry, and for uniform density it uses the face coloring
of \(H\) by \(W\). Put \(\alpha=c_\sigma P^*>0\). Choose
\(\delta\) small enough that
\[
 \frac{(n_0)_k}{n_0^k}(\beta-\delta)>1-\binom k2/q,\qquad
                 \beta-\delta>\Phi_{q,k}(\alpha/2).
\]
Restrict \(Q\) to a minimum optimal support. Every pair there
is covered by the convexity argument of Section~\ref{sec:tools}.

Call a color repeatable if some tuple on this support
repeats it. Replace each repeatable color by
\(l\) clones, leave all others single and retain all lifted
tuples with distinct entries. These rainbow palettes cover
pairs for \(l\ge k\). Distinct original colors were
covered by the convexity argument, and two clones of one color can
use a tuple witnessing repeatability. Their values tend
to \(\lambda(Q)\) by sampling the clones uniformly within
each color. None receives \(W\).

For each sufficiently large \(l\) there is a deletion of
at most \(q\) vertices leaving no core with covering tuples
of the bounded size used in \eqref{eq:core}, for at least
one required order. Otherwise the same branching, sampling
and extension argument giving \eqref{eq:W} would map \(W\)
to this rainbow palette. Indeed for large \(l\) its score
already passes the sampling threshold for the fixed \(n_0\),
and its pairs have witnesses for the extensions. Pass to a subsequence fixing the
order and the set of deleted single colors. Let \(R\)
be the original supported palette after deleting just those
single colors. Each of them was nonrepeatable, so
\begin{equation}\label{eq:delete}
                  \lambda(Q)\le\Phi_{q,k}(\lambda(R)).
\end{equation}

An empty \(R\) would give the upper bound \(\Phi_{q,k}(0)\),
excluded by our choice of \(\delta\).

Restrict \(R\) to a minimum optimal support, again covering
all distinct pairs by convexity. Clone only colors that
are still repeatable on that support,
using \(l-q\) clones each. For every other color take
one surviving representative. This gives pair-covered
rainbow subpalettes of the surviving palettes. Each has
a valid inner assignment for the fixed order, since
otherwise the bounded witness argument would produce
the missing core, with its pairs covered inside that
subpalette. At the weights divided equally among the
clones their values tend to \(\lambda(R)\).

Thus \(\lambda(R)>\alpha/2\). In these assignments let \(v\)
be the total mass outside the apices. For large \(l\) the
palette scores exceed \(\alpha/4\) and are at most
\(a_\sigma v^3/6\), with \(a_\ord=k!\), \(a_\unif=2\).
Hence \(v\) is bounded below. Normalize the nonapex weights
to sum to one. All divided weights are then at most
\(1/((l-q)v)\), and at most \(N\) other vertices remain.
For the resulting triple scores \(P_l\),
\(\lambda(R)\le c_\sigma\limsup_l P_l\) by
\eqref{eq:scaleinner}. Now \eqref{eq:delete} and
\eqref{eq:lowerslope} give the claimed inequality.

Finally \(\lambda(Q)\) arbitrarily close to \(\beta\) forces
\(\limsup P_l\) arbitrarily close to \(P^*\). Decrease
\(\delta\) and pass to a subsequence so that the localization
proof of Lemma~\ref{lem:box} applies. The replacement there
increases the score weakly. Split the replacement mass among
at least \(l\) new vertices of each unused type, retaining the
same estimates. This gives the last assertion.
\end{proof}

\begin{lemma}\label{lem:tight}
Suppose a sequence of finite admissible palettes for the
same graph has scores tending to its density \(\beta\).
In decreasing order of the assigned weights suppose the
mass beyond the first \(n\) is at most \(U_n\) for every
palette, with \(U_n\to0\). Then there is a countable
optimum with the same tail bound.
\end{lemma}

\begin{proof}
Extend the sorted palettes by isolated colors of weight zero.
These do not affect admissibility, since unused faces or
isolated vertices of \(H\) can be given any original color.
Take a diagonal subsequence on all weights and all tuple
indicators. The uniform tail bound gives total limiting mass
one. Any forbidden coloring would use only finitely many
tuples, hence would hold along the subsequence eventually.
The score on the first \(n\) colors converges termwise and
the omitted part is bounded by \(kU_n\). The limit therefore
attains \(\beta\) and retains the tail bound.
\end{proof}

\Needspace{13\baselineskip}
\section{Prescribing the value}
\label{sec:machine}

\subsection{The interval below one}

Fix \(r\ge6\) as in Section~\ref{sec:verify} and a positive
rational \(c\) with \(4(r+2)c<1\). We prove the assertion
of Theorem~\ref{thm:main} with a cutoff depending only on
\(k,r\). Taking \(r=6\) gives the stated range. The same
argument for other \(r\) will be used for the rate theorem.

For each \(\sigma\), take \(T_q(u)=\Phi_{q,k}(c_\sigma u)\)
with \(c_\sigma\) from \eqref{eq:scaleinner}. The compact
interval \(c_\sigma\mathcal I\) lies in \((0,1)\).
By \eqref{eq:near} the interiors of the \(T_q(\mathcal I)\)
cover a terminal interval. Use only \(q\)'s for which
Proposition~\ref{prop:transfer} applies and take a common
interval for the two choices of \(\sigma\).

\subsection{A computation on the initial segment}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(b\) in the asserted range and one of the two choices.
Choose \(q\) such that \(b\) is interior to \(T_q(\mathcal I)\).
All root counts and the underlying list of types are now
fixed. Write
\[
             F(w)=T_q(M(w)),\qquad F(\omega)=T_q(M(\omega))
\]
for finite and infinite words. There is an infinite word
\(\omega\) with \(F(\omega)=b\). We will use its existence
only in the lower bound. In particular we need no algorithm
for its digits.

By Lemma~\ref{lem:overlap} and \eqref{eq:lowerslope} choose
an integer \(J\ge1\) such that for every prefix \(w\) of
length \(n\) of any infinite word \(\xi\),
\begin{equation}\label{eq:margin}
              F(\xi)-F(wa)> 3\cdot 2^{-(2(r+2)n+J)}.
\end{equation}
Here \((4R)^2=2^{2(r+2)}\). Given a nonempty word \(w\) of length
\(n\), set \(p=2(r+2)n+J\). Run a branch of the machine for
\eqref{eq:lower} on \(1^p\), and round its output down to a
multiple \(d\) of \(2^{-p}\). Accept precisely if
\begin{equation}\label{eq:test}
                                F(wa)\le d .
\end{equation}
On every accepting branch \(F(wa)\le b\).
For each nonempty prefix of \(\omega\), at least one branch
accepts, since the maximum rounded output is at least
\(b-2\cdot2^{-p}\). The empty prefix already satisfies
\(F(a)<b\).

For clarity, \eqref{eq:test} is an exact comparison on a
\emph{finite} path. The polynomial-time part of
Lemma~\ref{lem:overlap} applies. The rounded rational has
only \(O(p)\) bits even if the branch originally wrote
an exponentially long fraction. On a fixed multitape
machine the time is bounded by
\[
                      O(2^{c(2(r+2)n+J)})+\operatorname{poly}(n+J).
\]
The fixed universal one-tape machine can carry this out
in time quadratic in this bound plus the input length,
with constants depending on the program. For example,
keep the simulated tapes and head marks on a single string
of blocks and make full scans for each step, using the
finite program to select a permitted transition. For a
fixed program the string length is linear in the number
of steps plus the input length. Returning to the left end
and entering the absorbing accepting state takes one
more scan. Since \(4(r+2)c<1\), for all sufficiently large
\(n\) this fits in the prescribed square, with room for
the initial program and input. For shorter inputs use
the finite table of acceptance by the complete comparison
algorithm, obtained by running all branches.

Use these tests in the model. The first part of
Lemma~\ref{lem:path} gives \(P^*\ge M(\omega)\) by taking
longer and longer prefixes. For every word \(w\) whose
nonempty prefixes pass, \eqref{eq:test} or the empty-word
bound gives \(T_q(M(wa))\le b\), hence \(M(wa)\le M(\omega)\).
The second part of that lemma now gives \(P^*=M(\omega)\).
Proposition~\ref{prop:transfer} realizes the number \(b\).

We spell out effectivity for fixed \(k,r,c\). The fixed choices
of \(m\) and a sufficiently large lower cutoff for \(q\)
can be hardwired. They are independent of the input
machine. Endpoints of \(\mathcal I\) can be approximated
effectively by constant words, using \eqref{eq:ratio} and
the geometric tail bound. The maximum in \eqref{eq:lower}
can be computed to any precision by finite search. Dovetail
the strict interval tests to find \(q\). A rational lower
bound on the optimizing \(t\)'s for \eqref{eq:lowerslope}
can be found by quantifier elimination on the larger interval
\(0\le u\le 1/6\). The explicit geometric estimates then
give \(J\). Take the supplied clock to be a known bound
\(K2^{cm}\) for every precision \(m\), absorbing any
specified finite exceptions into \(K\). This clock
and the polynomial cost of the fixed comparison algorithm
give a cutoff \(i_0\) by elementary growth estimates.
The number of variables in that algorithm is fixed even as
\(q\) varies, since \eqref{eq:join} uses just \(t\), with
\(q\) appearing in rational coefficients. One may fix a
polynomial time majorant for this part once for each \(k,r\).
Finally \(\Phi_{q,k}(0)>1-\binom k2/q\) gives a rational lower
bound strictly between these quantities for the finite
searches in the transfer. No step needs an equality test on
the input real.
\end{proof}

\section{Arithmetic decision problems}

\begin{proposition}\label{prop:approx}
Every value of either density for one finite forbidden
graph belongs to \(\lo(C)\) for some \(C\) depending on the
graph. Both densities are uniformly computable.
\end{proposition}

\begin{proof}
Use \eqref{eq:hom} or \eqref{eq:face}. A witness on any
finite color set can be sampled \(N\) times from its weights.
Pull its tuples back to the \(N\) positions, retaining only
tuples of distinct positions. The new palette maps to the
old one, so the relevant prohibition persists, also for a
symmetric palette with repeated entries. The expected
score at equal weights is at least \((N)_k/N^k\) times the
old probability. Take \(N\ge 2^{m+2}\binom k2\) of order
\(O_k(2^m)\). Guess a graph or palette on \(N\) colors,
check the prohibition by brute force, and return its
equal-weight score rounded down to \(m+2\) places, or
zero on a failed check. For fixed \(H\), all maps, vertex
orders and face assignments can be tested in time polynomial
in \(N\). The maximum output satisfies \eqref{eq:lower}.
Deterministic enumeration gives uniform computability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:complexity}]
Equality of a uniformly computable real to a rational is
a universal decidable condition, by testing containment
in all of its certified approximation intervals. So is
vanishing of a specified integer polynomial at it, by
computing the polynomial value. Quantifying over rationals
or over nonzero integer polynomials gives both upper bounds.

Fix a rational \(p\) in the interval of the theorem and a
positive dyadic \(r\) small enough that \(p+r\) is in
the same interval. Given a machine, take the value \(p\)
if it never halts and \(p+r2^{-t}\) if it first halts
at step \(t\ge1\). Simulation for \(m+O(1)\) steps gives
polynomial-time approximations with effective clocks.
Theorem~\ref{thm:main} reduces nonhalting to equality,
with the promised one-sided bound.

For the other two reductions use the set \(\fin\) of
programs enumerating a finite set of integers. It is
\(\Sigma^0_2\)-complete. Indeed finiteness asserts a stage
after which no new integer appears. For a predicate
\(\exists i\,\forall j\,R(x,i,j)\), enumerate at stage
\(s\) the least \(i\le s\) passing all tests with
\(j\le s\), or \(s+1\) if none exists. The sequence
stabilizes at the least witness when there is one, and
otherwise tends to infinity.

For a program \(e\), let \(\epsilon_j\) indicate that at
simulation step \(j\) it completes the output of an integer
not previously enumerated, using at most one output per
step. Form the number
\begin{equation}\label{eq:fin}
                   b_e=p+r\sum_{j\ge1}\epsilon_j\,2^{-(j+1)!}.
\end{equation}
Simulation through \(m+2\) steps and truncation give
polynomial-time approximations to \(m\) places, with a
computable time majorant depending on \(e,p,r\). One can
stop computing factorials once they exceed \(m+2\).
Finite output gives a rational. With infinitely many new
integers the binary series is irrational by its growing
gaps, and its truncation through a nonzero term at \(j\)
has denominator at most \(2^{(j+1)!}\) and positive error
at most \(2^{1-(j+2)!}\). It is a Liouville number, hence
transcendental. The nonconstant rational affine change in
\eqref{eq:fin} preserves this property. Apply the effective
construction to \(b_e\), choosing \(p,p+r\) inside any
given open subinterval. This reduces \(\fin\) to both
decision problems.
\end{proof}

\section{Finite attainment and a path that can stop}
\label{sec:attain}

An enumeration of a finite set may continue forever after
its last new output. To detect finiteness, the optimization
must be able to stop at that last output. In \eqref{eq:path}
even a further zero digit improves the value by relieving
the last penalty. We change the path so that adding any
number of zeros has exactly zero effect. A subsequent one
still improves the value strictly.

\subsection{The modified links}

Use the verification trees for \(r=6\), and set \(d=64\) and
\(a=64d^2\), with digits \(0,\ldots,a\). Here \(d\) denotes
the number of slots in each splitting step. Put \(J=10^6\)
and \(\xi=a/h\). The following
rules replace the path and digit groups in
Section~\ref{sec:links}. As before, fix the finite type list
and all special group sizes before choosing \(m\). In each
of the classes \(X_*,X_1,X_2\) give a path vertex an
additional bit declaring it continuing or terminal.
This bit is independent of the computation flag.
At the star root allow just one center across the entire
initial class \(X_*\). Use \(256a\) roots for the no-slot
relation on \(X_*\) alone, of total weight \(G\). Assign
\(Ja\) roots to each verification relation.

For a step to an odd path vertex take a relation with \(d\)
slots and target the continuing types of \(X_*\cup X_2\).
Slot one consists of \(X_1\). The other slots are new
individual types. For a step to an even vertex the target
is the continuing part of \(X_1\), the first slot is \(X_2\)
and the other types are again fresh. The arrows point from
child to parent. Read the first-slot arrows backwards for
the path in Lemma~\ref{lem:verification}. These are the
same partial matchings between path vertices as before,
restricted to continuing parents. For each parity match
slot one separately to each of the other slots, requiring
matched children to have the same parent whenever both
parents exist. Give each parent relation and each of these
matchings \(Ja\) roots.

Use \(a\) distinct reward roots, with weights \(z^\dagger_j\)
for \(1\le j\le a\), and put
\[
       Z(e)=\sum_{j=1}^e z^\dagger_j,\qquad Z(0)=0 .
\]
At root \(j\) let \(S\) be the set of path types with digit
at least \(j\), excluding \(X_*\). Take two fresh partner
types \(V_1,V_2\) private to this root. Use within-type
pairs on all participating types. Across \(S,V_u\) use just a matching
\(f_u\), for \(u=1,2\), with both matchings at this same
root. Keep the usual different-type rule elsewhere,
including between \(V_1,V_2\). In addition to the correction
depending only on type masses,
\[
 z^\dagger_j\left(
   \frac12\sum_{c\in S\cup V_1\cup V_2}y_c^2
            -y(S)(y(V_1)+y(V_2))\right),
\]
the contribution of this root now contains
\begin{equation}\label{eq:reward}
       \frac{z^\dagger_j}{2}
            \left(\sum_{v\in S}x_v^2-D_{f_1}-D_{f_2}\right).
\end{equation}
Indeed the within-type addition subtracts the individual
source squares once, while the two negative matching costs
subtract them twice. The displayed positive term restores
one copy. Two partners of the same weight as each source
make both matching costs vanish. Thus the total positive
square coefficient for a path vertex of digit \(e\) is
\(Z(e)/2\), where \(0\le Z(e)\le1.1\xi\).

In this section use \(P_0\) for all terms depending only on
root and type masses, with \(y(X_*)\) in the star subtraction.
The upper bound in the localization proof still holds since
\(\sum_{v\in S}x_v^2\le y(S)^2\). The lower comparison there
still uses isolated data. All the new restrictions are tested
on bounded diagrams. In the contact argument, the partner type
specifies which matching is present at the reward root.
Each endpoint still determines the other in its own matching.
Thus Proposition~\ref{prop:transfer} and
Lemmas~\ref{lem:compress} and~\ref{lem:descent} apply to
this model, with constants independent of the program.

\subsection{The cost of a complete step}

For the moment count costs and rewards before their common
factor \(1/2\). Consider a parent of weight \(x\) with a
first-slot child of weight \(y\). Write \(\alpha\) for the
root mass of its parent relation and \(\theta_j\) for
the root mass of the matching from slot one to slot \(j\).
All these masses lie between \(.9J\xi\) and \(1.1J\xi\).
Call the step complete if \(y\)'s matches in all other
slots exist and are children of this same parent. For their
weights \(u_j\), Cauchy--Schwarz gives
\begin{align}
 &\alpha\left(x-y-\sum_{j=2}^d u_j\right)^2
            +\sum_{j=2}^d\theta_j(y-u_j)^2
         \ \ge\ K(y-x/d)^2,\label{eq:relay}\\
 &K=d^2/B,\qquad B=1/\alpha+\sum_{j=2}^d1/\theta_j,\qquad
            .9dJ\xi\le K\le1.1dJ\xi.\notag
\end{align}
The sum of the signed residuals
\(x-y-\sum_j u_j\) and \(u_j-y\) is \(x-dy\).
Equality is achieved at
\(u_j=y+(x-dy)/(\theta_j B)\).
When \(x/d\le y\le2x/d\), these lie in \([0,y]\) since
\(\theta_j B\ge .9d/1.1>d/2\).

An incomplete step costs at least \(.45J\xi y^2\).
Indeed, an unmatched \(y\) costs \(\theta_j y^2\) for some
\(j\). Otherwise its match \(u\) in a defective slot has no
parent by the same-parent test. We can charge
\(\theta_j(y-u)^2+\alpha u^2\ge .45J\xi y^2\).
These charges are disjoint across steps. A parent has at
most one first-slot child, and a parentless auxiliary child
is used by at most one matching edge. In particular a step
of either kind costs at least
\begin{equation}\label{eq:weak-step}
                         2\xi y^2-4\xi x^2/d^2 .
\end{equation}

The first-slot edges form disjoint directed paths and cycles.
For a segment starting with weight \(x\), the total rewards
minus the allocated internal step costs are at most
\(2\xi x^2\). Sum \eqref{eq:weak-step} and use
\(Z(e)\le1.1\xi\) and \(1.1+4/d^2<2\).
On a cycle the net contribution is nonpositive.
A path without the marked center begins either in \(X_*\),
where the no-slot cost is \(Gx^2\ge .9\cdot256\xi x^2\),
or with a parentless first-slot child, paying at least
\(.9J\xi x^2\). This cancels its entire contribution.

\subsection{An exact stopping criterion}

For a finite word \(w=e_1\cdots e_n\) set \(e_0=0\) and
let \(K_i\) be the coefficient in \eqref{eq:relay} for the
parity of the step from \(i\) to \(i+1\). Define
\begin{equation}\label{eq:stop}
 \begin{aligned}
 U(w)=\max_{\mathcal B,\,x\ge0}\bigg\{
       &P_0+Lx_0-\tfrac12 Gx_0^2+
                    \tfrac12 \sum_{i=1}^n Z(e_i)x_i^2\\
       &-\tfrac12\sum_{i=0}^{n-1}K_i(x_{i+1}-x_i/d)^2\bigg\}.
 \end{aligned}
\end{equation}
Let \(\mathcal W\) consist of the words all of whose
nonempty prefixes pass, including the empty word.

\begin{proposition}\label{prop:stopping}
In the modified construction \(P^*=\sup_{w\in\mathcal W}U(w)\).
The transferred graph has a finite optimal admissible palette
if and only if this supremum is achieved by a finite word.
For every \(w\),
\[
                   U(w0)=U(w)<U(w1).
\]
\end{proposition}

\begin{proof}
For fixed parameters put \(T_n=Z(e_n)\) and work
backwards by
\begin{equation}\label{eq:stopback}
 T_i=Z(e_i)+
             \frac{K_iT_{i+1}}{d^2(K_i-T_{i+1})},\qquad
 t_i=\frac{K_i}{d(K_i-T_{i+1})}\quad (i<n).
\end{equation}
Induction gives \(0\le T_i\le2\xi\) and
\(1/d\le t_i\le1.01/d<1/40\). Completing squares writes
the expression in braces in \eqref{eq:stop} as
\begin{align}
 P_0+\frac{L^2}{2(G-T_0)}
 &-\frac{G-T_0}{2}\left(x_0-\frac{L}{G-T_0}\right)^2
 \notag\\
 &-\frac12\sum_{i<n}(K_i-T_{i+1})(x_{i+1}-t_i x_i)^2.
 \label{eq:stoploss}
\end{align}
The optimizer satisfies
\(x_0=L/(G-T_0)<1/(1000h)\) and \(x_{i+1}=t_i x_i\).
A zero extension leaves \(T_0\) unchanged. Any positive
extension digit increases it strictly by \eqref{eq:stopback}, even at a
maximizer for the shorter word. This proves the last assertion.

For a passing word choose all path vertices continuing except
the last. Use the optimizing weights, include the auxiliary
children giving equality in \eqref{eq:relay}, and realize all
rewards using equal partners. Lemma~\ref{lem:verification}
fills the computation with zero cost. Its sharper mass bound
in the proof is \(40x_0\) including the path. Each auxiliary
type and each partner type uses at most \(\sum_i x_i<2x_0\),
so every type fits its budget. Fill the remaining masses
by isolated vertices and saturate the permitted links.
The score tends to \(U(w)\). By Lemma~\ref{lem:compress}
this also gives a finite admissible palette of value at least
\(T_q(U(w))\).

For the reverse bound take a localized model. If the marked
center is absent the score is at most \(P_0\), strictly
below \(U(\varnothing)\) by a uniform positive gap on the
box. Otherwise follow the path from the center. At the first
incomplete step cut just before its child. At the first
\(x_i\le10\sqrt E\) cut just before \(i\). Use whichever
cut is earlier, or keep the whole path if neither occurs.
In the first case the defective step pays for the entire
discarded segment, since \(.45J\xi x_i^2\ge2\xi x_i^2\)
for its first weight \(x_i\). In the second case the verification
cost alone is at least \(.9J\xi E\ge9000\xi x_i^2\).
For a cut at zero keep just the star and initial penalty,
using the empty word. In that case the bound \(2\xi x_0^2\)
on the remainder is also paid by the verification cost.
When a cut drops an incoming step, the retained prefix is
allowed to stop without a penalty. All retained steps are complete and
Lemma~\ref{lem:verification} verifies every retained nonempty
prefix. Thus the score is bounded by \eqref{eq:stop} for
some \(w\in\mathcal W\), with the losses in
\eqref{eq:stoploss} still available. This proves the formula
for \(P^*\) and the finite-attainment implication when a
maximizing word exists.

If there is no such word, suppose a palette on \(N\) colors
attains the transferred value. By Lemma~\ref{lem:descent}
there are localized models of scores tending to \(P^*\)
with at most \(N\) weights outside a set of uniformly
vanishing weights. Their retained word lengths tend to infinity
since every bounded set of lengths gives only finitely many
values strictly below \(P^*\). The losses in \eqref{eq:stoploss}
tend to zero. On the box \(L/(G-T_0)\) has a positive lower
bound \(u\), and all the squared-error coefficients have a
positive lower bound independent of the word. Since
\(t_i\ge1/d\), each of the first \(N+1\) path weights is
eventually at least \(u/(2d^N)\). These are distinct vertices,
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:attain}]
For fixed \(N\), \(s_N(H)\) is uniformly computable by finite
enumeration and real quantifier elimination. Equality to the
density is a \(\Pi^0_1\) condition by
Proposition~\ref{prop:approx}. An existential quantifier
over \(N\) gives the upper bound.

We first locate a common interval for the reductions. For
fixed root and type masses in the box, the map of \(T_{i+1}\)
in \eqref{eq:stopback} has derivative \(t_i^2\), between
\(d^{-2}\) and \((1.01/d)^2\). Consequently the values of
finite prefixes converge uniformly on all streams and over
all masses. The same holds after optimization, by
\eqref{eq:stoploss}. Write \(U(\omega)\) for the limit.
The closed intervals between the constant-zero and
constant-\(a\) tails of successive children overlap. Indeed,
compare continuations \(e a a\cdots\) and
\((e+1)0 0\cdots\). The first has an advantage of at least
\(.9\xi\) in \(T\) at the first tail position, hence at
least \(.9\xi/d^2\) at the digit position before accounting
for a loss of at most \(1.1\xi/a\) in the digit itself.
The advantage is larger. The inequality propagates to
\(T_0\) and to the optimized value. As in
Lemma~\ref{lem:overlap}, the intervals shrink to points.
Thus the stream values form a nondegenerate interval in
\((0,1/6)\). The upper endpoint is strictly below \(1/6\)
by repeated roots in the box, using an accepting table for
each finite prefix. The lower endpoint is \(U(\varnothing)>0\).

By \eqref{eq:near}, after increasing \(b_k\) if necessary,
any prescribed open subinterval of \(I_k\) meets the interior
of the image under some admissible \(T_q\). Choose a finite
prefix \(v\) so that all continuations of \(v\) have their
transferred values in that open subinterval. This follows
by taking the prefixes of an interior preimage and using
uniform convergence. For a fixed subinterval one may hardwire
\(q,v\). For rational endpoints one can find them by searching
for strict containment, using the geometric bounds and
quantifier elimination on finite prefixes.

For hardness take an enumerator as in \eqref{eq:fin}. Check
whether a word is the initial segment of
\[
                        v\epsilon_1\epsilon_2\cdots ,
\]
where the bits indicate new outputs. Simulating \(n\) steps
and comparing the strings printed takes polynomial time
with an effective bound. The simulation and short-input table
of Section~\ref{sec:machine} implement this test, so the
passing words are precisely the prefixes of this stream.
The values of its finite prefixes are nondecreasing,
increasing strictly at each nonzero digit. By
Proposition~\ref{prop:stopping} the graph has a finite
optimum exactly when the enumerated set is finite. The
finite searches in Proposition~\ref{prop:transfer} use a
fixed rational lower bound strictly between \(1-\binom k2/q\)
and \(\Phi_{q,k}(0)\).

Finally these graphs always have a countable optimum. Use
the finite palettes obtained by compression for successive
prefixes. Their assigned scores tend to the transferred
value. Tree \(i\), its path vertex and their auxiliary
vertices have total mass \(O(8^i x_i)\), including slack
charged to its target, step partners and reward partners.
Indeed each tree has at most \(4^j\) nodes of weight
\(2^j x_i\) at depth \(j\le i\) and the number of extra
vertices per node is bounded. Auxiliary children in a step
ending at \(i\) have weight at most \(x_i\). The sum of
these bounds over \(i\) has uniformly small tails since
\(x_i\le x_0/40^i\). The remaining colors are bounded in
number, and at each fixed depth the number of vertices is
bounded independently of the prefix. Lemma~\ref{lem:tight}
therefore gives the required countable optimum.
\end{proof}

\section{The number of colors near an optimum}
\label{sec:gap}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
We give a modification which changes the fixed constants
and hence the terminal interval. The idea is to force a
given amount of mass to split indefinitely. A violation
of the splitting rule costs at least as much as an error
in a finite approximation to an equal split. The limiting
cost of the splits is zero, so the computation still
prescribes the exact value.

\smallskip
\noindent\textit{A family of splitting relations.}

Fix \(D>b\ge2\) as in the theorem and choose
\(r=\max(6,\lceil\nu+2\rceil)\) in the path construction.
Use the corresponding time condition \(4(r+2)c<1\).
For a given \(\nu\) choose one representing pair \(b,D\)
once and for all.

We use \(b\) here only for the branching number. Add \(D\)
child types of each parity. For each parity use one
relation with \(D\) slots, one of each child type of that
parity. Its targets are the first \(b\) child types of the
other parity, and for the odd slots also \(X_*\).
Thus the arrows go from child to parent. Slots \(b+1,\ldots,D\)
are terminal. Within each parity add a matching
relation between every two different slots, directed
from smaller to larger index. Require that two matched
children, if both have parents, have the same parent.
This is a positive test. Use one root for each added
relation. Their costs are additional to the verification
cost. All new types and relations are chosen before \(m\).

For a parent \(v\) let \(y_{v,j}\) denote the weight in
slot \(j\) attached to \(v\), zero if absent. If \(E_s\)
is the sum of the new unweighted costs, then
\begin{equation}\label{eq:splits}
         \sum_{v,j}(y_{v,j}-x_v/D)^2\le 4 E_s .
\end{equation}
Indeed the sum at \(v\) equals
\[
    \frac1D\left(
       \left(\sum_j y_{v,j}-x_v\right)^2+
             \sum_{j<l}(y_{v,j}-y_{v,l})^2\right).
\]
The first square is paid directly. For a pair of slots
the second square is paid directly if the two children
are matched. Otherwise bound it by twice the sum of
the two squared weights. Each present child is either
unmatched in this matching, or is matched to a child
without a parent. In the latter case use
\(u^2\le2(u-u')^2+2(u')^2\), with \(u'\) the weight of
that other child, charged by the unassigned-source term
in \eqref{eq:relation}. Write \(E_p,E_o,E_m\) for the
parent residuals, parentless-child squares and matching
costs, respectively. Each matched edge is charged at most
once and a parentless child at most \(D-1\) times. The
total bound is
\((E_p+4E_m+4(D-1)E_o)/D\le4E_s\).

At the mark we can pay asymptotically zero by taking the
full splitting tree to depth \(j\), giving each child a
\(1/D\) fraction of the parent's weight and matching all
siblings in their respective relations. The remaining
cost is \(x_0^2(b/D^2)^j\). Each individual child type
receives total weight at most
\((x_0/D)\sum_{i\ge0}(b/D)^i=x_0/(D-b)\le x_0\).
Hence every type budget permits this tree, and all
remaining masses still use isolated vertices for the
relations. Other vertices of type \(X_*\) can also be
divided into such isolated vertices. The lower bounds
in Lemma~\ref{lem:path} therefore hold for the enlarged
system, with its own \(P_0\). Its upper bounds hold
even after dropping the extra nonnegative costs. All
the localization, overlap, contact and transfer proofs
apply unchanged. In particular, for a prescribed value
realized as above, every fully declared model in the box satisfies
\begin{equation}\label{eq:strict}
              P^*-P\ge .45 E_s/h .
\end{equation}
For \(P\) sufficiently close to \(P^*\) the marked
weight is at least a fixed \(u>0\). Indeed
\(P^*\ge M(\varnothing)>\max_{\mathcal B}P_0\) by
\eqref{eq:ratio}, and \(P\le P_0+Lx_0\).

\smallskip
\noindent\textit{The mass required at depth \(j\).}

Follow the first \(b\) slots downwards from the mark and
pad missing subtrees by zeros. Each child has at most one
parent. The slots are disjoint and \(X_*\) is never a child. Thus all present vertices at depth \(j\) are
distinct. Write \(z_j\) for their padded weight vector
of length \(b^j\). The operation that repeats each
coordinate \(b\) times and divides by \(D\) has Euclidean
norm \(\sqrt b/D<1\). Iterating \eqref{eq:splits} by
the triangle inequality gives
\begin{equation}\label{eq:mass}
       \|z_j-x_0 D^{-j}\one\|_2\le
                    \frac{2\sqrt{E_s}}{1-\sqrt b/D}.
\end{equation}
Suppose at most \(N\) individual child vertices have
weight greater than \(u/(2D^j)\), with \(j\) least such
that \(b^j\ge2N\). Then at least half the coordinates
in \eqref{eq:mass} have a discrepancy of at least
\(u/(2D^j)\). Together with \eqref{eq:strict}, this gives
\begin{equation}\label{eq:gap}
               P^*-P\ge c_1 (b/D^2)^j
                          \ge c_2 N^{-\nu}
\end{equation}
for positive constants independent of \(N\).
Here \((b/D^2)^j=(b^j)^{-\nu}\) and \(b^j<2bN\). Decreasing the constants covers scores
outside the fixed neighborhood of \(P^*\). The proof of
Lemma~\ref{lem:box} also allows us to apply this argument
when at most \(N\) vertices of the original model exceed
the stated weight. Its replacement of ambiguous data
creates no vertex of a child type and never reduces the
score. The localization estimates apply to all scores
sufficiently close to the supremum.

By Lemma~\ref{lem:descent}, in considering an admissible
\(Q\) on at most \(N\) colors with value sufficiently close
to \(\beta\), we may apply \eqref{eq:gap} to a sequence of
models. First fix \(N\), hence \(j\). In each sufficiently
late model at most \(N\) weights can exceed \(u/(2D^j)\).
The bound therefore passes to the limit and gives
\(\beta-\lambda(Q)\ge c_q c_2 N^{-\nu}\).
A fixed gap covers the remaining palettes.

\smallskip
\noindent\textit{Finite palettes from the two trees.}
Fix an infinite word \(\omega\) in the proof of
Theorem~\ref{thm:main} giving \(\beta\).
Write \(w_n\) for its prefix of length \(n\).
Choose maximizing parameters in \eqref{eq:M} for \(w_n\)
and use the computation trees of
Lemma~\ref{lem:verification}. Include the splitting tree
to depth \(j\). Apart from filler costs, which tend to zero,
the score is at least
\[
                   M(w_n)-C(b/D^2)^j .
\]
Indeed only the \(b^j\) continuing vertices of weight
\(x_0D^{-j}\) at the last level have a residual there.
After compressing the fillers by Lemma~\ref{lem:compress},
the target value is within
\[
                   O\big(R^{-2n}+(b/D^2)^j\big)
\]
of \(\beta\), by Lemma~\ref{lem:overlap} and
\eqref{eq:lowerslope}. A single fixed \(H\) works for all
these palettes.

The computation trees use \(O(4^n)\) vertices since
\(\sum_{i=0}^n\sum_{t=0}^i4^t=O(4^n)\), including a bounded
number of intermediate and slack vertices per node.
The splitting tree uses \(D\sum_{t=0}^{j-1}b^t=O(b^j)\).
The remaining types, roots and outer colors contribute a
fixed number. Hence the palette has at most \(K(1+4^n+b^j)\)
colors for a fixed \(K\). For \(N\ge3K\) take \(n,j\)
maximal with \(4^n\le N/(3K)\), \(b^j\le N/(3K)\).
The deficit is then \(O(N^{-r}+N^{-\nu})=O(N^{-\nu})\).
Increasing the constant for bounded \(N\) proves
\eqref{eq:sharp}.
\end{proof}

\subsection{Tail mass and summability at a countable optimum}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gap}]
Let \(p_1\ge p_2\ge\cdots\) be the weights of any countable
optimum and put \(U_n=\sum_{i>n}p_i\).
Keep the first \(n\) colors and sample \(m\) further colors
independently from the conditional law on the tail, assigning
each sample position mass \(U_n/m\). Pull back all tuples
along this map, including repetitions. The result remains
admissible. The only discrepancy from \(k\) independent
draws arises when two draws use the same tail position.
Indeed one can resample its color independently upon each
reuse. A union bound gives the general estimate
\begin{equation}\label{eq:tailsamp}
             \beta-s_{n+m}(H)\le\binom k2\,U_n^2/m .
\end{equation}
This also holds for zero tail mass. In particular the existence
of a countable optimum always implies \(o(1/N)\) error.
Here \(m=n\) and \eqref{eq:sharp} imply
\(U_n=\Omega(n^{-(\nu-1)/2})\).

To obtain a matching example, take the compressed palettes
above with both depths tending to infinity. Use the pushed
weights from the specified active models and their maximizing
outer and apex distributions. These give scores tending to
\(\beta\). For each depth pair the filler counts can be
taken as large as needed before projection. Tree \(i\) of the
computation, including its path vertex and the intermediate
and slack vertices charged to its nodes, uses \(O(4^i)\)
colors of total mass \(O(8^i x_i)=O((8/R)^i)\).
Here each slack is charged to its target. Level \(t\ge1\)
of the splitting tree uses \(Db^{t-1}\) colors of total
mass at most \(x_0(b/D)^{t-1}\). The remaining colors
are bounded in number. Sorting the weights can only decrease
the omitted mass for a given number kept. Using the same
two depth cutoffs as before, the sorted tails satisfy
uniformly
\[
 U_n\le C\left(n^{-\log_4(R/8)}
                       +n^{-(\nu-1)/2}\right)
       \le C' n^{-(\nu-1)/2}
\]
since \(r\ge\nu+2\).

Lemma~\ref{lem:tight} gives a countable optimum retaining
this upper bound.
\end{proof}

\begin{corollary}\label{cor:summable}
For these graphs put \(p_*=2/(\nu+1)\). Every countable
optimum has \(\sum_i p_i^{p_*}=\infty\), while one countable
optimum satisfies \(\sum_i p_i^p<\infty\) simultaneously
for all \(p>p_*\).
\end{corollary}

\begin{proof}
Convergence at \(p_*\) would give \(p_i=o(i^{-1/p_*})\)
by summing over the preceding half of the indices and using
monotonicity. This implies \(U_n=o(n^{-(\nu-1)/2})\).
Conversely the matching upper tail bound gives
\(p_i=O(i^{-1/p_*})\) by the same half-interval argument.
\end{proof}

\section{A transfer when the uniformity grows}\label{var:outer}

For fixed uniformity the proof of Lemma~\ref{lem:profiles}
starts with a sample in which almost every tuple is allowed.
That estimate loses its force when \(k\) is large. With
\(q=k\) labels the probability of avoiding collisions in \(k\)
draws is just \(p_k\), exponentially small. We will sample
part of one edge instead of a clique. Two facts make this
possible. Only boundedly many positions are needed to read a
relation, and we can still force the marginal law of the sample
to spread over essentially \(q\) labels.

For a system of simple \(d\)-graphs let \(\alpha\) be the supremum
of their Lagrangians, normalized as edge probabilities. We use
a class of systems satisfying the following conditions, with
\(d\ge3\) fixed.
\begin{enumerate}
\item A valid graph is specified by a partial injective placement of
a fixed list of distinguished labels, all other vertices being data.
For a fixed placement, validity passes to subgraphs with the restricted
placement. Invalidity has a witness of bounded order with that
placement. The bound may depend on the tests.
\item In a valid graph every vertex has one of at most \(B\)
signatures, specifying in particular its distinguished label, if any.
The following condition concerns a finite simple \(d\)-graph \(C\)
in a larger simple \(d\)-graph \(D\) in which every pair of vertices
of \(C\) belongs to an edge. Vertices of \(D\) have lists of at least
\(d+2\) indices. Each vertex with a listed index is assigned a vertex
in one valid graph, of signature independent of the index. If every
edge of \(D\) goes to an edge on every choice of distinct listed
indices, then \(C\) is valid.
\end{enumerate}
All the indexed images in this condition lie in the same
valid target. Indices are chosen separately for each edge.
One consequence will be useful throughout. Any two distinct
vertices of \(C\) have distinct images at any two distinct
listed indices. Indeed, extend the chosen indices to distinct
ones on an edge of \(D\) covering that pair. We will use this
separation even when the covering edges are lost in a projection.
The second condition implements the argument in
Section~\ref{sec:contacts} without requiring all copies of a
datum to coincide.
The integer \(B\), unlike the witness bound, must be independent of
the program.

\subsection{A variable number of inner vertices}

For integers \(q\ge k>d\), write \(a_j=(q)_j/q^j\), using the
falling factorial, and set
\begin{equation}\label{var:outermap}
 T_{k,q}(\alpha)=
 \max_{0\le z\le1}\sum_{i=0}^d b_i\binom ki
 z^i(1-z)^{k-i}a_{k-i},
 \qquad b_0=\cdots=b_{d-1}=1,\quad b_d=\alpha .
\end{equation}
Here \(z\) is the total mass in the inner graph. The outer part has
\(q\) labels. An edge must use distinct outer labels and contain
at most \(d\) inner vertices. When there are exactly \(d\), they
must form a valid edge in the chosen inner graph. With fewer than
\(d\) there is no condition on inner labels, even on repetitions.
For fixed \(z\), the elementary symmetric means of the outer
weights are all maximized by equal weights. Thus \eqref{var:outermap}
is precisely the supremum for these targets. They can be realized
to arbitrary accuracy by ordinary finite simple graphs, by blowing
up each label and discarding repeated vertices. We will also write \(T^{[d]}_{k,q}\) for \(T_{k,q}\)
when two different inner uniformities occur in one formula.

\begin{lemma}\label{var:moments}
Let \(k\to\infty\), \(q\ge k\). In every simple \(k\)-graph
of Lagrangian at least \(a_k\) one can choose a random ordered
list of \(\lfloor k/2\rfloor\) distinct vertices extendible to
a single edge, with common marginal \(\nu\) satisfying
\[
 \max_x\nu(x)=O(1/q),\qquad
  \nu(S)=1-o(1)\ \Longrightarrow\ |S|\ge (1-o(1))q.
\]
These statements hold along any sequence on which either
\(q/k\) is bounded or \(q/k\to\infty\). The constant in the
first bound may depend on the bound for \(q/k\) in the first
case.
\end{lemma}

\begin{proof}
Take optimal weights \(\mu\). Condition \(k\) independent draws
on forming an edge. By stationarity on the positive support the
conditional marginal in each position is still \(\mu\).
Each vertex occurs at most once, so \(\max\mu\le1/k\).

First take \(q/k\) bounded and use the first half of this
edge, giving \(\nu=\mu\). Suppose \(\mu(S)=1-o(1)\) and
\(|S|\le(1-\eta)q\) for fixed \(\eta>0\). Under the conditioning,
with probability \(1-o(1)\) at least \(h=(1-o(1))k\) positions
are in \(S\), by Markov's inequality. Before conditioning,
given the positions of the draws in \(S\), the first \(h\)
of those draws are distinct with probability at most
\((|S|)_h/|S|^h\) by the elementary symmetric means.
Consequently
\[
          (1-o(1))a_k\le (|S|)_h/|S|^h .
\]
In particular \(|S|\ge h\). For \(u\ge l\) the logarithm
of \((u)_l/u^l\) is
\(-u f(l/u)+O(\log(u+1))\) by Stirling's formula, where
\(f(x)=x+(1-x)\log(1-x)\) is extended continuously to \(1\).
Pass to limits \(q/k\to C\), \(|S|/k\to C'<C\).
The right side has strictly smaller exponential rate since
\(y f(1/y)\) is strictly decreasing for \(y\ge1\), by strict
convexity of \(f\) and \(f(0)=0\). This is a contradiction.

Suppose now \(q/k\to\infty\).
Let \(P_j\) be the probability that \(j\) independent draws
are distinct. Conditional on distinctness, a vertex \(x\)
occurs with probability
\[
 \frac{\mu_x e_{j-1}(\mu_{\ne x})}
      {e_j(\mu_{\ne x})+\mu_x e_{j-1}(\mu_{\ne x})}
 \ \ge\ \frac{j\mu_x}{1+(j-1)\mu_x}
\]
because \(j e_j(\mu_{\ne x})\le(1-\mu_x)e_{j-1}(\mu_{\ne x})\).
The next draw collides with this set with probability
\(1-P_{j+1}/P_j\). Summing the collision bounds yields
\[
 \binom{k}2\sum_x\frac{\mu_x^2}{1+(k-2)\mu_x}
   \le -\log P_k\le-\log a_k\le\frac{\binom k2}{q-k+1}.
\]
The upper bound follows by summing \(-\log(1-i/q)\le i/(q-i)\).

Call a vertex heavy if \(\mu_x>10/q\) and write \(\delta\)
for the heavy mass. Using monotonicity of
\(u/(1+(k-2)u)\), we get
\[
 q\sum_{\rm light}\mu_x^2+10\delta\le1+o(1).
\]
In particular \(\delta<1/4\) and the first term is at most
\((1-\delta)^2+o(1)\). In the conditioned edge discard outcomes
with fewer than \(\lfloor k/2\rfloor\) light positions. This
loses mass \(o(1)\), since before conditioning the binomial
tail is exponentially small in \(k\), whereas
\(a_k=\exp(-o(k))\). Reweight each remaining outcome by its
number of light positions, then choose an ordered sample of
the required length uniformly among them without replacement.
The normalizing factor for the reweighting relative to the
conditioned edge law is \(k(1-\delta-o(1))\). Thus for each
light vertex
\[
        \nu(x)\le\mu_x/(1-\delta-o(1)).
\]
No heavy vertex occurs. Hence \(\max\nu=O(1/q)\) and
\(\sum\nu(x)^2\le(1+o(1))/q\). The mass assertion follows
by Cauchy--Schwarz.
\end{proof}

\begin{proposition}\label{var:transfer}
For fixed \(d,B\), all sufficiently large \(k\) have
the following property simultaneously for all \(q\ge k\).
For every system satisfying the two conditions above
with \(0<\alpha<1\) we have \(T_{k,q}(\alpha)\in\Pi_k^\ord\).
The threshold is independent of the bound on witnesses.
\end{proposition}

\begin{proof}
Put \(\beta=T_{k,q}(\alpha)\). We have \(\beta>a_k\) by the
positive derivative \(k(a_{k-1}-a_k)\) at zero in
\eqref{var:outermap}.
Also \(\beta<1\), since positive mass on an outer label
permits a collision and \(k>d\).
For uniformity of the threshold, argue along a putative
sequence of failures with \(k\to\infty\), passing to a
subsequence as in Lemma~\ref{var:moments}.
Start with a simple \(k\)-graph of Lagrangian greater than \(\beta\)
and pass to a minimum optimal support \(H\), so every pair is
covered. Tentatively assign outer labels to some vertices, using
each label at most once. Either some edge has more than \(d\)
unassigned vertices, or the \(d\)-graph formed by the
unassigned parts of edges with exactly \(d\) unassigned
vertices has Lagrangian greater than \(\alpha\).
Otherwise the weights on the assigned vertices and the
total unassigned mass give an upper bound \(\beta\) by
\eqref{var:outermap}, since the
normalized mass of the permitted inner \(d\)-tuples is at
most \(\alpha\). We call this \(d\)-graph the residual graph.

In the second case pass to a minimum optimal support in the
residual graph. It is pair covered and invalid. There is an
invalid subgraph \(C\) of bounded order. To see this, begin with
no distinguished labels placed. Retain a bounded witness of
invalidity for the current placement, with all currently placed
vertices. Any valid extension must assign an unused label to a
datum of the witness. Branch over all such choices. The depth
is at most the number of labels. The union of the witnesses
is invalid, since any valid placement on the union could be
followed down a branch until no such extension was possible.
For each pair in \(C\) retain an edge covering it in the chosen
support. Write \(D\) for the graph consisting of \(C\) and these
edges. Retain one original \(k\)-edge lifting each edge of \(D\).
In the first case retain the single offending edge.

Iterate this search to depth \(q\). At each certificate
branch over the assignment of any unused outer label to
any unassigned vertex of the retained edges of that certificate.
Fix any partial injective assignment on the union of these
bounded certificates. Follow a branch consistent with it.
Whenever some unassigned vertex of the current certificate
has a label in the fixed assignment, take that branch.
At termination the assignments agree on every vertex of the
certificate. Its obstruction therefore survives unchanged.

Include also a bounded sample
of Lagrangian greater than \(a_k\). Indeed for \(m\) independent
draws from the optimum the expected Lagrangian at uniform position
weights is at least \((m)_k\beta/m^k\), and a suitable \(m\) is
independent of \(H\). We may pass to the image of the sample.

List the finitely many resulting \(k\)-graphs \(A_i\) up to
isomorphism, repeating a factor if needed so there are at least
two. Complete each uncovered pair of vertices of \(A_i\) by
\(k-2\) fresh vertices in an edge, forming \(E_i\). Put
\(W=\prod_i E_i\) with edges given coordinatewise. Every graph
above \(\beta\) receives \(W\), by projection and pair coverage
in \(H\). The list is nonempty since \(\beta<1\).

Suppose \(W\) maps to one of the indicated targets.
On each \(A_i\) use the lists of Lemma~\ref{var:moments}.
An aligned sample, chosen independently in the factors, extends
to an edge of \(W\). Thus in the product measure \(\bigotimes_i\nu_i\)
the proportion of inner images is at most
\(d/\lfloor k/2\rfloor=o(1)\).

For clarity, the estimate used in the product is uniform in \(k\).
On the positive support of \(\nu_i\), put \(p_x=\nu_i(x)\),
\(u_x=(1-2p_x)^{-1}\) and \(\bar u=\sum_x p_xu_x\).
Use the symmetric kernel, relative to \(\nu_i\),
\[
 K_i(x,y)=\mathbf 1_{\{x\ne y\}}\frac{u_x+u_y}{1+\bar u}.
\]
Its row sums are one since \((1-2p_x)u_x=1\).
For a real function \(f\) of mean zero,
\[
 \langle f,K_if\rangle
       =-\frac{2}{1+\bar u}\sum_x p_x^2u_x f(x)^2 .
\]
Thus its norm on mean-zero functions is at most
\(\max_x p_x/(1-2\max_x p_x)=O(1/q)\) by
Lemma~\ref{var:moments}. Distinct vertices of \(A_i\) extend to
an edge in \(E_i\), so two points related in every coordinate
extend to a product edge. The first two product estimates preceding
Lemma~\ref{lem:profiles} now apply with \(\rho=O(1/q)\),
uniformly in the number of factors and in \(k\).

As in that lemma, each outer fiber of mass at least \(q^{-5/4}\)
has a coordinate section of conditional mass \(\Omega(q^{-3/8})\).
Other sections in that coordinate are cross-independent from
the chosen section and have mass \(O(q^{-13/8})\).
The fibers below the cutoff have total mass at most
\(q^{-1/4}\), and the mass outside the chosen sections
in the other fibers is \(O(q^{-5/8})\). Thus the chosen
slices cover \(1-o(1)\) of the product.
If \(n_i\) slices are assigned to coordinate \(i\), their union
in that factor has mass
\[
 s_i=O(n_i/q)
\]
by Lemma~\ref{var:moments}. Since
\(\sum s_i=O(1)\) and \(\prod(1-s_i)=o(1)\), some \(s_j=1-o(1)\),
so \(n_j=(1-o(1))q\) by the mass assertion of that lemma.

In the other factors, the set of lines where two distinct vertices
of \(A_j\), including vertices of zero weight, share an outer
image has measure \(o(1)\). Indeed for each of the \(n_j\) assigned
labels the bad set is cross-independent from its chosen section,
since one of the two occurrences differs from its assigned
slice. For each of the other \(o(q)\) labels the bad set is
independent, since on two related lines we can choose different
occurrences and cover that pair in \(E_j\).
The same bounds \(O(q^{-13/8})\) and \(O(q^{-1})\) apply.

Sample aligned lists in the other factors. Some outcome has at least
\((d+2)B\) good positions, all extendible jointly to one edge
in each such factor. Distinct vertices of \(A_j\) cannot use the
same outer image even at different selected positions, since the
pair extends in \(E_j\) and the other positions already extend.
Assign to each vertex using any outer label at a selected
position one of the labels it uses there. Every remaining
vertex has inner images at \emph{all} the selected positions.
Retain at least \(d+2\) indices with one common signature
for each such vertex. Use the certificate for this partial
assignment.

An offending edge with more than \(d\) unassigned vertices is
impossible. Choose distinct retained positions for \(d+1\) of them
and complete to a product edge using the preselected extensions.
For a certificate \(C\subseteq D\) in the residual graph, choose
distinct retained indices arbitrarily on the \(d\) vertices of
any edge of \(D\). Complete using its retained lift in \(A_j\)
and the same extensions in the other factors. Exactly those
\(d\) positions must be inner, so their images give an edge in
one valid graph. The second condition makes \(C\) valid, a
contradiction. This proves that \(W\) has no map to any target.
The blowups described after \eqref{var:outermap} and the homomorphism formula
\eqref{eq:hom} now give \(\pi(W)=\beta\).
\end{proof}

\begin{corollary}\label{var:bounded}
Fix \(d\ge3\) and \(b_*<1\). For all sufficiently large
\(k\), simultaneously for every \(q\ge k\),
\[
   T^{[d]}_{k,q}\bigl(\Pi_d^\ord\cap[0,b_*]\bigr)
                   \subseteq\Pi_k^\ord .
\]
For input values in \(\Pi_{d,\rm att}^{\ord}\) the output
belongs to \(\Pi_{k,\rm rep}^{\ord}\).
\end{corollary}

\begin{proof}
Choose \(h\ge d+2\) with \((h)_d/h^d>b_*\). For a single
\(d\)-graph \(F\) of density \(\alpha\le b_*\), formula
\eqref{eq:hom} forces \(F\to K_h^{(d)}\), since the complete
\(d\)-graph on \(h\) vertices has larger Lagrangian.
Fix such a coloring of \(F\). Its colors are distinct on
each edge.

In the proof of Proposition~\ref{var:transfer} take as
inner graphs all \(G\) with \(F\not\to G\), of supremum
\(\alpha\). The derivative is still positive for \(\alpha=0\).
When the residual graph has Lagrangian greater than
\(\alpha\), it receives \(F\) by \eqref{eq:hom}. Keep one
lift per edge of its image. This is a bounded certificate,
with bound allowed to depend on \(F\).

In the last step of that proof select \(h\) good positions.
All vertices left unassigned have inner images on the
\emph{same} \(h\) positions. An offending edge is excluded
as before. For the residual certificate send each vertex
of \(F\) to the inner image of its projected vertex at
the position of its color. These positions are distinct
on each edge, so the retained lifts give a homomorphism
\(F\to G\) into the chosen inner graph, a contradiction.
Thus the threshold depends only on \(d,h\). In particular
neither the order of \(F\) nor the number of its distinct
homomorphic images enters that threshold.

Suppose \(F\) has an admissible finite optimal pattern \(P\).
Use \(P\) as the inner part of the target for \(T_{k,q}\).
A map from the product to this pattern could be lifted by
giving different vertices mapped to an inner color distinct
clones of that color. On the inner clones keep exactly the
simple edges projecting to tuples of \(P\). Projection
excludes a map from \(F\), giving a target already ruled
out above. Thus this new finite pattern is admissible.
The maximizing inner mass lies strictly between zero and
one. The \(q\) outer weights are equal and positive. With
two inner entries, a repeated positive inner color is
allowed because \(2<d\).
\end{proof}

\subsection{Covering the upper range in two steps}

When \(q\) is much larger than \(k\), consecutive images of
a fixed nondegenerate interval overlap. When \(q\) is close
to \(k\), the change from one outer label can be much larger
than the image of a short interval. We first use the former
range to reach a fixed long interval at an intermediate
uniformity. At the second step we can then afford to lose
one outer label.

\begin{lemma}\label{var:cover}
Fix \(d\ge3\) and a nondegenerate compact interval
\(I=[a,b]\subset(0,1)\). For some \(C>1\) and all
sufficiently large \(k\), the images \(T_{k,q}(I)\),
\(q\ge\lceil Ck\rceil\), cover an interval
\([a'_k,1)\) with \(a'_k\to0\). For each \(q\ge k>d\)
the map \(T_{k,q}\) is increasing and bi-Lipschitz on every
compact interval in \((0,1)\).
\end{lemma}

\begin{proof}
We start with \eqref{var:outermap}. For fixed \(k,q\)
all maximizing masses on a compact interval of arguments stay
in a compact subinterval of \((0,1)\), by the positive derivative
at \(z=0\) and the zero value at \(z=1\). The coefficient of
\(\alpha\) is positive there. Evaluating at the maximizers
for the endpoints of any subinterval gives both Lipschitz bounds.

We give a uniform estimate for large \(q\). Let \(s=k/q\le
1/2\) and write \(a_j(q)=(q)_j/q^j\). Divide the objective
in \eqref{var:outermap} by \(a_k(q)\), obtaining the
Bernstein polynomial
\[
 P(z)=\mathbb E c_Z,\qquad Z\sim\operatorname{Bin}(k,z),
 \qquad c_i=
 \begin{cases}
 b_i a_{k-i}(q)/a_k(q),&i\le d,\\
 0,&i>d .
 \end{cases}
\]
All coefficients lie in \([0,2^d]\). At a maximum put
\(v=kz\). Since \(P(0)=1\), we have
\[
 1\le P(z)\le 2^d\Pr(Z\le d)
       \le 2^d e^d\,\mathbb E e^{-Z}
       \le 2^d \exp\{d-(1-e^{-1})v\}.
\]
Thus \(v\) is bounded in terms of \(d\) alone. To bound
it from below, differentiate the Bernstein polynomial. For
\(Y\sim\operatorname{Bin}(k-1,z)\),
\[
        0=P'(z)/k=\mathbb E(c_{Y+1}-c_Y).
\]
Here \(c_1-c_0=(k-1)/(q-k+1)\ge s/2\), and a negative
increment is possible only at \(Y\ge d-1\). For large
\(k\) we have \(z\le1/2\), whence
\[
 \tfrac{s}{2}e^{-2v}\le\tfrac{s}{2}\Pr(Y=0)
 \le 2^d\Pr(Y\ge d-1)
 \le \frac{2^d v^{d-1}}{(d-1)!}.
\]
In particular \(v\gg_d s^{1/(d-1)}\). Evaluating the
polynomial for \(b\) at the maximizer for \(a\), we get
\[
 \frac{T_{k,q}(b)-T_{k,q}(a)}{a_k(q)}
 \ge (b-a)\Pr(Z=d)
 \gg_d (b-a)s^{d/(d-1)} .
\]
Indeed \(\binom kd z^d(1-z)^{k-d}\gg_d v^d e^{-2v}\).

For \(j\le k\) and \(x\ge q\),
\[
 0\le\frac{d}{dx}\log a_j(x)
       =\sum_{i<j}\frac{i}{x(x-i)}
       \le \frac{k(k-1)}{2q(q-k+1)}\le s^2 .
\]
Thus \(T_{k,q+1}(a)\le e^{s^2}T_{k,q}(a)\), whereas
\(T_{k,q}(a)\le2^d a_k(q)\). Since \(d/(d-1)<2\),
consecutive images overlap whenever \(k\) is sufficiently
large and \(k/q\le\rho_0\), for some fixed \(\rho_0>0\).
For each fixed \(k\) the images tend to one as \(q\to\infty\),
since \(a_k(q)\to1\).

Take \(C\ge\max(2,1/\rho_0)\). Since the coefficients
increase with \(q\), we can take \(a'_k=T_{k,\lceil Ck\rceil}(a)\).
At this first integer \(q\) the upper bound
\(2^d a_k(q)\le2^d\exp(-\binom{k}{2}/q)\) tends to zero.
\end{proof}

\begin{lemma}\label{var:finite-overlap}
For \(q\ge k>D\ge3\) put
\(\Lambda=(q+1)/(q-k+D+1)\). If \(b=3/4\) and
\(0<a\le 1/(4\Lambda)\), then
\[
          T^{[D]}_{k,q}(b)\ \ge\ T^{[D]}_{k,q+1}(a).
\]
\end{lemma}
\begin{proof}
Take an optimizer on the right, with inner mass \(z\) and mass
\(y=(1-z)/(q+1)\) at each outer label. Transfer one outer
label to the inner part, trying mass \(z+y\) on the left.
Classify terms by the number \(j\) of positions in the enlarged
inner part and write
\[
                 C_j=\binom kj(q)_{k-j}y^{k-j}.
\]
For \(j<D\) the new contribution is \(C_j(z+y)^j\), which
dominates the old one, since previously the transferred label
could occur at most once. The old contributions for \(j=D,D+1\)
are respectively
\[
 C_D(az^D+Dy z^{D-1}),\qquad C_{D+1}a(D+1)y z^D .
\]
There are no higher terms. Since
\((D+1)y C_{D+1}=(\Lambda-1)C_D\), subtracting these two
terms from \(C_D b(z+y)^D\) leaves at least
\[
 C_D z^{D-2}\left((b-\Lambda a)z^2
         -(1-b)Dyz+b\binom D2 y^2\right).
\]
The quadratic is nonnegative since \(b-\Lambda a\ge1/2\)
and \((1-b)^2D^2<2b(b-\Lambda a)D(D-1)\).
\end{proof}

\begin{corollary}\label{var:expanded-cover}
Fix \(d\ge3\), a nondegenerate compact interval
\(I\subset(0,1)\) and \(0<\varepsilon<1\). There exist fixed
integers \(D>d\), arbitrarily large, and for each such
\(D\) a finite set \(\mathcal Q\) of integers
at least \(D\) such that for all sufficiently large \(k\),
\[
 [e^{-(1-\varepsilon)k},1)\ \subseteq\
 \bigcup_{\substack{q\ge k\\q_0\in\mathcal Q}}
 T^{[D]}_{k,q}\!\left(T^{[d]}_{D,q_0}(I)\right).
\]
\end{corollary}
\begin{proof}
Choose \(\tau>0\) with \(\tau\log(1+1/\tau)<\varepsilon\)
and put \(a=\tau/(4(1+\tau))\), \(b=3/4\).
Choose \(D>d\) as large as desired. For all sufficiently
large such \(D\), Lemma~\ref{var:cover} gives
\(a'_D<a\). The images of \(I\) start below \(a\),
overlap consecutively and tend to one. Thus finitely
many \(q_0\) suffice to cover \([a,b]\). For
\(q\ge q_*=\lceil(1+\tau)k\rceil\) we have
\(\Lambda\le(1+\tau)/\tau\), so Lemma~\ref{var:finite-overlap}
joins the successive images of \([a,b]\). The maps increase
in \(q\), since each falling-factorial ratio does, and tend
to one for fixed \(k\) as \(q\to\infty\). At \(q=q_*\) put
\(a_j=(q_*)_j/q_*^j\). For \(0\le j\le D\),
\(a_{k-j}/a_k\le ((1+\tau)/\tau)^D\). Hence
\[
 T^{[D]}_{k,q_*}(a)\le ((1+\tau)/\tau)^D a_k,\qquad
 \frac{\log a_k}{k}\ \longrightarrow\
 \int_0^1\log\left(1-\frac{x}{1+\tau}\right)\,dx
 =-1+\tau\log(1+1/\tau).
\]
This proves the lower endpoint bound. In this covering,
each target can be reached with the intermediate value in
\([a,3/4]\). Both maps are increasing and bi-Lipschitz
on compact subintervals of \((0,1)\) by Lemma~\ref{var:cover}.
\end{proof}

\subsection{Fixed numbers of positions in each class}
\label{var:blocks}

At the lower end of the spectrum we use a different transfer.
Prescribing the number of positions in a class makes its indicator
additive on the product. This yields an exact separation argument
even at the scale of the density of one edge.

For a finite simple \(s\)-graph \(F\) with an edge let
\(p_s=s!/s^s\) and \(R(F)=\lambda(F)/p_s\). For \(s=1\)
we may use a single vertex as the unique edge.

\begin{proposition}\label{var:fixed-blocks}
Suppose a system of simple \(d\)-graphs with \(0<\alpha<1\)
satisfies the first condition of Section~\ref{var:outer} and
the following requirement for some \(L_0\ge d+2\). In the
second condition it suffices to consider a common list of
\(L_0\) indices at all vertices, with no hypothesis on
signatures. That is, whenever all edges of \(D\) map into one
valid graph on every choice of distinct indices, \(C\) is
valid. The original two conditions imply this requirement
with \(L_0=(d+2)B\), by keeping \(d+2\) indices of one
signature at each vertex separately.

Let \(k\ge L_0\). For \(1\le j\le m\)
let \(F_j\) be a simple \(s_j\)-graph with an edge on \(n_j\)
vertices, where \(\sum_j s_j=k-d\) and
\(\max\{2,s_j\} n_j\le k\) for every \(j\).
Then
\[
          \beta=p_k\,\frac{\alpha}{p_d}
                         \prod_{j=1}^m R(F_j)
                   \ \in\ \Pi_k^\ord .
\]
\end{proposition}

\begin{proof}
Take disjoint outer classes with label sets \(V(F_j)\) and
one inner class consisting of the vertices of a valid
\(d\)-graph. An edge uses precisely one edge of \(F_j\) in
every outer class \(j\) and precisely one edge in the inner
graph. At total masses \(y_j,z\), respectively, the supremum
of the edge probabilities is
\[
     k!\,\frac{\alpha z^d}{d!}
                  \prod_j\frac{\lambda(F_j)y_j^{s_j}}{s_j!}.
\]
The maximizing masses are \(y_j=s_j/k\), \(z=d/k\), giving
\(\beta\). In particular \(0<\beta<1\), since two draws can
repeat an outer label with probability bounded below uniformly
over these allocations.

Let a simple \(k\)-graph have Lagrangian greater than \(\beta\).
As before, work in a minimum optimal support. Assign
distinct outer labels to some of its vertices, tentatively calling
the others inner. If some edge has incorrect counts or uses a
forbidden set of labels in an outer class, retain that edge as
a certificate. Otherwise the residual \(d\)-graph of inner parts of edges has Lagrangian
greater than \(\alpha\), by the displayed bound with unused labels
given zero weight. As in Proposition~\ref{var:transfer}, in a
minimum optimal support of this residual graph take a bounded
invalid \(C\), a graph \(D_0\) supplying its pair witnesses, and
one original \(k\)-edge lifting each edge of \(D_0\).
Retain all these lifts as the certificate in this case.

Starting with no assignments, branch over assigning any still
inner vertex of the certificate any unused outer label.
The depth is at most \(\sum_j n_j\). Keep all certificates and
an arbitrary edge to obtain a bounded graph \(A\). For every
partial assignment of distinct outer labels on \(A\), one
certificate has unchanged assignments on all its vertices.
Indeed, follow the assignment down the tree until no vertex
in the current certificate needs a further label. The branching bound and
depth may depend on \(k\) and on the tests.

Form the finite product \(W=\prod_i E_i\) of the resulting
graphs \(A_i\) with pair completions, as in
Proposition~\ref{var:transfer}. Each \(A_i\) contains an edge,
and we may repeat a factor. The product maps to every graph
of Lagrangian greater than \(\beta\).

Suppose there is a map from \(W\) to a target. For one of the
classes, including the inner class, let \(f\) be the indicator
that the image belongs to it. Its sum on every edge is constant.
Restrict \(f\) to \(\prod_i V(A_i)\). Fix \(x,x'\) in a
factor \(A_i\) and transverse points \(u,v\) differing in every
other coordinate. For \(x\ne x'\) the two points \((x,u),(x',v)\)
extend to a product edge, by pair completion in each factor.
Swapping their \(i\)-th coordinates gives another product edge.
Subtracting the two constant sums gives
\[
             f(x,u)-f(x',u)=f(x,v)-f(x',v).
\]
This also holds for arbitrary \(u,v\), by using a third point
differing from both in every transverse coordinate. Each factor
has at least \(k\ge3\) vertices.

Consequently the change on varying any one coordinate depends
only on its two values. Changing the coordinates successively
from a fixed point writes \(f\) as a constant plus a sum of
one-coordinate functions. Every nonconstant summand has range
of length at least one since its differences are integral.
The ranges add on the full product and \(f\) is Boolean, so at
most one summand is nonconstant. On an edge in \(\prod_i A_i\)
the indicator takes both values. It therefore depends on exactly
one coordinate. All classes depend on the same coordinate
\(i\), since two nonempty classes determined by different
coordinates would intersect.

This partitions \(V(A_i)\) into classes. Order one edge in every
other \(A_{i'}\) and align their \(k\) positions to obtain
transverse points \(w_1,\ldots,w_k\). For each \(x\) assigned
to outer class \(j\), the \(k\) images of \((x,w_l)\) all lie
in that class. Assign to \(x\) a label it uses at least
\(\max\{2,s_j\}\) times, possible by the bound on \(n_j\).
Two different vertices cannot be assigned the same repeated
label. Choose distinct positions at which they use it and
complete their pair in \(E_i\) against the ordered transverse
edges. The resulting product edge repeats an outer label.

Apply the certificate property to this assignment. An edge
with incorrect counts is impossible, since any edge of \(A_i\)
can be aligned with the transverse edges. If the \(s_j\)
labels in some class form a forbidden set, prescribe distinct
positions realizing them successively. Each vertex has at
least \(s_j\) choices. Complete the edge arbitrarily in the
other positions, obtaining the same forbidden set in that
class. This argument only prescribes positions in the offending
class. The count for that class is already exact, so all other
positions are free. Thus only the residual certificate can occur.
At each inner vertex keep the same \(L_0\) positions. For
every edge of \(D_0\) prescribe any distinct kept positions
on its vertices and complete the retained lift against the
transverse edges. The \(d\) images form an edge in the same
valid inner graph. The common list requirement forces \(C\)
to be valid, a contradiction. Now use \eqref{eq:hom}.
\end{proof}

We record two useful consequences. Suppose a finite pattern
of value \(\alpha\) can be used in the inner class, in the
sense that every map of a finite simple graph into this
pattern lifts to some valid graph by taking distinct clones
of its vertices. Then the full target with this inner
pattern is admissible for the same product. Indeed apply
the lifting property to the graph of the inner parts of the
product edges. The value is \(\beta\), so the optimum is
finite. Any tuple repeating a positive inner color extends
to such a tuple of the full target, by choosing a positive
edge of each \(F_j\) at an optimum.

There is also a boundary case with inner uniformity two
and \(\alpha=1\). Use \(k-2\) singleton classes and allow
every pair of distinct inner vertices, for any \(k\ge3\).
The supremum is \(2p_k\) by the same mass calculation.
In the certificate argument, correct counts everywhere
would already give the upper bound \(2p_k\). Thus only a
single edge of incorrect counts needs to be retained at
each node. The class-indicator argument gives the same
contradiction, with no residual graph or list condition.
The finite pattern having one inner color used twice and
each singleton once admits lifts to arbitrarily large
complete inner graphs. This proves \(2p_k\in\Pi_{k,\rm rep}^\ord\).

\begin{corollary}\label{var:small-cover}
Fix \(d\) and a nondegenerate interval \(I=[a,b]\subset(0,1)\).
For some \(0<\eta<1\) and all sufficiently large \(k\), the
maps \(u\mapsto (p_k/p_d)\,u\prod_j R(F_j)\) in
Proposition~\ref{var:fixed-blocks} send \(I\), collectively,
over the interval \([(a/p_d)p_k,e^{-(1-\eta)k}]\).
\end{corollary}

\begin{proof}
We need only one multiplier strictly between \(1\) and \(b/a\).
We use the substitution of an edge for a vertex of an edge,
a special case of the block substitution in
\cite[Section~3.1, Lemma~3.1]{Spectrum}. We give the calculation
in arbitrary uniformity.
Take an \(s\)-graph \(F\) with disjoint sets \(P,Q\) of sizes
\(s-1,s\). Its edges are \(Q\) and the sets \(P\cup\{x\}\)
for \(x\in Q\). With mass \(u\) on \(Q\), equalizing within
each set gives
\[
 g_s=R(F)=\max_{0\le u\le1}
 \left\{u^s+s\left(\frac{s}{s-1}\right)^{s-1}u(1-u)^{s-1}\right\}.
\]
The second term has maximum one at \(u=1/s\), so
\(g_s\ge1+s^{-s}\). On \(u\le1/2\) the sum is at most
\(1+2^{-s}\), and on \(u\ge1/2\) it is at most
\(1+es2^{1-s}\). Fix \(s\ge2\) large enough that \(g_s<b/a\).

Use \(m\) copies of this class and a singleton class for each
of the \(k-d-ms\) remaining positions. For \(k\ge s(2s-1)\)
the size condition holds. As \(m\) runs from zero to
\(\lfloor(k-d)/s\rfloor\), successive intervals
\((p_k/p_d)g_s^m I\) overlap. The logarithm of the largest
right endpoint divided by \(k\) tends to
\(-1+(\log g_s)/s\) by Stirling's formula. Take
\(\eta=(\log g_s)/(2s)\).
\end{proof}

\section{Testing relations of higher arity}\label{var:inner}

The ordinary path construction has an important limitation.
One missing arrow can be detected at the cost of the square
of a weight. A test of arity \(s\) might see a missing entry only
at the cost of the \(s\)-th power of this weight. We first build
models which charge precisely this product, without changing the
path optimization. We then show that rejection forces many missing
entries. The number of entries will compensate for the change
in the power.

\subsection{Two choices with the same weight}

Fix a sufficiently large integer \(d\) and put \(t=d-2\).
We use the model of Section~\ref{sec:links} with arbitrary fixed
finite type sets, relation groups of fixed positive integer sizes
and the same star. We continue to call its vertices the core.
Add \(P\) distinguished apex labels, at most one vertex per label.
Take \(m\) a large multiple of \(48\) and \(h=m^2/24\).
Partition the roots into blocks of size \(2m\). Within each block
use the same \(m\) cyclic shifts between the two halves for the
matchings \(M_c\). Use four whole blocks disjoint from all
exceptional roots, and select the root in the first position of
each. Denote these four selectors by \(1,2,3,4\).

A base edge consists of \(d-3\) distinct apices and a core triple.
Read the triple model on the union of the projections of all
base edges. Validity includes all its conditions. The other edges,
called table edges, consist of \(t\) data and a pair of selectors.
The two pairs in each row encode the indicated bit.
\[
          \begin{array}{c|cc}
          \text{bit}&\multicolumn{2}{c}{\text{selector pairs}}\\ \hline
              0&12&34\\
              1&13&24
          \end{array}
\]
An edge using an ambiguous datum has no further table conditions.

For each Boolean table \(F\) of arity \(1\le s\le t\), reserve
a separate list of \(t\) fresh types, disjoint across all lists.
The first \(s\) are its argument types, the rest padding types.
A table edge on declared data must have one datum of each type in
a list. All edges with the same list and the same ordered first
\(s\) data must specify the same bit, even with different padding.
Their presence writes that bit. If there is no such edge, the
entry is missing. To read an entry at given ordinary vertices,
use a separate copy instruction to each argument type,
injective on its ordinary source slot. Impose finite tests
on diagrams of types, arrows, equalities, inequalities of vertices
and written bits. Every argument of each bit read in a test must
be supplied by a displayed copy arrow. Every datum in a test
must be incident with a displayed arrow or be the star center.
A test is made only in
the presence of all of its arrows and written bits. No test asks
about the identity of a padding vertex.

\begin{lemma}\label{var:recovery}
These models satisfy both conditions of Section~\ref{var:outer}.
The number of signatures depends only on the types and the
numbers of distinguished labels.
\end{lemma}
\begin{proof}
Taking a subgraph may erase a declaration. Each surviving
declaration keeps its type. Existential witnesses for a projected triple or
a written bit need just one edge each. All forbidden diagrams
therefore have bounded witnesses with a fixed placement.
Use the exact apex and root labels, and the projected root-pair
links of data, as signatures.

In the notation of the second condition, assign to each vertex
of \(C\) the label or data status prescribed by its signature.
Every pair of its vertices is covered in \(D\), so distinguished
labels cannot repeat. Each edge has the required format. Project
the base edges of \(C\) and read the root-pair links from this
projection. Each is contained in the recorded link, since the
\(d-3\) apices can be carried along in every lift. Thus the
declarations in \(C\) are respected at every available index.
For an endpoint of an arrow, compare two indices using a common
index of its partner different from both. Complete to distinct
indices in the corresponding base edge. The endpoint has the
same image by functionality or slot injectivity. The star center
is fixed by uniqueness. Different fixed vertices have different
images by the covering edges in \(D\). Lemma~\ref{lem:contact}
therefore gives the triple conditions, including all tests
which only use arrows.

A table edge on declared data in \(C\) goes to the correct list.
To check compatibility of two edges writing at the same tuple,
choose identical indices on the argument vertices and complete
each edge separately. Their bits agree in the target. For a
diagram that reads several bits, each argument used is already
fixed by its copy arrow. Thus every bit read occurs at the
corresponding actual tuple in the target, with no need for a
common choice of padding. As in Lemma~\ref{lem:contact}, every
vertex on which a test compares identities is required to occur
in an arrow or be the star center. This proves validity of \(C\)
with the prescribed placement.

We record the exact role of pair coverage in this argument.
It suffices to assume that the images of two distinct
vertices at distinct listed indices are always distinct.
This separates any repeated distinguished label, since a label
names at most one vertex. It also separates the fixed images
of the data. All other arguments use just the lifts of the
edges of \(C\) and the recorded signatures. In particular
we may use this version after projecting away some of the
edges witnessing pair coverage.
\end{proof}

\subsection{Optimization and missing entries}

Give the core total weight \(v\) and normalize the weights within
it to sum to one. Retain \(z,y,x\) of Section~\ref{sec:links}
for these normalized weights. Put \(u=\sum_c y_c\) when all
data are declared, or take \(u\) to be the total normalized
weight of data in general. For a list belonging to \(F\),
let \(Y_F\) be the product of its \(t\) type masses and
\(Y'_F\) the product over its padding types. Set
\begin{equation}\label{var:delta}
 \Delta=\sum_F Y'_F
       \sum_{(b_1,\ldots,b_s)\ {\rm missing\ in}\ F}
                               \prod_{j=1}^s x_{b_j}.
\end{equation}
The inner sum here runs over all argument tuples, including
those on which no test is made. Write
\[
 D(v)=d!\binom P{d-3}\left(\frac{1-v}{P}\right)^{d-3}v^3,
 \qquad K(v,z)=2d!\,v^d z_1^2.
\]
For a fixed small \(\epsilon>0\) let \(\mathcal B'\) denote
\eqref{eq:box} with the root bounds replaced by
\((1\pm\epsilon)/h\), with weights equal at corresponding
positions of the four selected blocks, and with
\(1/d\le v\le10/d\).

\begin{lemma}\label{var:score}
For all sufficiently large \(d\), then sufficiently large \(P\),
and finally sufficiently large \(m\) depending also on \(\epsilon\),
the supremum of the edge probabilities is the supremum
over declared configurations in \(\mathcal B'\) of
\begin{equation}\label{var:value}
 D(v)\left(P_0+Lx_0-\tfrac12\sum_f Z_f D_f\right)
        +K(v,z)\left(\sum_F Y_F-\Delta\right).
\end{equation}
Here one may prescribe partial tables subject to the tests,
as well as all arrows and the star. All constants can be taken
independent of the program, provided the empty relations and
empty tables on isolated vertices are allowed.
\end{lemma}
\begin{proof}
Equalize the apex weights, inserting unused apices with zero
weight and using every choice of apices for each projected
triple. This preserves the projection and maximizes the
elementary symmetric mean. The base contribution is then
\(D(v)\) times the triple score. The selector pairs form a
four-cycle, so their weight sum is at most \((1-u)^2/4\).
Consequently the table contribution is at most
\[
       \frac{d(d-1)}4 v^d (1-u)^2u^{d-2}.
\]
The maximum of its coefficient of \(v^d\) tends to \(e^{-2}\).
The base contribution is at most
\(\binom d3 v^3(1-v)^{d-3}\), and at \(v=3/d\) we can
approach this latter bound for fixed \(d\) as \(P,m\) increase
by using just roots in the core. At this point the bound tends
to \(9e^{-3}/2>0.22\) as \(d\) increases. For \(v\ge1/2\)
the base bound tends uniformly to zero. For \(v\le1/2\)
the table bound tends uniformly to zero, and the base bound
outside \([1/d,10/d]\) has limiting supremum at most
\(\max(e^{-1}/6,10^3 e^{-10}/6)<0.07\), by unimodality.
This proves the asserted restriction on \(v\).

On that interval \(D(v)\) is bounded below by an absolute
positive constant for \(P\) sufficiently large depending on
\(d\). The choices up to this point are independent of
\(\epsilon\). Divide the score by \(D(v)\) and work at fixed \(v\).
The normalized table term is \(O_d(u^{d-2})\), at most
\(u^3/12\) by the displayed bound and \(v\le10/d\) for large
\(d\). Use the isolated construction of Lemma~\ref{lem:box}
without table edges, giving the same comparison
\(B^*-O(h^{-3})> B(0)\). The two disjoint failures used there
give
\[
                    u^3/2+\sum_r z_r^2<3/h .
\]
In particular \(u=o(1)\). Repeating the expansion at the
equal root vector now gives
\[
      0<3u(1+u)/h-u^3-2U^2+O_d(u^{d-2}).
\]
Thus \(u\le(\sqrt3+o(1))/\sqrt h\) and \(U^2=O(h^{-3/2})\).
Replacing ambiguous mass \(b\) as in that lemma can cost at
most an additional \(O_d(bu^{d-3})=o(b/h)\), by discarding
all its table incidences. This is absorbed by the strict
margin \(1/2-1/\sqrt8\) in units of \(b/h\). The whole table
term is now \(O(h^{-3})\). The final variance estimate of
the lemma applies unchanged, giving root weights
\((1+o(1))/h\) and type masses \((1/6+o(1))/h\).

It remains to justify the equality constraints on the blocks.
First saturate the triple permissions as in Lemma~\ref{lem:score}.
For each written entry include both pairs of its bit with all
padding choices. No new entry or arrow is created. Average
the four selected blocks position by position and let \(W^2\)
be the sum of squared changes. In the triple score the increase
in \(e_3\) is at least \(W^2/3\) for large \(m\). Indeed the
sum of root weights is fixed, the sum of squares drops by
\(W^2\), and the absolute change of the sum of cubes is at
most \(3\max_r z_r\, W^2\) by Taylor expansion at the averages.
Each \(\ell_c\) is concave at fixed root sum, since it is a
constant minus half the sum of squared matching-pair sums.
It is invariant under block permutations. All exceptional
root terms are unchanged. In the table contribution each
bit uses each selector exactly once. Its pair sum has no
linear change at equality, and changes by at most \(W^2/2\)
by \(2|ab|\le a^2+b^2\). Hence the possible loss after
division by \(D(v)\) is \(O_d(u^{d-2} W^2)=o(W^2)\).
This proves the averaging assertion. Each written entry
now contributes the same selector factor. Summation gives
\eqref{var:value}. Conversely one obtains this expression by
the same saturations for any specified admissible data in
the box, using a positive-mass vertex of every padding type.
\end{proof}

\section{Local certificates for long computations with erasures}
\label{var:codes}

In a computation table, erasing just the entry at the origin can
disable the test for the initial head. We encode both the bits of
the table and the tests for being on its boundary by polynomials on
a larger grid. Thus even the requirement at a single corner will
follow from identities checked on large sets.

Let \(X\) be a cycle of \(N\) elements with a designated first element
and its predecessor designated last. Cut the cycle there and number its
elements from \(0\) to \(N-1\) for the analysis. At each element we are
given a letter on each of the program and input tracks. A certificate
uses partial Boolean relations on \(X\). A forbidden diagram specifies
finitely many elements, with possible equalities and inequalities,
successor steps, endpoint and letter labels, and specified values of
relations on ordered tuples. Coordinates may repeat. Both \(0\) and
\(1\) are positive declarations. An absent value realizes neither.
In particular, deleting declarations preserves validity.

\begin{lemma}\label{var:robust}
Fix a universal nondeterministic one-tape machine with a left endpoint.
In the accepting state the head stays at that endpoint and the tape
remains unchanged. For an integer \(L\ge2\), use the local notation
\[
 a=2L,\qquad C_L=128L,\qquad
 M=\lfloor N/C_L\rfloor,\qquad T=M^L.
\]
There is an effective finite list of Boolean relations of arities
\(s\le a+2\) and forbidden diagrams, depending only on \(L\) and the
machine. For \(N\ge C_L^{a+2}\) the following hold.
\begin{enumerate}
\item If the machine accepts in at most \(T-1\) steps within the first
\(T\) cells, there is a valid certificate with every entry present.
\item If a valid certificate omits fewer than \(N^{s-5}\) entries in
each relation of arity \(s\), there is such an accepting computation.
\end{enumerate}
The two given tracks occupy the first \(N\) cells in order, with blanks
thereafter and blank work tracks initially. The list and the lower
cutoff on \(N\) are independent of the track contents, including the
length of the program. Besides equality, inequality and the given
labels, the only base relation used is cyclic successor.
\end{lemma}

\subsection{Repair from restrictions to lines}

Testing low individual degree on coordinate lines is classical.
For the bivariate test see Polishchuk and
Spielman~\cite[Theorem~9]{PS}. For tensor powers,
Kalachev~\cite[Lemmas~5--6]{Kal} combines tests using the
hyperplane bound of Chiesa, Manohar and
Shinkar~\cite[Theorem~2.6]{CMS}.
A global error bound of order \(N^{-2}\) would allow every entry
with one prescribed pair of input digits to be wrong. We first
repair the whole array and then bound errors on each such slice
by counting lines through it.

\begin{lemma}\label{var:repair}
Identify \(X\) with any \(N\) distinct elements of a field \(K\).
Let \(1\le b\le a\) and let \(1\le h_j\le N/(32a)\) be integers
for \(1\le j\le b\). Given \(f:X^b\to K\), call a line parallel to
axis \(j\) passing if the restriction of \(f\) to it is a polynomial
of degree less than \(h_j\). Suppose the fraction of failing lines
in each direction is at most \(\eta\). If
\[
                  N\eta\le (32a^2(2a)^b)^{-1},
\]
then \(f\) agrees outside a fraction \(2b\eta\) of the grid with a
polynomial of degree less than \(h_j\) in every variable \(j\).
\end{lemma}

\begin{proof}
For \(b=1\) the only line passes. For \(b>1\), slice at fixed last
coordinate. The mean of the sum of the first \(b-1\) failure fractions
within a slice is at most \((b-1)\eta\). On at least half the slices
this sum is at most \(2(b-1)\eta\). Choose \(h_b\) of these slices.
Since \(2(b-1)\le2a\), the hypothesis in dimension \(b-1\) holds
with parameter \(2(b-1)\eta\). Induction changes at most a fraction
\(4(b-1)^2\eta\) in each chosen slice. Interpolate the resulting
polynomials in the last coordinate to obtain \(P\) of the stated
degrees. On a passing last-coordinate line which meets no change in
the chosen slices, \(f\) and \(P\) agree throughout. Hence their
disagreement fraction \(\delta\) satisfies
\[
             \delta\le \eta+4h_b(b-1)^2\eta<1/4 .
\]

To avoid a factor \(h_b\) at each induction step, take two independent
uniform points and move from one to the other by replacing one
coordinate at a time. With probability \(\delta(1-\delta)\) we start
in disagreement and end in agreement. At step \(j\) the line fails
with probability at most \(\eta\). On a passing line, if we start
the step in disagreement, the difference is a nonzero polynomial
with fewer than \(h_j\) roots. The new coordinate is independent
and uniform. Since each intermediate point is uniform,
\[
             \delta(1-\delta)
             \le b\eta+\delta\sum_{j=1}^b h_j/N
             \le b\eta+\delta/32 .
\]
This gives \(\delta\le2b\eta\).
\end{proof}

\subsection{Local representation of the alphabet and the addresses}

Write \(o\) and \(e\) for the first and last elements. Use successor
steps without wrap unless indicated otherwise. We describe the tests
for Lemma~\ref{var:robust} by equations and specify how to turn
them into forbidden diagrams.

A function from \(X^d\) to \(X\) uses one Boolean relation of arity
\(d+1\). For each argument the last coordinate carries a string of
ones followed by zeros, starting with a one. Forbid an initial zero
and any adjacent \(0,1\) in that order. The value is the last one,
witnessed by \(1,0\) at a successor pair or by a one at \(e\).
On a complete string exactly one witness exists. A partial string
such as \(10{*}10\), with the middle bit missing, can have two.
We use uniqueness only for complete strings. A pair of elements
uses two strings. Finite labels use a fixed number of bits with
unused patterns forbidden.

In a test expand each function evaluation into its argument, its
value and one of these witness patterns. For nested evaluations use
the witnessed output in the next argument. Forbid the cases in
which the displayed values violate the equation or finite transition
rule. A difference of pairs can be witnessed in either coordinate.
To test that \(v\) is the next element after \(u\), display the
actual step \(u\to w\) and forbid \(v\ne w\). For a nonwrapping
step also forbid \(u=e\). Nonendpoint tests use inequality with
the named endpoint. All these expansions are finite. No rule asks
whether a witness is missing. In the soundness proof we infer an
equation from complete strings, which supply every needed witness.

Under the hypothesis in part 2 every relation of arity at most five
is complete. The following auxiliary tables all have this property.

\smallskip
\noindent\textit{The field.}
A binary membership table selects \(K\subseteq X^2\) containing
\(\iota(u)=(o,u)\) for all \(u\in X\). Take \(\iota(o)\) and
\(\iota(\operatorname{succ}(o))\) as zero and one. Use pair-valued
tables for addition and multiplication on pairs, and for additive
inverses and reciprocals. For the binary operations this takes four
argument coordinates and one string coordinate per relation.
On members impose closure and the field laws, requiring a reciprocal
only for nonzero arguments. For example, an associativity test
displays three members and the four witnessed sums, and forbids
unequal final sums. These are finite tests since the laws use
boundedly many operations. Off the specified domains fill unused
functions arbitrarily in a complete certificate.

Such a field exists. In a splitting field over the two-element
field, the roots of \(z^q-z\), with \(q\) the least power of two
at least \(N\), form a field of size \(q\). The roots are distinct
by the derivative and are closed under the field operations by
the Frobenius identity. Since \(N\le q<2N\le N^2\), embed this set
in \(X^2\) with the prescribed points and constants. Soundness uses
only the verified field laws and distinctness of the \(\iota(u)\).

\smallskip
\noindent\textit{Two initial intervals.}
Mark the first \(M\) and the first \(2M\) elements. To force these
marks, start a residue at zero and advance it modulo the fixed
\(C_L\) along the cut cycle. Two \(X\)-valued counters start at \(o\).
In passing to the next element they advance respectively one and two
steps if the new residue is \(C_L-1\), and stay put otherwise. Thus
at rank \(j\) their ranks are \(\lfloor(j+1)/C_L\rfloor\) and twice
this number. For each counter use an initial string of ones whose
last one immediately precedes its value at \(e\) without wrap.
This forces the two nonempty proper intervals.
Denote the first by \(S\). The change of its mark identifies
its last element. On \(S\) use ordinary successor steps with
a return to \(o\) from this last element.

\smallskip
\noindent\textit{Reading the two tracks.}
Our cutoff gives \(M\ge N/(2C_L)\) and \(M^2\ge N\). On \(S^2\), in
lexicographic order with the second coordinate changing fastest,
use an \(X\)-valued pointer and one exhaustion bit. At \((o,o)\)
start at \(o\) with bit zero. If the pointer differs from \(e\),
advance it and keep the bit zero. From \(e\) keep the pointer there
and set the bit to one. Thus the successive outputs are the actual letter
pairs at the pointer while the bit is zero, then the blank pair.
A step either advances the second digit within \(S\) or resets it
to \(o\) and advances the first. There is no step from the last
pair. These tests have just two address coordinates and the pointer
uses one more coordinate. In particular the pointer at the
\(N\)-th pair still reads the letter at \(e\).

\smallskip
\noindent\textit{The computation on \(S^a\).}
Use \(L\) digits for time and \(L\) for position, most significant
first in each block. We describe a fixed circuit acting on arrays
on \(S^a\). Its operations are pointwise Boolean gates and shifts
by one cyclic step in a single digit in either direction. Its fixed
inputs are constants, the tests that a digit is first or last in
\(S\), and the indicators of the letter pair just constructed as a
function of the last two position digits. When any of the higher
position digits is nonzero, the circuit selects blanks instead.
Thus on the first row it reads exactly the two prescribed tracks.

For example, to read the next position, branch on the rightmost
digit which is not last. Shift that digit and every digit to its
right forward by one cyclic step. All the trailing digits then
become zero. Combine these finitely many shifted arrays by the
corresponding Boolean masks on the original address. If all digits
are last, use the wall convention. Reversing the steps and exchanging
first and last gives the preceding position. The same construction
advances time, with no transition required from the final row.

The free bits at each address encode a tape symbol and optionally
a head with its state and chosen instruction. The circuit checks
valid codes, legality of the chosen instruction, and the initial
symbols and unique initial head at position zero on the first row.
For each nonfinal row it compares the next symbol and head at the
same position with the current cell and its two neighbors. A head
writes at its own cell, and an unscanned cell retains its symbol.
Each head staying there or moving in from a neighbor specifies
one arrival with its new state. Require exactly
the indicated symbol and head information, rejecting conflicting
arrivals and moves out of the permitted tape. Use the machine's
left-end convention. At time \(T-1\) and position zero require
the accepting head. All comparisons are finite truth tables and
can be written with AND and NOT. Require the combined output to
be one everywhere. Starting with the first row, induction gives
one head and one legal step per transition. The instruction stored
at a head is shared by all windows reading it. Conversely an
accepting history, extended by stationary steps, supplies all
these bits.

\subsection{Polynomial tests with two extra coordinates}

\begin{proof}[Proof of Lemma~\ref{var:robust}]
We now implement that circuit with erasures. Identify \(u\) with
\(\iota(u)\) when evaluating polynomials. A wire on \(S^a\) is
represented on \(X^a\) by its unique interpolant of degree less
than \(M\) in each variable. Existence and uniqueness follow by
univariate interpolation in successive variables. We also use
intermediate tables with individual degree bounds \(h_j\) equal
to \(M\) or \(2M\), always strict. Each field entry uses two
strings as above, with its witnessed pair required to belong to
\(K\).

\smallskip
\noindent\textit{Degree in one coordinate.}
For a table \(F\) and direction \(j\), denote the other \(a-1\)
coordinates by \(y\), and insert \(u\) in position \(j\) in the
notation \(F(y;u)\). Store coefficients \(c(y,r)\) for \(r\in X\),
requiring zero outside the marked interval of length \(h_j\).
Use a separate table \(B(y,u,r)\) and impose Horner's rule
\begin{align*}
 B(y,u,e)&=c(y,e),\\
 B(y,u,r)&=c(y,r)+\iota(u)B(y,u,r') &&(r'\text{ follows }r),\\
 F(y;u)&=B(y,u,o).
\end{align*}
Here \(r\) indexes the exponent by its rank. There is no wrap.
For complete strings the recurrence certifies the whole line,
and any polynomial of the required degree supplies these tables.
The coefficients are shared by every \(u\) on the line. The
largest table has \(a-1+2\) argument coordinates, hence its two
Boolean relations each have arity \(a+2\). Apply this test in
every direction to every wire and every intermediate table
\(H_j\) below. Each application has its own \(c,B\), which need
no further degree tests.

\smallskip
\noindent\textit{The circuit equations.}
The following requirements on field values are tested whenever
their values are witnessed.
\begin{enumerate}
\item For a fixed input depending on one or two digits, require
the wire to equal its prescribed value whenever those digits
belong to \(S\), with all other coordinates arbitrary in \(X\).
For constants use all of \(X^a\). For a single-digit shift require
\[
                   G(y;u)=F(y;\sigma(u))
                  \qquad(u\in S,\ y\in X^{a-1}),
\]
where \(\sigma\) is cyclic successor or predecessor on \(S\).
\item For NOT require \(G=1-F\) on \(X^a\). For AND form
\(H_0=FG\) on \(X^a\), with all degree bounds \(2M\). Use \(a\)
further tables \(H_j\), taking the output wire to be \(H_a\).
In \(H_j\) the first \(j\) bounds are \(M\), the rest \(2M\).
Impose
\[
             H_j(y;u)=H_{j-1}(y;u)
                 \qquad(u\in S,\ y\in X^{a-1})
\]
in direction \(j\). These equations retain the product on \(S^a\).
For a complete encoding obtain \(H_j\) by interpolation on \(S\)
in variable \(j\) alone. The other degree bounds are preserved
since the new coefficients are linear combinations of restrictions
at fixed values of that variable.
\item For each free wire \(F\) apply the product construction
to \(F,F\) and require the resulting wire to equal \(F\) on
\(X^a\). Require the final validity wire to equal one on \(X^a\).
\end{enumerate}
The last item forces free wires to be Boolean on \(S^a\). The
interpolation step is essential. For example, \(x\) is Boolean on
\(\{0,1\}\), but in a larger field its interpolant \(x\) need not
satisfy \(x^2=x\) elsewhere. Likewise we specify a single head
position by a conjunction of digit tests inside the circuit, so
that no equation reads a table only at that position.

These prescriptions give a complete valid certificate from an
accepting history. For example, the interpolant of a shifted wire
satisfies the shift equation for a fixed \(u\in S\) throughout
\(X^{a-1}\), since both sides have degrees less than \(M\) in
the other variables and agree on \(S^{a-1}\). The same argument
applies to the prescribed inputs. All the prescribed equalities of
output wires follow from uniqueness of interpolation.

\smallskip
\noindent\textit{Soundness.}
Suppose the omission bounds hold. For analysis only, replace any
entry of a tested table having an incomplete string by zero. For
each direction call a line spoiled if a string of \(F,c\) or \(B\)
for that line has an omission. For each of the six Boolean
relations the line is determined by projection to \(y\). Thus a
single omission spoils at most one line of this direction. There
are \(N^{a-1}\) lines, and the spoiled fraction is at most
\[
          \eta=\frac{4N^{a+1-5}+2N^{a+2-5}}{N^{a-1}}
              =4N^{-3}+2N^{-2}\le6N^{-2}.
\]
On all other lines the recurrence is fully enforced. Our cutoff gives
\(N\eta\le6/N\le(32a^2(2a)^a)^{-1}\), and
\(2M\le N/(32a)\). By
Lemma~\ref{var:repair} each tested table \(F\) therefore has a
polynomial \(P_F\) of the required degrees agreeing with the filled
table except on a fraction \(\delta_F\le2a\eta\).

We need witnesses for the repaired values even on a slice obtained
by fixing two digits. In any one direction mark all spoiled lines
and all unspoiled lines where \(F\) differs anywhere from \(P_F\).
On each line of the latter kind the two polynomials disagree at
more than \(N/2\) points. As parallel lines are disjoint, at most
\[
             (\eta+2\delta_F)N^{a-1}
                   \le (6+24a)N^{a-3}
\]
lines are marked in that direction. Off the marked lines the
strings are complete and witness \(P_F\) throughout.

Fix one or two coordinates and take lines parallel to one of
the fixed axes. Distinct points of this slice lie on distinct
such lines. Thus at most \((6+24a)N^{a-3}\) points of the slice
lack complete strings witnessing \(P_F\). The slice has at least
\(N^{a-2}\) points, so the exceptional fraction is at most
\((6+24a)/N\). On the full grid even \((6+24a)/N^2\) suffices,
by taking all points on the marked lines of one direction.

Now take any circuit equation and fix its prescribed digits,
at most two, leaving all other digits free in \(X\). For a shift
use the two corresponding slices with fixed values \(u\) and
\(\sigma(u)\). Each of the at most three tested entries runs
bijectively through its own slice as the free digits vary.
All required witnesses for the repaired values are present except
on a fraction at most \(3(6+24a)/N<1/2\). Hence the forbidden
diagrams enforce the repaired equation at more than half the
points. Its two sides differ by a polynomial of degree less than
\(2M\) in each free variable,
including for the product of two wires. A nonzero such polynomial
can vanish on at most a fraction \(2aM/N\le1/32\) of the slice.
Indeed, induct on the variables, counting zeros of the leading
coefficient and then roots in the last variable. The difference
must therefore vanish identically. This argument works separately
for every choice of the fixed digits, with a uniform bound.

Restrict all repaired tables to \(S^a\). The resulting wires now
satisfy the complete Boolean computation test with the original
letters, giving the required accepting history.
\end{proof}

\section{Arbitrary exponential time in the ordinary spectrum}
\label{var:long}

Fix a positive integer \(c\). The notation \(a\) for the
number of address coordinates was local to
Section~\ref{var:codes}. All choices through the construction
of the box in this section will depend on \(c\), not on the
particular real number or its approximating machine. Let \(r\) be
a sufficiently large integer and set
\[
 R=2^r,\quad l=12(c+1)r,\quad t=2l+2,\quad d=t+2,\quad
 H=\left\lfloor (1-1/t)R/2\right\rfloor.
\]
Use Lemma~\ref{var:robust} with \(L=l\).
In particular \(R>1000t\). Put
\[
 R_\pm=R(1\pm1/(10t)),\qquad a=100R^2 .
\]
The point of taking a large \(r\) is that \(2H<R_-\), while
\begin{equation}\label{var:expansion}
             2^{-5} R_+^2 (2H/R_+)^t>1 .
\end{equation}
Indeed \(2H/R_+>1-3/t\) and \(t\) increases linearly in \(r\).

\subsection{Certificates on the leaves of binary trees}

Use the digit set \(\{0,\ldots,a\}\) and the path
\eqref{eq:spine}. A prefix of length \(i\) passes if its reversed
word is accepted with \(N=2^i\) by the computation in
Lemma~\ref{var:robust}. As before we replace this definition
by a prescribed table for \(1\le i<i_0\). The cutoff \(i_0\)
may be made arbitrarily large after all group sizes have been
fixed. Use the flag tests of Lemma~\ref{lem:verification}.
Include a test on the arrow out of \(X_*\) to enforce the
initial flag of the path, or simply use only the off type at
\(X_*\).

Use the construction of that lemma in one coordinate.
The leaves now hold the two input tracks. The time evolution
on the old squares is replaced in its entirety by the table
tests of Lemma~\ref{var:robust}. In detail,
each \(p_i\) sends a single instruction to its own root. The
tree attached at \(p_0\) has a leaf as root. Other roots are
internal. At each internal node use two child steps \(C_0,C_1\)
in place of the four steps, and \(H\) routes per child in
place of two. Each route first uses a single instruction to
its own intermediate type. The \(H\) intermediate types for
one child are slots of one relation with that child type as
target, with an additional slack slot. Require the endpoints
of existing routes to agree. The level shift \(S\) uses
one instruction for each last bit, to the opposite bit. Require
\[
        S C_0 v=C_1v,\qquad S C_1 v=C_0 S v,
\]
where \(S\) on a root is the identity. All child steps used
in a test can be expressed in terms of the finitely many routes.
Propagate parity and path flag, update the all-zero and all-one
address flags, and impose equality of leaf status across shifts.
For the stem comparison \(P\) and the reversed input use the
same tests as in Lemma~\ref{lem:verification}, now with \(C=C_0\)
and \(S\) in place of the column shift. In particular the input
instruction satisfies \(Iv=C_0 v\) at the bottom of the stem,
and \(Iv=S I(C_0 v)\) farther up. Test the program from the
actual all-zero leaf. The program and input delimiters and
subsequent blanks are tested as there. Choose \(i_0\) so that
all enabled lengths fit and meet the cutoff of
Lemma~\ref{var:robust}.

Use the tables of Lemma~\ref{var:robust} and one further binary
table \(J\). For every table \(F\), including \(J\), and each
argument position \(j\), use one relation \(\rho_{F,j}\) with
\emph{all} enabled leaves as a single ordinary slot and with a
fresh slack slot. Its target is the \(j\)-th argument type of
\(F\). Reading \(F(u_1,\ldots,u_s)\) displays all the ordinary
arrows to \(\rho_{F,j}(u_j)\) and the bit at that ordered tuple.
Even a repeated \(u_j\) uses separate copies in different
positions. Neither slack arrows nor padding vertices supply
arguments.

Require \(J(u,u)=1\) and
\(J(u,v)=J(Su,v)=J(u,Sv)\), testing each equality separately
when its steps and both entries are present. These checks on
\(J\) itself have no same-cycle hypothesis. Expand every
forbidden diagram of Lemma~\ref{var:robust} on the cycle first.
In this expansion \(o,e\) are variables with the first and
last flags, and all witnesses for steps and function values
are variables as well. Display an outgoing cyclic step at any
such variable without an incident step. Require all these
variables, including the new step endpoints, to be enabled
leaves and guard the diagram by \(J=1\) on all their ordered
pairs, including the diagonal. Only now expand bit reads by
the copy arrows above. This last expansion creates no further
guards. Allow every identification of variables compatible
with the written equalities, inequalities and types. The list
is finite and every compared datum is fixed in the sense of
Lemma~\ref{var:recovery}.

Let \(E\) be the sum of the costs \(D_f\) of the verification
relations, including the copy instructions, excluding the two
path relations and the no-slot charges for path weights and
digits. The following observations will be used with
\(\delta=\sqrt E\).
\begin{enumerate}
\item If \(x_j>20\delta\) for \(0\le j\le i\), all tree
instructions described above on these path vertices are
available. In fact the tree root has weight at least
\(x_j-\delta\). A child of a node of weight \(x>2\delta\)
is reached by every route and has weight at least
\(Hx-(H+1)\delta\), by \eqref{eq:relation}.
At depth \(b\) induction gives the lower bound
\[
 H^b(x_j-\delta)-(H+1)\delta\,\frac{H^b-1}{H-1}
 \ \ge\ H^b(x_j-4\delta)>\tfrac12 H^b x_j .
\]
It starts at the attached root. The bound exceeds \(2\delta\)
at every step, so each intermediate vertex has weight greater
than \(\delta\), and every route needed for the next step is
indeed present. As in Lemma~\ref{lem:verification}, the preceding
stem supplies the height comparison, while \(S\) acts by binary
addition on each reached level. Two coincident addresses would
remain coincident after a common shift taking exactly one to
the all-zero flag. Hence there are \(2^j\) distinct leaves.

For clarity, on the enabled tree at \(p_j\) let
\(v_0,\ldots,v_j\) be its stem. The successive \(\sigma\)
labels on its internal nodes are \(d_1,\ldots,d_j\):
the first \(j-1\) come from the preceding stem under \(P\)
and the last from \(b(v_{j-1})=d_j\). Starting with
\(Iv_{j-1}=v_j\), upward induction now gives
\(Iv_b=S^{j-1-b}v_j\) for \(0\le b<j\). Each shift used
in this induction starts at an already reached leaf and has
an available arrow. The input, the program walk and both
delimiters are therefore on this very cycle. For every
argument position the ordinary copy map is defined and
injective on these leaves, and its images have weights at
least \(H^j x_j/2-\delta\ge H^j x_j/3\).
\item Conversely, for a passing path, meaning that every
nonempty prefix passes, and \(x_{j+1}\le x_j/R_-\), impose
the honest trees with weights \(H^b x_j\) at depth \(b\),
giving each intermediate vertex the weight of its source.
Every single instruction goes to a vertex of at least the
source weight, taking the copy weights equal to those of
their sources. Use a distinct slack vertex at each target
where needed. Include a zero-weight vertex of each padding
type if necessary. These vertices have no arrows and cost
nothing. Set \(J\) to the indicator of membership
in the same tree and place the full certificates on each
enabled tree. Tuples of copies from different trees can be
filled arbitrarily in the other tables, by the \(J\) tests.
All remaining entries, including those on arguments that
are not copies, can be filled as well. There is no test on
an entry lacking its copy arrows. Thus \(E=\Delta=0\).
The total active mass is at most \(C_*x_0\) for a fixed
\(C_*\), since
\[
              \sum_{j\ge0}x_j\sum_{b=0}^j(2H)^b=O(x_0)
\]
by \(2H<R_-\), and each tree weight pays for at most a
fixed number of intermediate vertices, copies and slack
vertices. Here and below, sums beyond a finite path use zeros.
Adding isolated vertices for the relations leaves the tables
completable and adds only a bounded multiple of the sum of
their squared weights to \(E\).
\end{enumerate}

\subsection{The cost of erasures}

Take \(\epsilon=1/(100t)\) in Lemma~\ref{var:score}.
Choose a large common integer multiplier \(b_0\) after \(C_*\)
has been fixed. Put \(A=b_0a\). Use \(A\) roots on each path
relation, \(RA\) for the no-slot relation on the path,
\(b_0\) per digit increment and \(R^4 A\) on every verification
relation. After this choice fix \(P,m\) as in Lemma~\ref{var:score}.
Use \(A_i,G,D(d_i),L\) from Section~\ref{sec:interval}
with these groups, writing \(D_{\rm dig}(d_i)\) for the digit
charge to distinguish it from the apex factor \(D(v)\).
Let \(\widetilde Q_w\) be \eqref{eq:path} with these coefficients.
Define
\begin{align}
 P_1&=P_0+\frac{K(v,z)}{D(v)}\sum_F Y_F,\qquad
 V=\sum_{f\ {\rm verification}} Z_f D_f+
          \frac{2K(v,z)}{D(v)}\Delta, \label{var:V}\\
 U(w)&=\max_{\mathcal B',\,x\ge0}
 D(v)\left(P_1+Lx_0-\tfrac12\widetilde Q_w(x)\right).
 \label{var:U}
\end{align}
Write \(\alpha\) for the actual supremum of the
\(d\)-graph edge probabilities with the specified tests.

\begin{lemma}\label{var:path}
For a sufficiently large cutoff \(i_0\), we have
\[
       U(w)\le\alpha\quad\text{for every passing }w,\qquad
       \alpha\le\sup_{w\ {\rm passing}} U(wa).
\]
Here a passing word has every nonempty prefix accepted.
The empty word counts as passing.
\end{lemma}
\begin{proof}
At fixed parameters the recurrence \eqref{eq:rec} still holds.
For its coefficients \(C_i\) we have
\[
 G+A_{i-1}\le C_i\le (R+3)(1+\epsilon)A/h,\qquad
 R_+^{-1}< A_{i-1}/C_i<R_-^{-1}\quad(i\ge1).
\]
For the lower bound use \(C_{i+1}\ge G+A_i\) inductively.
For the upper bound discard the subtracted term and use
\(D_{\rm dig}(a)\le (1+\epsilon)A/h\). For \(i\ge1\),
\[
 \frac{(R+1)(1-\epsilon)}{1+\epsilon}\le
 \frac{C_i}{A_{i-1}}\le
 \frac{(R+3)(1+\epsilon)}{1-\epsilon}.
\]
These endpoints lie strictly between \(R_-\) and \(R_+\),
since \(R>1000t\).
Thus the unique maximizing trajectory \(x^*\) at these parameters
has \(x_0^*=L/C_0=O(1/(RAh))\) and
\(x_i^*\ge c_1 R_+^{-i}\) for some uniform \(c_1>0\)
after \(m\) is fixed. The upper estimate for \(x_0^*\) has
an absolute implied constant. Choose \(b_0\) so large that
\(C_*x_0^*<1/(8h)\), which fits every type budget.
The second observation above and dilution of unused masses
on isolated data yield the lower bound by \eqref{var:value}.
When the padding types are needed, use these same isolated
vertices for padding. This has no cost in the relations.

For the upper bound work in the box. When there is no mark,
\(D(v)P_1\) suffices and is at most \(U(a)\). Otherwise follow
the path from the mark. In \eqref{var:value} its cost includes
\(\widetilde Q_w\), independently of all other paths, as
in Lemma~\ref{lem:path}. Put \(g=RA/h\). We claim that if \(i\)
is the first index such that
\[
 x_i\le20\sqrt E,\qquad
 x_i< c_1 R_+^{-i}/4,\qquad\text{or the prefix fails},
\]
where the conditions are alternatives, then either
\(V\ge4g x_i^2\) or the second inequality holds.

If \(x_i\le20\sqrt E\), then
\[
 V\ge(1-\epsilon)R^4 A E/h
    \ge (1-\epsilon)R^3g x_i^2/400\ge4g x_i^2.
\]
Suppose the prefix fails and neither weight inequality holds.
The path tests rule out a failure below \(i_0\). On the reached
cycle of \(N=2^i\) leaves every ordinary copy exists. An incomplete
\(J\) omits at least one entry, hence at least \(N^{2-5}\) entries.
Otherwise invariance and the diagonal force \(J=1\) everywhere on
this cycle. Restrict the other tables to it via the ordinary copies.
All the guards for witnesses inside this cycle are true. Its actual
input and program fail the test, so Lemma~\ref{var:robust} gives
at least \(N^{s-5}\) omissions in a table \(F\) of arity \(s\).

Put \(u_i=H^i x_i/3\). For each argument position the \(N\) copies
are distinct and each has weight at least \(u_i\), so \(Nu_i\le1\).
Different ordered tuples give different tuples of copies even when
coordinates repeat. Put
\[
 \chi=\min_{F,\,\mathcal B'} 2K(v,z)Y'_F/D(v)>0,
\]
where \(J\) is included. Equation~\eqref{var:delta} yields
\[
 V\ge\chi N^{-5}(Nu_i)^s\ge\chi N^{-5}(Nu_i)^t.
\]
In particular, including the unary case,
\[
 \frac{V}{x_i^2}\ge
 \frac{\chi}{3^t}\left(\frac{c_1}{4}\right)^{t-2}
 \left(2^{-5}R_+^2(2H/R_+)^t\right)^i.
\]
By \eqref{var:expansion} this is at least \(4g\) after a fixed
increase of \(i_0\). All constants here precede the choice of
program and do not use the outer uniformity.

To finish the comparison let \(w'\) be the prefix through \(i-1\)
followed by \(a\) if \(i\ge1\), and the empty word if \(i=0\).
Write \(\hat x=(x_0,\ldots,x_i)\) and
\(T_i=G+A_i+\mathbf 1_{\{i\ge1\}}D_{\rm dig}(a)\le2g\).
Keeping the incoming link when \(i>0\), the full path cost is
at least \(\widetilde Q_{w'}(\hat x)-T_i x_i^2\). At the
\emph{original} box parameters let \(x^*\) be the maximizing
trajectory for \(w'\). Completing the square bounds the score by
\[
 U(w')-\frac{D(v)}2
 \left(V+\widetilde Q_{w'}(\hat x-x^*)-T_i x_i^2\right).
\]
The parenthesis is nonnegative if \(V\ge4g x_i^2\).
Otherwise the second weight inequality gives
\(x_i^*\ge c_1R_+^{-i}>4x_i\), so the quadratic form is at least
\(9Gx_i^2\ge T_i x_i^2\). All prefixes before \(i\) pass, and
\(U(\varnothing)\le U(a)\) when \(i=0\).

Finally if no such index exists, the whole word passes
and \(U(w)\le U(wa)\) by appending zero weight.
This proves the upper bound.
\end{proof}

\subsection{Selecting a value by finite comparisons}\label{var:select}

We first isolate the part of the proof that will be common to
the two ordinary bounds. For an integer \(c\ge1\) make all
the choices in this section through the construction of
\(\mathcal B'\). Keep the physical types and all the groups
of roots fixed. Only the program, the cutoff and the finite
tests will vary.

\begin{lemma}\label{var:selection}
The limits \(U(\omega)\) along infinite words form a
nondegenerate compact interval \(I\subset(0,1)\).
Let \(\Psi\) be a fixed increasing function, semialgebraic
over \(\Q\), with a positive lower Lipschitz bound on the
closed interval spanned by \(I\) and the finite values \(U(w)\).
For every \(b\in\Psi(I)\cap\lo(c)\), the tests can be chosen
so that the resulting system has value \(\alpha\) with
\(\Psi(\alpha)=b\). Its uniformity and signature bound are
independent of \(\Psi\) and the machine for \(b\).
\end{lemma}

\begin{proof}
First disregard the tests and adapt Lemma~\ref{lem:overlap}.
The successive derivatives in \eqref{eq:rec} now lie between
\(R_+^{-2}\) and \(R_-^{-2}\). At fixed parameters the term
depending on the word in the optimized score is precisely
\(D(v)L^2/(2C_0)\), whose derivative with respect to \(C_0\)
is negative and bounded away from zero on the range in
question. The same uniform convergence and strict monotonicity
for a change of a single digit follow. In comparing consecutive
digits the change at the following position between all \(a\)'s
and all zeros contributes at least
\[
              (1-\epsilon)A/(hR_+^2)>
                    (1+\epsilon)b_0/h
\]
at the current position, more than the digit increment. Thus
the child intervals overlap. More precisely, the interval
between the two constant tails after any prefix is the union
of the analogous child intervals. Their diameters tend to
zero uniformly by the derivative bound. Successively choosing
children gives every point of the interval \(I\) between the
two constant infinite words. Its endpoints differ by strict
monotonicity in the first digit.

Each finite value is realized
to arbitrary precision for a choice of cutoff beyond its length
and a table accepting all shorter inputs. Equations
\eqref{var:value} and the root bounds give positivity and
a uniform gap from one, since two draws can repeat a
prescribed positive root with probability bounded away from
zero. For a uniform positive lower bound one can retain just
the root triples with all choices of apices. This also bounds
the limiting values.
Appending one final \(a\) instead of continuing indefinitely
increases the coefficient at the new last position by at least
\(A_{n+1}^2/C_{n+2}(\omega)\), uniformly positive for any
prefix \(w\) of length \(n\) of \(\omega\). Propagating back
to \(C_0\) gives
\[
               U(\omega)-U(wa)\ge c_5 R_+^{-2n}
\]
with \(c_5>0\). In this comparison use a maximizing parameter
point for \(wa\), and evaluate the infinite continuation at
that same point.

Choose an infinite word \(\omega\) for which
\(b=F(\omega)\), where \(F=\Psi\circ U\). This is an
existence argument. The program will use no digits of
\(\omega\). Since \(R_+^2<2^{3r}\), the lower Lipschitz
bound gives an integer \(J_0\ge1\) such that
\[
               b-F(wa)>3\cdot2^{-(3ri+J_0)}
\]
for every prefix \(w\) of length \(i\) of \(\omega\).

On input a nonempty word \(w\) of length \(i\), use precision
\(p=3ri+J_0\). Run a branch of the machine in
\eqref{eq:lower}, round its output down to \(p\) binary places,
and accept if this dyadic is at least \(F(wa)\).
This last comparison is exact and costs polynomial time
in \(i\) for the fixed construction. Indeed, write
\(C_0=B_0/B_1\) as in Lemma~\ref{lem:overlap}. At fixed
parameters the optimized inner expression for \(wa\) is
\[
       D(v)P_0+K(v,z)\sum_F Y_F+
                    D(v)L^2 B_1/(2B_0).
\]
The denominator is positive, the box is rational, and the
polynomial sizes have the same bounds as in that lemma.
We can specify the maximizing value by a point attaining
it and a comparison with all points in the box, and then
use the fixed graph of \(\Psi\). The total number of real
variables is fixed.

By the one-tape simulation of Section~\ref{sec:machine},
each branch of this computation takes at most
\(2^{6rci+O(\log(i+2))}\) steps. Since \(l>6rc\), this fits
within \(\lfloor 2^i/C_l\rfloor^l-1\) steps and cells for
all sufficiently large \(i\). Choose \(i_0\) accordingly,
also satisfying Lemma~\ref{var:path}. Tabulate the exact
acceptance outcomes on the finitely many shorter inputs.

For every prefix of \(\omega\) the best rounded output is
at least \(b-2\cdot 2^{-p}\), so every such prefix passes.
For every passing nonempty word the test gives \(F(wa)\le b\).
For the empty word this follows from the strict margin above.
Taking longer prefixes of \(\omega\) in the lower bound of
Lemma~\ref{var:path} gives \(\alpha\ge U(\omega)\).
Strict increase gives \(U(wa)\le U(\omega)\) for all passing
words, hence the reverse inequality by the upper bound
of that lemma. The test changes neither the list of types
nor any distinguished label.
\end{proof}

\subsection{The ordinary spectrum over all uniformities}

\begin{proof}[Proof of Theorem~\ref{var:main}]
Enlarge \(c\) to a positive integer if necessary. Use the
fixed \(d\), signature bound \(B\) and interval \(I\) of
Lemma~\ref{var:selection}. Put
\[
                  C_c=\frac{\min I}{p_d}.
\]
Take \(\eta\) from Corollary~\ref{var:small-cover} on \(I\).
Use Corollary~\ref{var:expanded-cover} with
\(\varepsilon=\eta\). Choose its intermediate uniformity
\(D\) large enough for Proposition~\ref{var:transfer}
with parameters \(d,B\). Choose \(k\) sufficiently large
for the two coverings, for Corollary~\ref{var:bounded} at
\(D\) with \(b_*=3/4\), and for Proposition~\ref{var:fixed-blocks}
at \(d,B\). All these choices precede the choice of the
target \(b\).

For \(b\in[C_c p_k,1)\cap\lo(c)\) the two coverings
give a map \(\Psi\) with \(b\in\Psi(I)\). In the upper
range choose
\[
       \Psi=T^{[D]}_{k,q}\circ T^{[d]}_{D,q_0}
\]
so that the intermediate value at the preimage of \(b\)
is at most \(3/4\). The lower Lipschitz bound follows from
Lemma~\ref{var:cover} and compactness. Both maxima use
rational polynomials on fixed intervals. Thus the graph
of \(\Psi\) is semialgebraic over \(\Q\).

In the lower
range the map is
\[
                  \Psi(u)=(p_k/p_d)\,u\,\prod_j R(F_j).
\]
The multipliers are positive and can be irrational. Introduce
a probability vector on \(V(F_j)\) for each \(j\) and use the
edge probability polynomial divided by \(p_{s_j}\). The
maximum over these independent vectors gives exactly the
product of the multipliers because all factors and \(u\)
are nonnegative. This gives a description over \(\Q\).
The number of labels may depend on \(k\) and \(b\), but
it is fixed before the comparison program is written.

Apply Lemma~\ref{var:selection} with this map. The resulting
system has the required signatures by Lemma~\ref{var:recovery}.
In the upper range Proposition~\ref{var:transfer} realizes
\(T^{[d]}_{D,q_0}(\alpha)\) by a single \(D\)-graph.
This intermediate value is at most \(3/4\) by strict
increase of \(\Psi\). Corollary~\ref{var:bounded} realizes
\(b\) by a single \(k\)-graph. In the lower range
Proposition~\ref{var:fixed-blocks} gives \(b\) directly.

For each fixed \(b\in\mathcal L\cap(0,1)\) the lower endpoint
tends to zero with \(c\) fixed for that \(b\). A single edge
realizes zero in every uniformity. Conversely,
Proposition~\ref{prop:approx} gives membership in \(\mathcal L\),
and \(\pi(H)<1\) for a finite forbidden graph with an edge
by averaging on sets of its order.
\end{proof}

\section{Ordinary densities near the smallest positive value}
\label{var:near-edge}

We next reduce the constant in the lower endpoint to any prescribed
number greater than one. In this section we divide an
edge probability of uniformity \(j\) by \(p_j=j!/j^j\).
In these units the value at weights of sum \(j\) is simply the
sum of the products over unordered edges. We call it the relative
score. In particular, a single edge has maximum relative score one.
We keep \(d\) for the original uniformity. All auxiliary counts
in this section, including \(h,m,r,a\), are local to the new
construction.

\begin{lemma}\label{var:compress}
Let \(d\ge3\), \(\xi>0\) and \(\kappa\in\{1,2\}\).
There are \(D>d\) and a strictly increasing bi-Lipschitz
function \(\Theta\) on \([0,1]\), semialgebraic over \(\Q\),
with
\[
      \kappa<\Theta(u)<\kappa+\xi\qquad(0\le u\le1).
\]
Take \(D\) so large that \(p_D(\kappa+\xi)<1\).
In the following two cases an input of value \(\alpha\)
gives a system of simple \(D\)-graphs of value
\(p_D\Theta(\alpha)\) satisfying the hypotheses of
Proposition~\ref{var:fixed-blocks}.
\begin{enumerate}
\item For \(\kappa=1\) take a system as in
Section~\ref{var:outer} with signature bound \(B\).
Assume its second condition in the following form.
It suffices to have the indexed edge maps on \(C\) itself
and separation of every pair of distinct vertices at
distinct listed indices. Validity must hold with the
placement specified by the signatures.
\item For either \(\kappa\) take one \(d\)-graph \(F\) of
density \(\alpha\le b_*<1\) with an admissible finite
optimal pattern \(P\) in which each tuple uses at least
\(d+1-\kappa\) distinct colors. The output has a finite pattern
with the lifting property following
Proposition~\ref{var:fixed-blocks}. A repeated color in
a supported tuple of \(P\) yields one in a supported tuple
of this pattern. For \(\kappa=1\) it is simple.
\end{enumerate}
The common list length is bounded in terms of \(d,\xi\)
and \(B\) in the first case or \(b_*\) in the second.
In particular it is independent of the number of tests,
the bounds on witnesses and the size of the input pattern.

\end{lemma}

\begin{proof}
The difficulty is already present in a group of edges containing
the same \(d-2\) vertices. The remaining pair of vertices can range
over a complete graph and hence contribute a relative factor
close to two. To see the obstruction, give each fixed
vertex weight one and distribute mass two uniformly on \(n\)
vertices. All pairs together then contribute \(2(1-1/n)\).
We split the group into pieces whose individual maxima are
at most \(1+\delta\) when \(\kappa=1\). For \(\kappa=2\)
we allow one pair of positions to carry the same
color and obtain the bound \(2+\delta\). At a common
choice of auxiliary weights their
sum still gives the original score. We then assign the
pieces to different sets of omitted labels. This forces
the maximum near a single prescribed distribution, where
the pieces can be recombined.

\smallskip
\noindent\textit{A family of label sets.}
Choose \(s\ge3\) large with \(1<g_s^2<1+\xi/4\), using
Corollary~\ref{var:small-cover}. For \(\kappa=1\) put
\(L=g_s^2\) and \(f=2s\). For \(\kappa=2\) choose \(N\ge3\)
large and put
\[
       L=2(1-1/N)g_s^2,\qquad f=2s+2,
\]
so that \(L-2\ge g_s^2-1\). Then
\(\kappa<L<\kappa+\xi/2\) in both cases. Set
\(\delta=(L-\kappa)/3\), so \(\kappa+2\delta<L\).
Take the least positive integer \(h\) with
\((9/10)^h<\delta p_d\), and put \(J=h\binom d2\).
We may assume \(\binom{2s}{s}\ge J+1\), since
\(g_s\ge1+s^{-s}\) gives \(J=O_d(s\log s)\).

Use two disjoint sets \(P_1,P_2\) of size \(s-1\) and a further
set \(Q\) of size \(2s\). For each role \(i=0,\ldots,J\), choose
a different \(s\)-subset \(Q_i\subset Q\). Define \(F_i\) on
these same labels by taking one edge in each of two disjoint
copies of the graph giving \(g_s\), on
\((P_1,Q_i)\) and \((P_2,Q\setminus Q_i)\), and taking their union.
For \(\kappa=2\) adjoin also one edge of the same
complete graph on \(N\) additional labels to each union.
Its maximum relative score is \(2(1-1/N)\), attained
only at equal weights. By allocating mass equal to the
size of the edge in each factor and using the arithmetic
and geometric mean inequality, each \(F_i\) has maximum
relative score \(L\). The maxima
are attained simultaneously. Use total mass \(s\) in each copy
with the same optimizing proportion on its second set, uniform
within each set.

All optimal weights for each \(F_i\) are positive. In a single
copy the endpoint values of the one-variable polynomial are at
most one, so the optimal masses of both sets are positive, and
equality in both product estimates requires equal weights in each
set. The product of the two copies also requires both masses
positive. Moreover the edge sets are distinct. Among the edges
containing \(P_2\) and disjoint from \(P_1\), the intersection
of their parts in \(Q\) is \(Q_i\). As the edge counts are equal,
every intersection of two distinct edge sets is proper in each.
If an intersection attained \(L\), its optimizing weights would
also optimize either full graph and hence be positive. The
omitted edge would strictly increase the score, a contradiction.
There are only finitely many pairs of roles. Fix
\(0<\gamma<L\) so that every such intersection has relative
score at most \(L-\gamma\).

\smallskip
\noindent\textit{Splitting the edges of the input graph.}
In case (1) take a valid old \(d\)-graph, giving each
vertex its own color. In case (2) the valid old
graphs are all simple \(d\)-graphs \(G\) with \(F\not\to G\),
of value at most \(\alpha\). For our construction take
the simple blowup of \(P\) with any common number of clones
per color. It is valid by projection, and the values approach
\(\alpha\) as the number of clones tends to infinity. Give
each clone its original color. Order the vertices by color,
breaking ties arbitrarily. When \(\kappa=1\) each edge
has distinct colors, including in the blowups. There are \(J=h\binom d2\) auxiliary classes, indexed
by \((\ell,a,b)\) with \(1\le\ell\le h\) and \(1\le a<b\le d\).
Identify them with the positive roles \(1,\ldots,J\).
In each class use a separate copy of the set of all binary
functions on the old colors, each with an additional
binary digit. For an old edge
\(e=\{x_1<\cdots<x_d\}\) extend \(e\) by a pair of functions
in each class. In class \((\ell,a,b)\), one function must
agree at \(x_a,x_b\), and the other must disagree there.
If \(x_a,x_b\) have the same color, use instead any two
functions with different additional digits. There is at most
one such pair of positions, called the exceptional pair.
The resulting edges have size \(r=d+2J\).

Group the extended edges by specifying the exceptional pair
or its absence and, for every class of a nonexceptional
pair, prescribing the two patterns on its positions,
\[
            (u,u),\quad(v,1-v),\qquad u,v\in\{0,1\}.
\]
There are at most \(4^J+\binom d2 4^{J-h}\) groups.
Every extended edge belongs to just one of them, since
in each prescribed pair the equal-bit member is uniquely
identified. For an exceptional pair the rules are invariant
under interchanging the two old vertices of that color. For a fixed old edge, the available pairs
in each class form a complete bipartite graph with equal sides.
Thus with mass two uniformly distributed on each class,
the sum of the extension products over the groups is one
for each old edge. At these auxiliary weights the sum of
the group scores recovers the old score.

We claim that under arbitrary weights of total mass \(r\)
each individual group has relative score at most \(\kappa+\delta\).
By homogeneity in each class and the arithmetic and geometric
mean inequality it suffices to use total mass \(d\) on the old
vertices and two in each auxiliary class. Write \(w_x\) for
the old weights and \(w(e)=\prod_{x\in e}w_x\).
Fix a group. In computing its score and defining good edges,
consider only old edges with exactly the exceptional pair
of this group, or with none if the group has none. All
other old edges contribute zero to this group.
For the class \((\ell,a,b)\) and such an old edge \(e\),
let \(A,B\) be the probabilities of its two prescribed patterns
at \(x_a,x_b\), for the weights in this class normalized to
sum one. For the exceptional pair let \(A,B\) instead
be the probabilities of the two additional digits.
In both cases the contribution to the extension sum is
\(c_{\ell,a,b}(e)=4AB\le1\), since \(A+B\le1\).

For fixed \(\ell\), call \(e\) good if \(c_{\ell,a,b}(e)>9/10\)
for every \(a<b\). The sets of vertices appearing in two different positions
in good edges are disjoint unless the two positions form
the exceptional pair. Indeed, for any nonexceptional
pair \(a,b\),
we have \(A+B>\sqrt{9/10}\) and \(A,B>9/40\).
At one of the positions the two prescribed patterns agree,
so a single bit there has probability greater than
\(\sqrt{9/10}\). At the other position both bits have
probability greater than \(9/40\). These properties are
incompatible and refer to the same fixed law on functions.
The choice of which position has which property is fixed
by the group. Thus a vertex occurring in position \(a\)
of one good edge cannot occur in position \(b\) of another.
With no exceptional pair, the good edges are \(d\)-partite,
of total weight at most one by the arithmetic and geometric
mean inequality. If there is an exceptional pair, combine
its two positions into one part of mass \(w\). The sum of
products on distinct unordered pairs in this part is at
most \(w^2/2\). Multiplying by the other \(d-2\) part
masses gives at most two, by applying the same inequality
with two entries \(w/2\). Thus in either case the total
weight of good edges is at most \(\kappa\).

Put \(C_\ell(e)=\prod_{a<b}c_{\ell,a,b}(e)\). On bad edges
\(C_\ell(e)\le9/10\), and the sum of \(w(e)\) over all old
edges is at most \(1/p_d\). The relative score of the group
is therefore at most
\[
 \sum_e w(e)\prod_{\ell=1}^h C_\ell(e)
 \le \frac1h\sum_{\ell=1}^h\sum_e w(e) C_\ell(e)^h
 \le \kappa+\frac{(9/10)^h}{p_d}<\kappa+\delta .
\]

\smallskip

\noindent\textit{A bounded test for each group.}
Let \(g\) be the number of groups, adding empty groups so
\(g\ge1/p_d\). Choose \(M\ge r\) with
\[
             \frac{(M)_r}{M^r}(\kappa+2\delta)>\kappa+\delta.
\]
For each group of \(r\)-edges, require every restriction to at
most \(M\) vertices to have maximum relative score at most
\(\kappa+\delta\). This holds for the construction just given.
It implies a global bound \(\kappa+2\delta\), without any
assumption on the roles of the vertices. Indeed, sample \(M\) vertices independently from any
probability vector. The expected relative score at the empirical
distribution is \((M)_r/M^r\) times the original relative score,
since only ordered choices of distinct draw positions
contribute to the product of empirical frequencies of the
vertices of an edge. The empirical distribution has support
of size at most \(M\), so the expected value is at most
\(\kappa+\delta\). The test is hereditary since we maximize over
nonnegative weights. There are finitely many forbidden
restrictions, determined by real quantifier elimination.

\smallskip
\noindent\textit{The new edges and the tests.}
Choose \(T>r+f+1\) sufficiently large after all the preceding
choices and put
\[
     a=T-f-1,\qquad m=ga+1,\qquad n=am,\qquad D=n+f+1.
\]
Require \(D+2\ge\max\{M,3r\}\) and \(p_D(\kappa+\xi)<1\).
Use \(n\) distinct distinguished anchors indexed by
\(\{1,\dots,a\}\times\mathbb Z/m\mathbb Z\). For group
\(j=1,\dots,g\) use the partition into the \(m\) blocks
\[
     S_{j,b}=\{(i,b+ji):1\le i\le a\},
          \qquad b\in\mathbb Z/m\mathbb Z.
\]
Two different blocks meet in at most one point, since a
nonzero product of slope and index differences has absolute
value smaller than \(m\). Use further distinguished labels for
the vertices of the graphs \(F_i\), for \(T-r\) pads, and for
the old distinguished labels, if any. In the second case
there are no old distinguished labels. All vertices except the anchors
and the labels of the \(F_i\) are called inner vertices.
The inner vertices other than pads are called ordinary vertices
here, including the old distinguished vertices.

A principal edge consists of all anchors, an \(f\)-set
on the common label set of the \(F_i\), and one inner vertex.
Call this \(f\)-set a label edge at the inner vertex. At a pad or an old
distinguished vertex require the label edge to be in \(F_0\).
At each other inner vertex retain as possible roles all \(i\)
such that every label edge used there belongs to \(F_i\).
Require at least one possible role. A unique role is called
determined. The pads and old distinguished vertices have
determined role zero. A vertex without a principal edge has every possible role
unless its role is prescribed. The supplementary edges consist
of all anchors
outside \(S_{j,b}\), all pads, and \(r\) ordinary vertices.
Project their ordinary parts into group \(j\), taking the union
over \(b\). Apply the bounded test above to each projected group,
including vertices whose roles are undetermined. Impose the
following further conditions only on projected edges with all
roles determined.
\begin{enumerate}
\item Such an edge occurs in a single group. It consists of
\(d\) vertices of role zero and two of each other role.
\item Read the old graph on the ordinary vertices of determined
role zero by projecting these edges onto their \(d\) vertices.
Require validity of this old graph with the given old labels.
\item For each fixed projected old edge and each \(i>0\),
the pairs in role \(i\) among all its fully determined
extensions, over all groups, form a triangle-free graph.
\end{enumerate}
There is no requirement to exhibit binary functions in an
arbitrary valid graph. They were used to construct valid examples.

These tests are hereditary at fixed placement. Deletion enlarges
sets of possible roles, and a role still determined after deletion
is unchanged. In particular no newly determined edge enters
the old projection. That projection can only lose vertices
and edges, with the restricted old placement. The group tests
on at most \(M\) vertices apply to all supplementary edges
regardless of roles, so they too are preserved. All violations
have bounded witnesses. A role can
be forced by retaining at most one principal edge excluding each
other role. A projected edge requires just one lift. The old
conditions have their own bounded witnesses. In the
second case a homomorphic image of \(F\) supplies one.

\smallskip
\noindent\textit{Recovery with a common list of indices.}
Consider a graph \(C\) with covering edges for its pairs
in a larger \(D\)-graph. Suppose we have images in one
valid target on a common list of indices as in
Proposition~\ref{var:fixed-blocks}. We keep shorter lists
as follows. It suffices to consider vertices of \(C\),
since any choices on the part of an edge in \(C\) can be
completed at the other vertices using the original lists.

In case (1) record the exact distinguished label,
if any, at each image and, on ordinary vertices of
determined role zero, the old signature. There are
boundedly many possibilities. Indeed the number of old
distinguished labels is at most \(B\) after discarding
unused labels. Starting with a sufficiently large common
list, retain \(D+2\) indices of one record for each vertex
separately.

In case (2) choose \(h_0\ge D+2\) with
\((h_0)_d/h_0^d>b_*\), so \(F\to K_{h_0}^{(d)}\).
We must retain a \emph{common} list on the vertices
that will occur in the old projection. Let \(m_0\) be
the number of distinguished labels. Start with
\(h_0+(D+1)m_0\) indices. Whenever an image vertex carries
a distinguished label on at least \(D+2\) indices of a
vertex of \(C\), assign that label to this vertex, choosing
one such label if necessary, and retain \(D+2\) of these
indices. By pair coverage this label is unavailable at
any other vertex. For the unassigned vertices discard
globally every index at which any of them uses a distinguished
label. Each label costs at most \(D+1\) indices. Indeed
if two distinct vertices use it at all, they can use it
only at one common index, again by pair coverage.
The unassigned vertices now have \(h_0\) common indices
giving only images without distinguished labels.

In both cases different vertices with distinguished labels
are assigned different labels, and all retained lists have
size at least \(D+2\). Thus the edge formats are read
from the placement. At any inner vertex each of its
principal label edges in \(C\) occurs at every retained
image, by extending that index to the edge. The possible
roles at each image are a nonempty subset of those in
\(C\). Hence any determined role in \(C\) persists at
every retained image.

For each bounded test on a projected group, choose distinct
indices simultaneously for its at most \(M\) vertices and
extend separately over the lifts. Two distinct chosen vertices
have distinct images, since one can extend their chosen indices
over a covering edge in the larger graph. The induced image may have additional edges, which only
increase the score for any fixed weights. Thus a violation
of the group bound would persist. For an edge in two groups,
choose the indices once on its \(r\) vertices and extend to
the two lifts separately. To transport a triangle in a link,
choose distinct indices on the union of its three witnesses,
using at most \(3r\) indices. In each case all determined
roles persist and we obtain the same violation in the target.

For the old projection, fix any projected \(d\)-edge.
It has a fully determined supplementary lift in the smaller
graph. Any choice of distinct indices on the \(d\) vertices
extends to that lift. The resulting old edge is therefore
present in the valid old projection of the target. The
covering \(D\)-edge for a pair of old vertices may contain
vertices whose roles are undetermined. Its images are
nevertheless distinct on the pair for every choice of two
different indices, as it is an edge in a simple graph. We
need no projection of this particular covering edge. In case (1) the assumed separation condition now
gives validity of the old projection with the prescribed
placement. In case (2) every vertex of the old
projection is unassigned in the preceding procedure,
so the \(h_0\) common indices apply. A map from \(F\)
into this projection would give one into the old projection
of the target, by taking the index given by the fixed
\(h_0\)-coloring at each vertex of \(F\) and using the
edge lifts just proved. This is excluded in the target.
Thus the common list requirement holds in both cases.

\smallskip

\noindent\textit{The value.}
Use total mass \(D\), with anchor weights \(z_i\), label mass
\(y\) on the common vertex set of the \(F_i\), and inner mass
\(x\). Give absent labels zero weight. Let \(\rho\) be the
fraction of the inner mass with undetermined role, setting it
to zero when \(x=0\). With
\[
 M_0=(y/f)^f x\prod_i z_i,\qquad
 M_{j,b}=(x/T)^T\prod_{i\notin S_{j,b}}z_i ,
\]
the relative score is bounded above by
\begin{equation}\label{var:compressed-majorant}
           (L-\gamma\rho)M_0+\sum_{j,b}r_j M_{j,b}.
\end{equation}
Indeed, at each undetermined vertex the principal link is
contained in a proper intersection. For \(r_j\) use the sum
of the products of group \(j\) with the pads attached, scaling
the inner weights to sum \(T\). This includes every possible
lift over the partition for an upper bound. For \(x=0\) put \(r_j=0\). We have
\[
       0\le r_j\le \kappa+2\delta,\qquad
       \sum_j r_j\le\alpha/p_d+C T^r\rho
\]
for a constant \(C\) independent of \(T\). The first inequality
uses the bounded test and the allocation of mass one to each
pad and \(r\) to the ordinary vertices in the product bound.
For the second, first omit all edges touching undetermined
roles. Every extended edge is counted once and, for each old
edge, each auxiliary pair graph is triangle-free. At mass \(w\)
a triangle-free graph has edge sum at most \(w^2/4\), by taking
a minimum optimal support, which is a clique. The sum of
extension products is bounded by the product of these estimates.
Using the old value and optimizing the mass allocation as before
gives \(\alpha/p_d\). For the omitted edges the pad product
is at most \((T/(T-r))^{T-r}\le e^r\). In each group, summing
over one vertex with undetermined role and over the remaining
\(r-1\) vertices costs at most \(T\rho\,T^{r-1}\). This proves
the claimed bound with \(C=ge^r\).

For a lower bound take valid old graphs approaching
\(\alpha\), using the specified simple blowups of \(P\)
in the second case, and use the binary functions above. Include all principal edges allowed by the
intended roles, which thereby become determined, and all lifts
of the constructed groups. The common maximizing distribution
on the label set and the prescribed inner allocations give
equality in \eqref{var:compressed-majorant} with \(\rho=0\)
and \(\sum_j r_j\) approaching \(\alpha/p_d\).
Explicitly, within the inner weight scaled to \(T\) put one
unit on each pad, two in each auxiliary class and \(d\) on
the old graph. For every old edge the auxiliary bipartite
graphs then contribute a factor one in total. Including every
lift realizes each projected group for every block of its
partition. The upper estimate for a general graph only used
containment in that family of lifts.

\smallskip
\noindent\textit{Equal anchor weights.}
At fixed \(\rho,r_1,\ldots,r_g\) maximize
\eqref{var:compressed-majorant} over \(x+y+\sum_i z_i=D\).
It is enough to consider maxima at least \(L\), since the
principal term alone attains \(L\) in the lower construction.
Every monomial above has the form
\(M_\nu(w)=\prod_{\nu_i>0}(w_i/\nu_i)^{\nu_i}\)
where \(w=(x,y,z_1,\ldots,z_n)\) and
\(\sum_i\nu_i=\sum_iw_i=D\). The inequality
\(\log u\le2(\sqrt u-1)\) gives
\[
        M_\nu(w)\le
        \exp\!\left(-\sum_i(\sqrt{w_i}-\sqrt{\nu_i})^2\right).
\]
The squared distance between the square roots of any two
different exponent vectors is at least \(a\), considering
only the omitted anchors. The principal and a supplementary
term differ on \(a\) of these coordinates. Two supplementary
terms differ on at least \(2a-2\) coordinates. Two monomials greater than \(e^{-a/5}\) would make this
distance less than \(2\sqrt{a/5}<\sqrt a\) before squaring.
Thus at most one monomial exceeds \(e^{-a/5}\). There are \(gm=O_g(T)\) supplementary terms and
each has coefficient at most \(\kappa+2\delta<L\). Hence for large
\(T\) the exceptional term is principal, and
\[
   (L-\gamma\rho)M_0\ge L-O_g(Te^{-a/5}).
\]
Since \(L-\gamma\rho\le L\), we have
\(M_0\ge1-O_g(Te^{-a/5})\). The square-root bound puts
\(x\) and every \(z_i\) in \([1/2,2]\) for large \(T\).

Average the anchor weights at fixed sum and write
\(V=\sum_i(z_i-\bar z)^2\) for their sum of squared deviations.
The principal gain is at least \((L-\gamma\rho)M_0V/8\)
since \((\log z)''\le-1/4\) on this interval. Indeed the
logarithm of the anchor product increases by at least
\(V/8\), and \(e^{V/8}\ge1+V/8\).
The first variations of the supplementary terms at equal
anchor weights sum to zero in this direction, since each
partition omits every anchor exactly once. Along the averaging
segment,
\[
       M_{j,b}\le (2/T)^T(D/(n-a))^{n-a}\le(2e/T)^T .
\]
Each second partial derivative in the anchor weights has
absolute value at most \(4(2e/T)^T\). Taylor's formula and
Cauchy--Schwarz bound the possible loss by
\(2(\kappa+2\delta)gmn(2e/T)^T V=o(V)\).
Thus all optimizing anchors have the same weight \(z\).
At these weights the error from the undetermined vertices
is at most \(mCT^r\rho(2e/T)^T\), absorbed by the principal
loss \(\gamma\rho M_0\) for all sufficiently large \(T\).
Here \(r,g,L,\gamma\) were fixed before choosing \(T\),
and \(M_0\ge1/2\). If the maximum of the majorant was
less than \(L\) to begin with, the same upper bound follows
from \(\Theta(\alpha)\ge L\) below.

Consequently the relative value is \(\Theta(\alpha)\), where
\[
  \Theta(u)=
       \max_{\substack{x,y,z\ge0\\ x+y+nz=D}}
        \left\{ L(y/f)^f x z^n+
               \frac{m\,u}{p_d}(x/T)^T z^{n-a}\right\}.
\]
The lower bound follows by evaluating the constructed models
at equal anchor weights. For every \(u\in[0,1]\) the same
monomial estimates apply by setting \(\rho=0\) and distributing
\(u/p_d\) among \(g\) coefficients of size at most one. Hence
\(\kappa<L\le\Theta(u)\le L+O_g(Te^{-a/5})<\kappa+\xi\),
and \(x,z\ge1/2\) at all optimizers. The coefficient of \(u\)
is bounded below by a positive constant there and bounded above
on the whole simplex. Evaluating at optimizers gives both
Lipschitz estimates. Replace \(L\) by the relative edge polynomial
of \(F_0\) on a variable probability vector and maximize jointly
to obtain a description over \(\mathbb Q\).

Finally consider case (2). In the lower construction
identify the old clones of each color to obtain a finite
pattern. This pattern is independent of the number of
clones once there are at least two per color. All
extensions depend only on the ordered colors, with the
exceptional pair treated symmetrically. Hence a map from
a finite simple graph to the pattern lifts by assigning
a distinct clone to each vertex mapped to an old color.
The target before identification is valid. This proves
the promised lifting property. When \(\kappa=1\) no
edge contains two old clones of the same color, so the
pattern is simple.

At any weighting of this pattern, split each old weight
equally among its clones. The scores before identification
tend to the score of the pattern, since the probability of
a repeated clone tends to zero. This gives the upper bound
\(p_D\Theta(\alpha)\) on the pattern. Equality holds by
the lower construction at a maximizing triple \(x,y,z\)
for \(\Theta(\alpha)\), using the optimal color weights
of \(P\) and uniform auxiliary weights. A supported tuple
with a repeated color in \(P\) has a supplementary lift
of positive weight, since \(x,z>0\) and the required
auxiliary pairs exist in every class. This proves the
last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{var:sharp}]
We may take \(0<\xi\le 1/2\). Fix the parameters of
Lemma~\ref{var:selection}, rounding \(c\) up to a positive
integer. The separation hypothesis of Lemma~\ref{var:compress}
holds by Lemma~\ref{var:recovery}. Apply Lemma~\ref{var:compress} with \(\kappa=1\).
We obtain a fixed \(D\), a common list length and a
map \(\Theta\), before the tests are chosen. The interval
\(I'=p_D\Theta(I)\) is nondegenerate and compact in \((0,1)\).

In Corollary~\ref{var:small-cover} use \(D\) in place of \(d\)
and \(I'\) in place of \(I\). The lower endpoint of its
coverage is
\[
                    p_k\min\Theta(I)<(1+\xi)p_k.
\]
Choose \(k\) sufficiently large for this covering and
for Proposition~\ref{var:fixed-blocks} at \(D\) with the
new common list length. Theorem~\ref{var:main} supplies the
rest of the range. Indeed the upper endpoint of this
covering is \(\exp(-(1-\eta)k)\) with \(\eta>0\) fixed,
and \(C_c p_k=o(\exp(-(1-\eta)k))\) by Stirling's formula.

For a target \(b\) in the lower range
the corollary gives fixed blocks such that \(b\in\Psi(I)\)
for
\[
                     \Psi(u)=p_k\Theta(u)\prod_j R(F_j).
\]
This map satisfies the hypotheses of Lemma~\ref{var:selection}.
In the fixed-dimensional comparison use the formula for
\(\Theta\), maximizing also over the label weights of \(F_0\),
and the probability vectors for all \(F_j\) as in the proof
of Theorem~\ref{var:main}. The coefficient of the preceding
value is nonnegative at each step. The selection lemma gives
a system of value \(\alpha\) with \(\Psi(\alpha)=b\).
Lemma~\ref{var:compress} gives a system of value
\(p_D\Theta(\alpha)\). Proposition~\ref{var:fixed-blocks}
then realizes \(b\) by one \(k\)-graph.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{var:algebraic}]
The lower bound and algebraicity were proved after the
statement. The construction following
Proposition~\ref{var:fixed-blocks} realizes \(2p_k\).
Fix a nondegenerate compact interval \(I=[a,b]\) with
rational endpoints in \(I_4\) of Theorem~\ref{thm:finite},
shrinking towards one if necessary. For each algebraic
\(u\in I\) we use two single 4-graphs of ordinary density
\(u\), one for each choice of \(\kappa\). For \(\kappa=1\) we use the simple
optimizer of Theorem~\ref{thm:finite}. For \(\kappa=2\)
we use the first version of the pattern in
Appendix~\ref{sec:pattern}, with full support. In this
case each tuple has at least three distinct colors and
some tuple has exactly three.
Roots never repeat. Tuples from distinct groups use
distinct colors of the pattern, and a test on four entries
of one group requires four different auxiliary colors.
Only the binary test allows a repetition. At a fixed
label \(i\) its matrix for the pair \(i,i\) has diagonal
one in the type with integer parameter one, since
\(d_{ii}\ge3M/8\) and \(b_{ii}\le1/4\). Two distinct roots
with the required type sum are available for sufficiently
large \(q\), and the optimal weights have full support.

For each \(\kappa=1,2\) use case (2) of
Lemma~\ref{var:compress} at \(d=4\) and \(b_*=b\).
It gives \(D,\Theta\)
and a common list length independent of \(u\) and its
pattern. Apply Corollary~\ref{var:small-cover} to
\(I'=p_D\Theta(I)\). The lower endpoint is
\(p_k\min\Theta(I)<(\kappa+\xi)p_k\). Choose \(k\) large enough
for this covering and the list length. An algebraic target
\(x\) in the covered range satisfies
\[
          x=p_k\Theta(u)\prod_j R(F_j)
                         \qquad\text{for some }u\in I .
\]
Every \(R(F_j)\) is algebraic by quantifier elimination.
Since \(\Theta\) is strictly increasing and semialgebraic
over \(\Q\), the unique inverse value \(u\) is algebraic.
The finite-pattern assertion of Lemma~\ref{var:compress},
followed by Proposition~\ref{var:fixed-blocks}, gives the
required finite optimum at \(x\). For \(\kappa=1\)
it is simple, since all the other factors are simple.
For \(\kappa=2\) it has a supported repeated pair. We
may take the smaller of the two exponents \(\eta>0\)
in Corollary~\ref{var:small-cover}.

For the remaining interval \([\exp(-(1-\eta)k),1)\),
use
Corollary~\ref{var:expanded-cover} with \(d=4\),
\(\varepsilon=\eta\) and the original \(I\). Choose its
intermediate uniformity large enough for
Corollary~\ref{var:bounded} at \(4,b\), then \(k\) large
enough for that corollary at the intermediate uniformity
with upper bound \(3/4\). In applying the covering, choose
the intermediate value in the subinterval ending at
\(3/4\) used in its proof. Both inverse values are again
algebraic by strict increase and quantifier elimination.
Applying the finite-pattern conclusion of
Corollary~\ref{var:bounded} twice finishes the proof.
\end{proof}

\section{Powers of uniform densities in larger uniformity}
\label{uni:powers}

The following observation allows us to work near one at a
single fixed uniformity. The issue is that the order witnessing
a face coloring may depend on the palette. To place a smaller
forbidden graph at prescribed positions of every edge we use
several disjoint intervals of positions. The auxiliary vertices
will be chosen so that every order puts a copy in one of
these intervals.

\begin{lemma}\label{uni:ramsey}
Let \(F\) be an \(s\)-graph with an edge, where \(s\ge3\),
and let \(b\) be a positive integer. There is a finite
\(s\)-graph \(C\) such that every \(b\)-coloring of its
vertices contains a monochromatic \(F\), and every palette
admitting a face coloring of \(F\) admits one of \(C\).
\end{lemma}

\begin{proof}
Write \(a=|V(F)|\) and put \(p=a!\). On \(V=[n]^p\) use
one coordinate for each linear order on \(V(F)\). A copy of
the vertex set is eligible if in every coordinate its values
are distinct and in the indicated order. Every set of at least
\(|V|/b\) vertices contains \(\Omega(|V|^a)\) eligible copies.
Indeed, by the complete partite theorem of
Erd\H{o}s~\cite[Theorem~1]{Erdos}, every subset of density
at least \(1/(2b)\) in a sufficiently large fixed box
\([m]^p\) contains a Cartesian product of \(p\) sets of
size \(a\). Choosing the \(a\) values in each coordinate
according to its order yields an eligible copy. A positive
fraction of the random boxes of side \(m\) have the required
density, by expectation. Each eligible copy belongs to a
random box with probability \(O(n^{-pa})\).

Put \(n'=|V|\). Sample \(\lceil (n')^{4/3}\rceil\) independent
uniform injections of \(V(F)\) into \(V\). With probability
tending to one, every subset of order at least \(n'/b\)
contains \(\Omega((n')^{4/3})\) eligible samples, by a binomial
tail bound and a union bound over subsets. The expected number
of pairs of samples meeting in two or more vertices is
\(O((n')^{2/3})\). Discard the ineligible samples and all
members of intersecting pairs of this kind. Some outcome
leaves a copy in every required subset.

Take the union of \(F\) on these copies. Given a face coloring
of \(F\), order \(V\) by the corresponding coordinate, breaking
ties arbitrarily. Each selected copy admits the given coloring
in this order. Since \(s-1\ge2\), the copies do not share a
face. This proves both assertions.
\end{proof}

\begin{theorem}\label{uni:power}
Let \(s\ge3\) and \(\xi\in\Pi_s^\unif\). If \(n\ge2\) and
\(k=ns\), then \(\xi^n\in\Pi_k^\unif\). If \(n\ge2\) is
even, the same holds for every \(k\ge ns\).
More precisely, from any realization \(F\) of \(\xi\)
one obtains a single \(H\) with
\[
                 s_N(H)=s_N(F)^n\qquad(N\ge1)
\]
in the uniform problem. A countable optimum for \(F\)
also gives one for \(H\).
\end{theorem}

\begin{proof}
For the first assertion use \(n-1\) pools of capacity \(s\).
For the second write \(n=2m\), and use \(m-1\) pools of
capacity \(s\) and one of capacity \(k-ms\ge ms\).
The capacities sum to \(k-s\). In the first case their
distinct subset sums are \(0,s,\ldots,(n-1)s\). In the
second they form the two lists
\[
 0,s,\ldots,(m-1)s,\qquad
 k-ms,k-ms+s,\ldots,k-s.
\]
Thus in both cases there are \(n\) disjoint windows of
length \(s\), a window starting immediately after each
distinct subset sum.

Take disjoint vertex pools of a common large size \(P\).
This choice is independent of the bound \(N\) on the number
of colors.
Choose a family \(\mathcal D\) of sets taking the prescribed
number from each pool, such that any two members have
intersection of size at most \(k-s-2\) and every two-coloring
of the vertices has a member monochromatic within each pool.
To see existence, sample \(\lceil P^{4/3}\rceil\) members
independently and uniformly. For any coloring, each sample
uses only majority colors in the respective pools with
probability bounded below by a positive constant. The same
binomial estimate and deletion argument as above apply,
since a pair fails the intersection condition with probability
\(O(P^{-(k-s-1)})=O(P^{-2})\).

Let \(\pi_{s-2}(F)=\xi\). Apply Lemma~\ref{uni:ramsey} with
enough vertex colors to name a member of \(\mathcal D\) and
a subset of the pools. Keep \(C\) disjoint from the pools.
Take the \(k\)-graph \(H\) of all unions \(D\cup e\) with
\(D\in\mathcal D\) and \(e\in E(C)\).

Suppose the projection of a \(k\)-palette on some window
colors \(F\), and hence \(C\), in some order.
Place the pools giving the chosen subset sum before
\(C\) and all others after it. Color \(D\cup f\), for each
\((s-1)\)-face \(f\) of \(C\), with the color of \(f\).
Complete each edge independently using its witnessing tuple.
Every remaining face identifies its entire core edge \(e\)
and all but one point of \(D\), hence also \(D\). These
prescriptions are consistent. Thus every palette admissible
for \(H\) projects on each window to one admissible for
\(F\). Since the windows are disjoint, its score at any
weights is at most the product of the projected scores.
This proves \(s_N(H)\le s_N(F)^n\).

Conversely take a palette not coloring \(F\) and impose it
on every window, with the same color set and no further
conditions. Its new value is the \(n\)-th power of its
original value. In any order on \(H\), each core vertex
two-colors the pools by their positions before or after it.
Choose a witnessing \(D\) and record it together with the
subset of pools whose selected vertices precede the core
vertex. On a copy of \(F\) these records are constant. In
every edge over this copy using the recorded \(D\), the
core positions form one fixed window. A face coloring of
\(H\) would restrict, by adjoining \(D\) to each face, to
a coloring of \(F\) in the original palette. The construction
uses the same colors, proving the reverse inequality at each
\(N\). Now apply \eqref{eq:face}. The same lower construction
works with a countable color set and its given weights.
\end{proof}

For example, by Theorem~\ref{thm:finite} at \(s=4\), for
some \(\tau>0\) and every sufficiently large \(k\),
\[
 \Pi_{k,\rm att}^\unif\cap[\exp(-\tau k),1)
       =\cA\cap[\exp(-\tau k),1).
\]
Indeed, increasing \(b_4\) to be positive if necessary,
take \(n=2\lfloor k/8\rfloor\) and
\(0<\tau<-\log(b_4)/4\). The positive \(n\)-th root of
any algebraic number in this interval is algebraic and
belongs to \(I_4\) for large \(k\). The reverse inclusion
is immediate by quantifier elimination. The identity for
\(s_N\) also preserves the order of every nonzero error
\( \xi-s_N(F)\) at \(\xi>0\), by factoring a difference
of powers.

\section{Sparse tables for ordered faces}\label{uni:sparse}

We next adapt the long computation to uniform density.
An argument of a table will be represented by a face.
We can arrange for an argument reached by a chain of instructions
to have a consistent interpretation. There are also isolated
data of positive total mass. In bounding the score we must rule
out writing two different values at the very same argument tuple
even on these data. An arbitrary Boolean table in a target need
not prevent this. For instance a binary table containing every
finite matrix could accommodate two independent readings of
each row and column. We will add one extra argument to each
table. A finite obstruction to unrestricted readings then
survives even as the lengths of the computations tend to infinity.

\subsection{An obstruction on a finite grid}

Let \(A\) be a table on \(b\ge2\) sets. A grid of side \(m\)
reads this table by a rule
\begin{equation}\label{uni:grid}
 c(i_1,\ldots,i_b)=A\big(f_1(i_{\ne1}),\ldots,
                                      f_b(i_{\ne b})\big),
               \qquad (i_1,\ldots,i_b)\in[m]^b.
\end{equation}
The notation \(i_{\ne j}\) means all coordinates except \(j\).
In particular, an argument may depend on every index other
than its own.

\begin{lemma}\label{uni:mask}
For each \(s\ge1\) there are constants \(L,m,N_0\) with the
following property. On \(X=\mathbb Z/N\mathbb Z\) for any
\(N\ge N_0\) there is a map \(P:X^s\to X\) computed by
a fixed circuit of additions and at most \(sL\) arbitrary
unary maps. For any Boolean \(A\) on \(X^s\) define
\[
 \widehat A(x,w)=
 \begin{cases}
  A(x)&\text{if }w=P(x),\\
  *&\text{otherwise}.
 \end{cases}
\]
For each pair of distinct symbols in \(\{0,1,*\}\) some
grid of side \(m\) in these two symbols cannot be read from
\(\widehat A\). The excluded grids are independent of \(N\)
and \(A\). The same exclusions hold for disjoint unions of
such tables, using \(*\) off the individual components and
on all unused arguments.
\end{lemma}

\begin{proof}
Write \(b=s+1\). Choose \(m\) sufficiently large, and put
\(L=\lfloor m^b/8\rfloor>b m^{b-1}\). We need a binary
array on \([m]^b\) whose ones meet every coordinate line,
are connected by moves along those lines, and have the
following property. For any maps \(f_j\) as in
\eqref{uni:grid}, if the resulting tuples of arguments
determine the array values, the ones use at least \(L\)
distinct tuples.

For the last property only the partitions into fibers of
the \(f_j\) matter. There are at most
\((m^{b-1})^{b m^{b-1}}\) choices. For each choice there
are at most \(\sum_{i=0}^L\binom{m^b}i\) arrays with
fewer than \(L\) tuples of ones, among arrays constant
on each full tuple. The product of these two bounds is
\(o(2^{m^b})\), by the binomial tail bound. Independent
fair bits also give the first two requirements with
probability tending to one. Indeed, with high probability
every pair of distinct parallel lines in any coordinate
plane has ones at a common value of the running coordinate,
by the union bound with failure probability \((3/4)^m\)
per pair. All lines are then nonempty. Parallel lines
communicate by changing one of their fixed coordinates
at a time, which proves connectivity.

Use a channel
\[
 u_0=0,\qquad u_j=h_j(u_{j-1}+x_j),\quad 1\le j\le s,
\]
with independent uniform random functions \(h_j:X\to X\).
For any \(L\) distinct inputs, with probability
\(1-O_{s,L}(N^{-1})\) the arguments of the last function
are distinct. In fact at each step require distinct arguments
for distinct prefixes. This holds at the first step. Given
success through step \(j\), the outputs there are independent
uniform values on the distinct prefixes. For the next step,
two extensions of the same prefix by different letters have
different arguments. Each other pair collides with probability
\(1/N\). This proves the estimate without revealing the
last function.

Sum the outputs of \(L\) independent channels in \(X\).
Unless all channels fail the last distinctness requirement,
the output vector on the prescribed inputs is uniform on
\(X^L\), by exposing the last function of one successful
channel last. The probability of any particular vector is
therefore \(O_{s,L}(N^{-L})\).

For the proposed two symbols assign a nonstar symbol to
the ones of our array. Any reading would place the arguments
of every one in a common component. Connectivity suffices
since a move along a line preserves the argument belonging
to that line. Every argument occurs at a one. In this
component the ones give \(L\) distinct constraints
\(P(x)=w\) on distinct inputs, since inconsistent constraints
already preclude a reading. For each choice of maps it
suffices to test any \(L\) of the distinct tuples of ones.
There are at most \(N^{b m^{b-1}}\) choices of maps.
The union bound shows that a suitable \(P\) exists for
all sufficiently large \(N\), independently of the bits
written. All constants can be chosen effectively by the
displayed estimates and finite search.
\end{proof}

\subsection{Local evaluation and the loss from erasures}

On each enabled cycle of Section~\ref{var:long}, use the
first leaf as zero and its successor order as
\(0,\ldots,N-1\). For every logical table of arity \(s\)
in Lemma~\ref{var:robust} use the physical table
\(\widehat A\) of Lemma~\ref{uni:mask}. The symbol \(*\)
is a written entry. A missing entry has no symbol. We keep
the binary table \(J\) of Section~\ref{var:long} without
any change of arity.

Use ternary tables for addition modulo \(N\), and a binary
table \(B_h(x,y)\) for \(y\le h(x)\) in the cut order.
These tables also have fixed excluded grids in two symbols.
For addition consider a cube of side two with seven ones
and one zero. The alternating sum of the eight expressions
\(x+y-z\) in \eqref{uni:grid} is zero because each summand
omits a coordinate. Thus seven vanishings force the eighth.
For a threshold use the array
\[
             \begin{pmatrix}
              1&0&1\\ 0&1&1\\ 1&1&1
              \end{pmatrix}.
\]
The neighborhoods within a component must be nested.
In both examples the ones meet every line and are connected.
Consequently the exclusions still hold if the tables are
set to zero across components or at unused arguments.
For \(J\), whose ones are the disjoint complete squares of
the enabled cycles, use a two-by-two array with three ones.
The same array works for a partial matching.

Here are the local requirements for these additional tables.
Use them on enabled leaves with all the \(J\) hypotheses of
Section~\ref{var:long}. At second argument zero the addition
table must agree with equality of the first and last arguments.
Require its bit to be unchanged on advancing the second
and third arguments together by one cyclic step. In each
threshold row require a one at zero and forbid a change
from zero to one at a nonwrapping step. For complete tables
these tests force addition, and the final one in a threshold
row determines a total function. Its value is read by a
one followed by a zero, or a one at the last point.
Thus a proposed evaluation of a circuit in
Lemma~\ref{uni:mask} uses a fixed finite diagram of positive
declarations. The random choice of functions was needed
only to build the targets.

For each read of a logical bit supply such a diagram and
read the physical table at the output address. Forbid a
star there, whenever the evaluation and the star are both
present. Impose the tests of Lemma~\ref{var:robust} on the
resulting reads. All these instructions expand into finite
lists of forbidden diagrams, including finitely many choices
for the end of a threshold row.

For clarity, first expand all logical reads, including the
witnesses for addition, threshold endpoints, first and last
leaves, and successor steps. Supply a cyclic step at any
leaf variable without an incident step. Require all leaves
of this expanded diagram to be enabled. For diagrams other
than the tests defining \(J\), add \(J=1\) on all ordered
pairs of these leaves, including the diagonal. The tests
defining \(J\) use no such guard. Finally realize every
physical read, including each read of \(J\), by its copy
arrows. The copies themselves require no further guards.

On complete arithmetic and threshold tables, each missing logical value requires a
missing physical entry. Distinct logical inputs use distinct
entries, even if the last coordinates coincide. Consequently
if the arithmetic, threshold and \(J\) tables are complete on
the cycle and a computation is rejected, then some physical
table of arity \(s+1\) has at least \(N^{s-5}\) missing entries.
Here the propagation of \(J\) from its diagonal is as in
Section~\ref{var:long}. Conversely, on an accepting computation
use a mask from Lemma~\ref{uni:mask} for each table and write
all entries, using the prescribed default symbols outside
the individual cycles.

\section{Recovering higher arity tables from face colorings}
\label{uni:model}

We use two kinds of palettes. The targets, used for lower
bounds, are the honest computations. For the upper bound
we give finite local conditions on a palette and allow some
of its tests to be absent. The purpose of the next construction
is to pass from a coloring by a target to these local conditions.

Fix an integer \(c\ge1\), and use the parameters and relations
of Section~\ref{var:long}, with the following changes. Use
\[
 t=2l+3,\qquad d=t+4,\qquad
 H=\lfloor (1-1/t)R/2\rfloor .
\]
Thus \(t\) bounds the arities of the physical tables in
Section~\ref{uni:sparse}. Choose \(r\) large enough that
\(R>1000t\) and
\begin{equation}\label{uni:exp}
                   2^{-6}R_+^2(2H/R_+)^t>1.
\end{equation}
As before \(R_\pm=R(1\pm 1/(10t))\).
The argument after \eqref{var:expansion} applies. Include
the bounds \(N_0\) of Lemma~\ref{uni:mask} in the choice
of cutoff for enabled trees.

\subsection{Copies and comparisons}

Use slots \(5,\ldots,d\) for arguments, starting each list
at slot \(5\). Give each physical table, including the
small tables and \(J\), its own list of \(t\) distinct
types as in Section~\ref{var:inner}. The lists are disjoint.
For a table of arity \(b\) the last \(t-b\) types are
padding. The first \(b\) are copies obtained by the ordinary
copy instructions from enabled leaves. An entry is read only
through displayed copy arrows, as before.

Call the path vertices, nodes of the attached trees and
intermediate vertices on the routes to children principal.
These are specified by type, and include the vertices on
the instructions from the path to the tree roots. For each
\(j=5,\ldots,d\) add a partial matching \(g_j\) from the
union of the principal types to one fresh type \(B_j\).
The \(B_j\)'s are distinct and disjoint from all the lists.
These are verification relations. In the honest construction
copy every active principal vertex with its own weight in
each \(B_j\). This is possible since the total active mass
in Section~\ref{var:long} is at most a fixed multiple of
\(x_0\). Increase \(b_0\) there as necessary before fixing
the group sizes. The unassigned parts of these types are
divided among isolated vertices as usual.

For each \(j>5\) reserve \(R^4 A\) ordinary roots as comparison
roots for \(j\). Here \(A=b_0a\), as in Section~\ref{var:long}.
They are disjoint from all exceptional groups. They have the
ordinary permission for different types. A comparison of
\(g_5(x)\) in position \(5\) with \(g_j(x)\) in position \(j\)
can record one bit. Denote it by \(e_j(x)\) when both arrows
and such a comparison are present. We give the precise order
rule below. Impose the following positive tests.
\begin{enumerate}
\item A recorded \(e_j\) at the marked vertex is one.
For an arrow between principal vertices, if both bits are
recorded, a one at the source forces a one at the target.
\item For each forbidden diagram testing the tables in
Section~\ref{uni:sparse}, including the tests on \(J\), require
in addition all \(e_j(x)=1\), \(j>5\), at the leaves used as
arguments, including all leaf variables of the expanded
diagram just described. Thus the diagram is tested when
these witnesses are present. Keep all purely structural arrow tests without
this extra condition.
\end{enumerate}
All requirements are finite. They make no reference to the
distance of a vertex from the mark.

\subsection{Orders in the inner palette}

Take \(d-3\) distinct apex labels with one distinguished
label \(o\). Use the roots and the matching codes of
Section~\ref{sec:links}, with three ordinary roots
\(r_1,r_2,r_3\) reserved outside all exceptional and comparison
groups. All placements of distinguished labels are partial
and injective. We specify the allowed orders of a rainbow
\(d\)-palette. Its base tuples project to the triple model
of Section~\ref{sec:links} by dropping all apices and
forgetting order. Require the conditions on this projection,
with the new instructions and tests just specified.

Each base tuple consists of the \(d-3\) apices and a projected
triple. Write \(M=(d-3)!\).
\begin{enumerate}
\item Except in the next case, use positions \(1,2,3\) for
the triple, placing data first. Within the data and within
the roots use any fixed rule giving one order on the triple,
with the following convention for two data. Allow both orders
of those two data and in each case half the permutations of
the apices, namely the even permutations in their label order.
With fewer than two data allow all permutations of the apices
and put the roots in increasing label order. Thus there are
\(M\) orders for each triple.
\item At a comparison root for \(j\), on a triple with two
data put \(o\) first and the two data in positions \(5,j\).
In each orientation of the data use the parity of the remaining
\(d-3\) labels in a fixed order to specify the bit. Allow
at most one bit for the given ordered pair of data at these
positions, across all comparison roots for this \(j\).
Each bit permits \(M/2\) permutations in that orientation.
For \(e_j(x)\) use the orientation specified above.
\end{enumerate}
The first rule on two data is symmetric in the two data
and uses no order of their names.

A table tuple has \(o\) first, a permutation of
\(r_1,r_2,r_3\) next, and \(t\) data in positions \(5,\ldots,d\).
Use three specified different permutations for \(0,1,*\),
using only the first two for binary tables. Each datum
appearing in table tuples must occupy a single slot throughout.
When all the data are declared, their types must be a listed
sequence, and the tuple writes the indicated symbol at its
first \(b\) arguments, independently of the padding. All
writings on the same arguments in a list must agree. With
ambiguous data keep the slot condition and allow any of
the three permutations, without reading an entry. All
permissions allow omissions.

Call palettes satisfying these conditions valid. For fixed
placement, failure has a bounded witness. This follows as
in Section~\ref{var:inner}, keeping one base tuple per
projected edge, one tuple for each written entry or comparison
and the declarations used in the test. In particular the
slot consistency condition needs only two tuples. Erasing
tuples may erase declarations and tests, and leaves every
surviving one unchanged. The bound on witnesses is effective
and may depend on the program and cutoff.

For the targets use the honest finite models on passing
paths, with every datum declared and all permitted base
orders of the specified triples. At comparison roots for
\(j\) write one on an ordered pair precisely when it is
\((g_5(x),g_j(x))\) for one common source \(x\). Write zero
otherwise. Use all \(M/2\) permitted orders for the chosen
bit in each orientation. The pairs writing one form a partial
matching in the two data positions. Write the tables of Section~\ref{uni:sparse}
on the corresponding copies, with all padding choices.
A nondefault entry requires actual copies in the intended
slots from the same enabled tree. The default is zero for
\(J\), thresholds and addition, and a star for masked tables.
All tests hold. In particular the \(J\) hypotheses of a
computation restrict it to one tree. These targets need
not realize every valid palette.

\subsection{The local conditions forced by a target}
\label{uni:recover}

\begin{proposition}\label{uni:transfer}
Suppose the valid palettes just defined have Lagrangians
bounded by \(\alpha\in(0,1)\), and targets have values tending
to \(\alpha\). For all sufficiently large \(q\),
\[
                       \Phi_{q,d}(\alpha)\in\Pi_d^\unif .
\]
The threshold depends only on \(d\), the root labels and the
types, independently of the sizes of the tests.
\end{proposition}

\begin{proof}
Use the product of Section~\ref{sec:profiles}, now with
\(k=d\) and \(\beta=\Phi_{q,d}(\alpha)\). In producing
\eqref{eq:core} use invalidity for the present rules and
their reversals. The proof applies verbatim to bounded
witnesses for a placement. If there is no valid placement,
branch by assigning an unused distinguished label to a
current datum of the witness. An assignment may always be
left partial. The resulting invalid core \(C\) comes with
tuples covering each pair of its colors in the remainder.
The product \(W\) maps to every palette of value above
\(\beta\).

Use the ordered Ramsey construction of
Section~\ref{sec:contacts} with tuple blocks and the additional
blocks below. Mark inner faces by exact apex or root labels,
and on data by their root-pair links and types. These take
a bounded number of values independent of the tests. Every
entirely inner tuple has a distinguished label, so a clique
has at most \(h+(d-3)+(d-1)\) inner members. Indeed no
distinguished label can repeat if there are at least \(d\)
inner members, and \(d\) data cannot occur together.
Lemma~\ref{lem:profiles} therefore supplies the lists
\([x,i]\) of Section~\ref{sec:contacts}, of length at least
\(d+2\) for each remaining color \(x\). Choose the core
for the order obtained. As in that section, in the reverse
case we describe blocks in forward format and reverse each
whole block to restore the order of the \(W\)-tuples.

The individual tuple blocks give the required formats, with
the following details. All distinguished labels on \(C\)
are distinct by the covering tuples. Every declaration read
in \(C\) is respected on all actual occurrences. In a table
tuple the type in the target determines the slot, since
lists have disjoint types and no repetitions. Thus even
an ambiguous datum of the core has a consistent slot.
Any two declared data of the same type that are covered
together must be covered by an ordinary base tuple with
data in positions \(1,2\). Indeed a table has distinct
argument and padding types, and a comparison root allows
only different declared types in the target. This remains
true for covering tuples with auxiliary colors outside \(C\).

We first prove uniqueness of written values, including
writings on data without arrows. Suppose two comparison
bits occur for the same ordered pair in positions \(5,j\),
or two table symbols occur on the same declared argument
tuple. In either case take the two tuples witnessing this,
including their chosen padding if any. The argument positions
are identical. For each argument position replace its
vertex in a \(d\)-vertex block by an ordered group of
\(m\) vertices, leaving all other positions single. On
every transversal choose either of the two tuples, according
to an arbitrary binary array. Lift them to \(W\), using one
fixed retained index per argument position, distinct across
these positions, and completing the other indices separately.
These prescriptions agree. Two distinct transversals sharing
a face differ in just one position, and the common face is
the argument in that position. Its prescribed color is the
same for both.

In an actual coloring, the argument read at a position
depends only on the other indices. The prescribed array
therefore has a reading of the form \eqref{uni:grid} in
the target. For a comparison use the partial matching
exclusion. For the small tables use the corresponding
exclusions of Section~\ref{uni:sparse}, and for the other
tables use Lemma~\ref{uni:mask}. All exclusions remain valid
on the copies, since an argument with a nondefault value
is a genuine copy, and the ones of the chosen pattern meet
every line. Thus one of these finite blocks gives a
contradiction.

It remains to check the tests, for which we need simultaneous
readings. Fix \(d-1\) ordered vertices
\(v_2<\cdots<v_d\). For \(j=5,\ldots,d\) put
\[
                T_j=\{v_2,\ldots,v_d\}\setminus\{v_j\}.
\]
For each required table or comparison tuple use a separate
new vertex \(v_1<v_2\) and color the faces of the resulting
edge by a lift. All these edges share the face obtained
by deleting \(v_1\). Its color is a fixed lift of \(o\),
since the label \(o\) belongs to just one color of
\(C\) whenever such a tuple is present. Reserve its index
first. If there are no such tuples we only need the
ordinary contacts below. The face representing
argument \(j\) is \(\{v_1\}\cup T_j\). This is the reason
for keeping the first apex fixed.

For each \(T_j\) use the construction of
Section~\ref{sec:contacts} on the ordinary contacts in
positions \(1,2\). In detail, represent each fixed datum
by a separate reference vertex below \(v_2\) with suffix
\(T_j\), and give each ordinary contact its own pair of
vertices. Include a covering pair for each pair of fixed
data of the same type. Tie each occurrence of a fixed datum,
including an argument just placed at \(\{v_1\}\cup T_j\),
to its reference by a common partner in an incident
functional arrow, with a fresh vertex for the partner.
Use a star contact for a datum fixed by the star alone.
The partner can be put before both vertices or after both
below \(v_2\), according to the tuple used. The two
partner edges use one retained index of the partner
different from both indices under comparison. Within a
suffix use a fresh reference whenever the datum changes,
and a fresh partner for each tie. The only orders imposed
on a partner are relative to the two occurrences that it
ties, so these choices give a common linear order.
All other indices can be completed since there are at least \(d+2\)
available.

These prescriptions cause no additional intersections.
Within a suffix each unordered pair of new vertices is
used once, and the remaining faces of its edge contain
both new vertices. Between suffixes, the only vertex
below \(v_2\) used in more than one construction is a
prescribed \(v_1\) of a table or comparison. A face with
one such vertex and the whole suffix agrees exactly with
its prescribed occurrence. A face with two vertices below
\(v_2\) is private to its suffix because at least one of
these vertices is private. This also shows
that a reversed block works without any symmetry of \(W\).

For each suffix we now have consistent actual images
\(\psi_j(x)\) of all fixed data \(x\). They are injective
by the covering pairs for a common type and by declarations
for different types. Lemma~\ref{lem:contact} gives the
ordinary triple conditions and structural tests within
each suffix. The comparison roots themselves have only
the different-type rule at this stage. For a recorded bit
\(e_j(x)\) the two actual arguments are
\[
              g_5(\psi_5(x)),\qquad g_j(\psi_j(x)).
\]
Hence the bit is one exactly when
\(\psi_5(x)=\psi_j(x)\), by the definition in the target
and injectivity of the matchings. At the star this equality
holds by uniqueness. For a principal arrow \(x\to y\)
the two suffixes read the same functional relation.
If \(\psi_5(x)=\psi_j(x)\), functionality gives
\(\psi_5(y)=\psi_j(y)\). This proves the required propagation
of recorded bits.
Finally, at each leaf used in a tested table diagram the
recorded ones identify its images with \(\psi_5\) in all
the required positions. Its copy arrows give the actual
arguments in the table tuples. The whole diagram is
therefore read in the target with one consistent injection
on its participating leaves. As in Section~\ref{var:long},
each additional datum compared in a test is incident to an
arrow or is the marked vertex. All required tests follow.

This proves validity of \(C\), a contradiction. The blocks
just described are finite in number before the target is
chosen. We include all choices of cores, representatives,
witnesses, indices and the fixed grid arrays, retaining
prescriptions by \(W\) only, exactly as in
Section~\ref{sec:contacts}. Thus the constructed graph
is colored by \(W\) and by no target with the added outer
labels. Formula~\eqref{eq:face} proves the proposition.
\end{proof}

\section{The uniform spectrum over all uniformities}
\label{uni:final}

\subsection{The contribution of the comparisons}

Give the core weight \(v\), with the usual normalized weights
on the core. Let \(p_i\) be the apex weights, of sum \(1-v\).
Write \(z_{r_i}\) for the three selector weights in the core.
In place of the two factors of Section~\ref{var:inner} use
\[
 D=Mv^3\prod_i p_i,\qquad
 K=p_o v^{d-1}z_{r_1}z_{r_2}z_{r_3},\qquad
 D_0=M\,27d^{-d}.
\]
Here \(D_0\) is the maximum of \(D\). Retain \(Y_F,Y'_F\)
and \(\Delta\) of \eqref{var:delta}, now for the physical
tables. In a fully declared palette put
\[
 \Xi=\frac12\sum_{j>5}\ \sum_x
            Z^{\rm cmp}_j x_{g_5(x)}x_{g_j(x)} ,
\]
where \(Z^{\rm cmp}_j\) is the total weight of the comparison
group for \(j\). In the inner sum \(x\) runs over principal
vertices with both copies present but no recorded comparison
in the specified orientation at any root in the group.
Here and below \(x_v\) denotes the weight of a vertex \(v\).

\begin{lemma}\label{uni:box}
For upper bounds on the supremum of valid palette scores
we may work with fully declared data in \eqref{eq:box},
with the root bounds changed to \((1\pm\epsilon)/h\),
where \(\epsilon=1/(100t)\), and with \(D\ge D_0/2\).
In this range an upper bound for the score is
\begin{equation}\label{uni:score}
 D\left(P_0+Lx_0-\tfrac12\sum_f Z_fD_f-\Xi\right)
                 +K\left(\sum_F Y_F-\Delta\right).
\end{equation}
The honest models on passing paths attain the corresponding
expression with \(\Xi=\Delta=0\), allowing errors tending
to zero from the division of unused type masses.
\end{lemma}

\begin{proof}
Each projected triple gives at most \(M\) orders. For a
comparison root each orientation has at most \(M/2\) orders,
so an absent orientation loses half of the potential score.
Distinct sources in the displayed sum for \(\Xi\) give
different ordered pairs by injectivity. The ordinary score
identity \eqref{eq:score} gives the first term of
\eqref{uni:score}. At full declaration there is at most
one table order per argument tuple and choice of padding,
of weight given by the same factor \(K\) for every symbol.
This gives the second term. All orders in this count can
be used in the honest construction. In particular the
comparison roots retain exactly the score of regular roots.

For localization put \(u=\sum_{\rm data}x_v\) in the core.
Even with ambiguous data, a set of \(t\) data appears in
at most one slot order, with at most three selector orders.
Thus the entire table contribution is at most
\(3u^t/t!\). Since \(t=d-4\) and \(M=(d-3)!\),
\[
                     3/(t!D_0)=o(1)\qquad(d\to\infty)
\]
by the factorial estimate. The base score is at most \(D/6\),
and putting equal weights on the roots in the core at the
maximizer of \(D\) gives \(D_0\binom h3/h^3\). We may
therefore require \(D\ge D_0/2\) for sufficiently large \(d\)
and then sufficiently large \(m\) in \(h=m^2/24\).

At fixed \(v,p\), divide by \(D\). The added term is at most
\(6u^t/(t!D_0)\), hence at most \(u^3/12\) for \(d\) large.
Use the baseline \(B^*-O(h^{-3})\) of Lemma~\ref{lem:box}
with isolated data, permitting all regular comparison
orientations with the zero bit. Unused data have no arrows
and all table entries can be filled by default. The two
disjoint failures in that proof now give
\[
                    u^3/2+\sum_r z_r^2<3/h.
\]
Consequently \(u=o(1)\). With \(U^2\) the sum of squared
root deviations the next bound there reads
\[
          0<3u(1+u)/h-u^3-2U^2+O_d(u^t).
\]
It follows that \(u\le(\sqrt3+o(1))/\sqrt h\) and
\(U^2=O(h^{-3/2})\). Replacing ambiguous mass \(b\)
as in that proof loses at most \(O_d(bu^{t-1})=o(b/h)\)
in table incidences. At comparison roots fill new permitted
pairs in both orientations using zero. These fresh data of
unused types are not matching images, so the replacement
creates no comparisons used in a test. The strict margin in
Lemma~\ref{lem:box} absorbs this loss. The entire table term
is now \(O_d(h^{-3})\), and the final variance estimate there
gives the asserted bounds on roots and type masses. No
equality between the selector weights is needed.
\end{proof}

\subsection{Cost of a failed computation}

Use \(\widetilde Q_w\) and the group sizes of
Section~\ref{var:long}, including the added matching
relations among the verification relations. Choose the
multiplier \(b_0\) after the total active mass bound, then
\(m\) after all group sizes. With the compact parameter set
of Lemma~\ref{uni:box} define
\begin{align}
 P_1&=P_0+\frac KD\sum_F Y_F,\qquad
 V=\sum_{f\ {\rm verification}}Z_f D_f+2\Xi+
                                    \frac{2K}D\Delta,
                                  \label{uni:V}\\
 U(w)&=\max D\left(P_1+Lx_0-
                          \tfrac12\widetilde Q_w(x)\right),
                                  \label{uni:U}
\end{align}
where the maximum also ranges over nonnegative path weights.
Let \(\alpha_-\) be the supremum over the targets before
adding the \(q\) outer labels, and \(\alpha_+\) the supremum
over valid palettes.

\begin{lemma}\label{uni:path}
For sufficiently large cutoff \(i_0\) we have
\[
       \sup_{w\ {\rm passing}} U(w)\le\alpha_-
        \le\alpha_+\le\sup_{w\ {\rm passing}} U(wa).
\]
The cutoff may be increased after fixing the parameter set.
\end{lemma}

\begin{proof}
The path coefficients and recurrence are unchanged from
Lemma~\ref{var:path}. In particular the optimizing weights
satisfy \(x_0^*=O(1/(RAh))\) and
\(x_i^*\ge c_1 R_+^{-i}\) for a fixed \(c_1>0\).
The matching copies multiply the bound on total active
mass by a fixed constant. On a passing path include the
honest tables of Section~\ref{uni:sparse}, the matchings
and their comparisons. Dilution and Lemma~\ref{uni:box}
give the first inequality.

For the last one put \(g=RA/h\) and let \(E\) be the
sum of the unweighted verification costs, including
the new matchings. By \eqref{uni:score} the subtraction
from the available score along the marked path includes
\(DV/2\). As in Lemma~\ref{var:path} take the first index
\(i\) with \(x_i\le20\sqrt E\), or
\(x_i<c_1R_+^{-i}/4\), a failed prefix, or
a missing comparison at the path vertex \(p_i\) itself.
Here a comparison is missing if either copy or the specified
oriented reading is absent. The first alternative gives
\(V\ge4g x_i^2\), and the second uses the same completed
square as in that lemma. We handle the other alternatives
in the absence of both weight conditions.

Write \(\delta=\sqrt E\). Whenever a principal vertex has
weight at least \(x_i/2\), its matching copies exist and
have weights at least \(x_i/2-\delta>x_i/3\), by
\eqref{eq:relation}. If a comparison there is missing then
\[
            V\ge 2\Xi\ge (1-\epsilon)
                          \frac{R^4 A}{9h}\,x_i^2
                       \ge 4g x_i^2.
\]
This covers the path vertex in particular. Otherwise the
comparison bits along the path through \(p_i\) are all
present by minimality of \(i\), and equal one by propagation
from the marked vertex.

It remains to handle rejection. The cutoff table is enforced
by the structural tests, so \(i\ge i_0\). The tree of \(p_i\)
and all its routes are present by the weight estimates of
Section~\ref{var:long}. Every principal vertex used on these
routes has weight at least \(x_i/2\). Indeed the tree root
has weight at least \(x_i-\delta\), the intermediate weights
lose at most one more \(\delta\), and each child step from
weight \(y\) gives at least \(Hy-(H+1)\delta\).
Thus either the preceding estimate on \(\Xi\) applies or
all comparison bits needed on these leaves are one.
We obtain the cycle with its correct program and input
and with the local tests of Section~\ref{uni:sparse}
in force.

For \(N=2^i\) some physical table of arity \(2\le b\le t\)
now has at least \(N^{b-6}\) missing entries. For an
incomplete \(J\), addition or threshold table a single
missing entry suffices. Otherwise apply the conclusion of
Section~\ref{uni:sparse} with \(b=s+1\).
Distinct tuples have distinct copy tuples, with each weight
at least \(H^i x_i/3\). All padding masses and \(K/D\)
have positive lower bounds on the compact parameter set.
Consequently
\[
 \frac{V}{x_i^2}\ge c_2\,2^{(b-6)i}H^{bi}x_i^{b-2}
              \ge c_3\big(2^{-6}R_+^2(2H/R_+)^t\big)^i
\]
for positive constants independent of \(i\). By
\eqref{uni:exp} this is at least \(4g\) for sufficiently
large \(i_0\). The cutoff choice leaves the group sizes
unchanged.

The terminal substitution at the first such \(i\) costs
at most \(2g x_i^2\) inside the quadratic cost, as in
Lemma~\ref{var:path}. If the second weight condition holds,
the loss is at least \(9G x_i^2\) in the comparison
quadratic, since \(x_i^*>4x_i\). Otherwise \(V\) pays
for the substitution. All preceding prefixes pass.
At \(i=0\) use the empty word. If there is no such index,
append a zero weight at digit \(a\). In the absence of a
mark use \(DP_1\le U(a)\). This proves the last inequality.
\end{proof}

\subsection{The prescribed value}

\begin{proof}[Proof of Theorem~\ref{uni:main}]
Enlarge \(c\) to a positive integer and make the preceding
choices. Disregarding the tests, the limits of \eqref{uni:U}
along infinite words form a nondegenerate compact interval
\(I\subset(0,1)\). The interval argument of Lemma~\ref{var:selection}
uses only the coefficient
bounds of Lemma~\ref{var:path}, compactness and a positive
lower bound on \(DL^2\). All hold here. For the uniform positive lower bound keep only the tuples
from root triples at a maximizer of \(D\). For the upper
bound, realize each finite word with an accepting cutoff
table. The compact region \(D\ge D_0/2\) puts a common
positive lower bound on the mass of \(o\), and a repetition
of \(o\) is always forbidden. For a prefix \(w\) of
length \(i\) of \(\omega\) we likewise have
\[
                 U(\omega)-U(wa)\ge c_4 R_+^{-2i}.
\]

By \eqref{eq:near} the images of \(I\) under
\(\Phi_{q,d}\), for \(q\) sufficiently large for
Proposition~\ref{uni:transfer}, cover a terminal interval.
Choose \(b_*\in(0,1)\) so that \((b_*,1)\) is contained in
this union, and fix \(0<\tau_c<-\log(b_*)/d\).
For sufficiently large \(k\), set \(n=2\lfloor k/(2d)\rfloor\).
Since \(k/n\to d\), every \(\beta\in[\exp(-\tau_c k),1)\)
satisfies \(\beta^{1/n}>b_*\). Fix such a \(\beta\in\lo(c)\), and
choose \(q,\omega\) so that
\[
         \beta=F(\omega),\qquad F=(\Phi_{q,d}\circ U)^n .
\]
The exponent denotes a power of the value.
The lower Lipschitz estimate \eqref{eq:lowerslope} and
positivity give \(\beta-F(wa)>3\cdot 2^{-3ri-J_0}\)
for every prefix, with an appropriate constant \(J_0\).

At precision \(3ri+J_0\) run the test in the proof of
Lemma~\ref{var:selection} with this \(F\). The cost estimate
is unchanged. After the two-by-two recurrence the
maximization is in fixed dimension over a fixed rational
semialgebraic set, the denominators are positive, and the
outer polynomial and the final power have fixed degrees.
The bound from Lemma~\ref{lem:overlap} applies. Thus
the one-tape branch time is \(2^{6rci+O(\log(i+2))}\),
within the capacity of Lemma~\ref{var:robust} for all
sufficiently large \(i\). The cutoff handles shorter inputs.
All prefixes of \(\omega\) pass and \(F(wa)\le\beta\)
for every passing word, including the empty word.
Lemma~\ref{uni:path} and strict monotonicity now give
\(\alpha_-=\alpha_+=U(\omega)\).
Proposition~\ref{uni:transfer} yields
\(\beta^{1/n}\in\Pi_d^\unif\), and Theorem~\ref{uni:power}
gives \(\beta\in\Pi_k^\unif\) since \(k\ge nd\).
The threshold on \(k\) is independent of \(\beta\) and of its
machine. The reverse inclusion over all uniformities follows
from Proposition~\ref{prop:approx} and
\(\pi_{k-2}(H)\le\pi(H)<1\). A single edge gives zero.
\end{proof}

\section{Single forbidden triples at and below one half}\label{low:sec:triple}

We now fix \(k=3\) and consider ordinary density. The
proofs in Sections~\ref{low:sec:triple}--\ref{low:sec:filling}
use the homomorphism formula~\eqref{eq:hom} and products
from Section~\ref{sec:profiles}. All parameters of the
constructions in these sections are local. In particular
\(d\) will denote a density.

There are two different uses of a product. For exact
attainment at \(1/2\) we must rule out a map to every
finite stage of one recursion. To obtain an interval in
the closure at \(4/9\) we can change the forbidden graph
with the desired accuracy. We must then keep the range
of values fixed as the accuracy improves.

\subsection{Recursive substitutions and cones}

Pikhurko's theorem on minimal patterns~\cite[Theorem~3]{Pik}
gives a finite forbidden family for the complete recursive
pattern on five parts. Indeed, the calculation in
Section~\ref{low:sec:exacthalf} gives the optimum
\((q-2)/(q+1)\) with \(q\) parts, so deleting a part
strictly decreases its value.

To obtain a single forbidden graph we start with a minimal
weighted support of value above \(1/2\). We
choose a bounded sample. Each nonconstant legal five-coloring
of the sample forces the colors of almost all vertices by mass
or fails immediately. Boundedly many additional vertices
record the failure of each candidate. The product method of
Chen and Liu~\cite{CL1} then gives one obstruction working at
every depth. A different passage from a family of density \(x\)
to a single graph due to Li and Liu~\cite[Theorem 1.1]{LLtwo}
gives \(1-(m+(1-x)^{-1/2})^{-2}\) for triples, with \(m\) a
sufficiently large positive integer. Its output is at least \(3/4\).

Theorem~\ref{low:thm:qsub} treats recursive substitutions on
\(q\) parts for \(5\le q\le8\). With five parts and no recursion
it strengthens the closure operation of
Chen and Liu~\cite[Theorem 1.5]{CL1} to an operation on single
densities themselves. With more parts their five-cycle argument
leaves unused colors. We use repeated colors to reduce the
number of factors, and link weights to rule out changes to any
of the extra colors.

The starting point is the cone of Liu and Mubayi~\cite{LM}. A
single apex is joined to all distinct pairs of a locally sparse
base, whose edges raise the density slightly above \(4/9\).
In the construction of Chen and Liu each base vertex at an optimum
has mass \(O(1/n)\), so deleting a triple moves the value by
\(O(n^{-3})\). This still gives a discrete set at each fixed \(n\).
Increasing \(n\) to obtain finer spacing also moves the whole
construction closer to the endpoint.

We keep \(n\) fixed while gaining precision. At a marked base vertex
of mass \(x\), insert a graph of internal value \(\theta\), keeping
the old adjacencies constant across the block. This adds
\(\theta x^3\) to the polynomial being maximized. We show that
a growing number of marked vertices can all be kept at mass
\(\Theta(1/n)\), even as the internal graphs vary. Their joint
range then exceeds the cost of one deletion. The argument uses a
nested set of choices for \(\theta\), and works even if that set
has gaps at every scale.

There are two obstructions to using this observation for single
densities. First, inserted graphs interfere with the recognition of
the apex in a product of forbidden graphs. We give a recognition
theorem and a way to remove the factors one at a time. Pair coverage
provides a bounded obstruction to a homomorphism, allowing us to
realize each of the relevant finite cone values \emph{exactly} as a
single density (Theorem~\ref{low:thm:exact}). Second, the inserted graphs must
permit the same removal of a factor while offering sufficiently
many different values. We modify a chain of Davis~\cite{Davis}.
A rule using repeated entries in each row handles the products,
and a contraction estimate controls the range of values available
after any prescribed initial sequence of choices.

\subsection{Weights and products}

Write \(abc\) for an unordered edge of a simple 3-graph.
For a probability weighting \(w\) put
\(p_H(w)=\Lambda_H(w)=6\sum_{abc\in H}w_aw_bw_c\).
We call \(H\) a minimal support if deleting any vertex lowers
\(\lambda(H)\). Write \(\mathcal H\) for the class of minimal supports with
\(\lambda(H)>4/9\). Every 3-graph of value above \(4/9\) contains
an induced member of \(\mathcal H\) of the same value.

Fix \(H\in\mathcal H\), an optimal weighting, and \(d=\lambda(H)\).
The weights are positive and the pairs are covered by
Section~\ref{sec:tools}. For every
vertex \(v\), the probability that two draws form an edge of its link
\(L_v=\{ij:vij\in H\}\) equals \(d\). Indeed the partial derivatives
are equal at the optimum and their weighted sum is \(3d\).
Consequently \(w_v\le 1/3\), since edges through \(v\) contribute
\(3w_vd\). The support has at least five vertices, by the value
\(3/8\) of the complete 3-graph on four vertices. No one vertex
meets every edge of \(L_v\), since at weight \(b\le1/3\) its link
contribution is at most \(2b(1-b)\le4/9\).

An edge in a product \(\prod_i H_i\) projects to an edge
in every factor. A homomorphism \(F\to\prod_i H_i\) is
equivalently a list of homomorphisms \(F\to H_i\).
The shadow of a 3-graph consists of the pairs lying in
its edges.

In these sections \(J=\{012,013,023\}\).
For a \(J\)-free 3-graph the three pair neighborhoods of each
edge are disjoint. If \(p\) is its edge probability and \(c\)
the neighborhood mass of a random ordered pair, set to zero
on equal entries, then
\(3p^2\le3\mathbb E c^2\le p\)
by counting the sum of the three neighborhood masses on a
random triple restricted to edges. Hence \(p\le1/3\).

\section{Exact recursive substitutions}\label{low:sec:exacthalf}

For \(5\le q\le8\) write
\[
    c_q=\frac{(q-1)(q-2)}{q^2},\qquad
    \alpha_q=\frac{q-2}{q+1}.
\]
Here \(c_q\) is the density of the balanced complete \(q\)-partite
construction. In the recursive construction we repeat inside
every part. For example, with five parts, the probability of
an edge after \(h\) levels is
\[
 b_h=\frac{12}{25}+\frac{b_{h-1}}{25}
     =\tfrac12(1-25^{-h}),\qquad b_0=0 .
\]
To obtain a single forbidden graph for this limiting value we
need an obstruction of bounded order, independent of how little
the value of the test graph exceeds \(1/2\).
We prove a result which also allows some parts to end the
recursion and carry prescribed single-graph densities.

Let \(Q\) be a 3-graph on \([q]\), and let \(R\subseteq[q]\)
index the recursive parts. For \(j\notin R\) choose a finite
3-graph \(F_j\) with an edge and write \(a_j=\pi(F_j)\).
On the probability simplex \(\Delta_q\) write
\(U_R(t)=\sum_{j\in R}t_j^3\). Define
\begin{equation}\label{low:eq:recurs}
 d=\sup_{\substack{t\in\Delta_q\\ U_R(t)<1}}
 \frac{p_Q(t)+\sum_{j\notin R}a_j t_j^3}{1-U_R(t)} .
\end{equation}

\begin{theorem}\label{low:thm:qsub}
If \(5\le q\le8\) and \(d\ge c_q\), then \(d\in\Pi_3^\ord\).
In particular the complete outer 3-graph is allowed with
every choice of \(R\) and every list of terminal densities.
\end{theorem}

For the complete outer 3-graph, uniform weights give at least
\(c_q\). The following calculation holds for every \(q\ge3\)
with the same formula for \(\alpha_q\). We have
\begin{equation}\label{low:eq:alphacross}
   6e_3(t)+\alpha_q\sum_j t_j^3\le\alpha_q,\qquad
   e_3(t)=\sum_{i<j<k} t_i t_j t_k .
\end{equation}
Indeed take a maximizer of minimum support. On any pair of
coordinates of fixed sum the objective is affine in their product.
The positive coordinates must therefore be equal. With \(k\)
positive coordinates the value is \(1-3/k+(2+\alpha_q)/k^2\).
This is convex in \(1/k\) and equals \(\alpha_q\) at both endpoints
\(k=1,q\). In particular \(d\) is at most the maximum of
\(\alpha_q\) and the terminal densities. Indeed, replace
\(\alpha_q\) by this maximum in the equivalent inequality
\(6e_3(t)\le\alpha_q(1-\sum_j t_j^3)\).
Thus \(d<1\).
When all parts are recursive and \(Q\) is complete, equality at
\(k=q\) gives \(d=\alpha_q\). This proves
Theorem~\ref{low:thm:half} from Theorem~\ref{low:thm:qsub}.

Call a coloring by \([q]\) \emph{legal} if every edge is
monochromatic or rainbow. Call it \emph{admissible for the
substitution} if in addition every rainbow edge projects to an
edge of \(Q\), and for each \(j\notin R\) the subgraph of color
\(j\) receives no homomorphism from \(F_j\).
For a minimal support \(H\) with \(\lambda(H)>d\), no such
coloring can be nonconstant. Otherwise the class masses \(t_i\)
would give
\[
 \lambda(H)\le p_Q(t)+\sum_{j\notin R}a_jt_j^3+
                 U_R(t)\lambda(H)
             \le (1-U_R(t))d+U_R(t)\lambda(H),
\]
a contradiction. We first detect this failure on a bounded set,
then show how to combine all the bounded witnesses into a single
forbidden graph.

\subsection{Samples and forced colors}

Write \(C\) for the tight 5-cycle with edges \(i(i+1)(i+2)\)
modulo five. We use Razborov's bound
\(\pi(C)<.4683\)~\cite[Section 6.3]{Raz}.
Graham~\cite[Theorem~1]{Graham} gives the sharper value
\(2\sqrt3-3\). The earlier bound suffices throughout.
We recall a merging argument from Chen and Liu~\cite[Lemma 5.3]{CL1}.
Starting with singleton classes, merge all classes meeting a copy
of \(C\), and whenever two vertices of an edge lie in one class,
merge in the class of the third. Apply these rules until neither
changes the partition. For the final class masses \(s_D\)
under any probability weights, the contribution of the crossing
edges is at most
\begin{equation}\label{low:eq:crosscycle}
  (1-\textstyle\sum_D s_D^3)\pi(C).
\end{equation}
In fact, crossing edges use three different classes. Their weight
is linear in the weights of any one class, so we may concentrate
each class in turn at one representative without reducing the
crossing contribution. The representatives induce a \(C\)-free
3-graph. Replace each representative by a copy of the same
\(C\)-free graph of value approaching \(\pi(C)\), including all
triples projecting to edges of the representatives.
The result remains \(C\)-free. Consecutive edges of \(C\) share
a pair, so a copy would lie in one class or project to a copy on
the representatives, since every pair of \(C\) is covered.
Using the class weights and optimal weights within the copies
gives~\eqref{low:eq:crosscycle} by~\eqref{eq:hom}.

Let \(\gamma=.0001\). For each \(q\) we use the number \(T_q\)
in the following table. Put \(b_q=(q-2)/(q-1)\).
\[
\begin{array}{c|cccc}
 q&5&6&7&8\\ \hline
 c_q&12/25&5/9&30/49&21/32\\
 T_q&.23&.19&.16&.14
\end{array}
\]
The slack in the next inequalities will allow us to use the
same sample at all positive excesses over \(d\).
For \(D\ge c_q\) we have
\begin{align}
 D t^2+b_q(1-t)^2 &< D-\gamma
               &&(T_q\le t\le .73), \label{low:eq:qmass}\\
 (1+(q-2)(q-3))T_q^2 &< c_q-\gamma,\qquad
 (q-1)T_q<1 . \label{low:eq:qsmall}
\end{align}
For~\eqref{low:eq:qmass} it suffices by monotonicity and convexity
to substitute \(D=c_q\) and the two endpoints. Both inequalities
then follow directly from the table.

\begin{lemma}\label{low:lem:rigid}
Suppose \(S\) has positive probability weights, \(\lambda(S)\le D\),
and minimum ordered link weight at least \(D-\gamma\), where
\(D\ge c_q\). Then the merging partition on \(S\) has one class.
In any nonconstant legal coloring of \(S\) all \(q\) colors occur,
each on mass less than \(T_q\). An extra vertex with ordered link
weight at least \(D-\gamma\) into \(S\) has at most one color
compatible with the coloring and the edges to pairs of \(S\).
\end{lemma}

\begin{proof}
For any nontrivial partition in which every edge is internal
or meets three different classes, each class mass \(t\)
satisfies \(D-\gamma\le1-t^2\) by taking a vertex outside it.
Thus \(t<.73\). If the merging partition were nontrivial,
\eqref{low:eq:crosscycle} would give an edge probability at most
\(.4683+(D-.4683)(.73)^2<D-\gamma\), a contradiction.

For a nonconstant legal coloring, averaging the degrees of
vertices in a class of mass \(t>0\) gives
\[
 D-\gamma\le D t^2+b_q(1-t)^2.
\]
The first term bounds the internal contribution by normalizing
within the class. The second bounds pairs in distinct other
colors. Thus \(t<T_q\) by~\eqref{low:eq:qmass}, and all colors
occur by~\eqref{low:eq:qsmall}. If two colors were possible at the
extra vertex, each link pair into \(S\) would have to use two
different colors avoiding both. Their ordered weight is at most
\((q-2)(q-3)T_q^2\), a contradiction.
\end{proof}

\begin{lemma}\label{low:lem:seed}
For the data in Theorem~\ref{low:thm:qsub} there is a constant \(M\)
with the following property. Every minimal support \(H\) with
\(D=\lambda(H)>d\) contains induced subgraphs \(S\subseteq A\)
with \(|V(A)|\le M\) such that
\begin{enumerate}
\item \(S\) admits weights as in Lemma~\ref{low:lem:rigid}.
All vertices of \(A\) can be reached from \(S\) by repeatedly
adding a vertex completing a pair already reached.
\item No nonconstant coloring of \(A\) is admissible for the
substitution, and \(F_j\to A\) for every \(j\notin R\).
\end{enumerate}
\end{lemma}

\begin{proof}
Fix optimal weights on \(H\). Choose a bounded sample \(S\)
with empirical weights satisfying the following two conditions.
Every vertex of \(S\) has ordered link weight at least \(D-\gamma\)
into \(S\). The set \(U\) of vertices of \(H\) with this same
property has original mass at least \(1-\gamma/4\).

Indeed, take \(N\) independent draws from the optimal weights,
use the distinct outcomes as the vertices of \(S\) and their
frequencies as weights. For a fixed vertex of \(H\), the expected
empirical degree is \((1-1/N)D\), and changing one draw changes
it by at most \(2/N\). The probability of a degree below
\(D-\gamma\) is \(\exp(-\Omega(N))\) uniformly in \(H\), by
bounded differences. The same estimate holds conditional on
any one draw being the tested vertex, since the remaining draws
alone have expected contribution \((N-1)(N-2)D/N^2\).
A union bound over the \(N\) positions and Markov's inequality
for the original mass of the low-degree vertices give both
conditions for some absolute \(N\).

The first condition gives \(S\subseteq U\), and
\(\lambda(S)\le D\) holds because \(S\) is induced in \(H\).
The weights on \(U\), now taken from the original weighting and
normalized, also meet the hypotheses of Lemma~\ref{low:lem:rigid}.
Every vertex of \(H\) has degree at least \(D-\gamma/2\) into
\(U\) in these weights, since at most \(\gamma/2\) of the original
ordered pair mass is lost.

Consider each nonconstant legal coloring of \(S\) in turn.
We will keep boundedly many vertices ruling out an admissible
extension. Each vertex of \(U\setminus S\) has at most one
possible color by Lemma~\ref{low:lem:rigid}. If a vertex has none,
keep it. Otherwise color all of \(U\) with the forced colors.
If this fails admissibility, keep the vertices of one offending
edge or of one offending image of \(F_j\). All vertices kept in
\(U\setminus S\) are forced by pairs of \(S\).

If the coloring of \(U\) is admissible, apply Lemma~\ref{low:lem:rigid}
to \(U\). The remaining vertices have at most one possible color
each. Either one vertex has none, or assigning the forced colors
gives a violation on an edge or on the image of some \(F_j\),
since \(H\) has no admissible nonconstant coloring.
Keep the vertex, edge or image witnessing the failure.
For each of its vertices outside \(U\) and each excluded color,
keep a pair in \(U\) witnessing that exclusion. Every retained
vertex outside \(U\) thus completes a retained pair in \(U\).
This rules out the candidate coloring already on the retained set.

Take the union of these sets with \(S\), over at most \(q^N\)
candidates. For each terminal label \(j\) also keep the image
of one map \(F_j\to H\), available by \(D>d\ge a_j\).
For every vertex of those images outside \(U\), keep one pair
in \(U\) which it completes. For example, with \(f_j=|V(F_j)|\) and
\(f_*=\max(\{3\}\cup\{f_j:j\notin R\})\), we may take
\[
        M=N+q^N(1+2q) f_*+3\sum_{j\notin R} f_j .
\]
Each failed candidate uses at most \(f_*\) vertices of a
violation and at most \(q\) rejecting pairs per such vertex.
The final term includes a completion pair for each terminal
image vertex. Thus the bound on the order of the induced
subgraph \(A\) is independent of \(D-d\), and all additions
are reached from \(S\) by pair completion. A legal coloring constant on \(S\) is therefore
constant on \(A\). The other candidates have all been excluded.
\end{proof}

\subsection{Colorings of products with completed pairs}

For \(S\subseteq A\) from Lemma~\ref{low:lem:seed}, choose in \(H\)
one completion for every pair of \(A\), using pair coverage.
Let \(W\) consist of \(A\) together with these witnesses and their
edges. We call \(A\) the core of \(W\).
In a product of such \(W_i\)'s, the core is \(\prod_i A_i\).
We will require legality only on product edges with at least two
vertices in the core. This convention permits pair witnesses
outside the core, without requiring new witnesses for pairs
involving them.

We first record two facts about cycles. On \(C^m\), any
nonconstant legal coloring gives different colors to any two
tuples differing everywhere. This is the first part of the proof
of Chen and Liu~\cite[Lemma 5.1]{CL1}, which uses no bound on the
number of colors. For completeness, if two such tuples have
the same color, every completion has that color. In each cycle
choose a completion consecutive to the second point, and relabel
so that the resulting consecutive pair is \(0,1\).
The two constant tuples \(0^m,1^m\) now force all tuples in
\(\{2,4\}^m\) to have this color. Pairing \(4^m\) with \(0^m\)
also gives \(\{1,3\}^m\). Every point can be completed from
the two boxes, because the neighborhoods of \(21,23,43\)
in \(C\) together cover \(V(C)\).

The second fact concerns \(e\times C\) for a single edge \(e\).
If entries in different rows and different columns share a
color, the whole grid has that color. Indeed, a completion first
gives a same-color pair in consecutive columns and different
rows. Relabel to have that color at \(0\) in the first row and
\(1\) in the second. We get \(2,4\) in the third row, then
\(3\) in both the first and second rows. Completing the pairs
of \(3\) in one of these rows with \(2,4\) in the third gives
\(0,1,2,4\) in the other row. The third row follows. The elementary grid calculation and
the numerical bounds in this and the next section are also
checked in \texttt{verify\_bounds.py}.

The next lemma replaces the propagation argument for five colors
in~\cite[Lemma 5.2]{CL1}. With more colors, a rainbow 5-cycle in
a column leaves unused colors. Once the column is legal on the
sample, however, any color change forces its link to split into
parts too small to support the required degree.

\begin{lemma}\label{low:lem:qprop}
Consider one factor \(W\) with core \(A\) and sample \(S\),
and write \(Y\) for the product of the other factors, with core
\(Y_0\). Suppose a coloring \(f\) of \(W\times Y\) is legal on
edges with at least two points in the core. If at one
\(y\in V(Y_0)\) the column \(f(\cdot,y)\) is nonconstant and
legal on \(A\), then all columns indexed by \(V(Y_0)\) agree on
\(A\).
\end{lemma}

\begin{proof}
The given column is nonconstant on \(S\) by pair completion.
Write \(A_j\) for its color classes on \(S\), of masses
less than \(T_q\) by Lemma~\ref{low:lem:rigid}. Let \(y'\) be a
point of the core differing from \(y\) in every coordinate and
take \(y''\) with \(yy'y''\in Y\).
Suppose \(x\in A_i\) has color \(j\ne i\) at \(y'\).
In the link of \(x\) on \(S\), every neighbor \(v\) of \(A_j\)
must have color \(j\) at \(y''\), by putting \(x\) at \(y'\)
and its partner in \(A_j\) at \(y\). Conversely every neighbor
of such a \(v\) must be in \(A_j\), by the same product edges.

In this link, \(A_i\) can meet only itself, and \(A_j\) is
independent, by legality of the column at \(y\).
The neighborhood of \(A_j\), of mass \(h\), thus lies in the
remaining \(q-2\) classes. Outside that neighborhood and
\(A_i\cup A_j\), the link is \((q-2)\)-partite.
Consequently the degree of \(x\) into \(S\) is at most
\[
 T_q^2+2T_qh+
       \frac{q-3}{q-2}\big((q-2)T_q-h\big)^2
 \le \big(1+(q-2)(q-3)\big)T_q^2 .
\]
The last inequality uses the endpoints of
\(0\le h\le(q-2)T_q\). This contradicts~\eqref{low:eq:qsmall}.
It follows that the two columns agree on \(S\). The argument
just used needs legality of the starting column only on \(S\),
so we can repeat it from \(y'\). All core columns agree there,
since any two core tuples have a common neighbor differing from
each in every coordinate. Pair coverage in each \(W_i\) on
pairs of its core provides a completion, possibly outside the
core, for every such pair of tuples.

For \(x\in V(A)\setminus V(S)\), suppose its color at \(y\) is
\(j\). Take \(u\in A_j\) and a witness \(w\) with \(xuw\in W\).
The entries \((x,y),(u,y')\) force \((w,y'')\) to have color \(j\).
Now \((u,y),(w,y'')\) force the same color at \((x,y')\).
Both edges use two core points. Connectivity again proves the
claim.
\end{proof}

\begin{proposition}\label{low:prop:qrigid}
Suppose a coloring by \([q]\) on \(\prod_{i=1}^m W_i\) is legal
on all edges with at least two points in the core. Its restriction
to the core is constant or depends on just one coordinate through
a nonconstant legal coloring of that \(A_i\).
\end{proposition}

\begin{proof}
We induct on \(m\), the case \(m=1\) being immediate.
First suppose every box \(\prod_i C_i\), with \(C_i\) a copy of
\(C\) in \(S_i\), is monochromatic. Enlarge from cycles to \(A_i\)
one coordinate at a time. With the other factors fixed, their
product \(X\) has no isolated vertices. If every cycle in \(S_i\)
times \(X\) is monochromatic, this remains true for each
nonsingleton class of the merging process. Colors agree on
intersections, and to complete two points in a class to a third
one can use an edge through any prescribed vertex of \(X\).
Lemma~\ref{low:lem:rigid} gives the conclusion for \(S_i\times X\).
The pair completions in Lemma~\ref{low:lem:seed} then give it for
\(A_i\times X\). This proves constancy on the core.

Otherwise fix a nonmonochromatic box. Put
\(Y=\prod_{i>1} W_i,\ Y_0=\prod_{i>1} A_i\) and
\(B=\prod_{i>1} C_i\). Regard \(C_1\) as the row index and
\(B\) as the set of columns. We distinguish two cases.

Suppose first that a column in this box uses five different
colors. Take a copy of \(C\) in \(B\) through that column,
by synchronizing isomorphisms to the cycles \(C_i\).
Restrict to \(A_1\times C\), retaining the pair witnesses in
\(W_1\times C\). On \(C_1\times C\), each row has a repeated
color. Indeed a row with five different colors and the given
column could share only their intersection color by the first
cycle fact, requiring at least nine colors in total.
The five repeated colors chosen from these rows are distinct.
A collision between two such rows would force a monochromatic
\(e\times C\) by the second cycle fact, using a completion of
the two row indices, contrary to the given rainbow column.
A collision with a row outside \(C_1\) likewise forces both
rows constant.

In particular every row of \(A_1\times C\) has a repeated color.
A row with five different colors would have to avoid all five
repeated colors of the first rows. Choose one repeated color per
row. These choices are legal on \(A_1\), since equal choices in
two rows of an edge force the whole edge times \(C\) to be
monochromatic. They are nonconstant on \(C_1\), hence use all
\(q\) colors by Lemma~\ref{low:lem:rigid}. Every row is therefore
constant. Indeed a color other than its choice is the repeated
choice of some other row, again forcing both rows constant.
Lemma~\ref{low:lem:qprop} now proves the assertion.

Suppose next that all columns of the box have a repeated color.
In fact every column in \(C_1\times Y_0\) has one. Given
\(y\in V(Y_0)\), choose four columns of \(B\) differing everywhere
from \(y\) and from each other. In each coordinate, at least four
cycle vertices remain after excluding the entry of \(y\).
Their four repeated colors are distinct by the first cycle fact.
If the column at \(y\) were rainbow, it would avoid all four by
the second cycle fact, using pair completions in \(Y\).
This again requires at least nine colors.

For \(y\in V(Y_0)\) select a repeated color \(g(y)\) in the column
on \(C_1\). For \(y\) outside the core choose any color occurring
in that column. This gives a legal coloring of \(Y\) on edges
with at least two core points. Indeed, any two equal choices on
such an edge involve at least one repeated choice, so the
corresponding edge times \(C_1\) is monochromatic.
The four distinct choices above show that \(g\) is nonconstant
on \(Y_0\). Induction makes it a function of one coordinate,
say \(i>1\), through a nonconstant legal coloring of \(A_i\)
using all \(q\) colors.

For any \(y\in V(Y_0)\), each color different from \(g(y)\)
is \(g(y')\) for a core tuple \(y'\) differing everywhere from
\(y\). Choose that color in coordinate \(i\) and change every
other entry arbitrarily. If this color occurred at \(y\) on
\(C_1\), the repeated choice at \(y'\) would force the two
columns to be identical constants, a contradiction.
Thus \(f=g\) on \(C_1\times Y_0\).
Applying Lemma~\ref{low:lem:qprop} to coordinate \(i\) finishes the
induction.
\end{proof}

\subsection{A single obstruction at every depth}

\begin{proof}[Proof of Theorem~\ref{low:thm:qsub}]
Take one representative of every isomorphism type of
\((S,A,W)\) obtained above from graphs of value greater than
\(d\), passing first to a minimal support. The orders are bounded
by \(M+\binom M2\), so the product \(F_*\) of the \(W_i\)'s is
finite and has an edge. There is at least one such type because \(d<1\) and the
values of complete 3-graphs tend to one. Projection shows
that every graph of value
greater than \(d\) receives \(F_*\), giving \(\pi(F_*)\le d\)
by~\eqref{eq:hom}.

Consider finite constructions of depth \(h\), starting with
singletons at depth zero. At a new level put constructions of
depth \(h-1\) in recursive parts and arbitrary graphs receiving
no map from \(F_j\) in terminal parts \(j\). Include all triples
projecting to \(Q\). For fixed part masses \(t\) with \(U_R(t)<1\)
and fixed terminal graphs of values \(a'_j\), the resulting values
are at least those given by iterating from zero the affine map
\[
       v\longmapsto p_Q(t)+\sum_{j\notin R}a'_j t_j^3+U_R(t)v .
\]
Taking \(h\) to infinity, then \(a'_j\) to \(a_j\) using
\eqref{eq:hom}, and finally the supremum in~\eqref{low:eq:recurs}
gives values arbitrarily close to \(d\) from below.

Suppose \(F_*\) maps to a construction of positive depth.
The top partition induces a legal coloring.
If nonconstant on the core, it is determined there by a legal
coloring of one \(A_i\) by Proposition~\ref{low:prop:qrigid}.
Every rainbow edge of \(A_i\) must project to \(Q\), by pairing
it with an edge of each other core. Moreover, a map from \(F_j\)
to a terminal color \(j\) in \(A_i\) could be combined with the
maps \(F_j\to A_\ell\) in the other factors, sending \(F_j\)
into that terminal part. Thus this coloring of \(A_i\) would be
admissible for the substitution, contradicting Lemma~\ref{low:lem:seed}.

The core therefore has constant color. Every vertex of each
\(W_i\) completes a pair of \(A_i\), since the core has no isolated
vertices. Thus every product vertex completes a pair of core
points, making the whole coloring constant. The constant color
cannot be terminal since \(F_j\to\prod_i A_i\) for every terminal
label \(j\). We may descend to a recursive part. Repeating
eventually puts an edge on a single vertex, a contradiction.
Equation~\eqref{eq:hom} now gives \(\pi(F_*)\ge d\).
\end{proof}

When there is no recursion, Theorem~\ref{low:thm:qsub}
also preserves finite attainment for finite optimal inputs.
Indeed replace each terminal graph by its admissible optimal
pattern, and use the same triples across distinct parts.
The value in~\eqref{low:eq:recurs} is now a maximum on a
compact simplex. A map from \(F_*\) to this pattern would
lift to a map to a finite construction of depth one, by
assigning a distinct clone to every vertex mapped to an
inner color. The terminal graphs on the clones exclude
\(F_j\) by projection. This contradicts the preceding proof.
Simple optimal inputs give a simple output. A supported
repetition in a terminal part of positive mass also persists.

\section{A transfer below one half}\label{low:sec:halflink}

The interval at \(4/9\) has a consequence at a second accumulation
point. We use a transformation that acts on individual densities.
For \(3/8\le x<1/2\) we have
\[
 T(x)=\max_{0\le r\le1}
 \left(xr^3+\tfrac38(1-r)(1+r)^2\right).
\]

The derivative of the objective is
\(\tfrac38((1-r)^2-4(1-2x)r^2)\).
Thus the maximum is at \(r=u(x)/(u(x)+2)\) and
\begin{equation}\label{low:eq:translation}
 T(x)=\tfrac12-\frac{1}{2(u(x)+2)^2},\qquad
 u(T(x))=u(x)+2 .
\end{equation}

\begin{proof}[Derivation of the left interval of Theorem~\ref{low:thm:main}]
Assume the right interval at \(4/9\), proved below, and
Theorem~\ref{low:thm:linktransfer}.
Taking limits from within \((4/9,1/2)\), and using
\(4/9\in\Pi_3^\ord\) at the left endpoint, gives the same transformation
on \(\overline{\Pi_3^\ord}\cap[4/9,1/2)\).
The complete five-part case of Theorem~\ref{low:thm:qsub}
with no recursion and five equal inputs \(x\in\Pi_3^\ord\),
\(x<1/2\), gives
\[
              B(x)=\frac{12}{25}+\frac{x}{25}\in\Pi_3^\ord .
\] Indeed the objective is
\(1-3\sum_i t_i^2+(2+x)\sum_i t_i^3\). At a maximizer of minimum
support its positive coordinates are equal, since on a fixed-sum
pair the objective is affine in their product. For \(k\) positive
coordinates the value is \(1-3/k+(2+x)/k^2\), a convex function
of \(1/k\), largest at \(k=5\) among \(1\le k\le5\).
Taking limits gives \(B(x)\in\overline{\Pi_3^\ord}\) for every
\(x\in\overline{\Pi_3^\ord}\) below \(1/2\). Since
\(1-2B(x)=(1-2x)/25\), we have \(u(B(x))=5u(x)\).
The assumed right interval gives a nondegenerate interval
starting at \(3\) in the \(u\)-coordinate. Repeated multiplication by five
gives an interval of length at least two. Its translates by the
nonnegative even integers cover a ray by~\eqref{low:eq:translation}.
Inverting \(u\) and taking the limit gives the claimed left interval.
\end{proof}

\subsection{Two colors in the links}

Fix a finite 3-graph \(F\) with \(\pi(F)=x\in[3/8,1/2)\) and set
\(d=T(x)\ge15/32\).
Consider 3-graphs with a partition \(R,W\) and a two-coloring of
the entire vertex set such that \(F\nrightarrow G[R]\) and every
link at a vertex of \(W\) has only edges between the two colors.
There are no edges inside \(W\), since the three pairs of such an
edge would all have to cross. Give vertices of \(R\) their original
weights and those of \(W\) half their original weights. If \(r\)
is the mass of \(R\), the new total mass is \(b=(1+r)/2\).
Each link at \(W\) has ordered edge weight at most \(b^2/2\)
with these new weights. Multiplying by three and summing over
\(W\) with the original weights counts triples meeting \(W\)
with exactly their original contributions, even when two vertices
belong to \(W\). Thus the value is at most
\(x r^3+3(1-r)b^2/2\).

Conversely take \(r\) maximizing the objective and put all of
\(W\) in one color. Split \(R\) into colors of masses
\((3r-1)/4,(1+r)/4\), the former sharing the color of \(W\).
These are nonnegative since \(r\ge1/2\).
Use an \(F\)-homomorphism-free graph of value approaching \(x\)
on \(R\), duplicating its vertices in the two colors in the same
proportions. Such graphs exist by~\eqref{eq:hom}.
Spread \(W\) uniformly over a growing number of vertices and add
all permitted triples meeting it. At each vertex of \(W\) the
two color masses in the modified weights are equal up to the
loss of that vertex itself. This proves that the supremum is \(d\).

The difficulty in a product is that a proper two-coloring of a
product of graphs need not be induced by a single coordinate.
Our proof will extract a set of vertices in a factor whose links
are bipartite on large components. The two sides align on most
of the ground set but need not agree everywhere. We first show
why this suffices.

\subsection{Large components and odd walks}

Take a weighted finite 3-graph \(H\) with positive weights \(p_v\)
summing to one, and ordered link weights greater than \(15/32\)
at all vertices. Here and below the weight of a graph is the
sum of \(p_i p_j\) over both orders of its edges. From each link
remove vertices of current weighted degree less than
\(\delta=1/20000\) one at a time until there are none.
Denote the remaining graph at \(v\) by \(G_v\).
Its weight exceeds \(.46865\), since the loss is less than
\(2\delta\) if any vertex is removed. Every pair of vertices
joined by a walk of prescribed parity in \(G_v\) can be joined
with that parity in at most \(6/\delta\) steps.
Indeed, take the bipartite double cover with the same vertex
weights on both sheets and use a shortest path. The open
neighborhoods of vertices three steps apart or more on this
path are disjoint, each of mass at least \(\delta\), and the
total mass is two.

\begin{lemma}\label{low:lem:twoblocks}
At each vertex \(z\) we can choose one or two disjoint sets
\(D_1,\ldots,D_k\) of vertices, each contained in a class of
even-walk reachability in \(G_z\), with the following properties.
If \(k=1\), every \(G_v\) has an odd walk with both ends in \(D_1\).
If \(k=2\), each set has mass greater than \(.24\) and their
union has mass greater than \(.87\).
Whenever \(G_v\) has no odd walk with both ends in the same \(D_j\),
it has a bipartite component of mass greater than \(.966\).
Its two sides can be named so that all vertices of \(D_j\) in
that component lie on side \(j\), for \(j=1,2\).
\end{lemma}

\begin{proof}
Let \(m\) be the largest component mass of \(G_z\).
Since the sum of squared masses is at most \(m\), we have
\(m>.46865\). If this component is bipartite, then
\[
 .46865<m^2/2+(1-m)^2 ,
\]
whence \(m>.966\), by convexity on \([.46865,.966]\).
Take its two sides. Each has mass greater than \(.37\),
since otherwise the weight is at most
\(2\cdot.37\cdot.63+.034^2<.46865\).

Suppose the largest component is nonbipartite. If \(m\ge.626\)
take this component alone as \(D_1\).
In any graph with no odd walk returning to \(D_1\), each component
meeting \(D_1\) is bipartite with all its vertices from \(D_1\)
on one side. Orient these sides alike and let \(h\) be the total
mass in components disjoint from \(D_1\), counting omitted vertices
as isolated. The edge weight is at most
\(2m(1-h-m)+h^2\le 2m(1-m)<.46865\).
This proves the one-set assertion.

For \(m<.626\) take the two largest components. The second exists
and is nonbipartite. Indeed, if it were bipartite, the sum of
edge weights off the largest component would be at most
\((1-m)^2/2\). If the second mass is at most \((1-m)/2\), use
that bound on every remaining mass. Otherwise use half the
square of the second mass plus the square of the residue.
But \(m^2+(1-m)^2/2<.46865\) on this range.
The two largest masses sum to more than \(.87\), for otherwise
the component masses, with zero padding, are weakly majorized by
\((.626,.244,.130,0,\ldots)\), whose sum of squares is
\(.468312\). Hence the smaller mass exceeds \(.244\).
Nonbipartite connected graphs have even walks between every pair.

Finally consider the two-set case and a link \(G_v\) with no
odd return. Every component meeting \(D_1\cup D_2\) is bipartite.
All other components have total mass less than \(.13\).
The largest component has mass greater than \(.46865\), so is
bipartite and again has mass greater than \(.966\).
Both sets meet it. Their intersections lie on separate sides,
since their combined mass there exceeds \(.836\) and each
side has mass less than \(.63\).
\end{proof}

\subsection{The cost of incompatible sides}

\begin{lemma}\label{low:lem:oddreturn}
If \(p_H(p)>d\), then for each \(z\) as in
Lemma~\ref{low:lem:twoblocks} the vertices \(v\) for which \(G_v\)
has an odd walk returning to one \(D_j\) induce a graph
receiving a homomorphism from \(F\).
\end{lemma}

\begin{proof}
Call the set of these vertices \(R\) and its complement \(W\),
of masses \(r,s\), respectively. Suppose \(F\nrightarrow H[R]\).
Then the contribution inside \(R\) is at most \(xr^3\), so
\(s>0\) and there are two sets \(D_1,D_2\).
For \(v\in W\) keep just the bipartite component from
Lemma~\ref{low:lem:twoblocks} in the link at \(v\), writing \(K_v\)
for this graph and \(t_v<.034\) for the missing mass, including
\(v\) itself. The discarded ordered link weight is at most
\[
 e_v=t_v^2+2\delta t_v .
\]
Indeed all vertices removed in the degree pruning are among
the missing vertices, and all other discarded edges have both
ends outside the component.

Use weights \(q_i=p_i\) on \(R\), \(q_i=p_i/2\) on \(W\),
of total mass \(b=(1+r)/2\). Define
\[
 L_v=\frac{b^2}{2}-\sum_{ij\in K_v}^{\rm ord}q_iq_j,\qquad
 L=\sum_{v\in W}p_v(L_v+e_v/2) .
\]
The graph \(K_v\) is bipartite on mass at most \(b-t_v/2\)
in these weights. In particular,
\[
 L_v\ge bt_v/2-t_v^2/8\ge .245t_v,\qquad
 e_v\le\tfrac17 L_v .
\]
Write \(Z\) for the ordered weight, in the original weights, of
triples \(uvw\) in \(W\) for which all three link edges survive
in \(K_u,K_v,K_w\). Writing \(P=p_H(p)\), we claim
\begin{equation}\label{low:eq:loss}
 P\le xr^3+\tfrac38 s(1+r)^2-\tfrac94 L+\tfrac14 Z .
\end{equation}
Indeed, summing the original links in the \(q\)-weights against
\(3p_v\) over \(W\) counts the full weight of edges with one or
two vertices in \(W\), and three quarters of the weight of edges
inside \(W\). By a union bound the latter edges outside \(Z\)
have ordered weight at most \(3\sum_{v\in W}p_v e_v\), so their
missing quarter costs at most \((3/4)\sum_{v\in W}p_v e_v\).
Replacing the original links by \(K_v\) costs at most
\(3\sum_{v\in W}p_v e_v\) more. Now \(e_v\le L_v/7\) gives
\(3L_v-15e_v/4\ge(9/4)(L_v+e_v/2)\), proving~\eqref{low:eq:loss}.

To bound \(Z\) more precisely, for \(u,v\in W\) with \(v\) in
the component \(K_u\), write \(c_u(v)\in\{1,2\}\) for its side
in that component. Call a pair conflicting if both sides
\(c_u(v),c_v(u)\) are defined and differ. Let \(D\) be the
ordered weight of conflicting pairs in the original weights.
Each triple counted by \(Z\) contains such a pair. Otherwise its
three pairs could be colored consistently with the two sides,
with different colors on the two pairs at each vertex.
Write \(h\) for the mass of \(W\setminus(D_1\cup D_2)\).
We have
\begin{equation}\label{low:eq:conflict}
 Z\le3sD,\qquad L\ge\tfrac12(r-.13+h)D .
\end{equation}
For the second bound extend the sides in each \(K_u\) to a
partition of all vertices using side \(j\) on \(D_j\).
The weight of missing crossing pairs in the \(q\)-weights is at
most \(L_u\). For a conflicting unordered pair \(uv\) and each
\(w\in R\cap(D_1\cup D_2)\), exactly one of the pairs
\(vw\) at \(u\) and \(uw\) at \(v\) crosses its extended partition.
If \(uvw\notin H\), that crossing pair is missing and contributes
\(p_up_vp_w\) to the lower bound on \(L\), using both orders,
the halved weight at the vertex of \(W\) and the outer weight.
If \(uvw\in H\), the noncrossing pair is discarded and its two
orders instead contribute \(p_up_vp_w\) via the term \(e_u/2\)
or \(e_v/2\). No charge is used twice, since \(w\) is the unique
vertex of the triple in \(R\).
Since the mass of \(R\cap(D_1\cup D_2)\) is at least
\(r-.13+h\), summing over unordered conflicting
pairs proves~\eqref{low:eq:conflict}.

A further bound uses the alignment of the two sides.
A triple counted by \(Z\) has at least one vertex outside
\(D_1\cup D_2\), since otherwise three pairs would all have to
cross this bipartition. If just one vertex is outside, the other
two must be in different sets. Consequently
\begin{equation}\label{low:eq:outside}
 Z\le\tfrac32 h(s-h)^2+3h^2(s-h)+h^3\le\tfrac32 hs^2 .
\end{equation}
This estimate matters when the range of \(x\) is extended down
to \(3/8\), where the maximizing mass \(r\) can be as small
as \(1/2\).

Write \(\phi(x,r)=xr^3+\tfrac38(1-r)(1+r)^2\).
By~\eqref{low:eq:loss} and~\eqref{low:eq:conflict} we have
\[
 P-\phi(x,r)
 \le \left(\frac14-\frac{3(r-.13+h)}{8s}\right)Z .
\]
If \(r-.13+h<0\) this still follows from \(L\ge0\).
There is nothing to prove if the coefficient is nonpositive,
as \(\phi(x,r)\le d\). Otherwise \(r<1/2\), and with
\(a=1/2-r\), \eqref{low:eq:outside} gives
\begin{align*}
 P-\phi(x,r)
 &\le \frac9{16}s h\left(\frac53 a-\frac{11}{300}-h\right)\\
 &\le \frac9{16}h\left(\frac85 a-h\right)
 \le \frac9{25}a^2 .
\end{align*}
For the middle inequality use \(s\le1\), positivity of the
parenthesis and \(a/15\le1/30<11/300\). The last one follows
by completing the square in \(h\). On the other hand,
\[
 d-\phi(x,r)\ge\phi(x,1/2)-\phi(x,r)
 =\tfrac38 a^2+(x-3/8)(1/8-r^3)\ge \tfrac38 a^2.
\]
This contradicts \(P>d\) and proves the lemma.
\end{proof}

\subsection{A bounded witness for odd walks}

\begin{proof}[Proof of Theorem~\ref{low:thm:linktransfer}]
For each finite 3-graph of value greater than \(d\), pass to
a minimal optimal support \(H\) with its optimal weighting.
All links have ordered weight \(\lambda(H)>d\).
Take an initial homomorphism \(F\to H\), which exists since
\(\lambda(H)>x\). For each \(z\) in its image, take the sets
of Lemma~\ref{low:lem:twoblocks}. Lemma~\ref{low:lem:oddreturn} supplies
a further homomorphism from \(F\) into \(H\) for this choice of \(z\).
For each vertex \(v\) of the further image retain an odd walk
in \(G_v\) with both ends in one \(D_j\), and an even walk in
\(G_z\) between the same ends.
All walks have length at most \(6/\delta\).
Keep the two kinds of homomorphism images and the triples
giving all these walks, including the link roots. This is a
subgraph of order bounded solely in terms of \(|V(F)|\).
For example, if \(f=|V(F)|\), a bound is
\(f+f^2(3+12/\delta)\).

Take one representative of each resulting isomorphism type,
with its data, and let \(F'\) be their product.
There are finitely many types, and each factor has an edge.
Every graph of value greater than \(d\) receives \(F'\) by
projection, so \(\pi(F')\le d\).

Suppose \(F'\) maps to one of the two-colored graphs \(G\)
defined above. Pull back its partition and colors.
Take the product of the initial maps, with domain \(F\).
Some image point \(z=(z_i)\) must be in the pullback of \(W\).
Now take the product of the further maps chosen for these \(z_i\),
again with domain \(F\). Some image point \(v=(v_i)\) must
also be in the pullback of \(W\). In each coordinate we have
an odd walk in the link of \(v_i\) and an even walk in the
link of \(z_i\) between the same two ends.
Pad walks of each parity to a common length by traversing an edge
back and forth, separately for the two parities. A length-zero
even walk, if present, can equivalently be replaced when choosing
the data by a two-step walk at its vertex in \(G_z\).
The synchronized walks in the product have common ends.
The odd one forces different colors there, the even one equal
colors. This contradiction gives \(F'\nrightarrow G\).
The supremum \(d\) of the values of the two-colored graphs
now gives \(\pi(F')\ge d\) by the homomorphism formula.
\end{proof}

\begin{corollary}\label{low:reptransfer}
If \(x\in\Pi_{3,\rm att}^{\ord}\cap[3/8,1/2)\), then
\(T(x)\in\Pi_{3,\rm rep}^{\ord}\).
\end{corollary}
\begin{proof}
In the lower construction for \(T(x)\) replace the graph
on \(R\) by an admissible finite optimal pattern for \(F\).
Use two copies of each color in the proportions of the
two sides, and collapse \(W\) to one new color. In the
resulting pattern allow exactly the tuples inside \(R\)
given by projection, and all tuples meeting \(W\) for
which the other two entries at each \(W\)-position
belong to opposite sides. A map from \(F'\) into this
pattern would lift to a map into a finite two-colored
graph as above, by taking separate clones. Thus the
pattern is admissible. With \(r=u(x)/(u(x)+2)\), the
modified masses of the two sides are exactly equal.
The calculation in the lower construction now gives
\(T(x)\) without a limit. Since \(r<1\), the color of
\(W\) can occur twice with positive weight in a tuple
whose third entry is on the opposite side.
\end{proof}

\section{Two large link components}\label{low:sec:roots}

We turn to the right interval at \(4/9\). First we locate
the apex of a cone in a product. Take \(H\in\mathcal H\), write
\(d=\lambda(H)\), and let \(w\) be an optimal weighting.

The shadow of \(H-v\) is connected for
every \(v\). If the shadow is disconnected, partition \(V(H)\setminus\{v\}\) into
two nonempty unions \(A_1,A_2\) of components. Every pair across
this partition has \(v\) as its unique completion by pair coverage.

Write \(b=w_v\), \(s=1-b\), and let \(m_i\) be the mass of \(A_i\).
With the original weights, let \(P_i\) be the probability that
three draws form an edge inside \(A_i\). Let \(U_i\) be the
probability that two draws both lie in \(A_i\) and fail to form
an edge of \(L_v\), including repeated draws. The probability of
an ordered pair in \(L_v\) with first vertex in \(A_i\) is
\(m_i s-U_i\), since all cross pairs lie in \(L_v\).
Summing the link probabilities over \(A_i\) with the vertex weights
therefore gives
\[
 m_i d=P_i+2b(m_i s-U_i).
\]
In particular \(P_i-2bU_i=m_i(d-2bs)>0\), since
\(2b(1-b)\le4/9<d\) for \(b\le1/3\).

Keep \(b\) fixed and multiply the weights on \(A_1,A_2\) by
\(u_1=1+t/m_1\) and \(u_2=1-t/m_2\), respectively. For small
\(t\) of either sign this gives a probability weighting with
edge probability
\[
 \sum_{i=1}^2 P_i u_i^3+
  3b\left(s^2-\sum_{i=1}^2 U_i u_i^2\right).
\]
Its second derivative at zero is
\(6\sum_{i=1}^2(P_i-bU_i)/m_i^2>0\), contrary to optimality.

In \(J\) distinguish \(0\) as the root. A vertex \(v\) is
called a large root if a component of \(L_v\) has mass greater than
\(2/5\) and contains a triangle. The mass threshold concerns the
whole component of the triangle.

\begin{lemma}\label{low:lem:roots}
Every \(H\in\mathcal H\) has two distinct large roots.
\end{lemma}

\begin{proof}
Suppose that all large roots belong to \(\{a\}\), and put \(b=w_a\),
\(s=1-b\). At \(v\ne a\), every component containing a triangle has
mass less than \(1/10\). Indeed, if one has mass \(u\in[1/10,2/5]\),
the link probability is at most
\[
 u^2+(1-u)\max\{(1-u)/2,\,2/5\}<4/9.
\]
Here each other component of mass \(z\) contributes at most \(z^2/2\)
if triangle-free, by the weighted Mantel bound, and at most \(2z/5\)
otherwise. The strict inequality follows by convexity for each of
the two quadratic bounds.

In fact the sum \(u_*\) of the masses of all components containing a
triangle at \(v\ne a\) is less than \(1/15\). The preceding estimate
gives \(d\le u_*/10+(1-u_*)^2/2\), and the right side is below \(4/9\)
on \([1/15,1]\).

Write \(Q=H-a\) and let \(q\) be its edge probability with the weights
outside \(a\) divided by \(s\). We claim \(q<17/50\).
For a pair \(ij\) in \(Q\) let \(c_{ij}\) be the normalized mass of
its neighborhood, taking \(c_{ii}=0\). On an edge \(ijk\) the three
neighborhoods either are disjoint or give a copy of \(J\) containing
the edge. In the latter case take its root, say \(i\).
The neighborhoods of \(ij,ik\) are in the triangle component of
\(L_i\) containing \(j,k\). Their normalized masses are each at most
\(1/(15s)\), and \(c_{jk}\le1\). An exceptional edge of the latter
kind has probability at most \(3/(15s)^2\) on three draws, by choosing
the position of the root and bounding the probability of both other
draws in the union of its triangle components. Therefore
\[
 3q^2\le3\EE c_{ij}^2
 =\EE\big[\one_{ijk\in Q}(c_{ij}+c_{ik}+c_{jk})\big]
 \le q+\frac{6}{(15s)^3}\le q+\frac{6}{1000},
\]
which gives the claim. Now \(s^3q=(1-3b)d\). If \(0\le b\le1/10\),
then \((1-3b)/(1-b)^3\ge 700/729\), a contradiction. Hence \(b>1/10\).

Let \(G=L_a\) and let \(g\) be its edge probability on the normalized
weights. Each triple of \(Q\) contains at most one pair of \(G\).
Two such pairs with common end \(v\) would put \(a\) in a triangle
component of \(L_v\). We use a four-position count as in
Chen and Liu~\cite[Lemma 3.2]{CL1}, allowing exceptional copies of \(J\).
On four independent draws, record the graph and 3-graph induced on
the positions by \(G,Q\), respectively. If there are \(0,1,2\) triples
then there are at most \(6,4,3\) pairs, respectively. With three or
four triples there are at most three pairs, since with three triples
all three pairs through their common vertex are excluded by the
triangle component bound. More precisely, in the link of the common
vertex the three other positions form a triangle, so no pair from the
common vertex to them belongs to \(G\). These positions are distinct
as vertices since \(J\) is pair-covered. Thus twice the number of
pairs plus three times the number of triples is at most \(12\) except
on an event of probability at most \(4/(15s)^3\), on which \(18\)
suffices. Taking expectations gives
\(g+q\le1+2/(15s)^3\).

Finally
\[
 d=3bs^2 g+s^3 q
 \le 3bs^2+s^2(4s-3)q+\frac{6b}{15^3s}.
\]
For \(s\ge3/4\) this is at most
\[
 \max_{0\le z\le1}\big((3-3q_0)z^2-(3-4q_0)z^3\big)+3/15^3<4/9
\]
with \(q_0=17/50\).
For \(7/10\le s<3/4\) the bound is at most
\(441/1000+3/15^3<4/9\). In the remaining range, the probability of
the exceptional event is also at most \(4q/(15s)\). For each root
position require a specified triple through it to be an edge and
the remaining draw to be in its triangle components. Hence
\(g+q\le1+2q/(15s)\) and
\[
 d\le 3bs^2+s^2 q\big(4s-3+2b/(5s)\big)\le 3bs^2\le4/9,
\]
as \(b/s\le1/2\). This proves the lemma.
\end{proof}

Call a set closed if it contains every completion of each of its
pairs. A proper nonempty closed set of mass \(m\) has
\begin{equation}\label{low:eq:closed}
 d\le m^2d+(1-m)^2,\qquad m\le(1-d)/(1+d)<5/13.
\end{equation}
To see this, average the link probabilities at its vertices with the
conditional weights there. The internal contribution is at most \(m^2d\)
by optimality, and no link pair has just one end in the set.

For sets \(U,W\), let \(N(U,W)\) consist of the completions of pairs
with one end in \(U\) and the other in \(W\).
Take a large root \(v\) and a triangle \(K\) in the component in its
definition. The closure of \(K\) contains \(v\), then the whole
component, so is all of \(H\) by~\eqref{low:eq:closed}. We will also
need to propagate the triangle and its root separately.

\begin{lemma}\label{low:lem:two}
Starting with \(D=K\), \(R=\{v\}\), iterate the simultaneous updates
\[
 R\gets N(D,D),\qquad D\gets N(D,R).
\]
The sets grow to a fixed pair, and the final \(R\) contains an edge.
\end{lemma}

\begin{proof}
The initial sets are contained in their respective successors, so
monotonicity proves the first assertion. At the fixed pair \(D\)
contains the entire chosen link component. If \(D,R\) meet, they
coincide. Indeed, take \(u\) in the intersection and complete a pair
from \(u\) to a second member of \(D\). Its completion belongs to
both sets, so the second member belongs to \(R\). For a second member
of \(R\) the completion belongs to \(D\), whence the member belongs
to \(D\). Thus \(D=R\) is closed and is the whole vertex set.

Otherwise write \(\ell,r,n\) for the masses of \(D,R\) and the
remaining set. Then \(n<3/5\). By the two closure rules, every link pair at a vertex of \(D\)
that touches \(D\cup R\) goes between \(D\) and \(R\).
All other pairs have both ends in the remaining set.
Consequently
\[
 4/9<d\le2\ell r+n^2\le (1-n)^2/2+n^2,
\]
forcing \(n<1/10\). If \(R\) contains no edge, the link bound there
is \(d\le\ell^2+2rn+n^2\). Combining it with twice the preceding
bound yields
\[
 3d\le\ell^2+4\ell r+2rn+3n^2
 \le\tfrac43(1-n)^2+2(1-n)n+3n^2\le4/3,
\]
a contradiction.
\end{proof}

\section{Products and marked cones}\label{low:sec:marked}

Call a finite 3-graph \(T\) admissible
for the following argument if it and every nonempty induced
subgraph satisfy the condition
\begin{equation}\label{low:eq:adm}
 \lambda(T)\le4/9,\qquad
 X\times H\longrightarrow T\quad\Longrightarrow\quad X\longrightarrow T
 \quad(H\in\mathcal H,\ X\text{ any finite 3-graph}).
\end{equation}
Here arrows denote homomorphisms. There is no restriction on the
order of \(X\).

Let \(Q\) be a 3-graph with a set \(M\) of marked vertices.
We impose the following conditions.
\begin{enumerate}
\item Every pair belongs to at most two edges. Each edge meeting
\(M\) has just one marked vertex and all three of its pairs have
codegree one.
\item Every \(s\)-set with \(2\le s\le12\) spans at most \(s-2\)
edges.
\item If an \(s\)-set with \(s\le9\) contains a mark and spans an
edge disjoint from \(M\), it spans at most \(s-3\) edges.
\end{enumerate}
An unmarked vertex is called ordinary. Replace each \(i\in M\)
by a nonempty admissible 3-graph \(T_i\) and each ordinary vertex by
one point. We call these blocks, with labels in \(V(Q)\). Keep all
internal edges and all triples projecting to edges of \(Q\). Add a
vertex \(o\), the apex, joined to every pair in different blocks.
Denote the graph by \(C\), and its subgraph off the apex by the base.
In particular two points of one marked block are never joined to the
apex as a pair. A copy of \(J\) in the base is inside one marked
block. Indeed, an internal edge propagates to the other edges along
shared pairs, and \(J\) cannot project to \(Q\) by condition 2.

\begin{lemma}\label{low:lem:apex}
Suppose there is a homomorphism from \(\prod_{i=1}^m H_i\) to \(C\),
where every \(H_i\in\mathcal H\). The preimage \(Z\) of \(o\) contains a full coordinate slice of
a box with three entries per coordinate and is contained in the
corresponding global fiber \(\{u:u_i=v\}\).
\end{lemma}

\begin{proof}
Any two members of \(Z\) agree somewhere, by pair coverage. Suppose
there is no full slice as in the statement.
Take three distinct entries per coordinate and their product box.
On this box join tuples differing in every coordinate, forming the
connected graph \(K_3^{\times m}\). If every triangle meets \(Z\),
then \(Z\) contains \(3^{m-1}\) points of the box, by partitioning it
into triangles using simultaneous cyclic shifts. It contains exactly
that many by independence. These points form a coordinate fiber
in the box. To see this, the normalized
adjacency operator on \(K_3\) has eigenvalue \(1\) on constants
and \(-1/2\) on centered functions. On the product the minimum
eigenvalue is \(-1/2\), attained exactly on sums of centered
single-coordinate functions. For the indicator \(I\) of our
independent set and the product operator \(P\), using the
uniform measure, we have
\[
  0=\langle I,PI\rangle\ge(1/3)^2-\tfrac12(1/3)(2/3)=0.
\]
Thus \(I-1/3\) is in that eigenspace. Two nonconstant
summands would give at least three possible values by varying
their two coordinates independently. Hence \(I\) depends on
one coordinate alone. A point of \(Z\) outside the corresponding global fiber
would differ everywhere from a suitable point in this local fiber,
which is impossible. Thus a full slice would prove the entire
assertion. Under our supposition every box has a triangle missing
\(Z\).

Choose large roots \(v_i\) with \(v=(v_i)\notin Z\). This is possible
by Lemma~\ref{low:lem:roots}, using two tuples differing everywhere.
Take triangles \(K_i\) as in Lemma~\ref{low:lem:two}. In the box
\(\prod_i K_i\) a triangle missing \(Z\), together with \(v\), gives
a copy of \(J\) in the base. Its images lie in one marked block \(A\).
Write \(U\) for the preimage of this block. Any edge with two points
in \(U\) has its third point there. Since \(v\in U\), propagation
along the connected box graph puts the whole box in \(U\). Applying
the simultaneous updates in each coordinate gives
\[
 \prod_i D_i\subseteq U,\qquad \prod_i R_i\subseteq U
\]
at every step. Indeed witnesses for the two input positions can be
chosen independently per coordinate. At the fixed pair take an edge
\(e_i\) in each \(R_i\).

Fix \(i\) and take a new box with \(K_i\) in coordinate \(i\) and
the three points of \(e_j\) in every other coordinate. Two points
differing everywhere have a completion in \(U\), using \(v_i\) and
the remaining point of each \(e_j\). If the box meets \(U\), it
therefore lies in \(U\). If it misses \(U\), take a triangle in the
box avoiding \(Z\). The three images have distinct labels, since
each pair is completed by a point of \(A\). Each of the three pairs
of labels belongs to the link of the label of \(A\) in \(Q\).
This link is a matching by condition 1, a contradiction.

The closure of \(K_i\) is all of \(H_i\), so we obtain
\[
 V(H_i)\times\prod_{j\ne i}e_j\ \subseteq U
\]
with coordinates understood in their original order. During the
closure, any desired entry of another edge can be supplied by
completing its other two points. Now combine two such boxes by taking
all possible completions, one input in each box. This frees the
union of their free coordinates, because
\(N(V(H_j),e_j)=V(H_j)\) by pair coverage, and
\(N(e_j,e_j)\supseteq e_j\). Thus the whole product maps into \(A\).
Applying~\eqref{low:eq:adm} successively gives a map of one \(H_i\)
into the internal graph of \(A\), impossible since a homomorphism
cannot decrease the target Lagrangian below that of its source
(push the weights forward).
\end{proof}

The next step removes one factor at a time. A row may use the apex
at only one position. We must still separate the labels on every
pair that will be joined to that row after projection.

\begin{lemma}\label{low:lem:strip}
Let \(X\) be a 3-graph, \(P\subseteq V(X)\) a set meeting every edge
at most once and \(H\in\mathcal H\). Suppose \(f:X\times H\to C\) maps
only rows in \(P\) to the apex, meaning \(f^{-1}(o)\subseteq
P\times V(H)\). Then \(X\) maps to a marked cone obtained from
\(C\) by adding ordinary isolated labels to \(Q\). Exactly the
rows using \(o\) map to \(o\).
\end{lemma}

\begin{proof}
Call a row active if it uses \(o\), and delete the active rows to
obtain \(X_0\). We first assign labels on \(X_0\).
The graph \(B=\{123,124,125,345\}\) maps to \(H\) by
\(\pi(B)=4/9\)~\cite{FPS}. Otherwise blow-ups of \(H\) of proportions
approaching its optimal weights would be \(B\)-free. Since \(B\) is
pair-covered we may use these five vertices as columns, with
\(3,4,5\) called leaf columns.

For each nonisolated row of \(X_0\) take the majority of its three
leaf labels. To see that this exists, take an edge containing the row
and use columns \(1,2\) for its other rows. The three leaf labels
complete one fixed pair. If one is marked, they all agree, by
condition 1 and the within-block rule. Otherwise there are at most
two possible labels. For each edge, the three majority labels
give an edge of \(Q\) or are all the same mark. Indeed if a row
has constant leaf label, representatives in distinct leaf columns
exist by Hall's theorem. If none is constant, no leaf label is
marked, so all product edges of the table on the five columns project
to edges of \(Q\). In this case the assertion is exactly the
three-row majority lemma of Chen and Liu~\cite[Lemma 3.4]{CL1}.
Give the isolated rows distinct new ordinary labels.

Consider an edge whose three majority labels are one mark \(A\).
Each of its three rows takes the label \(A\) on all leaf columns.
Fix one such column \(w\). For any other column \(v\in V(H)\) take
\(z\) with \(wvz\in H\). Against the label \(A\) at \(w\), a label
at \(z\) has a unique possible partner at \(v\), by the matching
condition or the within-block rule. Holding the row at \(z\) fixed
and interchanging the other two rows shows that all three entries
at \(v\) have the same label. This gives a coloring of \(H\) in which
every edge is monochromatic or projects to \(Q\).

Such a coloring is constant. To recall the argument of
\cite[Lemma 5.3]{CL1}, let the color masses be \(s_j\) and put
\(S=\sum s_j^3\). The crossing contribution is at least
\((1-S)\lambda(H)\), since internal contributions are at most
\(S\lambda(H)\). It is at most \((1-S)\pi(J)\). To see this, substitute in each
label of \(Q\) a copy of the same \(J\)-free graph, with all crossing
edges of \(Q\). This is still \(J\)-free by propagation along shared
pairs. Take the internal densities to \(\pi(J)\) using blow-ups
and their prescribed masses. Now \(\pi(J)\le1/3\), as the three
pair neighborhoods on each edge of a \(J\)-free graph are disjoint
and the second-moment argument of Lemma~\ref{low:lem:roots} gives
\(3q^2\le q\). Thus \(S=1\). In particular all entries of our three
rows have label \(A\).

For each marked label, the subgraph on the rows with that label,
after discarding its isolated vertices, therefore maps after product
with \(H\) to the internal graph \(T_A\). Use~\eqref{low:eq:adm} and
assign the isolated vertices arbitrarily within their block. This
gives the required map on \(X_0\).

It remains to check an edge \(zuv\) with active row \(z\). Ordinary
labels on \(u,v\) cannot agree, since a common old label would occur
in distinct leaf columns of the two rows and force equal images on a
product edge. Suppose both majority labels are the same mark \(A\).
Then all leaf entries of \(u,v\) have label \(A\), and so do those
of \(z\), by completing the other two leaf columns. Choose a column
\(j\) with \(f(z,j)=o\), a leaf column \(w\), and \(k\) with
\(wjk\in H\). At \(k\), both \(u,v\) have labels different from
\(A\) by the apex edges using \(j,w\). Using \(z\) at \(w\) now shows
that the entries of \(u,v\) at both \(j,k\) are ordinary.

There is an edge \(u u' u''\) of \(X_0\). If its majority labels
were all \(A\), we would already have a contradiction. Choose \(w\)
above so that this edge at column \(w\) has labels \(A,B,C'\) with
\(AB C'\) an edge of \(Q\).
This is possible since the two majority sets on the three leaves
intersect. To simplify the array write \(C_1=C'\).
The labels in the three rows now have the form
\[
 \begin{array}{c|ccc}
       &w&j&k\\ \hline
 u     &A&D&E\\
 u'    &B&P&S\\
 u''   &C_1&R&T
 \end{array}
\]
where \(B,C_1,D,E\) are ordinary. The six transversals require
\[
 APT,\quad ARS,\quad DBT,\quad DC_1S,\quad EBR,\quad EC_1P.
\]
The last four are ordinary crossing triples in the sense that all
their labels must be distinct. In particular \(D,E\) avoid \(B,C_1\).
None of \(P,R,S,T\) is \(A\), by uniqueness on \(AB,AC_1\), so the
first two triples are edges of \(Q\). Thus \(P,R,S,T\) are ordinary
and avoid \(B,C_1\), by uniqueness on \(BC_1\) in the last four
triples.

Let \(h\) count the distinct pairs \(PT,RS\), and \(l\) the
distinct elements of \(\{D,E\}\) outside their union. The pairs
are identical or disjoint. The array uses \(3+2h+l\) labels. The
last four triples give at least \(h+l\) distinct edges, as follows.
They split into two disjoint groups according to \(B,C_1\), giving
at least two. When \(l=2\), all four differ. When \(h=2,l=1\),
the two edges through \(B\) differ because \(T\ne R\) and at least
one of \(D,E\) lies outside the pairs. Including \(ABC_1\) and the
\(h\) edges at \(A\) gives at least \(1+2h+l\) edges, contrary to
condition 3. This proves separation, completing the proof.
\end{proof}

\begin{theorem}\label{low:thm:exact}
If \(C\) is a marked cone as above and \(\lambda(C)>4/9\), then
\(\lambda(C)\) is the Turán density of a single finite 3-graph.
\end{theorem}

\begin{proof}
Put \(d=\lambda(C)\), \(h=|V(C)|\), and
\(b=h+1+\binom{h+1}{2}\). Since \(C\) is finite and simple,
\(d<1\), so large complete 3-graphs have value above \(d\).
For each finite \(G\) with
\(\lambda(G)>d\), choose a minimal support \(H\) in \(G\)
with \(\lambda(H)=\lambda(G)\).
We first find an induced subgraph \(W\) of \(H\) of order at most
\(b\) that does not map to \(C\). If \(|V(H)|\le h\), take \(W=H\)
and use \(\lambda(H)>d\). Otherwise choose \(h+1\) vertices in
\(H\) and, for each pair among them, include one vertex completing
that pair to an edge. Take \(W\) to be the subgraph induced by
the resulting set. Any homomorphism from \(W\) to a simple
3-graph is injective on the \(h+1\) chosen vertices, so
\(W\nrightarrow C\).

We also need a bounded subgraph in \(\mathcal H\). Take
\(m=\lceil 3d/(d-4/9)\rceil\) independent draws from an optimal
weighting of \(H\). Make a triple of sample positions an edge if
the three sampled vertices form an edge. The expected edge
probability for uniform weights on the positions is
\[
 \lambda(H)\frac{(m-1)(m-2)}{m^2}>d(1-3/m)\ge4/9.
\]
Choose a sample with edge probability above \(4/9\). Pushing
the uniform weights forward to its image and taking a minimal
optimal support there gives \(K\in\mathcal H\) of order at most \(m\).

For each \(w\in V(W)\), choose a pair of \(L_w\) and, for each
end of that pair, a further pair of \(L_w\) missing that end.
These at most three pairs have no common vertex. Let \(S\)
consist of \(V(W)\), \(V(K)\) and the ends of all these pairs.
Retain \(H[S]\) and, for every pair in \(S\) uncovered in \(H[S]\),
add a vertex of \(H\) completing it and the corresponding edge.
The resulting graph \(G'\) has order at most
\(s_0+\binom{s_0}{2}\), where \(s_0=m+7b\).

Take one representative, with the indicated sets, of each of the
finitely many isomorphism types so obtained, and let \(F\) be their
product. Every graph of value above \(d\) receives \(F\) by projection.
Suppose \(F\to C\). On the product of the \(K_i\), Lemma~\ref{low:lem:apex}
gives a full slice sent to the apex, say in coordinate one.
The slice locates the fiber
even on \(S_1\times\prod_{i>1}V(K_i)\), since any tuple there
outside that fiber differs
everywhere from a point of the slice and has a common completion with
it in the full product, by the added pair witnesses.

Apply Lemma~\ref{low:lem:strip} to remove \(K_i\) for \(i>1\) one by
one, using as \(P\) the indicated fiber in the remaining product.
It meets each edge at most once, and adding isolated labels preserves
the three conditions. The final map on \(S_1\) takes at most one
vertex to the apex. Every vertex of \(W_1\) off the apex lies in an
edge avoiding it by the choice of its link pairs, so its image cannot be
a new isolated label. Thus \(W_1\) maps into \(C\), a contradiction.

Every factor contains an edge of its \(K_i\), so \(F\) has an edge.
The projections above are homomorphisms and need not be injective.
Since \(F\not\to C\) and every graph of value greater than
\(d\) receives \(F\), formula~\eqref{eq:hom} gives
\(\pi(F)=\lambda(C)=d\). In particular \(d\in\mathcal S_3\).
\end{proof}

\section{Chains with a choice of distinguished vertex}

The internal graphs in our construction are chains. Start at the
bottom with one distinguished vertex. A step adds \(x,y\) above a
chain \(T'\) with distinguished vertex \(a\). Retain its edges and add
\begin{equation}\label{low:eq:chain}
 xyv\quad(v\in T'),\qquad x a v\quad(v\in T'-a).
\end{equation}
Distinguish either \(x\) or \(y\) in the new graph, calling the step
\(X\) or \(Y\), respectively. Read a word from the top down, so
that its first letter prescribes the last addition. We use the
recurrence of Davis~\cite[Section 1]{Davis}, who takes steps of type
\(Y\) between two end constructions in a proof of a non-jump below
\(1/3\). Allowing both choices makes it possible to vary the value
at indefinitely many places while preserving the following rule.

\begin{lemma}\label{low:lem:chain}
For every chain and every nonempty induced subgraph \(T\) of the
chain, \(F\times H\to T\) implies \(F\to T\) for \(H\in\mathcal H\).
\end{lemma}

\begin{proof}
Order the chain from the top down, the distinguished vertex of
each step first among the two vertices of that step. In each row
of the given map choose the first vertex occurring at least twice.
When there is none, choose the last vertex occurring in the row.
Thus the choices always remain in \(T\).

Take any three rows corresponding to an edge of \(F\). Entries of
different rows at different positions are distinct, by pair coverage
of \(H\). Consider the highest step used anywhere in the three rows
and use the notation of~\eqref{low:eq:chain} for that step. Some entry
must be \(x\), since every product triple using \(y\) needs \(x\).
The possible pairs against \(x\) are exactly those in different
classes of
\begin{equation}\label{low:eq:parts}
 \{y\},\quad\{a\},\quad T'-a.
\end{equation}

First suppose \(x\) occurs at least twice in one row. Only that row
can use \(x\), so it never uses \(y\) and chooses \(x\).
If \(y\) occurs at least twice in another row, that row chooses
\(y\) and the third chooses a vertex of \(T'\), as required.
Otherwise \(y\) occurs at most at a single position \(v\), possibly
in two rows. If present, it forces \(x\) at every position except
possibly \(v\) in the first row, again by pair coverage. On the
shadow of \(H-v\), the other two rows must therefore take opposite
classes \(\{a\},T'-a\) at adjacent positions in both orders.
They are constant in these two classes, one of each. Indeed on a
triangle this follows by comparing two neighbors of the same position,
and every shadow edge is in a triangle, with the shadow connected.
Thus one chooses \(a\) and the other a vertex of \(T'-a\).
If \(y\) never occurs, take a position of \(x\). On every edge of
its link the remaining rows use opposite classes in both orders.
One of them uses \(a\) at least twice, since otherwise all uses of
\(a\) are at a single position, which would meet every link edge.
The other row avoids \(a\). This finishes the first case.

Now \(x\) occurs at just one position \(v\), possibly in more than
one row. No row uses \(y\). At \(v\) it would need another position
with \(x\), and away from \(v\) it would lie on an edge of \(H-v\).
Against an occurrence of \(x\) the remaining two rows use opposite
classes \(\{a\},T'-a\) on the link at \(v\). As above one uses
\(a\) at least twice and the other avoids it. The former uses \(a\)
everywhere off \(v\), since there is no isolated vertex of the link.
Call this the middle row. Both of the other rows avoid \(a\)
entirely, and the middle row chooses \(a\). The two other rows use
only \(T'-a\) off \(v\), and must supply a pair in the link of \(a\)
in \(T'\) on every shadow edge of \(H-v\), in both orders.

Write \(x',y'\) for the top step of \(T'\), which exists because
\(H-v\) has an edge. If \(a=y'\), that link is a star at \(x'\), so
as above one row uses \(x'\) everywhere off \(v\), the other uses
only deeper vertices there. The rule makes the required choices.
If \(a=x'\), let \(a'\) be the next distinguished vertex. The link
has the three classes in~\eqref{low:eq:parts} one step down. If \(y'\)
is unused off \(v\), the same two-class argument applies, now with
\(a'\) as the singleton. If \(y'\) occurs off \(v\), use its position
in a link edge at \(v\), putting the middle row at \(v\). The third
entry is in \(T'-a\), so the middle entry must be \(x'\). Indeed a triple
with \(y'\) and two vertices of \(T'\) needs \(x'\), and a triple
using the higher \(x\) would require \(y\) or \(a\) in one of the
other two positions. Thus the middle row is constant. The two other
rows now take different link classes at every pair of distinct
positions off \(v\), by pair coverage of \(H\). If either singleton
class occurs twice in one row, it is avoided entirely in the other,
and the rule prefers a repeated singleton to the remaining class.
Otherwise the two singleton classes occur at at most two positions
in total. At least two other positions off \(v\) remain, since
\(|H|\ge5\), giving a forbidden pair in the third class. In all
these arguments the entry at \(v\) of a row using \(x\) there cannot
affect the choice, and a row using a singleton only at \(v\) prefers
its deeper entries. This proves the rule.
\end{proof}

\section{A nested set of chain values}\label{low:sec:nested}

For a word \(w\), we now use the unnormalized edge sum \(P=p/6\)
of its chain. Let \(d\) be the mass of its distinguished vertex,
\(h(d)=d(1-d)\), and put
\[
 V_w(k)=\max(P+k h(d)).
\]
The linear parameter \(k\) measures the effect of the preceding
step after the remaining mass has been normalized to one. Write
\(x,y,t\) for the masses of the first two vertices and of the
remaining chain. At the first step \(d=x\) for \(X\) and \(d=y\)
for \(Y\). For \(w=Aw'\) we have
\begin{equation}\label{low:eq:bellman}
 V_w(k)=\max_{x+y+t=1}
 \{k h(d)+xyt+t^3 V_{w'}(x/t)\}.
\end{equation}
All masses are nonnegative. At \(t=0\) take the last term to be
zero. In fact the two terms from the new edges are \(xyt\) and
\(xt^2h(u)\) if \(u\) is the normalized distinguished mass in \(w'\).

An infinite sequence of choices can lose its influence if an
optimum puts all its mass below a particular step. We start with
two consecutive \(X\)'s after the first letter. Their contribution
forces a positive fraction of the mass through the beginning of the
chain. Thereafter we separate successive \(X\)'s. To compare two
possible continuations far down a chain we need control of the
product of the successive tail fractions, including changes in the
earlier maximizing weights.

\begin{lemma}\label{low:lem:control}
Use the interval \(I=[1/2,2]\). The following assertions hold.
\begin{enumerate}
\item For a word \(YXXYw\) with no consecutive \(X\)'s in \(Yw\),
the maximum at \(k=0\) is strictly between \(0.0578\) and
\(7/120\). At any maximum the first \(t\) is greater than \(4/5\)
and the next parameter \(x/t\) lies in \((1/10,1/5)\).
For the following step the tail fraction exceeds \(0.32\)
and the output parameter belongs to the interior of \(I\).
\item For any nonempty word \(w\) with no consecutive \(X\)'s
and \(k\in I\), \(V_w\) is twice continuously differentiable,
with
\[
 0.23\le V'_w\le 1/4,\qquad 0\le V''_w\le 0.06.
\]
If the word has at least two letters, the maximizing \((d,t)\)
is unique, \(0.24<t<1/2\), and \(r_w(k)=x/t\) lies in the
interior of \(I\). Both \(t_w(k)=t\) and \(r_w(k)\) are
uniformly Lipschitz, with \(|r'_w(k)|\le0.95\).
\item Under the hypotheses of part 2, a word starting with \(X\)
of length at least two has value at least \(0.002\) greater
than any such word starting with \(Y\), at the same \(k\).
\end{enumerate}
\end{lemma}

\begin{proof}
Here and in Appendix~\ref{low:sec:arith} decimals denote rationals. We give the
localization inequalities first. Their short finite checks, including
all subdivisions, are specified in Appendix~\ref{low:sec:arith}.
For \(Aw'\) with \(|w'|\ge1\) the following rows give open bounds on
every maximum. The first row uses \(Aw'=XXYw\) as in part 1, the
other two rows use words without consecutive \(X\)'s.
\begin{center}
\begin{tabular}{ccccc}
\hline
\(A\)& \(k\)& \(d\)& \(t\)& \(r=x/t\)\\ \hline
\(X\)& \([.1,.2]\)& \((.25,.47)\)& \((.32,.62)\)& \((.5,2)\)\\
\(X\)& \(I\)& \((.38,.52)\)& \((.305,.5)\)& \((.75,1.6)\)\\
\(Y\)& \(I\)& \((.38,.52)\)& \((.24,.38)\)& \((.55,1.1)\)\\ \hline
\end{tabular}
\end{center}
In each row \(x,y,t\) are positive. Appendix~\ref{low:sec:arith} also proves
\(V_w(0)\le.05765\) for words without consecutive \(X\)'s, the
top-step estimates in part 1 and the separation in part 3.

We prove part 2 by induction. For one letter maximize
\(d(1-d)^2/4+kh(d)\), since the other two masses split equally.
The second derivative is \(3d/2-1-2k\), and the maximizer is in
\((.4,.5)\) by the derivative signs. Differentiation at the
maximum gives \(V'_w=h(d)\) and
\(V''_w=(1-2d)^2/(1+2k-3d/2)\), as required.

For two or more letters restrict to the closed box of the
appropriate row in the table intersected with the feasible
triangle and the indicated closed ratio bounds. This is convex,
since ratio bounds are linear inequalities in \(d,t\).
At an arbitrary point in this region write
\[
 H=V'_{w'}(r),\qquad p=V_{w'}(r)-rH,\qquad m=V''_{w'}(r).
\]
Then \(.23\le H\le.25\), \(0\le m\le.06\) and
\(1/32\le p\le.058\). Indeed a distinguished mass \(1/2\) and
two other masses \(1/4\) on the first edge give the lower test
\(V_{w'}(r)\ge r/4+1/32\), while \(p\) is the internal value at
a maximum. Here one can take any maximizing weighting since
differentiability identifies its slope.

Freezing \(p,H\), the maximand is
\begin{equation}\label{low:eq:frozen}
 (k+t)h(d)+t^2(a-bd)+ct^3,\quad
 (a,b,c)=
 \begin{cases}
 (0,1-H,p)&(X),\\
 (H,1+H,p-H)&(Y).
 \end{cases}
\end{equation}
Its gradient is the true gradient. The negative Hessian of the
true maximand is
\begin{equation}\label{low:eq:hess}
 D=\begin{pmatrix}
 2(k+t)&B\\ B&C
 \end{pmatrix}-tm\,g g^{\mathsf T},
 \quad B=2bt-1+2d,\quad C=2(bd-a)-6ct,
\end{equation}
where \(g=(1,-r)^{\mathsf T}\) for \(X\) and
\(g=(-1,-1-r)^{\mathsf T}\) for \(Y\).
This follows by differentiating \(t^3 V_{w'}(x/t)\), using
\(t\nabla r=g\). Appendix~\ref{low:sec:arith} verifies positive
definiteness, with determinant greater than \(1/10\), uniformly on
the indicated regions. Thus the maximum is unique. By the implicit
function theorem it depends smoothly to first order on \(k\),
and \(V'_w=h(d)\). The critical equation gives
\[
 1-2d=bt^2/(k+t).
\]
Writing \(e_1=(1,0)^{\mathsf T}\), we obtain
\begin{align*}
 (d',t')^{\mathsf T}&=(1-2d)D^{-1}e_1,\\
 V''_w&=(1-2d)^2(D^{-1})_{11},\\
 r'_w&=\frac{(1-2d)(g_1 C-g_2 B)}{t\det D}.
\end{align*}
The last numerator uses cancellation of the rank-one correction.
The bounds on these expressions in Appendix~\ref{low:sec:arith} prove the induction,
including a uniform bound on \(t'\).
\end{proof}

Consider now the words
\begin{equation}\label{low:eq:words}
 YXXY\, A_1Y\, A_2Y\,\cdots\,A_jY,
 \qquad A_i\in\{Y,X\}.
\end{equation}
For each infinite sequence take the limit of the normalized values
\(6V_w(0)\) of these truncations. We call a closed interval
a hull of a prefix if its endpoints are the infimum and supremum
of the limits extending that prefix.

\begin{proposition}\label{low:prop:thick}
The limits exist and form a compact set \(K\subset(0,7/20]\).
Each prefix hull has positive length. Its two child hulls contain
the respective endpoints and each has length at least \(\eta\)
times the length of its parent, for a fixed \(\eta>0\).
The lengths tend to zero uniformly with the length of the prefix.
All chains in~\eqref{low:eq:words} are admissible.
\end{proposition}

\begin{proof}
At each step of a maximizing weighting with positive remaining mass
the normalized suffix must be optimal for its parameter. Replacing
the suffix at that point, with the same mass \(m\), changes the best
value with the preceding weights fixed by precisely \(m^3\) times
the difference of the two conditional values. In particular if the
two words share the first \(j\) choices and both continue, comparison
in both directions gives a bound \(O(2^{-6j})\), since all tail
fractions after the first two are below \(1/2\) up to the first
unshared step. The same comparison applies if one word ends there
by cutting just before its final \(Y\), losing at most a constant
factor. This proves convergence and continuity on the compact binary
sequence space. Part 3 of Lemma~\ref{low:lem:control} gives strict order
at a first differing choice, with \(Y<X\). For a fixed prefix the
mass reaching this position is bounded below by part 1 and the
positive lower bound in part 2. Thus strict order passes to the
limit and gives the endpoint assertion.

We prove that the ratios in the proposition are uniform. For two
suffix words in part 2 sharing the first \(l\) letters and both
continuing after them, the comparison just used gives
\[
 \|V_w-V_{\widetilde w}\|_{\infty,I}\le C_0 8^{-l}.
\]
For \(l\ge1\), their maximizing pairs at any common \(k\in I\)
differ by at most \(C_1 8^{-(l-1)/2}\). Indeed both are in the
same convex region of the table. There the objectives differ by at
most \(C_0 8^{-(l-1)}\) by applying the bound to the next suffix.
The negative Hessian has uniformly bounded entries and determinant
bounded below, so integration along the segment gives a uniform
quadratic loss from the maximum. This also bounds the difference
of the output ratios, since \(t\) stays away from zero.

Compare any two optimal paths down the same prefix, allowing
different later words and different maximizing choices at the top.
At the third step their parameters in \(I\) differ by at most
\(3/2\). If \(l\) common letters remain before the cut, their
current parameter difference \(\Delta\) satisfies
\[
 \Delta_{\rm next}\le .95\Delta+C_2 8^{-(l-1)/2},
 \qquad
 |\log t-\log\widetilde t|\le C_3\Delta+C_3 8^{-(l-1)/2}.
\]
Here we first change the input parameter at a fixed word and then
change the word at a fixed input. Summing the first inequality
bounds the sum of all parameter differences by an absolute constant.
The second then bounds the logarithm of the ratio of the masses at
the cut. The first two tail fractions have bounded ratio as well.

Consequently all masses reaching the next choice after a prefix
are within a fixed factor of one another. Taking one such mass
\(m\), the length of the parent hull is at most \(C_4m^3\).
The next two steps leave at least \(0.24^2\) of this mass, up to
the fixed factor. Comparing words in either child that differ at
the following choice, using the optimizing path of the lesser
word, gives a lower bound \(c_4m^3\) by the uniform separation in
part 3. These comparisons hold for arbitrarily long truncations,
proving the asserted ratio. Finally Lemma~\ref{low:lem:chain} and
the bound on the normalized value give admissibility, since
induced subgraphs have no larger value.
\end{proof}

\section{Local control of the cone polynomial}

For a marked 3-graph \(Q\), a parameter vector
\(\theta\in[0,7/20]^M\), apex mass \(a\) and block masses \(x_i\)
of sum \(z=1-a\), put
\begin{equation}\label{low:eq:val}
 D_Q(\theta)=\max_{a,x}
 \left\{3a(z^2-\sigma)+6\sum_{ijk\in Q}x_ix_jx_k+
                 \sum_{i\in M}\theta_i x_i^3\right\},
 \qquad \sigma=\sum_i x_i^2 .
\end{equation}
In differentiating this polynomial we take \(z=\sum_i x_i\).
For the internal graph values \(\theta_i=\lambda(T_i)\) this is
exactly \(\lambda(C)\), by optimizing within the blocks. The
last term is the gain we will use to move between consecutive values
of an edge-deletion sequence. We first show that it cannot by itself
produce an unwanted maximum on a small support.

Call a 3-graph sparse if every set of \(s\ge2\) vertices spans at
most \(s-2\) edges.
\begin{lemma}\label{low:lem:sparse}
If \(Q\) is sparse and satisfies condition 1 of Section~\ref{low:sec:marked}, then
\(D_Q(\theta)\le4/9\).
\end{lemma}

\begin{proof}
We refine the argument of Liu and Mubayi~\cite[Section 3]{LM}.
On a probability vector \(w\) on the base put
\[
 \rho=\sum_i w_i^2,\qquad
 q=\sum_{ijk\in Q}w_iw_jw_k+\frac16\sum_{i\in M}\theta_i w_i^3.
\]
It suffices to show \(q\le \tau(\rho)\), where
\[
 \tau(\rho)=
 \begin{cases}
 (1-\rho)(1-\sqrt{1-\rho})/2&(\rho\le5/9),\\
 2/27&(\rho\ge5/9).
 \end{cases}
\]
Indeed this is the threshold for
\(3(1-z)z^2(1-\rho)+6z^3 q\le4/9\) for every \(z\in[0,1]\),
by minimizing the bound on \(q\) over \(z>0\).

Two useful bounds are
\begin{equation}\label{low:eq:twoq}
 q\le 7/120,\qquad q\le1/27+(7/120)\rho^{3/2}.
\end{equation}
To maximize \(q\), two vertices in no common edge in the support
can be combined at one of them by convexity along the transfer.
Hence a minimal maximizing support of size \(n\ge2\) is pair-covered,
so \(\binom n2\le3(n-2)\). Four vertices with at most two edges
are not pair-covered, leaving just a single edge or a single vertex.
On that edge use \(24uvw+u^3+v^3+w^3\le1\) at \(u+v+w=1\)
by AM--GM on the six terms of type \(u^2v\). This proves the first
bound. The same reduction without the cube terms gives the second.
For \(\rho\ge.32\) use \(\tau(.32)>7/120\) and monotonicity.
On \([.21,.32]\) the second bound lies below \(\tau\) at the left
endpoint, and its derivative is less than \(.05\) whereas
\(\tau'>.11\).

If the claim fails, maximize \(q-\tau(\rho)\) on \(\rho\le.21\)
and restrict to its positive support of size \(n\). We have
\(\rho<.21\). There is a mark on the support by the unmarked bound
of Liu and Mubayi~\cite[Proposition 3.3]{LM}. Put \(s=\sqrt{1-\rho}\),
\(B=(3s-2)/4=\tau'(\rho)\), \(A=3\tau(\rho)-2B\rho
=(1-s)(2-s)/2\). With \(\theta_i=0\) off \(M\), the multiplier
equations give
\begin{equation}\label{low:eq:stationlocal}
 L_i+\tfrac12\theta_i w_i^2=3q-2B\rho+2B w_i>A+2B w_i,
 \qquad L_i=\sum_{jk:ijk\in Q}w_jw_k .
\end{equation}
All links on the support are nonempty since \(2B>7/40\).
For the induced pair codegrees \(m_{ij}\) this yields
\[
 \sum_{i<j}m_{ij}^2\le 6(n-2)-3.
\]
Indeed \(m_{ij}^2\le2m_{ij}\) and an edge through a mark
saves one unit on each pair. Also \(\sum w_i^4\ge\rho^3\) by
Jensen with weights \(w_i\). Summing~\eqref{low:eq:stationlocal}
and applying Cauchy--Schwarz now gives
\[
 nA+2B-\tfrac7{40}\rho
 < \sum_{i<j}m_{ij}w_iw_j
 \le \rho s\sqrt{3(n-5/2)} .
\]
Completing the square in the square root would imply
\[
 \tfrac52 A+2B-\tfrac7{40}\rho<\frac{3\rho^2s^2}{4A}.
\]
For \(v=1-s\in(0,.12)\), the left side is
\(1/2-3v/5+57v^2/40\), decreasing, and the right side is
\(3v(2-v)^2(1-v)^2/(2(1+v))\), increasing by logarithmic
differentiation. At \(.12\) the left side is larger by more than
\(.008\), the required contradiction.
\end{proof}

\begin{lemma}\label{low:lem:spread}
Suppose \(Q\) satisfies condition 1, is sparse on all sets of size
at most \(100\), and
\[
 |Q[S]|\le |S|^2/100\qquad (100\le |S|\le\delta n)
\]
for a constant \(\delta>0\). If \(D=D_Q(\theta)>4/9\), then at
every optimum
\[
 z=2/3+O_\delta(1/n),\quad \sigma=O_\delta(1/n),\quad
 \max_i x_i=O_\delta(1/n).
\]
\end{lemma}

\begin{proof}
The apex mass is positive. Indeed \(Q\) is \(J\)-free, and the
substitution bound in Section~\ref{low:sec:marked} gives
\(6\sum_{ijk\in Q}x_ix_jx_k\le(1-\sum_i x_i^3)/3\) at \(z=1\).
The whole expression there is at most \(7/20\).
Let \(S\) be the positive base support and \(s=|S|\). By
Lemma~\ref{low:lem:sparse}, \(s>100\). As in
\cite[Lemma 4.2]{CL1}, differentiating at the apex and on \(S\) gives
\begin{align}
 D&=z^2-\sigma,\qquad
 L_i+\tfrac12\theta_i x_i^2=A+a x_i
 \quad(i\in S),\label{low:eq:station}\\
 A&=D/2-az=\sigma/4+
 \tfrac34\big((z-2/3)^2+D-4/9\big)>\sigma/4,\label{low:eq:A}
\end{align}
where \(L_i\) uses \(x\) in place of \(w\).
Consequently
\[
 (s/4-7/40)\sigma<\sum_{i\in S}L_i
 \le \sqrt{3|Q[S]|}\,\sigma
\]
by the codegree bound and Cauchy--Schwarz. This forces \(s>\delta n\).
Also \(\sum L_i\le z^2-\sigma\le1\), so \(A=O_\delta(1/n)\)
by summing~\eqref{low:eq:station}. Equations~\eqref{low:eq:station}
and~\eqref{low:eq:A} give the estimates for \(\sigma,D-4/9\) and
then \(z-2/3\). Finally \(L_i\le\sigma\) since every vertex in
each link has degree at most two. Now \((a-7/40)x_i\le L_i\)
gives the last estimate for large \(n\).
\end{proof}

\section{A sequence of bases with large marked links}

We require a nearly uniform distribution of triples even after
deleting many of them. The two partial Steiner systems below play
the role of the two systems in~\cite[Lemma 4.1]{CL1}. The additional
vertices support matchings which we protect throughout deletion.

\begin{lemma}\label{low:lem:bases}
For all sufficiently large even \(n\) there are \(n\) ordinary
vertices, a marked set \(M\) of size \((1+o(1))\sqrt n\) and an
increasing sequence \(Q_0,\ldots,Q_N\) on these vertices with
the following properties.
\begin{enumerate}
\item Each \(Q_j\) satisfies conditions 1--3 of Section~\ref{low:sec:marked} and the
hypotheses of Lemma~\ref{low:lem:spread} with a fixed \(\delta>0\).
\item Edges meeting the marks stay fixed. Each mark has a matching
on the ordinary vertices covering \(n-o(n)\) of them as its link,
uniformly over the marks.
\item There are exactly \(j\) ordinary edges in \(Q_j\), with
\(6N/n^2=9/5+o(1)\). For ordinary vertex subsets \(U,V,W\),
the number of ordered ordinary edges in \(U\times V\times W\) is
\begin{equation}\label{low:eq:cuts}
 6j\,\frac{|U||V||W|}{n^3}+o(n^2)
\end{equation}
uniformly over the three sets and the index.
\end{enumerate}
\end{lemma}

\begin{proof}
Run two independent triangle removal processes on the complete graph
on the ordinary vertices, each for \(\lfloor .9n^2/6\rfloor\)
steps, choosing uniformly from the triangles present and removing
their three pairs. Record the chosen triples in order, one process
after the other. Stop a process early if fewer than \(n^3/10000\)
triangles remain. By Bohman, Frieze and Lubetzky~\cite[Theorem 2]{BFL},
with probability tending to one there is no early stop and at all
steps of either process every pair has
\(p^2n+o(n)\) common neighbors in the remaining graph,
where \(p=1-6i/n^2\) after \(i\) steps.

We include details of the uniformity consequence. Let \(A\) be
the remaining adjacency matrix and \(J_n\) the all-ones matrix.
The common-neighbor estimate and the deterministic edge count give
\(\sum_v(\deg v-pn)^2=o(n^3)\) by summing the entries of \(A^2\).
For every indicator vector \(b\), expanding the squared norm gives
\(\|(A-pJ_n)b\|_2^2=o(n^3)\) uniformly. The off-diagonal entries of
\(A^2\) are \(p^2n+o(n)\), the diagonal contributes \(O(n^2)\),
and \(\sum_{v\in\supp b}\deg v=pn|\supp b|+o(n^2)\).
Thus the discrepancy on any rectangle is \(o(n^2)\).
Replacing the three adjacency factors of the ordered triangle count
one at a time by \(p\) costs \(o(n^3)\) on every box, since fixing
the third vertex leaves a rectangle for each replaced factor, up
to a constant multiplier. Hence the conditional expectation of the
number of ordered versions of the next triple in \(U\times V\times W\)
is \(6|U||V||W|/n^3+o(1)\) throughout these trajectories.
For each box subtract the actual conditional expectations, with
zero increments after an early stop. The martingale differences
are bounded by six. Azuma's inequality with error \(n^{7/4}\)
and a union bound over all \(8^n\) boxes and all prefixes give
\eqref{low:eq:cuts} for the recorded list with probability tending to
one. This argument applies to overlapping sets as well.

Independently give each of \(\lfloor\sqrt n\rfloor\) marks a
uniform random perfect matching, recording one marked edge per
matched pair. For any fixed collection of \(f\) distinct triples,
the probability all occur is at most \((C/n)^f\) with an absolute
\(C\), also when \(f\) grows. For the ordinary triples assign distinct
time slots in the two lists and use the stopping bound for each
conditional probability. For \(b\) prescribed disjoint pairs at
one mark the probability is
\[
 \frac1{(n-1)(n-3)\cdots(n-2b+1)}\le (C/n)^b.
\]
This follows by bounding the geometric mean below by the one for
\(b=n/2\), and using \((n/2)!\ge(n/(2e))^{n/2}\).

Among all \(s\)-sets with \(3\le s\le100\), the expected number
spanning at least \(s-1\) edges is \(O(n)\) by this bound. Among
the sets of size \(s\le9\) meeting the marks, the expected number
spanning at least \(s-2\) edges and containing an ordinary edge
is \(O(n^{3/2})\), since the mark saves a factor \(n^{1/2}\).
For \(100\le s\le\delta n\), put \(b=\lceil s^2/100\rceil\).
The union bound for a set spanning at least \(b\) edges is
\[
 \binom{2n}s\binom{\binom s3}b(C/n)^b
 \le (2en/s)^s(C' s/n)^b .
\]
For \(s\ge200\) this is at most \((C''s/n)^s\) for small \(\delta\),
so the sum tends to zero. For the finitely many \(101\le s<200\)
use \(b>s\). At \(s=100\) the first small-set deletion suffices.

Delete duplicates in the ordinary lists and delete every ordinary
triple using a pair in a marked matching. The expected duplicate
count is \(O(n)\) by independence and the one-triple bound, and
at most \(O(n^{3/2})\) ordinary triples meet the matched pairs,
since each pair occurs at most twice. Resolve pairs common to
two or more matchings by keeping just one occurrence, losing
\(O(n)\) marked triples in expectation. For every offending set
in the first small-set count delete all its triples. In the second
count delete all ordinary triples of the set. This enforces all
three conditions, with expected losses \(O(n^{3/2})\) ordinary and
\(O(n)\) marked. We can thus take an outcome with \(o(n^2)\)
ordinary losses and at most \(n^{9/8}\) marked losses, together
with the preceding uniform estimates. Discard marks losing more
than \(n^{3/4}\) pairs, at most \(n^{3/8}\) of them.
The prefixes of the surviving ordinary list together with all
surviving marked edges give the assertion, since each prefix
differs from an original prefix by \(o(n^2)\) triples.
\end{proof}

\begin{lemma}\label{low:lem:bulk}
For the bases of Lemma~\ref{low:lem:bases}, uniformly over \(j\) and
\(\theta\in[0,7/20]^M\) with \(D=D_{Q_j}(\theta)>4/9\), put
\(\kappa=6j/n^2\). Then
\begin{equation}\label{low:eq:asym}
 n(D-4/9)=\frac{8\kappa-12}{27}+o(1).
\end{equation}
At every optimum there are absolute constants \(0<c<C\) such that
\(c/n\le x_i\le C/n\) at each mark for all sufficiently large \(n\).
\end{lemma}

\begin{proof}
Lemma~\ref{low:lem:spread} gives the upper bound at all vertices.
The marked edges and cube terms contribute \(o(1/n)\) since
there are \(O(n^{3/2})\) such edges. The ordinary contribution,
by~\eqref{low:eq:cuts}, is
\[
 6\sum_{ijk\text{ ordinary edge}}x_ix_jx_k
 =\frac{\kappa}{n}\left(\sum_{i\text{ ordinary}}x_i\right)^3
       +o(1/n)=\frac{\kappa z^3}{n}+o(1/n).
\]
Indeed one can integrate the box estimate over three thresholds
between \(0\) and \(C/n\). Compare at the same \(z\) with the
uniform distribution on the ordinary vertices alone. The displayed
contribution changes by \(o(1/n)\), so optimality gives
\(\sigma\le z^2/n+o(1/n)\), since \(a\to1/3\).
Cauchy--Schwarz on the \(n+o(n)\) vertices gives the reverse
estimate. Hence
\[
 \sum_{i\text{ ordinary}}(x_i-z/n)^2=o(1/n),\qquad
 n\sigma=4/9+o(1).
\]
Equation~\eqref{low:eq:asym} follows by substitution in~\eqref{low:eq:val},
using that \(3(1-z)z^2\) has zero derivative at \(2/3\) and
\(z-2/3=O(1/n)\).

On any marked matching the uniform estimate and Cauchy--Schwarz
give \(L_i=z^2/(2n)+o(1/n)\). For example the errors linear in
\(x_j-z/n\) sum in absolute value to \(o(1/n)\) after multiplication
by \(z/n\), and the quadratic errors are bounded by the sum of
squares. From~\eqref{low:eq:A} we have
\[
 nA=(2\kappa-2)/9+o(1),\qquad n(L_i-A)=(4-2\kappa)/9+o(1).
\]
The second expression is bounded away from zero since
\(\kappa\le9/5+o(1)\). A zero coordinate must have \(L_i\le A\)
by the one-sided derivative test against the apex. Thus every mark
has positive weight, and~\eqref{low:eq:station} gives the lower bound.
\end{proof}

\section{A right interval at four ninths}\label{low:sec:filling}

\begin{proof}[Proof of the right interval of Theorem~\ref{low:thm:main}]
Let \([u,v]\) be the hull of the compact set \(K\) in
Proposition~\ref{low:prop:thick}. In particular \(u<v\).
For each sufficiently large even \(n\) choose the bases of
Lemma~\ref{low:lem:bases}. We will cover the whole interval
\[
 \left[\frac49+\frac1{40n},\ \frac49+\frac1{20n}\right].
\]
Write \(D_j=D_{Q_j}\) and use boldface for constant parameter
vectors. By~\eqref{low:eq:asym}, \(D_0(\mathbf u)\le4/9\), since a
larger value would have a negative leading excess. At the other
end, the uniform test on the ordinary vertices with \(z=2/3\)
gives
\[
 D_N(\mathbf u)\ge
 \frac49+\frac{8(9/5)-12+o(1)}{27n}>\frac49+\frac1{20n}.
\]
Fix a desired value \(\xi\) in the displayed interval and take the
last \(j\) with \(D_j(\mathbf u)\le \xi\). Testing \(Q_j\) at an
optimum for the next base loses at most \(O(n^{-3})\) by
Lemma~\ref{low:lem:spread}, since the two differ by one edge. Thus
\[
 4/9<D_j(\mathbf u)\le\xi\le D_j(\mathbf u)+O(n^{-3}).
\]
For any \(\theta\le\theta'\) coordinatewise in \([u,v]^M\),
testing each optimum in the other polynomial and using
Lemma~\ref{low:lem:bulk} gives
\begin{equation}\label{low:eq:two-sided}
 \frac{c^3}{n^3}\sum_{i\in M}(\theta'_i-\theta_i)
 \le D_j(\theta')-D_j(\theta)
 \le\frac{C^3}{n^3}\sum_{i\in M}(\theta'_i-\theta_i).
\end{equation}
In particular \(D_j(\mathbf v)\ge \xi\) for large \(n\).

We explain why the parameters can all be taken in \(K\).
Start with one copy of \([u,v]\) in each coordinate and maintain
a product of prefix hulls whose least and greatest corners bracket
\(\xi\) in value. Split a longest coordinate, of length \(b\),
into its two child hulls. Every other coordinate has length at
least \(\eta b\), by induction since a longest coordinate was split
at each earlier step. The loss from moving the split coordinate
between the two inner endpoints is at most \(C^3 b/n^3\).
The gain available from the remaining coordinates is at least
\(c^3(|M|-1)\eta b/n^3\), which is larger for sufficiently large
\(n\). Thus the two ranges between corner values overlap
by~\eqref{low:eq:two-sided}. Retain one bracketing \(\xi\).
The longest length tends to zero, since there are finitely many
coordinates and in each one the lengths at depth \(l\) tend
uniformly to zero. Compactness and continuity give a vector in
\(K^M\) of value exactly \(\xi\).

Approximate each coordinate by values of the finite chains
in~\eqref{low:eq:words}. Each resulting cone has value tending to
\(\xi>4/9\). Theorem~\ref{low:thm:exact} puts every sufficiently
late value in \(\mathcal S_3\), so
\(\xi\in\overline{\mathcal S_3}\subseteq\overline{\Pi_3^\ord}\). The displayed intervals overlap for successive
large even \(n\) and tend to \(4/9\), proving the result.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{low:attained}]
The right interval was just obtained, including \(4/9\)
by taking a limit. In the proof of the left interval in
Section~\ref{low:sec:halflink} start with these finite
simple optima. The operation \(B\) preserves them by the
nonrecursive case of Theorem~\ref{low:thm:qsub}.
In the \(u\)-coordinate take the interval of length at
least two obtained by multiplying by five sufficiently
many times. Translate this interval by the \emph{positive}
even integers. The translates still cover a ray.
Every translate is approximated using at least one
application of Corollary~\ref{low:reptransfer}, so we
obtain the asserted left interval in the closure, after
decreasing \(\eta\) if necessary.

Finally \(4/9=2p_3\) belongs to \(\Pi_{3,\rm rep}^\ord\)
by Theorem~\ref{var:algebraic}, and \(3/8\) has a finite
simple optimum by the expansion argument in
Section~\ref{sec:tools}. The translation by two now
gives the assertion for every \(n\ge3\).
\end{proof}

\appendix

\section{Real conjugates and critical values}\label{sec:critical}

\begin{proposition}\label{prop:necess}
The largest value of a rational polynomial of degree at most
three on a rational simplex belongs to \(\cA_3\).
\end{proposition}

\begin{proof}
Let \(f\) denote the polynomial. The value \(b\) and a
maximizing point can be taken over the
real algebraic numbers by quantifier elimination for real closed
fields. Use a face of smallest dimension attaining \(b\) and
rational affine coordinates on its span. At a maximizing point
\(p\) in the relative interior the gradient vanishes. If the
dimension is zero, \(b\) is rational. Otherwise the Hessian is
negative definite. Indeed, in any null direction the restriction
to the corresponding line would have zero cubic term as well,
by maximality on both sides of \(p\). It would then be constant
up to the boundary of the face.

Every other real critical point \(q\) of the restriction to the
affine span has value strictly less than \(b\), even if it lies
outside the face. To see this, put \(g(t)=f(p+t(q-p))\).
As \(g'(0)=g'(1)=0\) and \(g''(0)<0\), we have
\[
                 g(1)-g(0)=g''(0)/6<0 .
\]
Let \(E=\Q(p)\), the field generated by the coordinates. It
contains \(\Q(b)\). The given real embedding of \(\Q(b)\) has
just one real extension to \(E\), since any other would give
a distinct real critical point at the same value. The nonreal
extensions come in pairs. Hence \([E: \Q(b)]\) is odd and every
real embedding of \(\Q(b)\) extends to a real embedding of \(E\).
Applying the strict inequality to those points proves the claim.
\end{proof}

In every degree the maximum is algebraic by the same real
closed field argument. This proves the necessary inclusion of
Theorem~\ref{thm:finite}. Conversely, for any \(b\in\cA_3\)
a positive rational affine change takes \(b\) into \(I_3\)
and preserves the ordering of the real conjugates. Applying
the inverse affine change to a pattern polynomial from the
theorem gives a rational cubic with maximum \(b\).
We next prepare forms for the reverse inclusion. The interpolation at conjugate points is related to
the idempotent coordinates of Xiao and Yang~\cite[Theorem 3.1]{XY}.

\subsection{Rational interpolation at conjugate points}

Let \(K\subset\RR\) be a number field of degree \(n+1\) and
\(\sigma_i\), \(0\le i\le n\), its embeddings into \(\CC\),
with \(\sigma_0\) the inclusion. We write \(v_i=\sigma_i(v)\)
for \(v\in K^n\). In \(\CC^n\) choose an affinely independent
model of these points \(p_0,\ldots,p_n\) respecting complex
conjugation. The \(v_i\) may be taken simultaneously as close
as desired to the \(p_i\). In fact on a power basis of \(K\)
the evaluation matrix is Vandermonde. On real coefficient
vectors it is an isomorphism onto the vectors respecting
conjugation, and rational coefficients are dense.

We will prescribe values and first derivatives at these points.
For degree at most three, values and gradients at all \(n+1\)
points may be interpolated independently. In affine barycentric
coordinates \(t_i\), the monomials \(t_i^3,t_i^2t_j\) for
\(j\ne i\) control all first jets at point \(i\) and vanish
to first order at the others. At degree two the values alone
are freely prescribable. These right inverses vary continuously
with the points and respect conjugation.

Consequently a real polynomial meeting such data at the model
can be perturbed by arbitrarily little to a rational polynomial
meeting the corresponding data at the \(v_i\), provided the data
are evaluations under the embeddings of elements of \(K\) and
converge to the model data. Indeed the right inverses give a
nearby real solution. The simultaneous equations at \(v_i\) are
a rational linear system after expanding point \(v\) and its
data in a rational basis of \(K\) and inverting the evaluation
matrix. Real solutions of a consistent rational linear system
are approximated by rational ones. This argument applies also
to prescribing the values of a quadratic \(Q\), followed by
the values and gradients of a cubic \(H\) whose gradient data
depend rationally and linearly on those of \(Q\).

\begin{lemma}\label{lem:jets}
Let \(b\in\cA_k\) have degree \(n+1>1\), put \(K=\Q(b)\)
and let \(r=\min(k,4)\). Suppose \(A,B\) are positive
rationals and \(\tau,\sigma\in K\) satisfy
\begin{equation}\label{eq:affine}
                      A\tau+B\sigma-b\in\Q .
\end{equation}
There are rational polynomials \(Q',H'\) in \(n\) variables
of degrees at most two and \(r\), and \(v\in K^n\), with
\[
 Q'(v)=\tau,\qquad H'(v)=\sigma,\qquad
             \nabla(AQ'+BH')(v)=0 .
\]
They can be taken arbitrarily close to a fixed real model
with \(p_0=0\), both gradients zero there, negative definite
Hessian of the combination there, and affinely independent
conjugate points.
\end{lemma}

\begin{proof}
Set \(g=A\tau+B\sigma\). We first construct a model \(G_0\)
of the combination with value \(g+b_i-b\) and zero gradient
at \(p_i\), where \(b_i=\sigma_i(b)\).

For \(r=3\) use the quadratic form \(R(X)=X^t X\), extended bilinearly over \(\CC\).
Choose a basis \(p_1,\ldots,p_n\) respecting conjugation with
\(R(p_i)=b-b_i\). For each real conjugate use a separate axis,
which is possible precisely because \(b-b_i>0\). For each
nonreal pair use the vector \((\sqrt{b-b_i+s^2},\mathrm i s)\)
and its conjugate in a separate coordinate plane, where
\(s>0\). The square root has nonzero real part, so
the vectors are independent.

Choose a real homogeneous cubic \(C\) with
\(\nabla C(p_i)=3p_i\) for \(i\ge1\). In coordinates in this
basis the pure cubes and the monomials of type \(X_i^2X_j\)
prescribe the entries of all these gradients separately.
Conjugation preserves the prescriptions. Euler's identity gives
\(C(p_i)=R(p_i)\).
Then \(G_0=g-3R+2C\) has the stated values and gradients
and negative definite Hessian at zero.

For \(r=4\) choose any basis \(p_1,\ldots,p_n\) respecting
conjugation, using \(e_i\pm\mathrm i e_j\) for each nonreal
pair. Start with \(g-X^tX\). In coordinates \(u_i\) in this
basis add a cubic and a quartic to prescribe the conjugate
values and vanishing gradients. At \(p_i\) the terms \(u_i^3,u_i^4\)
independently control the value and the derivative in direction
\(p_i\), with determinant one. The terms \(u_i^2u_j\) control
the other derivatives. These adjustments preserve all other
prescribed first jets and the Hessian at zero. Conjugation
respects the construction.

In either case, in the resulting basis write
\[
          Q_0=\tau+\sum_{i=1}^n(\sigma_i(\tau)-\tau)u_i^2 .
\]
Its coefficients in the original variables are real by
conjugation. Its gradient at zero is zero. Interpolate the
values of \(Q_0\) and the first jets of \(G_0\) by rational
polynomials \(Q'\) and \(G\) at the same points \(v_i\).
The data for \(G\) are compatible by \eqref{eq:affine}.
Take \(H'=(G-AQ')/B\).
\end{proof}

For the cubic parameters \(A=aw^2(1-w)\), \(B=dw^3\)
with rational \(a,d>0\) and \(0<w<1\), the special data
\(\tau-3b/(aw^2),\sigma-(3w-2)b/(dw^3)\in\Q\) even allow
both model Hessians to be negative definite. Take
\(Q_0=\tau-3R/(aw^2)\) and \(H_0=\sigma+(-3wR+2C)/(dw^3)\).
We use the joint estimate so that the same argument applies
in degree four.

\section{Sparse polynomials with integer coefficients}\label{sec:arith}

The preceding polynomials may have dense coefficient arrays and
large denominators. We replace them by integral forms with
absolute bounds on both coefficients and incidence. The main
point is to keep the prescribed values exact. Approximating the
objective uniformly would still allow a shift of the optimum.

\subsection{Quadratic forms with auxiliary variables}

\begin{lemma}\label{lem:dyad}
For every dyadic number \(d\in[2,4]\) there is a square
invertible integer matrix \(M\) with a distinguished column,
indexed by \(0\), such that
\[
 \min_{v\in\R^{\dim M}}
 \big(\norm{Mv}_2^2-2s v_0\big)=-d s^2\qquad(s\in\R).
\]
The absolute row and column sums of \(M\) and \(M^{-1}\) are
bounded by an absolute constant.
\end{lemma}

\begin{proof}
Choose \(n\) with \(4^nd\) integral. Write
\[
                 d=\sum_{i=0}^n r_i4^{i-n},
                 \qquad r_i\in\{1,2,3,4\}.
\]
Indeed, subtract \(\sum_{i=0}^n4^i\) from \(4^nd\) and use
\(n+1\) base-four digits for the nonnegative remainder, which
is smaller than \(4^{n+1}\).

Give a vector \(y\) coordinates \(y_i\) and \(r_i-1\) copies
\(y_{ih}\) at level \(i\). Define \(M^t y\) by listing first
\(y_n\), then all the differences
\[
       2y_i-y_{i+1}\quad(0\le i<n),\qquad
       y_{ih}-y_i\quad(1\le h<r_i).
\]
Solving from the top down multiplies the previous value by
\(1/2\) at each step and finally adds the copy differences.
The geometric series and \(r_i\le4\) bound both absolute line
sums of the inverse. The vector \(M^{-t}e_0\) has value
\(2^{i-n}\) throughout level \(i\). Completing the square in
\(Mv\) now gives the claim.
\end{proof}

\begin{lemma}\label{lem:scalar}
Every rational \(\tau\in[0,1]\) has a representation
\[
                   \tau s^2=\min_x Q(s,x)
\]
by an integral quadratic form of bounded absolute row sums.
The minimizing vector is unique, rational linear in \(s\), and
has \(\ell^1\) norm at most an absolute constant times \(|s|\).
\end{lemma}

\begin{proof}
Write \(\tau=p/t\) and choose a power of two \(N\) with
\(N/2<t\le N\). Put \(a=(2t-p)/N\), \(b=t/N\). These dyadics
satisfy \(1/2\le a\le2\), \(1/2<b\le1\). With \(s\) a
homogenizing variable,
\begin{equation}\label{eq:schur}
      \min_v(2s^2-2asv+abv^2)=(2-a/b)s^2=\tau s^2 .
\end{equation}
To obtain a form with integral coefficients,
take \(h=\lceil a+ab\rceil+2\). The form on the left before
minimization is
\[
 2(s+v)^2+6s^2+hv^2
       -(2+a)(s+v)^2-(4-a)s^2-(h-a-ab)v^2 .
\]
All three subtracted coefficients lie in \([2,4]\). Replace each
negative square by the objective of Lemma~\ref{lem:dyad}, using
fresh coordinates. The resulting form \(Q(s,x)\), where \(x\)
includes \(v\), has an integral symmetric matrix with bounded
absolute row and column sums.

The minimizing \(v=s/b\) is unique. Each of the three other
blocks has the unique minimizer
\(s' M^{-1}M^{-t}e_0\) with \(s'=s+v,s,v\), respectively.
The row and column bounds give the assertion.
\end{proof}

Call the incidence of a variable the number of nonconstant
monomials with nonzero coefficient in which it occurs.
By negating the last representation and adding an integral
square coefficient, any bounded rational multiple of a square
is the maximum of an integral quadratic form over extra
variables. For a mixed term use
\(2xy=(x+y)^2-x^2-y^2\). Consequently a rational quadratic form
of bounded incidence and bounded coefficients is the maximum
of an integral form with both bounds retained up to constants.
The extra variables at equality are unique rational linear
functions of the inputs with total \(\ell^1\) norm bounded
by a constant times the input norm. Indeed each input occurs in
boundedly many of the square substitutions.

The following version allows arbitrarily many simultaneous
interactions provided the individual mixed coefficients are
small enough. The diagonal coefficients need no such smallness.

\begin{lemma}\label{lem:matrix}
There is an absolute \(C_0\) such that, for each \(h\), there
is a \(\delta_h>0\) with the following property. Let \(D\)
be a rational quadratic form on \(\RR^h\). Assume the
coefficients of squares and mixed terms are bounded in
absolute value by \(2\) and \(\delta_h\), respectively. There is an integral
quadratic form \(T\) with coefficients and incidences bounded
by \(C_0\) such that
\[
                 D(z)=\max_u T(z,u).
\]
The unique maximizing \(u\) is rational linear in \(z\) and
satisfies \(\norm u_1\le C_0\norm z_1\).
\end{lemma}

\begin{proof}
For each \(z_i\) take a binary tree of depth \(j\ge1\) with
\(2^j\ge h\), rooted at \(z_i\). Give its nonroot vertices
variables \(x\). The equations
\(x_{\rm child}=x_{\rm parent}/4\) have the form \(Mx=Nz\).
The strict triangular part of \(M\) has absolute column sums
at most \(1/2\) and absolute row sums at most \(1/4\). Thus
\(M^{-1}\) has absolute line sums at most two. The intended
leaf values are \(4^{-j}z_i\).

Write \(D=D_0+D_1\) for the diagonal and mixed parts. On the
leaves write \(V(x)\) for the form obtained from \(D_1\) by
assigning a different leaf to each use of \(z_i\) and multiplying
the corresponding coefficient by \(4^{2j}\). Take
\(\delta_h=4^{-2j}\) for the least admissible \(j\).
The leaves occur in disjoint pairs, so \(\norm{\nabla^2 V}_2
\le1\) in operator norm. At \(x_*=M^{-1}Nz\) we have
\(V(x_*)=D_1(z)\).

A penalty on the tree equations alone would generally move
the maximizing leaf values. Introduce another vector \(y\) and
use the quadratic form
\begin{align*}
 D_0(z)+V(x)+y^t(Mx-Nz)
       -20\big(\norm{Mx-Nz}_2^2+
               \norm{M^ty+\nabla V(x)}_2^2\big).
\end{align*}
Let \(e=x-x_*\), \(u=Mx-Nz\), \(v=M^ty+\nabla V(x)\).
The excess over \(D(z)\) is exactly
\[
        e^t v-V(e)-20(\norm u_2^2+\norm v_2^2).
\]
Since \(\norm e_2\le 2\norm u_2\), this is negative unless
both residuals vanish. The resulting \(x,y\) are rational
linear in \(z\) and the line sum bounds give the required
\(\ell^1\) estimate. Every coefficient and incidence in the
new rational form is absolutely bounded because each equation
and each variable has bounded incidence. The square substitutions
above complete the proof.
\end{proof}

\subsection{Exact values and gradients on the simplex}

For an integer \(D\), say that a polynomial on \(\Delta_I\)
with distinguished label \(0\) satisfies the bounds \(D\) if it
is written in the variables \(z_i\), \(i\ne0\), with integral
coefficients of absolute value at most \(D\), incidences at most
\(D\), and at most \(D\) linear monomials. The last condition
will allow us to use label zero in a product.

\begin{proposition}\label{prop:encode}
There is an absolute \(D\) with the following property.
Suppose \(b\in\cA_k\), \(K=\Q(b)\), \(r=\min(k,4)\) and the
data \(A,B,\tau,\sigma\) satisfy \eqref{eq:affine} as in
Lemma~\ref{lem:jets}, allowing \(K=\Q\). Take
\(0<\tau,\sigma<1\). For every \(\eta>0\) we can construct
\(Q,H\) of degrees at most two and \(r\) satisfying the bounds
\(D\) on the same simplex. At a full-support vector \(z^*\)
over \(K\) they take the values \(\tau,\sigma\). With an
affine map \(X\), \(v=X(z^*)\), and a polynomial \(Q'\) of
degree at most two we have
\begin{equation}\label{eq:upper}
 \begin{aligned}
 Q(z)&\le Q'(X(z)),\qquad Q'(v)=\tau,\\
 AQ'(X(z))+BH(z)&\le A\tau+B\sigma-c_0\norm{X(z)-v}_2^2 .
 \end{aligned}
\end{equation}
Here \(c_0>0\) and a bound on \(\norm{\nabla^2 Q'}\) are
independent of \(\eta\), while \(\norm{\nabla Q'(v)}_2\)
and \(\max_z\norm{X(z)-v}_2\) are at most \(\eta\).
Simultaneous equality with \(X=v\) holds only at \(z^*\).
\end{proposition}

\begin{proof}
We first work with signed coordinates of total absolute value
at most an absolute integer \(S\). Take
\(S>100(C_0+1)\), with \(C_0\) as in Lemma~\ref{lem:matrix},
enlarged to be at least one and to include the norm constant
for the bounded number of square substitutions on coefficients
of size at most four used in Appendix~\ref{sec:recursive}. For a rational constant use
Lemma~\ref{lem:matrix} on one coordinate fixed at 1. Two
independent applications give the rational case before the
final change of coordinates.
Here \(X=v=0\) and \(Q'=\tau\).

Otherwise use Lemma~\ref{lem:jets}. Write \(\xi\) for the
argument and take \(X=\xi=\nu u\) for arbitrarily small
rational \(\nu>0\). Take the perturbation small enough that
\(\norm v_1<\nu^2\), \(\norm{\nabla Q'(v)}_2\le\eta\) and
the Hessian of \(Q'\) is bounded by a constant fixed by the
model. In a fixed ball about zero, Taylor's inequality gives
\[
 AQ'(\xi)+BH'(\xi)\le A\tau+B\sigma-c\norm{\xi-v}_2^2
\]
for a fixed \(c>0\). Decreasing \(\nu\) makes the whole
domain \(\norm u_1\le S\) map into this ball within \(\eta\)
of \(v\).

\smallskip
\noindent\textbf{Disjoint products.}
Write \(H'=H'_{\le2}+H'_{\ge3}\) by degree. We shall factor
\[
                        H'_{\ge3}(\xi)=V(L\xi)
\]
where \(V(y)\) is a sum of monomials on disjoint sets of
three or four new variables, all with coefficient one, and
each row of \(L\) has just one possible nonzero entry.
For each monomial \(a\xi_{i_1}\cdots\xi_{i_j}\), \(j=3,4\),
use \(N\) copies of a product, with fresh variables even for
repeated indices. Split \(a/N\) into \(j\) rational factors
of magnitude \(O(N^{-1/j})\). For instance take the first
\(j-1\) equal to a rational in
\([N^{-1/j},2N^{-1/j}]\) and solve for the last. These are
the entries of the corresponding rows of \(L\). We include
zero coefficients if necessary to fix the dimensions before
choosing the perturbation. Constants here may depend on the
model but are uniform over small perturbations.

Let \(J(\xi)\) be the affine vector function interpolating
\(\nabla V(Lv_i)\) at the \(n+1\) conjugate points \(v_i\).
Its coefficients are rational. Indeed the coefficients of an
affine function meeting these conjugate prescriptions are the
solution of a nonsingular rational system, by the evaluation
matrix argument in Appendix~\ref{sec:critical}.
For any fixed \(\kappa>0\) we can choose \(N\) so large that
throughout a fixed bounded ball about zero containing all the
\(v_i\) and the local real ball,
\begin{equation}\label{eq:graderr}
 \norm{\nabla V(L\xi)-J(\xi)}_2\le \kappa\norm{\xi-v}_2
 \qquad\text{for real }\xi\text{ in the ball}.
\end{equation}
In fact each component belonging to a degree-\(j\) product,
and its first derivatives in \(\xi\), are
\(O(N^{-(j-1)/j})\) there. The same holds for its affine
interpolant since the inverse interpolation matrices stay
bounded. There are \(O(N)\) such components, so the derivative
norm of the difference tends to zero, at rate \(O(N^{-1/6})\)
or faster. The difference vanishes at \(v\).
Splitting a term into copies is what makes this error small.

\smallskip
\noindent\textbf{A correction of degree two.}
For \(e=y-L\xi\) use the polynomial
\begin{equation}\label{eq:extended}
       H'_{\le2}(\xi)+V(y)-e^tJ(\xi)-C\norm e_2^2 ,
       \qquad C=10(S+1)^2 .
\end{equation}
The integer \(C\) is absolute. Choose \(\nu\) small enough
that \(\norm{L\nu u}_1\le1\) for \(\norm u_1\le S\), uniformly
in the subsequent perturbation. On \(\norm y_1\le S\)
the Hessian of \(V\) has operator norm at most \(3(S+1)^2\),
since its monomials are disjoint. Taylor expansion at \(L\xi\)
and \eqref{eq:graderr} show that \eqref{eq:extended} is at most
\[
  H'(\xi)+\kappa\norm{\xi-v}_2\norm e_2-2\norm e_2^2
       \le H'(\xi)+\tfrac14\kappa^2\norm{\xi-v}_2^2-\norm e_2^2 .
\]
Choose \(\kappa\) with \(B\kappa^2/4<c/2\). Combining the
estimates gives \eqref{eq:upper} with \(c_0=c/2\) before
integer conversion, with equality at \(\xi=v\) precisely
for \(y=Lv\).

\smallskip
\noindent\textbf{Integral coefficients and positive weights.}
Leave the integral part \(V(y)-C\norm y_2^2\) untouched.
The rest of \eqref{eq:extended} and the polynomial \(Q'(\nu u)\)
are rational quadratics or lower. Homogenize them separately
with a coordinate fixed at one. With \(N\) already fixed,
their square coefficients are bounded by two and their mixed
coefficients can all be made as small as desired. For terms
containing \(u\) this follows from the factor \(\nu\).
For terms linear in \(y\) with no \(u\) it follows from
\(J(0)\to0\), since \(v\to0\), \(J(v)=\nabla V(Lv)\to0\)
and the affine coefficients stay bounded. The only remaining
coefficients are the constant terms \(Q'(0),H'(0)\), tending
to \(\tau,\sigma\). Thus we may first fix \(N\), next decrease
\(\nu\), then approximate the model closely enough to apply
Lemma~\ref{lem:matrix} to both forms, with separate extra
variables. Their dimensions before this application were fixed
at the first step. At equality the inputs \(u=v/\nu,y=Lv\)
have total absolute value less than one for small \(\nu\).
The two lists of optimizing extra variables together have
\(\ell^1\) norm at most \(4C_0\).

Change the sign of each coordinate as needed to make the
designated point nonnegative, and fix every coordinate zero
there at zero throughout. Substitute \(S z_i\), \(i\ne0\),
for the remaining signed coordinates, with one common slack
label \(0\). The domain is inside the bounds used above.
The designated point lies in it with positive mass left for
label zero. All its weights are positive, and all equality
claims follow from the strict losses and the uniqueness in
Lemma~\ref{lem:matrix}. Fixing the homogenizing coordinate
at one creates only boundedly many linear terms, by its
incidence bound. The substitutions multiply coefficients by
at most \(S^4\). This proves all the absolute bounds.
All extra optimizing variables are rational linear functions
of the homogenized inputs. The point \(u=v/\nu,y=Lv\)
is over \(K\) and the remaining substitutions preserve this
field.
\end{proof}

\subsection{Prescribing zero weight on the default label}

A second form of Proposition~\ref{prop:encode} will
produce a simple graph at the optimum. The default label
is needed when mapping products. We want to keep that
label available for maps while giving it weight zero at
the unique maximum. The equation \(\sum_{i\ne0}z_i=1\)
would introduce too many interactions if we penalized
its square directly.

\begin{lemma}\label{lem:empty-default}
Proposition~\ref{prop:encode} also holds with
\(z^*_0=0\) and \(z_i^*>0\) for all \(i\ne0\), in place of
full support. An absolute bound \(D\) suffices for both
versions.
\end{lemma}

\begin{proof}
We first record a stronger estimate for the cost of the
auxiliary coordinates. Write \(p=3/4\) and
\(S_p(x)=\sum_i |x_i|^p\). In Lemma~\ref{lem:matrix}
we have
\[
                    S_p(u)\le C_* S_p(z)
\]
for an absolute constant. Indeed, subadditivity of
\(u^p\) on \([0,\infty)\) gives
\[
           S_p(Ax)\le \left(\max_j\sum_i|A_{ij}|^p\right)S_p(x).
\]
For \(M^{-1}\) in Lemma~\ref{lem:dyad} the row and column
sums of the \(p\)-th powers are bounded, by the same
geometric series with ratio \(2^{-p}\) and multiplicity
at most four. Thus the minimizer in Lemma~\ref{lem:scalar}
costs \(O(|s|^p)\), since \(1/b\le2\). The bounded
incidence square substitutions preserve such an estimate.
In the binary trees of Lemma~\ref{lem:matrix}, the column
sums of the \(p\)-th powers in the inverse are at most
\(\sum_{j\ge0}(2\cdot4^{-p})^j\), and the row sums are
bounded by the same series. This applies to the transpose
as well. Both \(N\) and the Hessian of \(V\) have bounded
entries and bounded column incidence. Apply the estimate
first to \(x_*=M^{-1}Nz\), then to
\(y=-M^{-t}\nabla V(x_*)\), and finally to the square
substitutions.

Increase the absolute integer \(S\) in the proof of
Proposition~\ref{prop:encode} before making any of the
choices depending on the input. The two applications of
Lemma~\ref{lem:matrix} have inputs with bounded \(S_p\)
at equality. In fact, after choosing the number of copies
\(N\), the pre-conversion dimensions are fixed and the
coordinates \(v/\nu,Lv\) can be made arbitrarily small.
We may take their combined \(S_p\) at most one. The two
homogenizing entries contribute two more. The same bound
holds in the rational case. After the sign changes,
deletion of zero entries and division by \(S\), the
positive weights \(t_i\) of the old nondefault labels
therefore satisfy
\[
              \sum_i t_i^p\le (1+3C_*)S^{-p}<1/4 .
\]
The constant \(10(S+1)^2\) in~\eqref{eq:extended}
multiplies a term retained outside the two conversions,
so the bound \(C_*\) is independent of \(S\).

Choose \(\ell_i\) maximal with
\((2/5)^{\ell_i}>t_i\). Since \(2(2/5)^p>1\),
\[
        2^{-\ell_i}\le 2t_i^p,\qquad
        \sum_i 2^{-\ell_i}<1 .
\]
There is a finite full binary tree with a separate leaf
of depth \(\ell_i\) for each \(i\), and possibly other
leaves. To see this, in order of increasing depth choose
disjoint dyadic intervals of lengths \(2^{-\ell_i}\)
successively from the left of \([0,1]\), and complete the
rest at the largest depth. The bound on \(\sum_i t_i^p\) ensures that all
\(\ell_i\) are positive. If the list is empty, use a
root and two unused leaves.

Introduce a simplex coordinate \(s_v\) at each internal
vertex and impose \(5s_{\rm root}=1\). For an internal
child \(w\) of \(v\) impose \(5s_w=2s_v\). For a leaf
of \(v\) assigned to \(i\), impose \(z_i+u_i=2s_v\)
with a new coordinate \(u_i\). For an unused leaf impose
\(u=2s_v\) with its own coordinate. Subtract the squares
of all residuals from \(Q\). The old polynomials ignore
the new coordinates, which can be added to the default
mass when applying the original upper bounds. The new
terms have bounded coefficients and incidences, and only
the root equation introduces a linear term.

At equality the mass below and including each internal
vertex \(v\) is \(5s_v\) by induction. Thus the entire
mass is used and the default label has weight zero. A
leaf of depth \(\ell_i\) receives mass \((2/5)^{\ell_i}\),
strictly more than the required \(t_i\), so every new
coordinate is positive. For the prescribed old weights
the equations determine the new coordinates uniquely
over \(K\). The upper bounds and the equality condition
in~\eqref{eq:upper} follow.
\end{proof}

\section{Zero-one patterns and equal weights}\label{sec:pattern}

Fix \(k\ge3\). From now on \(r=\min(k,4)\).
The integers \(m,M,R\) in the finite construction are local
to it and are chosen independently of the machine model. We use the bounds \(D\) of Proposition~\ref{prop:encode}.
All constants in this section may depend on \(k,D\) and on fixed
integers chosen in terms of them. They are independent of the
number of labels and of the real algebraic inputs.

\subsection{An additional color within each group}

Let \(Q,H\) be any two polynomials as in the proposition.
Homogenize to degrees two and \(r\) by multiplying each term by
a power of \(\sum_{i\in I}z_i\). Write \(T_2,T_r\) for the
symmetric coefficient tensors, with the convention
\(Q(z)=\sum_{i,j}T_2(i,j)z_i z_j\), and similarly for \(H\).
Then \(j! T_j\) has integer entries bounded by a fixed \(D_1\)
for \(j=2,r\).
For each fixed list of all but one of the inputs,
\begin{equation}\label{eq:default}
 T_j(i,i_2,\ldots,i_j)=T_j(0,i_2,\ldots,i_j)
 \quad\text{for all but at most }D_1\text{ labels }i .
\end{equation}
Indeed a monomial of degree \(h\le j\) contributes the average
over injections of its \(h\) factors into the \(j\) slots.
This gives the integrality and boundedness. A change in the
first slot requires either a linear monomial or a monomial
also using a label in a fixed slot. The bounds on incidence
and the number of linear monomials give \eqref{eq:default}.

Attach to each label a color in \(\Z/M\Z\), where \(M\)
is a sufficiently large multiple of eight fixed below.
There will be a list of symmetric binary tests indexed by
types \(t\), and one symmetric \(r\)-ary test. They have the
following properties.
\begin{enumerate}
\item With independent uniform colors, for each binary type
and for the \(r\)-ary test the respective probabilities of
acceptance, at independent labels of law \(z\), are
\begin{equation}\label{eq:color-test}
        g(z)=\tfrac12+\alpha Q(z),\qquad
        h(z)=\gamma+\theta H(z)
\end{equation}
for fixed positive rational \(\alpha,\gamma,\theta\).
The \(r\)-ary test always requires distinct colors.
\item At fixed colors the exception bound
\eqref{eq:default} holds also for the tests, with a possibly
larger absolute bound \(D_2\), uniformly over the types.
\item Averaged over the binary types, the gain from replacing
the actual colors by independent uniform colors has a
uniform quadratic lower bound at each fixed marginal \(z\).
\end{enumerate}

We give two versions of the binary tests. The first uses
the full-support weights of Proposition~\ref{prop:encode}.
The second uses Lemma~\ref{lem:empty-default} and excludes
repeated entries on the positive support. The second is
needed to obtain the factor \(1+\xi\) for finite optima
in Theorem~\ref{var:algebraic}.

Here is the binary construction. For a label pair \(i,j\)
write \(d_{ij}=M/2+2T_2(i,j)\), so \(3M/8\le d_{ij}\le5M/8\)
for large \(M\). The type consists of an integer \(a\in[1,M]\)
and a permutation of the colors, giving \(R=M\cdot M!\)
types. Put
\[
         b_{ij}=\tfrac18(1+\one_{i=j\ne0}).
\]
In the second version only, replace \(b_{ii}\) by
\(d_{ii}/M\) for \(i\ne0\). On the colors take a regular symmetric zero-one matrix with
row sum \(d_{ij}\). Its whole diagonal is one if
\(a\le d_{ij}-M b_{ij}\), and zero otherwise. Such a matrix
exists by taking the required number of perfect matchings
from a factorization of the complete graph on \(M\) vertices,
and adding the diagonal when required. One factorization labels
the vertices by \(\infty\) and residues modulo \(M-1\), pairing
\(\infty\) with \(u\) and \(u+j\) with \(u-j\) in round \(u\).
Use a fixed choice depending only on the degree and diagonal.
Conjugate the matrix by the permutation in the type. The result
tests the two colors. Regularity gives \eqref{eq:color-test} with
\(\alpha=2/M\). The equality condition in \(b_{ij}\)
adds at most one exception in \eqref{eq:default} in
either version. In the second version the test for
\(i,i\) with \(i\ne0\) always has diagonal zero.

For the \(r\)-ary test take \(D_1+1+r!T_r(i_1,\ldots,i_r)\)
full translation orbits of \(r\)-sets of colors, in a common
fixed ordering, and accept all orders of each selected set.
There are enough full orbits for large \(M\). For instance
the sets \(\{0,\ldots,r-2,t\}\), \(r\le t<M/3\), have a
unique longest circular gap and give distinct full orbits.
This gives \eqref{eq:color-test} with
\(\gamma=r!(D_1+1)/M^{r-1}\) and
\(\theta=(r!)^2/M^{r-1}\).
Fix \(M\) large enough also that \(\alpha<1/8\) and
\(\gamma+\theta<1/2\).

\subsection{The loss from unequal color weights}

Write \(u_{pi}\) for a joint probability vector on colors
\(p\) and labels \(i\), with label marginal \(z_i\). Put
\[
 e_{pi}=u_{pi}-z_i/M,\qquad t_p=\sum_i e_{pi},\qquad
 E(u)=\sum_p\left(t_p^2+\sum_{i\ne0}e_{pi}^2\right).
\]
Both the binary tests separately and the \(r\)-ary test have
zero first variation at \(u_{pi}=z_i/M\) in directions fixing
\(z\). For binary tests this is regularity. For the other test
it follows from translation invariance.

For a fixed label pair, the binary matrix averaged over types
has diagonal \(d_{ij}/M-b_{ij}\) and off-diagonal
\(d_{ij}/M+b_{ij}/(M-1)\). Thus its quadratic contribution
on deviations, summed over label pairs, satisfies
\begin{equation}\label{eq:phase}
     -\frac{M}{M-1}\sum_{p,i,j} b_{ij}e_{pi}e_{pj}
       \le-\frac{M}{8(M-1)}E(u).
\end{equation}
There is equality in the first version. In the second
only the coefficients of squares in the sum increase,
since \(d_{ii}/M\ge3/8\).

For any individual test the absolute change in acceptance
probability from the equal-color point is \(O(E(u))\).
We give the dimension-independent estimate. In a second
derivative along the segment to \(u\), fix the other slots
and both remaining colors. Let \(B_{ij}\) be the resulting
binary table of labels. Write
\[
 B_{ij}= B_{00}+(B_{i0}-B_{00})+(B_{0j}-B_{00})
       +(B_{ij}-B_{i0}-B_{0j}+B_{00}).
\]
The two single-index differences have bounded support. The
last matrix is zero in row and column zero and has boundedly
many nonzero entries in every row and column by
\eqref{eq:default}. It has bounded Euclidean operator norm.
The contraction against \(e_{pi}e_{qj}\) is therefore
\(O(E(u))\), with constant terms using \(t_p,t_q\).
The remaining slots are averaged against probability vectors
and there are only \(M^2\) color pairs. Integration of the
second derivative proves the bound. In particular
\eqref{eq:phase} gives a loss at least \(E(u)/16\) even if the
type distribution is sufficiently close to uniform.

\subsection{Roots and groups}

Take a fixed large integer \(m\ge k\), to be specified in
Appendix~\ref{sec:contact}, and let \(q\) tend to infinity through
multiples of \(R\). Use \(q\) individual root labels, divided
equally into the \(R\) types, and \(m\) disjoint groups, each
with the color-label pairs just constructed. Identify the
types with \(\Z/R\Z\). An allowed \(k\)-tuple may never
repeat a root. Let \(j\) count entries from groups,
including repetitions.
\begin{itemize}
\item Allow every tuple with distinct group indices.
\item If \(j=2\) and the two entries are in one group,
apply the binary test with type the sum of the root types
modulo \(R\).
\item If \(j=r\) and all \(r\) entries are in one group,
apply the \(r\)-ary test.
\end{itemize}
All other tuples are forbidden. In particular no \(k\) entries
of the same group and color form an allowed tuple.
Call the resulting pattern \(P\). A pattern is minimal if
deleting any label decreases its maximum value.

Let \(y_1,\ldots,y_q\) be root weights of sum \(s=1-w\),
and \(x_1,\ldots,x_m\) group weights of sum \(w\). Put
\[
 \rho_j=(q)_j/q^j,\qquad
 U_j(y)=j!e_j(y),\qquad
 d_i=y_i-s/q,\quad \xi_i=x_i-w/m .
\]
Here \((q)_j\) is the falling factorial and \(e_j\) is the
elementary symmetric function, both equal to one at \(j=0\).
Write \(z_i\) for the conditional label law of group \(i\).

\begin{lemma}\label{lem:balance}
At every maximum for all sufficiently large \(q\) one has
\(0<w\le C_1/q\), equal root weights and independent uniform
colors conditional on the label in every positive group.
The value with these last two choices is
\begin{align}
 \Phi(w,x,z)={}&\sum_{j=0}^k\binom kj
       \rho_{k-j}s^{k-j} j!e_j(x)\nonumber\\
 &+\binom k2\rho_{k-2}s^{k-2}\sum_i x_i^2 g(z_i)
   +\binom kr\rho_{k-r}s^{k-r}\sum_i x_i^r h(z_i).
 \label{eq:phi}
\end{align}
All bounds are uniform in the polynomials satisfying the
specified bounds.
\end{lemma}

\begin{proof}
Putting equal mass on the roots alone gives \(\rho_k\).
Allowing all group entries but still requiring distinct roots
gives the upper bound
\[
 A_q(w)=\sum_{j=0}^k\binom kj\rho_{k-j}s^{k-j}w^j
                 =\rho_k+O(w/q),
\]
since pair averaging gives \(U_j(y)\le\rho_j s^j\).
At an optimum, the events that all entries lie in a single
group and color or that the first two positions repeat a
root show that
\[
             w^k/(mM)^{k-1}\le1-\rho_k,\qquad
             \sum_i y_i^2\le1-\rho_k .
\]
Thus \(w=o(1)\) and \(\max y_i=o(1)\). The all-root term loses
at least \(c_1\norm d_2^2\) from its symmetric upper bound.
Indeed averaging a pair of weights \(a,b\) gains
\[
          \frac{k(k-1)}4(a-b)^2 U_{k-2}(y_{\rm rest}).
\]
The last factor tends uniformly to one throughout repeated
averaging, by the bound on the largest weight. Averaging a
largest and a smallest coordinate until convergence gives the
claim by summing the decreases \((a-b)^2/2\) in squared deviation.
Consequently \(\norm d_1\le\sqrt q\norm d_2=O(\sqrt w)\).

Given \(k-2\) distinct root samples, their type sum now has
distribution \(o(1)\) from uniform in total variation. Indeed
independent uniform root samples give a uniform sum, the
probability of a collision tends to zero, and replacing their
law by \(y/s\) costs \(O(\norm d_1)\) by telescoping.
At fixed \(x,y,z\) replacing the colors of group \(i\)
by independent uniform colors gains at least a constant
times \(x_i^2 E(u_i)\) in the binary term, by
\eqref{eq:phase} and \(U_{k-2}(y)=1-o(1)\). The \(r\)-ary
term can lose at most \(O(x_i^r E(u_i))\), and all other
terms are unchanged. Since \(x_i\le w=o(1)\), the asserted
color uniformity follows.

At those weights the binary averages are independent of
type, so equal root weights maximize every term and strictly
improve the all-root term unless already equal. This proves
\eqref{eq:phi}. The binary case now loses at least a constant
times \(\sum x_i^2\) relative to \(A_q(w)\), since
\(g(z_i)\le5/8\). Thus \(w^2/m=O(w/q)\), as desired.
Giving a small mass \(w\) to the groups has derivative
\(k(\rho_{k-1}-\rho_k)>0\) at zero, so \(w>0\).
\end{proof}

\section{Prescribing the maximum}\label{sec:contact}

We first choose the desired real values of the two polynomials
at a common label vector. Put \(c=\binom k2\). For
\(0\le\tau,\sigma\le1\) define
\begin{align}
 P_q(w\mid\tau,\sigma)
   &=\sum_{j=0}^k\binom kj
      \rho_{k-j}(1-w)^{k-j}w^j a_j ,\label{eq:contact}\\
 a_2&=1-D(\tau)/m,\qquad D(\tau)=\tfrac12-\alpha\tau,\nonumber\\
 a_r&=(m)_r/m^r+(\gamma+\theta\sigma)/m^{r-1},\qquad
 a_j=(m)_j/m^j\quad(j\ne 2,r).\nonumber
\end{align}
This is \eqref{eq:phi} at equal group masses and common
values \(\tau,\sigma\). We take \(m\) sufficiently large that
\(a_k<1\) uniformly and
\begin{equation}\label{eq:m}
           m\big(1/D(3/4)-1/D(1/4)\big)>R.
\end{equation}
In particular all \(a_j\) are in \((0,1]\).

\begin{lemma}\label{lem:window}
For every sufficiently large multiple \(q\) of \(R\), the
polynomial in \eqref{eq:contact} has a unique interior maximum
at \(w=w_0\), with \(q w_0\) bounded. Its maximum
\(M_q(\tau,\sigma)\) satisfies, uniformly on the unit square,
\begin{equation}\label{eq:window}
 M_q(\tau,\sigma)=1-\frac c q+
       \frac{\kappa_k+cm/D(\tau)}{q^2}+O(q^{-3}),
\end{equation}
where \(\kappa_k\) is the coefficient of \(q^{-2}\) in \(\rho_k\).
For any sufficiently large fixed \(C_2\), on \(0\le w\le C_2/q\)
we have
\[
         P_q(w\mid\tau,\sigma)\le
         M_q(\tau,\sigma)-c_2(w-w_0)^2
\]
for some fixed \(c_2>0\) and all sufficiently large \(q\).
\end{lemma}

\begin{proof}
The loss in the \(j=k\) term relative to \(A_q(w)\) is at
least a constant times \(w^k\), giving \(w=o(1)\) at a
maximum. The loss in the \(j=2\) term then gives \(w=O(1/q)\).
For bounded \(u\), expansion of \eqref{eq:contact} gives
\[
 P_q(u/q\mid\tau,\sigma)
 =1-\frac c q+
      \frac{\kappa_k+2cu-cD(\tau)u^2/m}{q^2}+O(q^{-3})
\]
with the same error bound for the first two derivatives in
\(u\). Here \(k(\rho_{k-1}-\rho_k)=2c/q+O(q^{-2})\)
gives the linear term. Strict concavity on the indicated range,
the derivative at zero and \(qw_0=m/D(\tau)+O(q^{-1})\)
give all the claims.
\end{proof}

\begin{lemma}\label{lem:choose}
Given any lower bound for \(q\), all \(b\in\cA_k\)
sufficiently close to one from below can be expressed as
\(M_q(\tau,\sigma)\), with \(q\) a multiple of \(R\) above
the bound, \(0<\tau,\sigma<1\), and data to which
Proposition~\ref{prop:encode} applies. One can take \(w_0\)
rational and \(\tau,\sigma\in\Q(b)\).
\end{lemma}

\begin{proof}
The maximum is continuous and strictly increasing in each
parameter since both coefficients are positive in the interior.
For all sufficiently large consecutive multiples of \(R\), the
intervals
\[
               (M_q(1/4,1/2), M_q(3/4,1/2))
\]
overlap by \eqref{eq:m} and \eqref{eq:window}. Both endpoints
move by \(cR/q^2+O(q^{-3})\). The intervals thus cover a
terminal open interval. Fix \(b\) in one of them and start at
a pair \((\tau',1/2)\) giving \(b\).

Choose a rational \(w_0\)
sufficiently close to the corresponding maximizing weight and
solve the two equations
\begin{equation}\label{eq:match}
          P_q(w_0\mid\tau,\sigma)=b,\qquad
          \partial_w P_q(w_0\mid\tau,\sigma)=0 .
\end{equation}
Their determinant is nonzero. Up to positive rational factors
the two coefficient functions in the first equation are
\[
          w^2(1-w)^{k-2},\qquad w^r(1-w)^{k-r},
\]
and the ratio of the second to the first has positive derivative.
The solution stays inside the open unit square by continuity.
The concavity interval in Lemma~\ref{lem:window} can be taken
large enough to contain \(w_0\) and every possible maximum,
so \(w_0\) gives the global maximum. Write \(s_0=1-w_0\) and
\begin{align*}
 p(s)&=\binom k2\rho_{k-2}s^{k-2}\alpha,
 &A&=p(s_0)w_0^2/m,\\
 t(s)&=\binom kr\rho_{k-r}s^{k-r}\theta,
 &B&=t(s_0)w_0^r/m^{r-1}.
\end{align*}
Then \(A,B\) are positive rationals, \(\tau,\sigma\in\Q(b)\),
and \eqref{eq:affine} follows from the first equation of
\eqref{eq:match}. In particular, for \(k=3\) put
\[
                  a=3\alpha/m,\qquad d=\theta/m^2 .
\]
The coefficients are exactly \(aw^2(1-w)\) and \(dw^3\).
The slopes of \(\tau,\sigma\) as functions of \(b\) are
\(3/(aw_0^2)\) and \((3w_0-2)/(dw_0^3)\), respectively, by
\eqref{eq:match}.
\end{proof}

\subsection{Stability under changes of the label distributions}

\begin{lemma}\label{lem:joint}
Take contact data as in \eqref{eq:match} and functions \(Q,H\)
satisfying \eqref{eq:upper} and its size and equality
conditions, including the values at \(z^*\). We allow \(H\)
to include an additional term, provided these hypotheses
hold for the resulting function. Fix \(C_2>C_1\) sufficiently
large in Lemma~\ref{lem:window}. For sufficiently large \(q\)
and then sufficiently small \(\eta\), the unique maximum of
\eqref{eq:phi} on \(0\le w\le C_2/q\) is \(b\), at
\(w=w_0\), \(x_i=w_0/m\), \(z_i=z^*\).
\end{lemma}

\begin{proof}
Write \(\xi_i=x_i-w/m\). Setting all \(z_i=z^*\) gives
\begin{equation}\label{eq:bulk}
  \Phi(w,x,(z^*)_i)
   \le b-c_3\big((w-w_0)^2+\norm{\xi}_2^2\big)
\end{equation}
for some \(c_3>0\). Indeed at fixed \(w\), pair averaging
maximizes each distinct-group sum. The full term with two
group entries loses exactly
\(c\rho_{k-2}s^{k-2} D(\tau)\norm\xi_2^2\) from its balanced
value. The extra term with \(r\) entries of one group can
gain only \(O(w^{r-2}\norm\xi_2^2)\), by Taylor's formula
for \(\sum x_i^r\) at equal masses. Apply the preceding bound
on the maximum in \(w\). Equality with value \(b\) is attained
at \(w_0,x_i=w_0/m\).

Put \(X_i=X(z_i)\), \(\Delta X_i=X_i-v\). By the two
inequalities in \eqref{eq:upper} the gain from changing
labels in group \(i\) is at most
\begin{equation}\label{eq:gain}
 x_i^2\left[
 \left(p(s)-x_i^{r-2}t(s)A/B\right)(Q'(X_i)-\tau)
 -\frac{x_i^{r-2}t(s)c_0}{B}\norm{\Delta X_i}_2^2\right].
\end{equation}

In particular the coefficient multiplying \(Q'(X_i)-\tau\)
inside the brackets vanishes at the prescribed masses.
The bounded Hessian gives
\[
 |Q'(X_i)-\tau|\le\eta\norm{\Delta X_i}_2+
                              C_4\norm{\Delta X_i}_2^2 .
\]
The first coefficient in brackets is bounded by a constant
times \(|w-w_0|+|\xi_i|\), by the mean value theorem.

For fixed data, take a neighborhood of the prescribed masses
in which \(x_i\ge w_0/(2m)\) for every \(i\) and the quadratic
error with coefficient \(C_4\) is absorbed by half the loss
in \eqref{eq:gain}. Completing squares on the linear term
gives a total gain at most
\(C_5\eta^2((w-w_0)^2+\norm{\xi}_2^2)\). Choose
\(C_5\eta^2<c_3\). Outside the neighborhood the loss in
\eqref{eq:bulk} is bounded below by a positive constant for
these fixed data. There the total upper bound for the gain
can be made smaller by shrinking the range of \(X-v\).
The bounds on the range and gradient thus suffice. At the
prescribed masses equality requires \(X_i=v\) and both
bounds in \eqref{eq:upper} to be tight for every \(i\),
forcing \(z_i=z^*\).
\end{proof}

\begin{proposition}\label{prop:balance}
With \(q\) as large as required independently of the input
complexity, the data in Lemma~\ref{lem:choose} give a pattern \(P\)
with \(\lambda(P)=b\) and a unique maximizing vector,
all of whose entries belong to \(\Q(b)\). In the first version \(P\) is minimal and the
maximizer has full support. In the second the only zero
coordinates are the labels with index \(0\) in the groups,
and the positive support induces a simple graph.
\end{proposition}

\begin{proof}
Take the indicated \(q\) and the data from Lemma~\ref{lem:choose}.
Use Proposition~\ref{prop:encode} or
Lemma~\ref{lem:empty-default}, respectively, choosing \(\eta\) small
enough for Lemma~\ref{lem:joint}. Lemma~\ref{lem:balance}
reduces the optimization to exactly that lemma. All bounds
on the number of exceptional labels and on the coefficients
are independent of \(\eta\), so every requirement on \(q\)
was fixed in advance. Equal root and color weights and the
unique label vector give the asserted unique optimum.
In the first version this implies minimality. In the
second only a binary test could allow a repeated entry,
and its diagonal is absent for every nondefault label
paired with itself. All weights lie in \(\Q(b)\) by the
rational choice of \(w_0\).
\end{proof}

\section{Products mapping to the pattern}\label{sec:product}

We need a product assertion uniform in the number of labels
within a group. Otherwise a requirement on \(q\) could depend
on the algebraic data in Lemma~\ref{lem:choose}.
We give the argument for ordered tuples so that the same proof
works for uniform densities.

\begin{proposition}\label{prop:product}
For all sufficiently large \(q\), let \(A_1,\ldots,A_d\)
be rainbow palettes, \(d\ge1\), satisfying
\[
               \lambda(A_i)>1-\binom k2/q .
\]
For each \(i\), let \(E_i\) be a rainbow extension covering
every pair of distinct labels of \(A_i\). If
\(\prod_i E_i\to P\) for the pattern of
Appendix~\ref{sec:pattern}, then \(A_j\to P\) for some \(j\).
The bound on \(q\) is independent of \(d,\tau,\sigma\) and
the orders of the palettes.
\end{proposition}

\subsection{Recovery of types, colors and labels}

\begin{proof}[Proof of Proposition~\ref{prop:product}]
Fix \(h\) so large that
\[
                   h/(R+mM)>(D_2+2)k .
\]
For \(d=1\) restrict the map to \(A_1\). Otherwise designate
all groups inner and the \(q\) roots outer. Every clique in
the product has at most \(mM(k-1)\) inner members. Indeed,
\(k\) members with the same group and color would give
a forbidden tuple in \(P\). No tuple repeats a root.

Apply Lemma~\ref{lem:profiles} with \(b=mM(k-1)\) and
\(l=h\). For each label \(x\) of
\(A_j\), the list \((\phi(x,w_a))_{a=1}^h\) has a single
root type or a single group and color on at least
\(h/(R+mM)\) positions. Keep those positions.

If the choice is a root type, send \(x\) to any individual
root appearing there. Root choices for distinct labels are
distinct. For a group and color, send \(x\) to a label
appearing at least \(k\) times there if one exists, retaining
just positions with that label. Otherwise send it to label
zero of the given group and color, keeping the full selected
list. Call this last choice a default.

Consider a tuple of \(A_j\). We must verify its images under
these fixed choices. For all entries except defaults choose
distinct retained positions. There are at least \(k\) choices
at each step. For any completion by distinct positions for
the defaults, the original images form an allowed tuple by the
clique property. The individual root choices preserve root
distinctness and type, and all group and color choices are
unchanged. Thus there is at most one binary or \(r\)-ary test
to verify.

Choose positions for defaults one at a time. In the test keep
the labels already chosen and set all defaults still to come
to zero. In the slot being chosen we can replace zero by the
actual label while preserving the test, since at most \(D_2\)
labels are exceptional by \eqref{eq:default} and the test
construction. Each occurs fewer than \(k\) times on this
list and fewer than \(k\) positions have been used. The choice
of \(h\) leaves an available position. If a slot is untested,
any available position suffices. At the end the test has the
same result as on the fixed assignment, and it accepts the
actual tuple. The positions may vary from tuple to tuple.
This proves \(A_j\to P\).
\end{proof}

\section{Finite obstructions and the two hypergraphs}\label{sec:single}

Fix a pattern from Proposition~\ref{prop:balance} with
\(\beta=\lambda(P)\). We take \(q\) sufficiently large for all
preceding estimates. The strict inequality
\[
                 \beta>\rho_k\ge1-\binom k2/q
\]
follows from the derivative at zero and the union bound. Also
\(\beta<1\) because each constant tuple is forbidden.

\subsection{A bound on witnesses from the positive support}

A minimal pattern has bounded obstructions at its optimal
density by Pikhurko's theorem. In our second construction
some labels have zero weight at the maximum. Deleting
them too soon would remove the default choices in the
product argument. We give a criterion that retains all
the labels.

\begin{lemma}\label{lem:rigid-support}
Let \(P\) be a finite pattern on \(I\) with unique
maximizing vector \(z\) and \(0<\lambda(P)=\beta<1\).
Write \(A=\supp z\). Suppose the restriction \(U=P[A]\)
is a simple \(k\)-graph and the sets
\[
 L_i=\{(a_2,\ldots,a_k)\in A^{k-1}:
                   (i,a_2,\ldots,a_k)\in P\},\qquad i\in I ,
\]
are pairwise distinct. There is a bound \(N=N(P)\) such
that every simple \(k\)-graph of Lagrangian greater than
\(\beta\) contains a subgraph of order at most \(N\)
which does not map to \(P\).
\end{lemma}

\begin{proof}
Use product measure \(z^{k-1}\) on \(A^{k-1}\). By the
first derivative conditions every \(L_i\) has measure at
most \(\beta\), with equality for \(i\in A\). Hence no
\(L_i\) with \(i\in A\) is contained in another link.
Also the intersection of any two distinct links has
measure strictly less than \(\beta\), with a fixed gap
by finiteness. Every map \(U\to P\) acts on \(A\) as an
automorphism of \(U\) preserving \(z\). Indeed the
pushforward of \(z\) is optimal, hence equals \(z\).
The map therefore permutes \(A\), and a permutation
preserving edges is an automorphism.

Suppose for a contradiction that for unbounded \(n\)
there is a simple \(G\) of value greater than \(\beta\)
all of whose induced subgraphs on at most \(n\) vertices
map to \(P\). Restrict to a positive optimizing support
and call its weights \(\mu\). At each vertex the probability
of completing an edge with \(k-1\) independent \(\mu\)-draws
equals \(\lambda(G)>\beta\). All error terms below tend
to zero as \(n\) grows along this sequence.

For a map \(f:U\to G\) say a vertex \(v\) is forced to
\(a\in A\) if every tuple in \(L_a\), mapped by \(f\),
completes \(v\) to an edge. For any map \(g\) to \(P\)
on the subgraph induced by \(f(A)\cup\{v\}\), we have
\(gf=\sigma\) for
some automorphism of \(U\). Consequently
\(L_{\sigma(a)}\subseteq L_{g(v)}\), so \(g(v)=\sigma(a)\).
In particular the forced classes are disjoint.

We claim that some \(f\) forces mass \(1-o(1)\). Draw
\(n\) vertices independently with law \(\mu\) and fix a
map of the sampled subgraph to \(P\). Let \(y\) be the
empirical law of its labels and \(d\) the probability
that \(k\) independent uniform sample positions give
an edge of \(G\). Then
\[
       d\le\Lambda_P(y)\le\beta,\qquad
       \mathbb E d\ge \frac{(n)_k}{n^k}\lambda(G).
\]
It follows that \(y\) tends to \(z\) in probability by
uniqueness and compactness. The probability that a tuple
of sample positions maps to an allowed tuple but fails to
be an edge is \(o(1)\), averaging over the sample.

Choose \(|A|\) independent uniform positions as the images
of the vertices of \(U\), and another independent position
as \(v\). With probability bounded away from zero the
first positions give a map \(f:U\to G\). Indeed the
probability of drawing their prescribed labels is
\(\mathbb E\prod_{a\in A} y_a\to\prod_{a\in A}z_a>0\),
and each required edge can fail on this event with
probability \(o(1)\). Whenever \(f\) is a map, its labels
are given by an automorphism \(\sigma\). Except with
probability \(o(1)\) the label of \(v\) is in \(A\), say
\(\sigma(a)\). Each required edge forcing \(v\) to \(a\)
then has an allowed label tuple. Since \(U\) is simple,
each such test uses \(k\) independently chosen positions.
A union bound over the fixed list of possible tests shows
that the probability of a map \(f\) with \(v\) unforced
is \(o(1)\). These two probability statements concern
only the sampled vertices at the chosen positions.
Their joint law differs from independent \(\mu\)-draws
by \(O_P(1/n)\) in total variation, by the chance of a
coincidence of positions. Indeed, conditional on their
indices being distinct the selected draws are independent
with law \(\mu\). Averaging over \(f\) proves the
claim.

Fix such an \(f\), and let \(w_a\) be the mass forced to
\(a\). Every edge on forced vertices respects \(U\), by
mapping it together with \(f(U)\) to \(P\) and undoing
the automorphism. Edges with any unforced vertex have
total probability \(o(1)\). Thus
\[
                    \Lambda_U(w)\ge\beta-o(1).
\]
Since \(\sum w_a=1-o(1)\), uniqueness gives \(w\to z\)
on \(A\).

For any vertex \(v\) let \(B_v\subseteq A^{k-1}\) consist
of the ordered lists of forced classes completing \(v\)
to an edge, recording one witnessing edge per list.
Under the product weights \(w^{k-1}\) its measure is at
least \(\lambda(G)-o(1)\), uniformly in \(v\), since
unforced vertices have negligible mass. The same lower
bound up to \(o(1)\) holds with \(z^{k-1}\). Consider a map
to \(P\) on the subgraph induced by \(f(A)\), \(v\) and all
vertices of its recorded witnesses. If it agrees with
\(\sigma\) on \(f(U)\), each witness vertex forced to \(a\)
maps to \(\sigma(a)\), since all edges forcing it are present.
Thus the image \(i\) of \(v\) satisfies
\[
                          \sigma(B_v)\subseteq L_i .
\]
The intersection gap shows that for each \(\sigma,v\)
there is at most one such \(i\) when \(n\) is large.

For each automorphism \(\sigma\) of \(U\), either there
is a vertex with no choice, or the unique choices on all
vertices violate some edge, since \(G\) does not map to
\(P\). Retain that vertex or that edge and the recorded
witnesses of its vertices. Take the subgraph induced by
\(f(A)\) and all vertices retained over all \(\sigma\).
It has at most
\[
 |A|+|\operatorname{Aut}(U)|\,k\bigl(1+(k-1)|A|^{k-1}\bigr)
\]
vertices and admits no map to \(P\). For large \(n\) this
contradicts the choice of \(G\).
\end{proof}

\begin{lemma}\label{lem:separate-links}
For the version with zero default weight, the pattern of
Proposition~\ref{prop:balance} satisfies the hypotheses of
Lemma~\ref{lem:rigid-support}.
\end{lemma}

\begin{proof}
On the positive support there are no repetitions in any
tuple. Every pair of distinct positive labels is covered
by an edge there, since otherwise we could merge their
weights without a loss, contrary to uniqueness. Thus
their links are distinct. A default label and a positive
label also occur together with \(k-2\) other positive
labels. For a root or a different group use distinct
roots for the remaining entries. In the same group a
binary test can accept the pair of colors, since the
diagonal for a default and a nondefault label is present
at \(a=1\), and the permutations allow any prescribed
off-diagonal pair. Root type sums can be chosen freely
for large \(q\). The resulting link tuple contains the
positive label itself and distinguishes the two links.

For two defaults in different groups, test against an
active label in the first group with the first default's
color, and use roots giving type parameter \(a=M\).
The first diagonal is then absent, while the second
default gives an edge by the distinct groups rule.
For two defaults of the same group their colors differ.
Use the same test, choosing the permutation to accept
the off-diagonal pair. These cases exhaust the labels.
\end{proof}

\subsection{A common obstruction above the optimum}

\begin{lemma}\label{lem:witness}
There is a finite rainbow palette \(W\) which does not map
to \(P\) and maps to every finite palette of Lagrangian
greater than \(\beta\). There is also a symmetric rainbow
version \(W_{\rm o}\) with the latter condition restricted
to symmetric rainbow targets.
\end{lemma}

\begin{proof}
For the first version of \(P\), Pikhurko's finite-pattern
theorem \cite[Theorem 3 and Section 3.4]{Pik}
provides a bound \(N\) such that forbidding the \(k\)-graphs
on at most \(N\) vertices not mapping to \(P\) has density
\(\beta\). Indeed, the pattern constructions in that case are
the complete blowups of the pattern, allowing empty parts.
Minimality in this version was proved in
Proposition~\ref{prop:balance}. Thus every simple graph
of Lagrangian greater than \(\beta\) has a subgraph of
order at most \(N\) not mapping to \(P\). Indeed a
sufficiently large blowup has density above \(\beta\)
by a fixed margin, and one can project the resulting
obstruction back to the graph. For the second version
this conclusion is supplied directly by
Lemmas~\ref{lem:rigid-support} and~\ref{lem:separate-links}.

Let \(Q'\) be any rainbow palette of value greater than
\(\beta\) covering all pairs. Form a simple \(k\)-graph on the labels of \(Q'\) by including
the underlying set of each allowed tuple. Its Lagrangian is
at least \(\lambda(Q')>\beta\). Restrict to the labels of the bounded obstruction just
obtained. The induced subpalette on them cannot map to \(P\),
by symmetry of \(P\).

Use the selection in Section~\ref{sec:profiles} with
\(\mathcal P\) the failure of a map to \(P\). The preceding
argument bounds the witness order by \(N\). Now the product
\(W\) in \eqref{eq:W} maps to every required target, and
Proposition~\ref{prop:product} rules out \(W\to P\) since
each \(A_i\) fails to map to \(P\). The bound \(N\) may depend
on the whole pattern since the lower bound on \(q\) in
Proposition~\ref{prop:product} is independent of \(N\). For \(W_{\rm o}\) take the symmetric closure of \(W\),
adding all permutations of every tuple. This changes neither
the obstruction to \(P\) nor the maps to symmetric targets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Choose \(q,\tau,\sigma\) by Lemma~\ref{lem:choose},
taking the prescribed lower bound on \(q\) large enough for
Propositions~\ref{prop:balance} and~\ref{prop:product}.
Then \(\beta=b\). Apply Lemma~\ref{lem:witness} to either
version of the pattern.

For ordinary density, take \(F\) to be the \(k\)-graph of
\(W_{\rm o}\). Blowups of \(P\) avoid \(F\) and approach
\(\beta\). Since \(F\) maps to every finite \(k\)-graph of
value above \(\beta\), \eqref{eq:hom} gives \(\pi(F)=\beta\).

For uniform density, Lin, Sun, Wang and Zhou~\cite[Theorem 1.6]{LSWZ}
show that some \(k\)-graph admits a face coloring by \(W\) and
none by \(P\) if \(W\) maps neither to \(P\) nor to its reversal.
Here the reversal equals \(P\). Take such a graph \(H\).
The palette \(P\) gives the lower bound in \eqref{eq:face},
and every palette of value above \(\beta\) receives \(W\),
hence colors \(H\). Both graphs have an edge since an edgeless
graph admits either coloring by \(P\). Proposition~\ref{prop:balance}
and its proof give all assertions on the weights.
For the second version restrict \(P\) to its positive
support after these two graphs have been constructed.
Restriction preserves admissibility and the optimum,
and the restricted pattern is a simple \(k\)-graph
with a unique full-support maximizer. For necessity,
any finite palette has a rational objective of degree \(k\),
so the argument of Appendix~\ref{sec:critical} applies also to
palettes without symmetry.
\end{proof}

\section{Recursive patterns for triples}\label{sec:recursive}

We now seek a finite recursive description for the algebraic
ordinary densities excluded by Proposition~\ref{prop:necess}.
We use Pikhurko's
recursive patterns~\cite{Pik}. In such a pattern certain labels
are marked. No allowed triple may repeat a marked label.
Inside each marked part of a blowup we may apply the same
construction again, stopping after any finite number of steps.
For a weight vector \(\mu\) put
\[
    D(\mu)=1-\sum_{a\ {\rm marked}}\mu_a^3 .
\]
If the nonrecursive polynomial is \(P\), the recursive value is
\(\sup_{D(\mu)>0}P(\mu)/D(\mu)\). Indeed, an upper bound
\(b\) on this ratio gives \(P(\mu)+b(1-D(\mu))\le b\)
at every split. Induction bounds all finite constructions.
Repeating any fixed split approaches the ratio by a geometric
series, with finite blowups approximating the weights. We
shall attain the ratio with positive weight on every label.

At a nontrivial split we use the structure of
Appendix~\ref{sec:pattern} with \(k=r=3\), marking one
distinguished nonzero label in every group and every color.
Write \(Z=S z_*\) for its rescaled mass under the conditional
label law. Here the subscript \(*\) denotes the distinguished
label, and \(S\) is the absolute integer in
Proposition~\ref{prop:encode}. At uniform colors and equal
group weights the contribution from all recursive terms is
\[
        b\,\frac{w^3}{m^2 M^2}\left(\frac ZS\right)^3
                = B b\omega Z^3,\qquad
        B=\theta w^3/m^2,\qquad
        \omega=\frac1{36S^3}.
\]
This uses \(\theta=36/M^2\). With \(A=3\alpha w^2(1-w)/m\),
the part of the objective that depends on the label law
therefore has the form
\[
                       A Q+B(H+b\omega Z^3).
\]
We shall keep \(q,m,M\) fixed while varying the algebraic input
over a whole interval. All new absolute bounds below will be
chosen independently of these integers.

\subsection{Changing the order of the real critical values}

Here is the reason a marked coordinate helps. Suppose an
objective \(F_b=F_0+B b\omega Z^3\), with \(F_0\) cubic, has
a critical point at \(Z=1\). Suppose at a conjugate point
with \(Z=Z_i\) the objective \(F_{b_i}\) is critical, and
its value differs from the first by \(\Delta_i=b_i-b\).
Along the line from the first point to the second,
\(F_b\) has increment \(\Delta_i(1-B\omega Z_i^3)\) and
final derivative \(-3B\omega\Delta_i Z_i^2(Z_i-1)\).
Its initial derivative is zero. Thus its initial second
derivative is
\begin{equation}\label{eq:reverse}
                     6\Delta_i(1-B\omega Z_i^2).
\end{equation}
For a larger real conjugate we can take \(Z_i\) so large
that this expression is negative. Only the original critical
point needs to lie in the simplex.

Fix \(b\in(0,1)\) real algebraic of degree \(n+1>1\),
\(K=\Q(b)\), and positive rational \(A,B\) with \(B<1\).
Take \(\tau,\sigma\in K\cap(0,1)\) satisfying \eqref{eq:affine}.
We index
conjugates by \(i=0,\ldots,n\), writing \(b_i,\tau^{(i)},\sigma^{(i)}\)
for the conjugates of the three scalars. For any parameter \(\beta\)
consider the form
\begin{equation}\label{eq:recmodel}
 F_\beta(X,Z)= A Q_0(X)+B\big(G_0(X)+(Z-1)L_0(X)
                         -(Z-1)^2+\beta\omega Z^3\big).
\end{equation}
The degrees of \(Q_0,G_0,L_0\) are at most two, three and
two, respectively.

\begin{lemma}\label{lem:recmodel}
There is a real model \eqref{eq:recmodel} with affinely
independent \(p_i\in\CC^n\) and numbers \(Z_i\) respecting
conjugation, \(p_0=0,Z_0=1\), such that
\begin{equation}\label{eq:jets}
 Q_0(p_i)=\tau^{(i)},\quad F_{b_i}(p_i,Z_i)=A\tau^{(i)}+B\sigma^{(i)},
           \qquad\nabla F_{b_i}(p_i,Z_i)=0 .
\end{equation}
Moreover \(\nabla Q_0(0)=0\) and \(F_b\) has negative
definite Hessian at \((0,1)\). The values \(Z_i\) for
\(b_i>b\) may avoid any prescribed countable set.
\end{lemma}

\begin{proof}
Use a conjugation-compatible basis \(p_1,\ldots,p_n\), as
in Lemma~\ref{lem:jets}. Take \(Z_i=1\) except at larger
real conjugates, where \(Z_i>(B\omega)^{-1/2}\) can be chosen
freely with the indicated exceptions. Choose \(Q_0\) with
constant \(\tau\), no linear term and the required values,
using pure squares in the coordinates of this basis. Choose
the quadratic \(L_0\) by prescribing
\[
 L_0(p_i)=2(Z_i-1)-3b_i\omega Z_i^2,\qquad
 \nabla L_0(0)^t p_i=2(1-3b\omega)(Z_i-1).
\]
The constant, linear terms and pure squares suffice.
The remaining values and \(X\)-gradients in \eqref{eq:jets}
can be set by cubic interpolation of \(G_0\).
All these choices respect complex conjugation.

For the Hessian at \((0,1)\), the pure \(Z\)-direction is
strictly negative and orthogonal in this form to
\(d_i=(p_i,Z_i-1)\) by the gradient prescription on \(L_0\).
By \eqref{eq:affine},
\(A(\tau^{(i)}-\tau)+B(\sigma^{(i)}-\sigma)=\Delta_i\), so the
diagonal entries in the \(d_i\) directions are
\eqref{eq:reverse}. They are strictly negative for real \(b_i\).
The remaining off-diagonal entries can be set at will,
compatibly with conjugation. In barycentric coordinates of
the \(p_i\), adding \(t_0 t_i t_j\) to \(G_0\), for
\(1\le i<j\le n\), preserves all first jets and changes just
the indicated mixed entry and its transpose. Set the mixed
entries to zero except on pairs of conjugate indices, where
we take a negative real number of magnitude larger than that
of the diagonal entry. On vectors with coordinates \(z,\bar z\)
the corresponding block then contributes a strictly negative
quantity for \(z\ne0\). This proves negative definiteness
on the real space.
\end{proof}

\subsection{An integral interaction with the marked coordinate}

To apply Appendix~\ref{sec:arith}, we can shrink \(X\) arbitrarily.
We cannot do the same with \(Z\), which records an actual part
mass in the recursive term. The difficult term of
\eqref{eq:recmodel} is \((Z-1)L_{0,2}(X)\), where \(L_{0,2}\)
is the homogeneous quadratic part of \(L_0\). We approximate
this term by optimizing an integral interaction, then restore
all the critical equations \emph{exactly} by affine and cubic
interpolation.

Put \(D_*=8(S+1)\). Let \(T\) be a direct sum of signed path
Laplacians. The path Laplacian has quadratic form
\(\sum_{j=1}^{l-1}(Y_j-Y_{j+1})^2\) on a path of order \(l\).
Its operator norm is at most four and it has nonzero eigenvalues
arbitrarily close to zero as \(l\) grows, by testing the
Rayleigh quotient on the centered sequence \(1,\ldots,l\).
For a rational matrix \(U\) set
\begin{align}
 R(X,Z,Y)&=-D_*\norm{Y-UX}_2^2+(Z-1)Y^tTY,\nonumber\\
 \widehat R(X,Z)&= X^t U^t
   \left[D_*^2(D_*I-(Z-1)T)^{-1}-D_*I\right]U X .
 \label{eq:laplacian}
\end{align}
For \(0\le Z\le S\), the latter is the maximum of the former
over \(Y\), with unique maximizing vector
\((D_*I-(Z-1)T)^{-1}D_*UX\).
At other arguments we simply use the displayed rational
function when defined.

\begin{lemma}\label{lem:laplacian}
The term \((Z-1)L_{0,2}(X)\) can be approximated arbitrarily
closely by \(\widehat R\), with two derivatives, on bounded
real \(X\) and \(Z\in[0,S]\) and at all the points \((p_i,Z_i)\).
Here the larger real \(Z_i\) in Lemma~\ref{lem:recmodel} are
chosen to avoid the poles in \eqref{eq:laplacian} for all path orders.
\end{lemma}

\begin{proof}
Decompose \(L_{0,2}\) as a sum of signed squares
\(\epsilon L(X)^2\), \(\epsilon=\pm1\), of real linear forms.
For one term take a unit eigenvector \(e\) of a path Laplacian
with small positive eigenvalue \(\lambda\), use the sign
\(\epsilon\) on the block, and temporarily take
\(UX=eL(X)/\sqrt\lambda\) there. Its contribution is
\[
              \frac{(Z-1)\epsilon L(X)^2}
                   {1-(Z-1)\epsilon\lambda/D_*}.
\]
This converges with the stated derivatives to the desired
term as \(\lambda\) tends to zero. After the orders have been
fixed, rational approximation of \(U\) preserves any strict
error bound by continuity, also at the finitely many additional
points. The exceptional poles form a countable set.
\end{proof}

Use the new objective
\begin{equation}\label{eq:effective}
 \widetilde F_\beta(X,Z)=
 A Q'(X)+B\big(G(X)+(Z-1)L(X)-(Z-1)^2
                  +\widehat R(X,Z)+\beta\omega Z^3\big)
\end{equation}
with \(L\) now affine. We can choose \(Q',G,L\) rational of
degrees at most two, three and one, and \(v\in K^n,\ \zeta\in K\)
near \(0,1\) in the given embedding, so that
\begin{equation}\label{eq:exactrec}
 Q'(v)=\tau,\qquad
 \widetilde F_b(v,\zeta)=A\tau+B\sigma,\qquad
 \nabla\widetilde F_b(v,\zeta)=0 .
\end{equation}
Indeed, approximate the model points simultaneously by
\((v_i,\zeta_i)\) as in Appendix~\ref{sec:critical}, keeping
the denominators nonzero. First impose \(Q'(v_i)=\tau^{(i)}\)
near \(Q_0\). Impose the \(Z\)-derivatives by interpolating
\[
          L(v_i)=2(\zeta_i-1)-3b_i\omega\zeta_i^2
                         -\partial_Z\widehat R(v_i,\zeta_i).
\]
The \(n+1\) values are conjugate data, so \(L\) is rational.
The remaining values and \(X\)-gradients prescribe the first
jets of \(G\) and have a rational solution by the interpolation
argument. By Lemma~\ref{lem:laplacian} the resulting functions can
be taken arbitrarily close in two derivatives to the model on
the physical region with bounded \(X\).
In particular \(\norm{\nabla Q'(v)}_2\) can be as small as desired.

For some \(c_4,\delta>0\) fixed by the model we have
\begin{equation}\label{eq:recloss}
 \widetilde F_b(X,Z)\le A\tau+B\sigma
        -c_4\big(\norm{X-v}_2^2+|Z-\zeta|^2\big)
        \qquad (\norm X_2\le\delta,\ 0\le Z\le S).
\end{equation}
Near \((0,1)\) this follows by negative definiteness and
\eqref{eq:exactrec}. At \(X=0\) the model has strictly negative
second \(Z\)-derivative throughout \([0,S]\), since
\(6b\omega S<1\). On the remainder of that segment outside
a neighborhood of \(1\) there is a fixed positive gap.
Compactness and continuity give \eqref{eq:recloss} after
decreasing \(c_4,\delta\). These choices work throughout
sufficiently close approximations.

\subsection{Encoding the recursive objective}

\begin{lemma}\label{lem:encoderec}
There is a simplex with a distinguished nonzero label,
\(Z=S z_*\), and integral polynomials \(Q,H\) of degrees at
most two and three on the simplex, for which the tensor
bounds of Appendix~\ref{sec:pattern} hold with absolute constants.
For any prescribed small \(\eta>0\) we may arrange an affine
map \(X=X(z)\) and a rational quadratic \(Q'\) such that
\begin{align}
 Q(z)&\le Q'(X),\qquad Q'(v)=\tau,\qquad
                  \norm{\nabla Q'(v)}_2\le\eta,\nonumber\\
 A Q'(X)+B\big(H(z)+b\omega Z^3\big)
     &\le A\tau+B\sigma
             -c_5\big(\norm{X-v}_2^2+|Z-\zeta|^2\big).
 \label{eq:encoderec}
\end{align}
The two bounds are attained together with \(X=v,Z=\zeta\)
at a unique full-support vector. The constant \(c_5>0\) and
a bound on the Hessian of \(Q'\) may depend on the model,
independently of \(\eta\). The supremum of \(\norm{X-v}_2\)
on the simplex can be made arbitrarily small.
\end{lemma}

\begin{proof}
Use \eqref{eq:effective} and set \(X=\nu u\) for small
rational \(\nu>0\). We describe the changes to the proof
of Proposition~\ref{prop:encode}. Keep the argument \(Z\)
as a separate coordinate, with no shrinking. Replace
\(\widehat R\) by \(R\) from \eqref{eq:laplacian}. This cannot
increase the objective on the indicated domain.

Apply the disjoint-product construction
\eqref{eq:graderr}--\eqref{eq:extended} to the cubic part of
\(G\), using \(v_i\) as interpolation points. This replacement
requires no concavity of \(G\) alone. It increases the right
side available to the objective by at most
\(B\kappa^2\norm{X-v}_2^2/4\), and is exact at \(X=v\)
with unique designated auxiliary vector. Choose \(\kappa\) so
that this cost is less than half of the quadratic loss in
\eqref{eq:recloss}. We may take \(c_5=c_4/2\).

In the nonrecursive part of \(H\) retain the following terms
with their integral coefficients.
\[
 V(y)-C\norm y_2^2,\qquad
 -(Z-1)^2-D_*\norm Y_2^2+(Z-1)Y^tTY .
\]
Here \(y\) is the disjoint-product vector and \(Y\) is the
path vector. What remains in \(Q',H\) is rational of degree
at most two. In each, the constant term and the linear term
in \(Z\) are bounded in absolute value by four, since the
model has \(L_0(0)=-3b\omega\) and
\(G_0(0)=\sigma-b\omega\). Handle these terms separately
by the bounded-incidence square substitutions of
Appendix~\ref{sec:arith}. We include their absolute norm
constant in \(C_0\) when choosing \(S\).

Every other coefficient of these remaining quadratics can be
made arbitrarily small. Indeed terms involving \(u\) carry a
factor \(\nu\), and the terms involving \(y\) with no \(u\)
use \(J(0)\to0\) as before. For clarity, first choose the path
blocks and rational \(U\) sufficiently accurately, then the
number of disjoint products for a neighborhood of the model
data. Now the dimensions for Lemma~\ref{lem:matrix} are fixed.
Choose \(\nu\) sufficiently small, then choose the conjugate
points so close that \(\norm v_1<\nu^2\) and \(\zeta\) is
arbitrarily close to one. This last step is possible with the
path blocks already fixed. For fixed \(U,T\) the optimal \(Y\)
at \(v,\zeta\) tends to zero. All coefficients with a factor
\(\nu\) have the required bounds since the polynomials stay
in a bounded coefficient set. Lemma~\ref{lem:matrix} applies.

At equality the input coordinates \(u,y,Y\) have total
absolute value less than one and \(0<Z<2\). All the extra
quadratic variables have total absolute value less than
\(20 C_0\) by the preceding estimates. Change signs, fix
vanishing variables at zero, and scale the remaining variables
by \(S\) as in Proposition~\ref{prop:encode}, with a common
slack label. This gives \(Z=S z_*\) since its designated
value is positive. The estimates and uniqueness follow from
the separate equalities in the maximizations.

The only terms for which the incidence of a variable can
grow are those from \(Z Y^tTY\). Their coefficients are
absolutely bounded after scaling. Their symmetric tensor still
satisfies \eqref{eq:default}. With two slots fixed, one can
either put the distinguished label in the remaining slot or,
if it already occurs, choose a path neighbor of the other
fixed label or that label itself. There are boundedly many
choices. This proves the tensor bounds without any dependence
on the path orders.
\end{proof}

\subsection{A fixed interval of recursive values}

\begin{proposition}\label{prop:rec}
There is a fixed open interval \(J\subset(0,1)\) on which
every real algebraic number is the value of a minimal
recursive triple pattern. Their top levels have uniformly
bounded numbers of roots, groups and additional colors and
a common exception bound \eqref{eq:default} for the tests.
There is at most one marked label per group and color,
and the default is unmarked. No allowed triple repeats a marked label.
\end{proposition}

\begin{proof}
Increase the absolute tensor bounds of
Appendix~\ref{sec:pattern} to include Lemma~\ref{lem:encoderec}
before choosing \(M\), then \(R,m\), and finally a single
sufficiently large multiple \(q_0\) of \(R\). The order of
choices is legitimate because the bounds in that lemma only
use \(S,C_0\) and absolute constants. Use the interval
\[
 J=(M_{q_0}(1/4,1/2), M_{q_0}(3/4,1/2)).
\]
The rational inputs are already covered by
Proposition~\ref{prop:balance} without marks, at this same
\(q_0\). For any irrational algebraic \(b\in J\) use the
rational \(w_0\) and the solution of \eqref{eq:match}. The
argument in Lemma~\ref{lem:choose} giving \eqref{eq:affine}
is unchanged for any real algebraic \(b\). Use
Lemma~\ref{lem:encoderec} with
\(A=3\alpha w_0^2(1-w_0)/m,\ B=\theta w_0^3/m^2\).

Mark the distinguished label for every group and color.
In the binary construction, for the pair of distinguished
labels change \(b_{**}\) to \(d_{**}/M\). This makes the
diagonal of that color matrix zero for every type, with
unchanged regular degree. The quadratic loss in
\eqref{eq:phase} only increases, since
\(d_{**}/M\ge3/8>1/4\). The change adds at most one exception
to the label bound. The ternary test uses distinct colors,
so repetition of a marked label is impossible.

Let \(P(\mu)\) be the top polynomial. We show
\begin{equation}\label{eq:top}
       P(\mu)+b\sum_{a\ {\rm marked}}\mu_a^3\le b .
\end{equation}
Equal weights at the roots and groups, total group mass
\(w_0\), uniform colors and the designated label vector
attain \(b\) by \eqref{eq:match} and \eqref{eq:encoderec}.
We need consider only a maximum attaining at least \(b\)
with \(D(\mu)>0\). Point masses at marked labels already
give equality.

Here are the details allowing the use of
Lemma~\ref{lem:balance}. If a marked label has mass \(p<1\),
the objective is bounded by
\[
           bp^3+3p(1-p)^2+(1-p)^3 .
\]
For \(p\ge1/2\) this is less than \(b\) when \(b\) is
sufficiently close to one, since
\((1-p)(1+2p)/(1+p+p^2)\le 4/7\) there.
For \(p<1/2\) the missing probability on the first two
positions equal to this label is at least \(p^2-bp^3\),
so every such mass is \(O(q_0^{-1/2})\). There are only
\(mM\) marked labels. Their total cubic correction is
\(O(q_0^{-3/2})\). The loss in the top polynomial from
triples in a single group and color therefore still gives
\(w=o(1)\). Also the corrected objective is bounded by
\(A_{q_0}(w)\), since even with correction repeated roots
are forbidden and all other tuple weights are at most one.
Thus the same estimate for the root weights and the type
sum holds. At fixed label marginals the change of the
correction in group \(i\) from uniform colors is
\(O(x_i^3 E(u_i))\), by expanding the cubes of the weights
on the distinguished nonzero label. The linear terms cancel.
Consequently the same binary loss enforces uniform colors,
and equal root weights and \(w=O(1/q_0)\) follow as before.
All small error terms here are uniform in \(b\) and in the
label sets as \(q_0\) increases through the allowed choices.
This justifies choosing \(q_0\) once.

The expression to maximize is now \eqref{eq:phi}, with
\(H(z_i)\) replaced by \(H(z_i)+b\omega Z_i^3\), where here
\(Z_i\) is the rescaled distinguished mass in group \(i\).
At the designated vectors \eqref{eq:bulk} applies unchanged.
By \eqref{eq:encoderec} the hypotheses of Lemma~\ref{lem:joint}
hold for this replacement, with the additional loss in
\(Z_i-\zeta\). We choose \(\eta\) after fixing the contact
data. The lemma forces \(w=w_0\), equal group masses and
the designated vectors at every nontrivial equality.

This proves \eqref{eq:top}, with every nontrivial equality
using every label by the strict losses and uniqueness in
Lemma~\ref{lem:encoderec}. Finally \(P(\mu)/D(\mu)\) tends
to zero at each marked point mass, since
\(P(\mu)\le3p(1-p)^2+(1-p)^3\). Extending the ratio by
zero there makes it continuous on the compact simplex.
Its maximum on each proper face is strictly smaller than \(b\).
This proves minimality for the recursive value.
\end{proof}

\section{The ordinary triple spectrum near one}
\label{sec:all}

We apply the transformation of Li and Liu~\cite{LL}
to the fixed interval \(J\) of Proposition~\ref{prop:rec}.
We need a single threshold for the outer parameter that
works throughout \(J\). The inner patterns can have an
unbounded number of labels, and we must also allow unbounded
recursion depth.

\subsection{A bounded list of positions at every depth}

Use a word to record a label of a finite iterate of a
recursive pattern. Its letters are marked labels followed
by one unmarked label. A triple of words is accepted by
removing their common initial string of marks and applying
the top rule to the three next letters. Write \(T\) for this
relation on all finite words of the indicated form. Stopping
inside a marked part can be encoded by using the same
unmarked letter throughout that part, since constant triples
are forbidden. A finite graph maps to \(T\) precisely when it
embeds into some finite pattern construction. Indeed one may
make as many copies of each final label as needed. If a split
uses only one marked part, suppress that split.

There is an absolute bound \(K_0\) on the order of a clique
mapping to any \(T\) under consideration. If two vertices
of a clique of order at least three use the same first mark,
every third vertex must use it, so remove that common mark.
At the first remaining level no root occurs twice, and a
group with a given color contains at most two vertices,
since three entries there would fail the top test. Thus
\(K_0=q_0+2mM\) suffices.

\begin{lemma}\label{lem:words}
There is a fixed \(h_0\) with the following property for every
such \(T\). Assign to each vertex of a finite triple system
a list of words in \(T\), on at least \(h_0\) distinct
positions per vertex in a common index set. Suppose that,
for every edge, every choice of three distinct positions on
its three vertices gives an accepted triple. Then the system
maps to \(T\).
\end{lemma}

\begin{proof}
At a vertex, keep a most frequent individual root or group
and color among the current first letters. There are just
\(q_0+mM\) choices. If a label occurs at least three times
on this sublist choose it. Otherwise choose the default
label zero. Use \(h_0\) large enough that the retained sublist
has length greater than \(3(D_2+3)\), where \(D_2\) includes
all exceptions from the marks. A default can be tested using
an actual position avoiding the marked label, the finitely
many exceptional labels in \eqref{eq:default}, and two used
positions. The replacement argument in Appendix~\ref{sec:product}
therefore verifies the top test on every edge except those
whose chosen letters are three equal marks. In particular
an edge with just two occurrences of the same mark is
impossible. For the replacement, a tuple containing a default
is tested using an unmarked entry, so it must be accepted
already at the top level.

For an edge with three equal chosen marks, every position
on each of its three vertices must actually start with that
mark. To see this, fix any one position and take two distinct
positions different from it carrying the mark at the other
two vertices. Acceptance forces the marked prefix at the first
position as well. Thus for each fixed mark, on the vertices
incident with such edges we retain the \emph{entire} original
lists. Delete the common first mark and repeat on those edges.
The maximum length decreases and the number of positions
required stays fixed. Vertices without a further constraint
can finish with any unmarked label if needed. This gives
consistent words on the whole system.
\end{proof}

\subsection{The outer transformation}

For an inner value \(a\in J\cap\cA\) take the corresponding
word relation \(T\). Add \(q\) individual outer roots. Allow
every triple meeting a root unless it repeats a root, keeping
\(T\) on the remaining triples. Denote the enlarged relation
by \(T^+\). Its supremal value on finite probability vectors
is
\begin{equation}\label{eq:outer}
 \beta=\Phi_{q,3}(a)=
 \max_{0\le t\le1}
 \left(1-\frac{3(1-t)^2}q+\frac{2(1-t)^3}{q^2}-(1-a)t^3\right).
\end{equation}
Indeed \(t\) is the mass in \(T\), and equalizing root weights
maximizes each distinct-root sum. The word relation has
supremal value \(a\) by finite iteration and blowups.
For \(q\ge3\) we have \(1-3/q<\beta<1\).

\begin{proposition}\label{prop:outer}
For all sufficiently large \(q\), independently of \(a\in
J\cap\cA\), the value \eqref{eq:outer} is the ordinary Turán
density of a single finite triple system.
\end{proposition}

\begin{proof}
By Pikhurko's theorem~\cite[Theorem 3 and Section 3.4]{Pik}
there is a finite family of graphs not mapping to \(T\)
with density \(a\). We may take all such obstructions up to
some order \(N\). In particular any finite triple system of
Lagrangian greater than \(a\) has an induced subgraph on at
most \(N\) vertices not mapping to \(T\), by projecting a
forbidden copy in a blowup.

Take a triple system of Lagrangian greater than \(\beta\)
and restrict it to a minimum optimal support \(G\), which
covers pairs. After deleting at most \(q\) vertices of \(G\)
the remaining system has Lagrangian greater than \(a\).
Otherwise place the deleted vertices at distinct roots and
bound the contribution on the other vertices by \(a\) times
the cube of their mass. Equation~\eqref{eq:outer} gives a
contradiction. A remainder with no edges has contribution
zero and is covered by the same argument.

Apply the symmetric case of Section~\ref{sec:profiles} to
the property of retaining an obstruction to \(T\) after any
\(q\) or fewer deletions. The bound there is
\(N\sum_{i=0}^q N^i\) before sampling. The product \(W\) of
\eqref{eq:W} maps to every triple system of Lagrangian above
\(\beta\), and we take at least two factors.

Suppose \(W\to T^+\). Use Lemma~\ref{lem:profiles} with
\(k=3\), \(b=K_0\) and \(l=h_0\ge3\). Indeed no outer root
can repeat and the inner members of a clique map to \(T\).
We obtain a coordinate \(j\) and \(h_0\) positions on which
distinct
vertices of \(A_j\) share no individual outer root. Delete
all vertices of \(A_j\) whose lists contain a root, at
most \(q\) in total. On the remaining vertices the lists
are in \(T\) and the hypotheses of Lemma~\ref{lem:words}
hold by the aligned clique condition. We have contradicted
the deletion property. Only \(K_0,h_0\) and the absolute
product estimates enter the lower bound on \(q\).

Thus \(W\) does not map to \(T^+\). Finite blowups from
\(T^+\) avoid \(W\) and approach \(\beta\). The maps from
\(W\) into all systems of larger Lagrangian give the reverse
inequality by \eqref{eq:hom}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:recursive}]
Fix rational \(a_1<a_2\) in \(J\). By \eqref{eq:near}, the
intervals \(\Phi_{q,3}([a_1,a_2])\) for successive large
\(q\) overlap and cover a terminal interval. Each map is
continuous and strictly increasing. The unique preimage of
an algebraic number in its image is algebraic by quantifier
elimination applied to \eqref{eq:outer}.
Proposition~\ref{prop:outer} gives the required graph.
Restricting \(T^+\) to words of bounded length gives finite
admissible patterns whose values tend to the required value.
\end{proof}

\section{Rational checks for the chain bounds}\label{low:sec:arith}

This appendix gives a finite certificate for the estimates used in
Lemma~\ref{low:lem:control}. The accompanying file
\texttt{verify\_chain.py} implements the recursions below in integer
and rational arithmetic. The inequalities, subdivision rule and
bounds on the number of subdivisions are included here to specify
the check independently.

\subsection{Bounds on the conditional values}

For a row \(G\) of the table below, the proposed bounds are
\(V_w(k)-k/4\le G(k)\) at all the listed \(k\)'s. The first row is
the argument multiplied by \(1000\), the remaining rows are values
multiplied by \(10^5\).
\begin{center}
\begin{tabular}{c|rrrrrrrr}
\(1000k\)&0&40&100&175&300&550&900&2000\\ \hline
\(X\)&5765&5265&5092&4946&4792&4636&4540&4435\\
\(Y\)&5765&5118&4728&4448&4195&3972&3850&3732\\
\(XX\)&5765&5375&5178&5018&4852&4686&4580&4470
\end{tabular}
\end{center}
Use the first two bounds for words starting with the indicated letter
and containing no consecutive \(X\)'s. The third is for an additional
\(X\) before a word of the first kind.
Interpolate linearly, extending the bounds constantly to the right.
This is valid by convexity of \(V_w(k)-k/4\) and its nonpositive
slopes. The single bottom vertex satisfies all the bounds.

Here are the polynomial tests. For each segment of an input row \(G\),
including the last unbounded segment, write
\(G(r)+r/4=\alpha+\beta r\). Substitute \(x=sz\), \(y=1-s\),
\(t=s(1-z)\) on \(0\le s\le1\), with \(z=r/(1+r)\) in the closed
interval for that segment, including \(z=1\) on the last segment.
Set
\[
 U_G=xyt+t^2(\alpha t+\beta x).
\]
By~\eqref{low:eq:bellman} the quantity to bound above is
\(U_G-k(1/2-d)^2\). For each of the eight arguments and eight
segments check that
\[
 G_{\rm out}(k)+k(1/2-d)^2-U_G\ge0
\]
for input row, letter and output row given successively by
\((X,Y,Y)\), \((Y,X,X)\) and \((X,X,XX)\). Since \(G_Y\le G_X\), this proves
the table by induction.

For the top step of \(YXXYw\), distributing mass in thousandths as
\[
 (133,0),\ (313,133),\ (190,68),\ (43,77),\ 43
\]
on its four pairs and a single remaining vertex gives
\(28916179/500000000>.0578\). Check \(U_{XX}<7/120\)
everywhere and \(U_{XX}<.0578\) unless
\(t>4/5,\ 10z>1-z,\ 5z<1-z\).

For each line below check that \(U_X-k(1/2-d)^2\) is strictly
below the specified test value unless the strict region in the
localization table of Lemma~\ref{low:lem:control} holds and \(1-s>0\).
Convert the bounds on \(r\) to linear bounds on \(x\) in terms of
\(t\). In each comparison use both endpoints of the indicated
\(k\)-interval on every box being discarded. This suffices by
affinity in \(k\). The test value at the indicated \(x_*,t_*\) is
\[
 x_* (1-x_*-t_*)t_*+x_*t_*^2 H_*+t_*^3p_*
       -k(1/2-d_*)^2 .
\]
\begin{center}
\begin{tabular}{c|c|cc|cc}
Letter& \(k\)& \(x_*\)&\(t_*\)&\(H_*\)&\(p_*\)\\ \hline
\(X\)& \([.1,.2]\)&.35&.50&\(.43\cdot.57\)& \(p_0\)\\
\(X\)& \([.5,1]\)&.44&.40&\(1/4\)&\(1/32\)\\
\(X\)& \([1,2]\)&.475&.37&\(1/4\)&\(1/32\)\\
\(Y\)& \([.5,1]\)&.25&.31&\(1/4\)&\(1/32\)\\
\(Y\)& \([1,2]\)&.235&.29&\(1/4\)&\(1/32\)
\end{tabular}
\end{center}
Here \(p_0=.43\cdot.16\cdot.41+.43\cdot.41^2/4+.41^3/32\),
using the next \(X\) and a single edge in the following chain.
The remaining tests use that single-edge weighting directly.
For part 3 of the lemma, use the \(X\)-test
\((x_*,t_*,H_*,p_*)=(.48,.36,1/4,1/32)\), which exceeds
\(.043\) even at \(k=2\), while \(G_Y<.041\) throughout \(I\).

For precision, each sign check above has the following recursion.
On its initial rectangle take the coefficients in the product
Bernstein basis of degree three in both variables after rescaling
to the unit square. All the polynomials have degree at most three
in each variable. To obtain the coefficients in one variable from
values \(a,b,c,d\) at \(0,1/3,2/3,1\), use
\[
 (6a,-5a+18b-9c+2d,2a-9b+18c-5d,6d)/6.
\]
Apply this in both directions. Accept a box if every inequality
describing the exceptional open region, when present, has all
coefficients strictly positive after moving terms to the left.
Otherwise accept if all the required differences have positive
coefficients, allowing zero in the non-strict table test.
This is sufficient as the basis functions are nonnegative and sum
to one. In all other cases bisect both axes and test the four
children. In one direction, with coefficients \(a,b,c,d\) and
\(e=a+3b+3c+d\), the two lists after multiplication by eight are
\[
 (8a,4(a+b),2(a+2b+c),e),\quad
 (e,2(b+2c+d),4(c+d),8d).
\]
The three table tests visit respectively \(1236,732,756\) boxes.
The top tests visit \(196\) in total, the five localization tests
\(112,224,124,548,272\). The greatest depth is seven with initial
depth zero.

\subsection{Curvature}

Here are rational bounds for checking~\eqref{low:eq:hess}.
Use \(.23\le H\le.25,\ 1/32\le p\le.058\). Divide the closed
\(d,t\) rectangles in the last two lines of the localization table
into squares of side \(.005\), giving \(1876\) squares. For each
\([u,v]\times[l,t_+]\), bound \(b,B,C,|g_2|\) by intervals
\([b_0,b_1],[B_0,B_1],[C_0,C_1],[r_0,r_1]\) by direct substitution
of lower and upper endpoints, treating appearances independently.
For \(Y\) use
\(C=2(bd-H)+6(H-p)t\), \(|g_2|=(1-d)/t\), and for \(X\)
use \(|g_2|=d/t\). Put \(e=.06t_+\). It suffices to lower bound
\(D\) at \(k=.5\) and \(m=.06\), since increasing \(k\) or
decreasing \(m\) adds a positive semidefinite matrix with the
other parameters fixed. For the check set
\[
 A_*=1+2l-e,\qquad C_*=C_0-er_1^2,\qquad
 B_*=\begin{cases} B_1+er_1 &(X),\\
                    B_1-.06l r_0 &(Y).\end{cases}
\]
Check \(B_0>0\) and for \(Y\) also \(B_0-er_1>0\). Then check
\(C_*>0,\ D_*=A_*C_*-B_*^2>1/10\). These give the claimed
definiteness and determinant bound.

For the derivative tests discard a square if \(u>1/2\) or
\(1-2v>b_1 t_+^2/(1/2+t_+)\), using the critical equation. Otherwise
put
\[
 \delta=\min\{1-2u,b_1t_+^2/(1/2+t_+)\},\qquad
 E=\begin{cases}
 C_1+r_1B_1 &(X),\\
 \max(C_1-r_0B_0,r_1B_1-C_0)&(Y).
 \end{cases}
\]
The remaining two checks on every retained square are
\(\delta^2 C_1<.06 D_*\) and \(\delta E<.95lD_*\).
The formulas in the proof of Lemma~\ref{low:lem:control} give the
claimed bounds directly.

\section{A counterexample to the input tests in version 1.0}
\label{app:old}

In \href{https://github.com/GhoulRabbit/computation-single-turan-spectra/tree/v1.0}{version 1.0}
the internal stem digits ran from \(d_i\) to \(d_1\) down
the tree. The root's \(I\)-image had the two zero flags
and successive images followed \(N_2\). Nothing identified
the first image with the leaf reached by the zero stem.
We show that Lemma 2.1(i) and Lemma 4.1(ii) of that version
both fail. We use its parameters in this appendix. They
were \(a=2^{20}\), \(64a\) all-path roots and \(10^6a\)
roots per verification relation. In its box the recursion
\eqref{eq:rec} has \(57.6a/h\le G\le C_i\le 80a/h\)
and \(.9a/h\le A_j\le1.1a/h\), hence
\(1/100<A_j/C_i<1/40\). The first weight satisfies
\(x_0=L/C_0<1/(200ah)\) by \(L\le .22/h^2\).

Choose a universal machine that simulates arbitrary programs
with initial bit \(1\). Reserve program \(0\) for a computation
that stays at the left endpoint, accepting after one step
if the first input digit is \(a\) and after exactly four steps
otherwise. Take \(i_0=2\) and accept every one-letter word
by the table. A two-letter word passes precisely when its
second digit is \(a\), since the time limit is three steps.

Take the word \(00\) with positive path weights decreasing
by a factor of at least \(40\) at each step. Build the three
trees as in the proof of Lemma~\ref{lem:verification}, using
the old stem labels. On the actual \(4\) by \(4\) square put
the accepting history for input \(a0\). Separately add a
\(16\) by \(16\) square of enabled nonroot leaves of even
path parity, with the usual address flags, cyclic shifts
and no incoming child steps. Give it the accepting history
for \(00\). Both histories use program \(0\), the prescribed
delimiters and blanks, and the absorbing accepting state.
Send the two internal stem nodes of tree \(2\) to columns
zero and one of the extra square's first row. These images
satisfy the old tests, including the delimiter in column
two. No child test connects the extra square to a parent.

Give each extra leaf weight \(4x_2\). The shifts preserve
weights and the two input sources weigh \(x_2\) and \(2x_2\).
Separate slack slots fill all deficits, including those
from missing incoming child steps. Thus \(E=0\) although
\(00\) fails. The extra mass including slack is at most
\(11\cdot16^2\cdot4x_2\le7.04x_0\). The total is less
than \(48x_0\), by the estimate in Lemma~\ref{lem:verification}.
At the optimizer for \(M(00)\) this fits every type budget.
Filling the remaining masses as in Lemma~\ref{lem:path}
gives \(P^*\ge M(00)\) for the old construction.

Set \(B=\sup_{j\ge0} M(0a0^j)\). Every word \(w\) of length
at least two whose prefixes pass has second digit \(a\).
Decreasing all other digits of \(wa\) to zero shows
\(M(wa)\le B\). For one letter use \(M(wa)\le M(0a)\),
and for the empty word use \(M(a)\le M(0)\le M(0a)\).
Yet at every point of \(\mathcal B\), for every \(j\ge0\),
\[
 C_2(0a0^j)-C_2(00)
 \ge D(a)-A_2^2/G
 \ge (.9-1.21/57.6)a/h>.87a/h .
\]
Each of the two preceding steps in \eqref{eq:rec} retains
at least \(100^{-2}\) of this difference. Since
\(L\ge .9/(8h^2)\) and both initial coefficients are at most
\(80a/h\), the objective in \eqref{eq:ratio} for \(00\)
exceeds that for \(0a0^j\) by at least
\[
 \frac{(.9/8)^2\cdot .87\cdot 100^{-4}}{2\cdot80^2 a h^3}.
\]
This bound is uniform in the parameters and in \(j\).
Taking maxima and then the supremum gives
\(P^*\ge M(00)>B\). The new equality \(Iv=Cv\) at the
last internal stem node rules out the extra square as
an input destination.

\section*{Acknowledgment}
I asked for a complete answer to an explicit question with
a history of successive advances, and for the strongest
range supported by the constructions. This led from
rational and algebraic densities to values specified by
computation. I asked for particular attention to the
range near the smallest positive ordinary density and to
the exact value \(1/2\) for a single triple system,
and for a unified treatment of these questions.

Astra, an AI assistant from OpenAI, selected the realization
problems, including the questions of Conlon and Schülke and
of Chen and Liu, developed the constructions and proofs,
checked the literature, carried out the rational checks
and drafted and reviewed the manuscript. Astra found and
corrected the input-test error in the first computational
version and two gaps in the earlier proof at \(4/9\).
Astra also developed the proofs over all uniformities,
the construction of simple optimizers, and the refinements
on optimal weights, finite attainment and approximation
rates.


\begin{thebibliography}{99}
\bibitem{Kal}
G. Kalachev, High-dimensional expansion of product codes
is stronger than robust and agreement testability,
\arxiv{2308.02889v1}.
\end{thebibliography}
\end{document}